\documentclass[10pt,twoside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathptmx}
\usepackage[scaled=.9]{helvet}
\usepackage{courier}
\usepackage[paperwidth=155mm,paperheight=235mm,textwidth=119mm,textheight=193mm,inner=19mm,top=20mm,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,array,booktabs,longtable,multicol,microtype,enumitem,graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,shadings,decorations.pathreplacing}
\usepackage[most]{tcolorbox}
\usepackage[font=small,labelfont={bf,sf}]{caption}
\usepackage{titlesec,fancyhdr,makeidx}
\makeindex
\definecolor{bookblue}{RGB}{18,44,92}
\definecolor{bookgold}{RGB}{206,152,34}
\definecolor{kA}{RGB}{190,40,45}\definecolor{kB}{RGB}{35,90,175}\definecolor{kC}{RGB}{40,130,70}\definecolor{kD}{RGB}{225,130,20}
\titleformat{\part}[display]{\centering\sffamily\color{bookblue}}{\Large Part \thepart}{14pt}{\Huge\bfseries}
\titleformat{\chapter}[display]{\sffamily\color{bookblue}\raggedright}{\large Chapter \thechapter}{6pt}{\LARGE\bfseries}[\vspace{4pt}{\color{bookgold}\titlerule[1pt]}]
\titlespacing*{\chapter}{0pt}{10pt}{22pt}
\titleformat{\section}{\sffamily\large\bfseries\color{bookblue}\raggedright}{\thesection}{.7em}{}
\titleformat{\subsection}{\sffamily\bfseries\raggedright}{\thesubsection}{.7em}{}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\sffamily\thepage}}
\newtheoremstyle{bk}{8pt}{8pt}{\itshape}{}{\sffamily\bfseries}{.}{.5em}{\thmname{#1}\thmnumber{ #2}\thmnote{ {\mdseries(#3)}}}
\newtheoremstyle{bkup}{8pt}{8pt}{\upshape}{}{\sffamily\bfseries}{.}{.5em}{\thmname{#1}\thmnumber{ #2}\thmnote{ {\mdseries(#3)}}}
\theoremstyle{bk}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{bkup}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{chapter}
\newtcolorbox{principle}[2]{enhanced,colback=bookgold!7,colframe=bookgold,boxrule=.6pt,arc=1pt,left=8pt,right=8pt,top=6pt,bottom=6pt,fonttitle=\sffamily\bfseries,coltitle=black,colbacktitle=bookgold!30,title={Principle #1\quad #2}}
\newtcolorbox{status}{enhanced,breakable,lines before break=5,colback=bookblue!4,colframe=bookblue!45,boxrule=.5pt,arc=1pt,left=8pt,right=8pt,top=5pt,bottom=5pt,fonttitle=\sffamily\bfseries\small,coltitle=bookblue,colbacktitle=bookblue!10,title={What is proved, what is assumed, what is open},fontupper=\small}
\newenvironment{chapterabstract}{\begin{quote}\small\itshape}{\end{quote}\medskip}

\newcommand{\RR}{\mathbb R}\newcommand{\CC}{\mathbb C}\newcommand{\ZZ}{\mathbb Z}
\newcommand{\HH}{\mathbb H}\newcommand{\FF}{\mathbb F_4}
\newcommand{\Hur}{\mathcal H}           
\newcommand{\TT}{2T}                    
\newcommand{\La}{\Lambda}\newcommand{\Lap}{\Lambda'}  
\newcommand{\Mir}{\mathsf W}            
\newcommand{\GG}{G_{\mathrm{SM}}}       
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Real}{\operatorname{Re}}\newcommand{\diag}{\operatorname{diag}}
\newcommand{\SU}{\mathrm{SU}}\newcommand{\U}{\mathrm{U}}\newcommand{\SO}{\mathrm{SO}}\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\g}[1]{\gamma\!\cdot\!#1}   
\newcommand{\norm}[1]{\lVert#1\rVert}\newcommand{\abs}[1]{\lvert#1\rvert}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\setlist{nosep,leftmargin=1.6em}
\usepackage[hidelinks]{hyperref}
\assignpagestyle{\part}{empty}

\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{1.5em}{2.9em}}
\renewcommand{\cleardoublepage}{\clearpage\if@twoside\ifodd\c@page\else\hbox{}\thispagestyle{empty}\newpage\if@twocolumn\hbox{}\newpage\fi\fi\fi}
\makeatother
\hypersetup{pdftitle={From the Platonic Solids to the Standard Model},pdfauthor={D. Corradetti}}
\newcommand{\Ch}[1]{\IfFileExists{ch/#1.tex}{\clearpage\input{ch/#1}\clearpage}{}}
\newcommand{\Ap}[1]{\IfFileExists{app/#1.tex}{\clearpage\input{app/#1}\clearpage}{}}
\begin{document}
\frontmatter
\begin{titlepage}\thispagestyle{empty}\begin{tikzpicture}[remember picture,overlay,x=1mm,y=1mm]
\fill[bookblue!92!black] (current page.south west) rectangle (current page.north east);
\fill[bookgold] ([yshift=-78mm]current page.north west) rectangle ([yshift=-79.2mm]current page.north east);
\node[anchor=north west,text=white,font=\sffamily\Large] at ([xshift=14mm,yshift=-16mm]current page.north west) {D. Corradetti};
\node[anchor=north west,text=white,align=left,font=\sffamily\bfseries\fontsize{27}{33}\selectfont] at ([xshift=13.5mm,yshift=-30mm]current page.north west) {From the Platonic Solids\\to the Standard Model};
\node[anchor=north west,text=bookgold!75!white,align=left,font=\sffamily\large] at ([xshift=14mm,yshift=-60mm]current page.north west) {The motions of a tetrahedron, and the world that they make};
\begin{scope}[shift={([yshift=-155mm]current page.north)}]
\draw[white,opacity=.34,line width=.35pt] (45.03,26.00)--(52.00,-0.00);
\draw[white,opacity=.34,line width=.35pt] (45.03,26.00)--(0.00,52.00);
\draw[white,opacity=.34,line width=.35pt] (45.03,26.00)--(19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (45.03,26.00)--(19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (26.00,45.03)--(52.00,-0.00);
\draw[white,opacity=.34,line width=.35pt] (26.00,45.03)--(0.00,52.00);
\draw[white,opacity=.34,line width=.35pt] (26.00,45.03)--(19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (26.00,45.03)--(-19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (26.00,45.03)--(45.03,26.00);
\draw[white,opacity=.34,line width=.35pt] (26.00,6.97)--(52.00,-0.00);
\draw[white,opacity=.34,line width=.35pt] (26.00,6.97)--(0.00,52.00);
\draw[white,opacity=.34,line width=.35pt] (26.00,6.97)--(-19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (26.00,6.97)--(19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (26.00,6.97)--(45.03,26.00);
\draw[white,opacity=.34,line width=.35pt] (6.97,26.00)--(52.00,-0.00);
\draw[white,opacity=.34,line width=.35pt] (6.97,26.00)--(0.00,52.00);
\draw[white,opacity=.34,line width=.35pt] (6.97,26.00)--(-19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (6.97,26.00)--(-19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (6.97,26.00)--(26.00,45.03);
\draw[white,opacity=.34,line width=.35pt] (6.97,26.00)--(26.00,6.97);
\draw[white,opacity=.34,line width=.35pt] (45.03,-26.00)--(52.00,-0.00);
\draw[white,opacity=.34,line width=.35pt] (45.03,-26.00)--(-0.00,-52.00);
\draw[white,opacity=.34,line width=.35pt] (45.03,-26.00)--(19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (45.03,-26.00)--(19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (45.03,-26.00)--(45.03,26.00);
\draw[white,opacity=.34,line width=.35pt] (26.00,-6.97)--(52.00,-0.00);
\draw[white,opacity=.34,line width=.35pt] (26.00,-6.97)--(-0.00,-52.00);
\draw[white,opacity=.34,line width=.35pt] (26.00,-6.97)--(19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (26.00,-6.97)--(-19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (26.00,-6.97)--(26.00,45.03);
\draw[white,opacity=.34,line width=.35pt] (26.00,-6.97)--(45.03,-26.00);
\draw[white,opacity=.34,line width=.35pt] (26.00,-45.03)--(52.00,-0.00);
\draw[white,opacity=.34,line width=.35pt] (26.00,-45.03)--(-0.00,-52.00);
\draw[white,opacity=.34,line width=.35pt] (26.00,-45.03)--(-19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (26.00,-45.03)--(19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (26.00,-45.03)--(26.00,6.97);
\draw[white,opacity=.34,line width=.35pt] (26.00,-45.03)--(45.03,-26.00);
\draw[white,opacity=.34,line width=.35pt] (6.97,-26.00)--(52.00,-0.00);
\draw[white,opacity=.34,line width=.35pt] (6.97,-26.00)--(-0.00,-52.00);
\draw[white,opacity=.34,line width=.35pt] (6.97,-26.00)--(-19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (6.97,-26.00)--(-19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (6.97,-26.00)--(6.97,26.00);
\draw[white,opacity=.34,line width=.35pt] (6.97,-26.00)--(26.00,-6.97);
\draw[white,opacity=.34,line width=.35pt] (6.97,-26.00)--(26.00,-45.03);
\draw[white,opacity=.34,line width=.35pt] (-6.97,26.00)--(-52.00,0.00);
\draw[white,opacity=.34,line width=.35pt] (-6.97,26.00)--(0.00,52.00);
\draw[white,opacity=.34,line width=.35pt] (-6.97,26.00)--(19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (-6.97,26.00)--(19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (-6.97,26.00)--(45.03,26.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,45.03)--(-52.00,0.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,45.03)--(0.00,52.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,45.03)--(19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (-26.00,45.03)--(-19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (-26.00,45.03)--(26.00,45.03);
\draw[white,opacity=.34,line width=.35pt] (-26.00,45.03)--(-6.97,26.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,6.97)--(-52.00,0.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,6.97)--(0.00,52.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,6.97)--(-19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (-26.00,6.97)--(19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (-26.00,6.97)--(26.00,6.97);
\draw[white,opacity=.34,line width=.35pt] (-26.00,6.97)--(-6.97,26.00);
\draw[white,opacity=.34,line width=.35pt] (-45.03,26.00)--(-52.00,0.00);
\draw[white,opacity=.34,line width=.35pt] (-45.03,26.00)--(0.00,52.00);
\draw[white,opacity=.34,line width=.35pt] (-45.03,26.00)--(-19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (-45.03,26.00)--(-19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (-45.03,26.00)--(6.97,26.00);
\draw[white,opacity=.34,line width=.35pt] (-45.03,26.00)--(-26.00,45.03);
\draw[white,opacity=.34,line width=.35pt] (-45.03,26.00)--(-26.00,6.97);
\draw[white,opacity=.34,line width=.35pt] (-6.97,-26.00)--(-52.00,0.00);
\draw[white,opacity=.34,line width=.35pt] (-6.97,-26.00)--(-0.00,-52.00);
\draw[white,opacity=.34,line width=.35pt] (-6.97,-26.00)--(19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (-6.97,-26.00)--(19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (-6.97,-26.00)--(45.03,-26.00);
\draw[white,opacity=.34,line width=.35pt] (-6.97,-26.00)--(-6.97,26.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-6.97)--(-52.00,0.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-6.97)--(-0.00,-52.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-6.97)--(19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-6.97)--(-19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-6.97)--(26.00,-6.97);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-6.97)--(-26.00,45.03);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-6.97)--(-6.97,-26.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-45.03)--(-52.00,0.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-45.03)--(-0.00,-52.00);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-45.03)--(-19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-45.03)--(19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-45.03)--(26.00,-45.03);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-45.03)--(-26.00,6.97);
\draw[white,opacity=.34,line width=.35pt] (-26.00,-45.03)--(-6.97,-26.00);
\draw[white,opacity=.34,line width=.35pt] (-45.03,-26.00)--(-52.00,0.00);
\draw[white,opacity=.34,line width=.35pt] (-45.03,-26.00)--(-0.00,-52.00);
\draw[white,opacity=.34,line width=.35pt] (-45.03,-26.00)--(-19.03,-19.03);
\draw[white,opacity=.34,line width=.35pt] (-45.03,-26.00)--(-19.03,19.03);
\draw[white,opacity=.34,line width=.35pt] (-45.03,-26.00)--(6.97,-26.00);
\draw[white,opacity=.34,line width=.35pt] (-45.03,-26.00)--(-45.03,26.00);
\draw[white,opacity=.34,line width=.35pt] (-45.03,-26.00)--(-26.00,-6.97);
\draw[white,opacity=.34,line width=.35pt] (-45.03,-26.00)--(-26.00,-45.03);
\shade[ball color=bookgold] (52.00,-0.00) circle(1.5);
\shade[ball color=bookgold] (-52.00,0.00) circle(1.5);
\shade[ball color=bookgold] (0.00,52.00) circle(1.5);
\shade[ball color=bookgold] (-0.00,-52.00) circle(1.5);
\shade[ball color=white] (19.03,19.03) circle(1.2);
\shade[ball color=white] (-19.03,-19.03) circle(1.2);
\shade[ball color=white] (19.03,-19.03) circle(1.2);
\shade[ball color=white] (-19.03,19.03) circle(1.2);
\shade[ball color=bookgold] (45.03,26.00) circle(1.5);
\shade[ball color=bookgold] (26.00,45.03) circle(1.5);
\shade[ball color=white] (26.00,6.97) circle(1.2);
\shade[ball color=white] (6.97,26.00) circle(1.2);
\shade[ball color=bookgold] (45.03,-26.00) circle(1.5);
\shade[ball color=white] (26.00,-6.97) circle(1.2);
\shade[ball color=bookgold] (26.00,-45.03) circle(1.5);
\shade[ball color=white] (6.97,-26.00) circle(1.2);
\shade[ball color=white] (-6.97,26.00) circle(1.2);
\shade[ball color=bookgold] (-26.00,45.03) circle(1.5);
\shade[ball color=white] (-26.00,6.97) circle(1.2);
\shade[ball color=bookgold] (-45.03,26.00) circle(1.5);
\shade[ball color=white] (-6.97,-26.00) circle(1.2);
\shade[ball color=white] (-26.00,-6.97) circle(1.2);
\shade[ball color=bookgold] (-26.00,-45.03) circle(1.5);
\shade[ball color=bookgold] (-45.03,-26.00) circle(1.5);
\fill[white,opacity=.10] (10.83,6.61)--(-4.14,-11.03)--(-10.83,9.06)--cycle;
\fill[white,opacity=.10] (10.83,6.61)--(-4.14,-11.03)--(4.14,-4.63)--cycle;
\fill[white,opacity=.10] (10.83,6.61)--(-10.83,9.06)--(4.14,-4.63)--cycle;
\fill[white,opacity=.10] (-4.14,-11.03)--(-10.83,9.06)--(4.14,-4.63)--cycle;
\draw[white,line width=1.5pt] (10.83,6.61)--(-4.14,-11.03);
\draw[white,line width=1.5pt] (10.83,6.61)--(-10.83,9.06);
\draw[white,opacity=.55,line width=1.5pt] (10.83,6.61)--(4.14,-4.63);
\draw[white,line width=1.5pt] (-4.14,-11.03)--(-10.83,9.06);
\draw[white,opacity=.55,line width=1.5pt] (-4.14,-11.03)--(4.14,-4.63);
\draw[white,opacity=.55,line width=1.5pt] (-10.83,9.06)--(4.14,-4.63);
\shade[ball color=kD] (4.14,-4.63) circle(2.3);
\shade[ball color=kC] (-10.83,9.06) circle(2.3);
\shade[ball color=kA] (10.83,6.61) circle(2.3);
\shade[ball color=kB] (-4.14,-11.03) circle(2.3);
\end{scope}\end{tikzpicture}\end{titlepage}\cleardoublepage

\thispagestyle{empty}
\vspace*{35mm}
{\sffamily\raggedright\color{bookblue}
{\Large D. Corradetti}\par\vspace{14mm}
{\Huge\bfseries From the Platonic Solids\\[4pt]to the Standard Model\par}\vspace{6mm}
{\large The motions of a tetrahedron,\\and the world that they make\par}}
\vfill
{\small\raggedright Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Lisboa, Portugal\\
Departamento de Matem\'atica, Universidade do Algarve, Faro, Portugal\par}
\clearpage
\thispagestyle{empty}
\vspace*{\fill}
{\small\noindent D. Corradetti\\ \emph{From the Platonic Solids to the Standard Model}\\ Draft of December 2026\\[8pt]
\par}
\cleardoublepage

\clearpage\chapter*{Preface}\addcontentsline{toc}{chapter}{Preface}\markboth{Preface}{Preface}
This book follows one idea as far as it goes. The idea is that the motions of a body can be added, as the states of a quantum particle are added, and that the sums form a crystal. From this request, and from the requests that no direction is preferred and that some motion can turn another one, we find that space has three dimensions and that the body is a tetrahedron. The rest of the book looks at the crystal that the tetrahedron makes, and asks how much of the physics of the elementary particles can be read on it.

The answer is divided in two. A large part of the \emph{shape} of the Standard Model finds a place on this simple body, i.e., the number of the families, the sixteen particles of one of them with their charges, the group of the three forces, the equation of motion of matter, the form of the light cone and the linear law of gravity. Each of these results needs some principle, and the principles are eight. The \emph{numbers} of the Standard Model, instead, are not obtained. The masses, the angles and the strengths of the forces remain free, and there are open problems that we do not know how to solve, the first of which is a second copy of matter with the opposite hand. We have tried to write a book that can be read with pleasure by those who love the solids, and with trust by those who love the accounts.

\section*{How the book is made}
Part I is about motions. It asks what can be added, why the number of dimensions is three, and which solid makes a crystal. Part II describes the crystal, its four kinds of points, its mirrors and the rooms between them, it writes the law by which a particle goes from room to room, and it asks which direction can be the time. Part III is about matter and light. Here are the three families, the reason why light goes at the same speed in all the directions, the particles of one family and the three forces. Part IV puts everything in one action, and it compares it with the world, i.e., with masses, strengths and gravity. Part V keeps the accounts.

The main assumptions of the theory are in golden frames, and they are called principles. The smaller ones are declared in the text, and Chapter~\ref{ch:ledger} collects them. At the end of each chapter a blue frame says what has been proved, what has been assumed and what is open. When a statement was not proved but computed with a program, the text says so, and the programs are distributed together with the book. The long proofs and the calculations are in the appendices, and each chapter ends with a section of notes, where the reader finds who had the ideas on which we build.

Many of the results come from articles by the author, and they are rewritten here so that the book can be read without them. The articles on the motions and on the solids are \cite{Corradetti2026n38,Corradetti2026n39,Corradetti2026n40,Corradetti2026n29}, those on the crystal, on its law and on time are \cite{Corradetti2026n23,Corradetti2026n30,Corradetti2026n42,Corradetti2026n34,Corradetti2026n1,Corradetti2026n20,Corradetti2026n26}, those on the families, on light and on the forces are \cite{Corradetti2026n25,Corradetti2026n36,Corradetti2026n37,Corradetti2026n35,Corradetti2026n22}, and those on the masses, on the strengths and on gravity are \cite{Corradetti2026n24,Corradetti2026n3,Corradetti2026n11,Corradetti2026n31,Corradetti2026n32,Corradetti2026n4,Corradetti2026n8,Corradetti2026n13,Corradetti2026n41}. The second wall is studied in \cite{Corradetti2026n33}, and two articles collect the whole construction \cite{Corradetti2026n7,Corradetti2026n43}.

Another book by the author, with a similar title, is \emph{From Platonic Solids to the Standard Model: Finite Symmetry, Chiral Matter and the Origin of Mass} \cite{Corradetti2026book}. It starts from the same crystal, but it studies another model, where the masses and the mixing are described with an effective action and compared with the experiments. In the present book the crystal is derived from the sum of the motions of a body, and no mass is determined.

\section*{What the reader needs}
We suppose some linear algebra, the idea of a group and a first course in quantum mechanics. Quaternions, spinors, lattices, gauge fields, walls and the calculus of Regge are introduced when they are needed. A reader who is more interested in the ideas can go through the chapters without the proofs, and a mathematician can take the words \emph{time}, \emph{family} and \emph{colour} as names, since the theorems do not depend on them.

Chapters~\ref{ch:states} to \ref{ch:rooms} can be read as a short book on the tetrahedron. Chapter~\ref{ch:families} is the heart of the work. The reader who wants to know at once what is not explained can begin from Chapter~\ref{ch:ledger}, and we shall not be offended.

\bigskip
\noindent December 2026\hfill D. Corradetti

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.
\clearpage
{\setcounter{tocdepth}{1}\tableofcontents}
\IfFileExists{front/symbols.tex}{\clearpage\chapter*{List of Symbols}\addcontentsline{toc}{chapter}{List of Symbols}\markboth{List of Symbols}{List of Symbols}
The number on the right is the chapter in which the symbol appears for the first time with this meaning. Some letters are used twice, when the tradition is stronger than our good will, and the context decides.

\medskip
{\small\newcommand{\sy}[3]{#1 & #2 & \ref{ch:#3}\\}
\begin{longtable}{@{}L{.225\textwidth}L{.64\textwidth}r@{}}
\multicolumn{3}{@{}l}{\sffamily\bfseries\color{bookblue}The motions and the crystal}\\[2pt]
\sy{$\HH$}{the quaternions, with units $1,i,j,k$}{states}
\sy{$\TT$}{the $24$ motions of the tetrahedron, with their sign}{crystal}
\sy{$\Hur$}{the sums of the motions, i.e., the Hurwitz integers}{crystal}
\sy{$\La=(1+i)\Hur$}{the corners, i.e., the integer vectors with even sum}{kinds}
\sy{$\Lap=2\Hur$}{the corners of the same kind as the origin}{kinds}
\sy{$\FF$, $\;0,1,\omega,\omega^2$}{the field with four elements, and the names of the four kinds}{kinds}
\sy{$\chi_1,\chi_2,\chi_3$; $K_1,K_2,K_3$}{the three waves that depend only on the kind, and their momenta}{kinds}
\sy{$S_4$}{the $24$ permutations of the four kinds}{rooms}
\sy{$\Mir$}{the group generated by the mirrors}{kinds}
\sy{$n$}{a unit normal of a mirror, i.e., one of the $24$ motions; also the index of a layer}{kinds}
\sy{$a$}{the size of the crystal, i.e., the length of a motion. The step between two rooms is $a/3$}{light}
\\[-4pt]\multicolumn{3}{@{}l}{\sffamily\bfseries\color{bookblue}The room}\\[2pt]
\sy{$x,y$}{rooms, and in the chapters on the crystal also points and corners. The centre of the room $x$ is $c_x$}{law}
\sy{$c$}{the hole of a room}{rooms}
\sy{$s_1,s_2,s_3,s_4$}{the orthonormal vectors from the hole to the four corners, ordered by the kind}{rooms}
\sy{$\sigma=\frac12\sum_is_i$}{the direction of the door opposite to the hole}{rooms}
\sy{$u_a=\frac12\sum_i\chi_a(i)s_i$}{the three axes of the room, $a=1,2,3$}{rooms}
\sy{$d$, $w_d$, $n_d$}{a door, its weight ($2$ or $1$) and its outgoing normal, with $\sum_dw_dn_d=0$}{rooms}
\\[-4pt]\multicolumn{3}{@{}l}{\sffamily\bfseries\color{bookblue}Matter}\\[2pt]
\sy{$\sigma_1,\sigma_2,\sigma_3$}{the matrices of Pauli, not related to the vector $\sigma$}{law}
\sy{$\gamma_\mu$, $\gamma_5$, $\g n$}{the hermitian matrices of Dirac in imaginary time, and $\sum_\mu\gamma_\mu n_\mu$}{law}
\sy{$\psi$, $\bar\psi$}{the field of matter and its independent partner}{law}
\sy{$D=R+A$}{the law in the rooms, with its hermitian and its antihermitian part}{law}
\sy{$\lambda$}{a value of $R$ on a wave with $A=0$}{law}
\sy{$p$, $q$}{a momentum, and a small momentum measured from a massless point}{law}
\sy{$\theta$}{the reflection in a mirror, for points and for fields; also the angle of the strong force}{time}
\sy{$m$, $N$}{the mass of the wall and the number of layers in the fifth direction}{families}
\sy{$P_\pm$}{the projectors on the two hands}{families}
\sy{$U=\CC u\oplus V$}{all the functions on the six edges, where $u$ is the constant one. With two indices, $U_{xy}$ is a force}{family}
\sy{$V=C\oplus W$}{the functions with zero sum on the six edges, with the part of the colour (dimension $3$) and of the isospin (dimension $2$)}{family}
\sy{$\Lambda V$}{the exterior algebra of $V$, i.e., the figures without boundary}{family}
\sy{$Q,L,u,d,e,\nu$}{the six fields of one family. With the exponent $c$ the left-handed form of the singlets}{family}
\sy{$B$, $L$}{the baryon and the lepton number}{mirrorfam}
\sy{$\mathcal Q$}{the hermitian matrix whose signs count the light waves}{mirrorfam}
\\[-4pt]\multicolumn{3}{@{}l}{\sffamily\bfseries\color{bookblue}Forces, masses and lengths}\\[2pt]
\sy{$\tau_l$}{the exchange of the two corners of the edge $l$}{forces}
\sy{$\GG$}{the group $S(\U(3)\times\U(2))$ of the forces}{forces}
\sy{$Y$}{the hypercharge, $-\frac13$ on $C$ and $\frac12$ on $W$}{forces}
\sy{$U_{xy}=U_{xd}U_{dy}$}{the force on the step between two rooms, which in Chapter~\ref{ch:action} is made of two half steps}{law}
\sy{$\mathcal F$; $\epsilon$}{the sixteen components of one family, and the sign $+1$ on the doublets and $-1$ on the singlets}{action}
\sy{$\beta_4,\beta_6$}{the weights of the loops of four and of six rooms}{action}
\sy{$\varphi$; $\mu^2,\lambda_H$}{the Higgs field on the doors, and the numbers of its potential}{action}
\sy{$\phi$}{the field of the kinds, on the corners}{action}
\sy{$\mathsf Y$}{the operator that adds a weak mode, with its coefficients}{action}
\sy{$M^u,M^d,M^e,M^\nu$}{the matrices of the masses of the three families}{action}
\sy{$\sin^2\theta_W$}{the mixing angle of the weak force}{strength}
\sy{$\ell$}{the lengths of the sides of a room}{lengths}
\sy{$\varepsilon_t$}{the missing angle around the triangle $t$}{lengths}
\sy{$\lambda_g$, $G_N$}{the coefficient of the additional term for the lengths, and the constant of Newton}{lengths}
\end{longtable}}\clearpage}{}
\mainmatter
\chapter*{Prologue: Five Solids and One Question}
\addcontentsline{toc}{chapter}{Prologue: Five Solids and One Question}
\markboth{Prologue}{Prologue}

\section*{The first theory of matter}
There are five regular solids in space, and there is no sixth. The last book of Euclid's \emph{Elements} ends with this statement, and it is hard to imagine a better end. Nothing in the definition of a regular solid announces the number five. We ask only that all the faces are the same regular polygon and that all the corners look the same, and we expect either nothing or an endless list, as for the polygons in the plane. We receive instead the tetrahedron, the cube, the octahedron, the dodecahedron and the icosahedron, as if they had been waiting.

Plato drew from this a theory of matter. In the \emph{Timaeus} fire is made of tetrahedra, air of octahedra, water of icosahedra and earth of cubes, while the dodecahedron is kept for the whole. It is easy to smile at this list. But let us look at what Plato does with it. The faces of three of the solids are equilateral triangles, and the triangles can be taken apart and put together again. Water has twenty of them, air has eight and fire has four, and since
\[ 20=8+8+4 , \]
one body of water can become two bodies of air and one of fire. This is an equation of a reaction. The qualities of the things that we touch are explained by a shape, the changes of the things by a rearrangement of the shape, and what does not change is a number. The list of the elements was wrong. The \emph{form} of the explanation is still ours.

\section*{Shape and number}
Today we have another list. Matter is made of quarks and leptons, and they come in three families that differ only in their masses. There are three forces, described by the groups $\SU(3)$, $\SU(2)$ and $\U(1)$, and a field, the one of Higgs, which gives the masses. The list is called the Standard Model, and it agrees with nearly everything that we can measure. Yet nobody who meets it for the first time finds it inevitable. Why three families, when all the things around us are made of one? Why these groups and not others? Why is the electric charge of the proton exactly opposite to the one of the electron, although one is made of quarks and the other is not? Why does nature distinguish the left hand from the right one? And under these questions there are the older ones. Why has space three dimensions? Why is there one time?

To these questions of shape we must add the questions of number. The Standard Model contains more than twenty numbers that we measure and do not understand. A complete theory would explain the shape and the numbers together. In this book we shall see how far one can go with the shape. We say at once, so that the reader is not deceived, that the numbers will resist us, and that also one question of shape, the one on the left hand and the right one, will remain open.

\section*{The question of this book}
\enlargethispage{4\baselineskip}The solids of Plato were made of matter. We use them in a different way. What is alive in a tetrahedron is not the wood or the paper of which it is made, but the set of the ways in which it can be moved and look the same. There are twelve of them. We can do one motion after another, and we find again one of the twelve. This is the group of the tetrahedron, and since the nineteenth century it is the natural way to say what a regular solid is.

Our question is the following.
\begin{quote}\itshape
Can the motions of a body be added? And if they can, what world do they make?
\end{quote}
To do one motion after the other is easy. To add them seems to have no meaning, as if we asked for the sum of two keys. But there is one place in nature where motions are added every day. The state of an electron at rest can be described as a small body that has been turned, and quantum mechanics asks that the sum of two states is again a state. We shall take this seriously. We shall see that motions can be added only in a space of three dimensions, or in the poor world of a circle; that if the sums have to form a crystal, and no direction is preferred, the body is a tetrahedron and no other one; and that the crystal has four dimensions, one of which is the motion that does nothing. We shall look at the mirrors of this crystal and at the rooms between them. Each room is again a tetrahedron, with a hole above it. In the room there is a place for the matter, for the forces and for the lengths from which gravity is made.

The path is not a deduction of the world from nothing. At certain points we must choose, and we shall mark each choice as a \emph{principle}, in a golden frame. There are eight of them in the whole book. Some smaller choices, as two fields that we add in order to have masses, are declared where they are made, and they are collected in Chapter~\ref{ch:ledger}. The rest consists of theorems, with their proofs, and of calculations, and it is said which of the two. When the path stops we shall say that it stops.

\section*{What beauty can and cannot do}
A picture of this kind is dangerous, because it is beautiful. Kepler, who loved the five solids more than anybody else, put them one inside the other between the spheres of the planets. The planets known to him were six, the intervals between them were five, and the solids were five. It was one of the most elegant ideas in the history of astronomy, and it was false. The same Kepler, some years later, gave up the circle for eight minutes of arc, i.e., for a small disagreement with the data of Tycho Brahe, and he found the ellipse. Both these men must sit at our table, the one who sees the solids in the sky and the one who believes the eight minutes.

For this reason the book has two voices. The first one follows the tetrahedron and asks where it leads. The second one keeps the accounts. At the end of each chapter there is a frame that says what has been proved, what has been assumed and what is open, and towards the end of the book a whole chapter is a ledger, in which the failures have the same place as the successes. We believe that a reader can enjoy a beautiful road much more if the map shows also where the bridge is missing.

What do we hope to obtain, then? Not a final theory. We hope to show that a large part of the shape of the world, which is usually given as a list, can be read on one simple body, the simplest that space allows. If this is an accident, it is a remarkable one. If it is not, somebody will find the numbers.

\part{The Motions}
\chapter{What Can Be Added?}\label{ch:states}
\begin{chapterabstract}
Nobody adds two motions of a chair, but nature adds two motions of an electron every day. We take this fact as our first principle: a state is a body that has been moved, and the sum of two states is a state. If no continuous motion is hidden, very little freedom is left. The motions are the turns of a circle, or the rotations of a space with three dimensions, counted with a sign. We prove this without saying in advance that there is a space.
\end{chapterabstract}

\section{The chair and the electron}\label{sec:sta:chair}
Take a chair and turn it by a quarter of a turn around the vertical. Then put it back, and lay it on its side. These are two motions. We can make the first and then the second, and in this way we \emph{compose} them. But what would be their sum? It should be a third motion of the chair, obtained from the first two as five is obtained from two and three, and it should not depend on which of them we name first. The question sounds like a joke. We can add lengths, weights, amounts of money, and arrows in space. A motion does not seem to be a quantity.

Now take an electron. It has a spin, i.e., it behaves in many respects as a very small body with an axis. We can prepare it with the axis up, and we can prepare it with the axis down. Quantum mechanics says that these two states are vectors, and that vectors can be added. The sum of \emph{up} and \emph{down} is a new state of the same electron. One could expect something blurred, half up and half down, as when we mix two colours. It is nothing of this kind. The sum is an electron whose axis points in a precise \emph{horizontal} direction, as sharp as before, and an apparatus turned on its side confirms it every time (Fig.~\ref{fig:sta:updown}).

\begin{figure}[ht]\centering
\begin{tikzpicture}\shade[ball color=bookblue!12,opacity=.5] (0,0) circle(1.05);\draw[gray!60] (0,0) circle(1.05);\draw[gray!70] (-1.05,0) arc(180:360:1.05 and 0.315);\draw[gray!45,densely dotted] (-1.05,0) arc(180:0:1.05 and 0.315);\fill[kA!85!black] (0,0.961)--(0,0.561)--(-0.455,0.654)--cycle;\draw[-{Stealth[length=6pt]},line width=1.5pt,bookblue] (0,0)--(0,0.981);\fill (0,0) circle(.045);\node[font=\small] at (0,-1.5) {up: the motion $1$};\shade[ball color=bookblue!12,opacity=.5] (3.6,0) circle(1.05);\draw[gray!60] (3.6,0) circle(1.05);\draw[gray!70] (2.55,0) arc(180:360:1.05 and 0.315);\draw[gray!45,densely dotted] (2.55,0) arc(180:0:1.05 and 0.315);\draw[-{Stealth[length=6pt]},line width=1.5pt,bookblue] (3.6,0)--(3.6,-0.981);\fill (3.6,0) circle(.045);\fill[kA!85!black] (3.6,-0.961)--(3.6,-0.561)--(3.145,-0.868)--cycle;\node[font=\small] at (3.6,-1.5) {down: the motion $i$};\shade[ball color=bookblue!12,opacity=.5] (7.4,0) circle(1.05);\draw[gray!60] (7.4,0) circle(1.05);\draw[gray!70] (6.35,0) arc(180:360:1.05 and 0.315);\draw[gray!45,densely dotted] (6.35,0) arc(180:0:1.05 and 0.315);\draw[-{Stealth[length=6pt]},line width=1.5pt,bookblue] (7.4,0)--(6.766,0.244);\fill (7.4,0) circle(.045);\fill[kA!85!black] (6.779,0.239)--(7.038,0.139)--(6.454,0.082)--cycle;\node[font=\small] at (7.4,-1.5) {the motion $(1+i)/\sqrt2$};\node[font=\Large] at (1.8,0) {$+$};\node[font=\Large] at (5.45,0) {$=\ \sqrt2$};\end{tikzpicture}
\caption{The sum of two positions of a small body is a third position of the same body, with a size. The arrow is the axis, and the red flag, which is fixed to the body, shows how the body is turned around it. The names of the motions are explained in Sect.~\ref{sec:sta:theorem}.}\label{fig:sta:updown}
\end{figure}

Let us read again what happened, but with the words that we used for the chair. The electron with the axis down is the electron with the axis up, moved by half a turn. The electron with the horizontal axis is again the same electron, moved by a quarter of a turn. Therefore
\begin{quote}
the sum of two moved electrons is an electron that has been moved in a third way.
\end{quote}
This is the sentence that sounded like a joke, and it is a fact of every laboratory. Motions can be added after all, provided that they are the motions of the smallest things.

Physicists call it the \emph{superposition principle},\index{superposition principle} and they are so used to it that its strangeness has been forgotten. It says two things at the same time. The first one is that states can be added, and this is the part that all the books repeat. The second one is hidden in the example. What we obtain by adding is not a new sort of object, for which a new name is needed. It is the old object, in another position. For a large system, e.g., an atom with many levels, the second half has a price, i.e., either some sums cannot be reached, or there are motions that the state does not show. We shall see it at the end of the chapter. For the smallest spin it is true. We want to know how much of the world is already contained in it.

\section{A state is a body that has been moved}\label{sec:sta:principle}
We must now say precisely what we require, and we try to say it without mentioning any space. This is important. If we wrote ``rotations of the space with three dimensions'' in the hypotheses, we could not be surprised to find the number three in the conclusions.

There is a body, and there is one of its positions that we call the reference position. It is described by a vector $\psi_0$ of length one, in a real vector space $V$ of finite dimension $d$ with a scalar product. A complex vector is a particular case, because $\CC^N$ is $\RR^{2N}$ if we forget the multiplication by the imaginary unit. There is also a set $G$ of \emph{motions}.\index{motion} We only suppose that they can be composed and undone, that they act on $V$ respecting the sums and the lengths, that one can go from any of them to any other without jumps, and that a limit of motions is a motion. In mathematical language $G$ is a closed and connected group of rotations of $V$. We do not say that they are the motions of something in a space. That will come out.

\begin{definition}\label{def:sta:state}
A \emph{state}\index{state} is a vector $\lambda\,g\psi_0$, where $g$ is a motion and $\lambda$ is a real number, called the \emph{size}. The space $V$ is the one generated by the states, and $d\geq2$, since for $d=1$ there is nothing to move.
\end{definition}

\begin{principle}{1}{States are moved bodies, and they can be added}
Every state of the smallest thing is one reference state that has been moved, with a size, in the sense of Definition~\ref{def:sta:state}. We ask two things.

\smallskip\noindent\textbf{(S) Superposition.} The sum of two states is a state.

\smallskip\noindent\textbf{(I) No motion is invisible.} If a continuous group of motions with one parameter leaves the reference state where it is, then it does not move anything.
\end{principle}

Let us look at the two requests one by one, because everything that follows rests on them.

In (S) the reader should notice where the content is. The sums of the states fill $V$ by definition. What (S) adds is that \emph{no vector of $V$ is missing}, i.e., that each sum can be reached by taking the reference body, moving it, and changing its size. A sum of positions is a position.

The request (I) is about the body. Take a bottle without a label and turn it around its axis. Nothing changes, and if somebody shows us the bottle afterwards we cannot say whether it has been turned. The bottle has positions that do not tell the whole story of the motion. The request (I) says that our body is not a bottle. Its state shows all the motion, or at least all the motions that can be made little by little.

Is (I) natural, or did we put it in because it is useful? We must say both. It is natural if we take seriously the sentence ``a state is the position of a body'', because a position that hides a part of the motion is not a complete position. But quantum mechanics does not ask it in general. A particle with three states obeys the superposition principle, and every connected group that can reach all its states contains invisible motions. Thus (I) is a property of the smallest thing, and we take it as a property from which one can build. This is the first assumption of the book, and one of the heaviest.

There is a third request, hidden in the words that we have used for $G$, and it should be made visible. A motion does not change the length of a state. If we dropped this, also a point that runs along a logarithmic spiral in the plane, growing while it turns, would satisfy (S) and (I).

\section{There is place for one, or for three}\label{sec:sta:theorem}
We recall that the \emph{quaternions}\index{quaternions} $\HH$ are the numbers $q=q_0+q_1i+q_2j+q_3k$ with real components, where $i^2=j^2=k^2=-1$ and $ij=k=-ji$, $jk=i=-kj$, $ki=j=-ik$. The conjugate is $\bar q=q_0-q_1i-q_2j-q_3k$, and $q\bar q=|q|^2$ is the square of the length, so that every quaternion different from zero has the inverse $\bar q/|q|^2$. The length of a product is the product of the lengths. The reader who meets them for the first time will find all that we need in Appendix~\ref{app:quat}. In what follows a \emph{unit} quaternion is one of length one.

\begin{theorem}[superposition of positions]\label{thm:sta:main}
Suppose \textup{(S)} and \textup{(I)}. Then $d=2$ or $d=4$, and in a suitable basis one of the following is true.
\begin{itemize}
\item[\textup{(i)}] $V=\CC$, and $G$ is the group of the complex numbers of length one.
\item[\textup{(ii)}] $V=\HH$, and $G$ is the group of the unit quaternions, which act by multiplication from the left.
\end{itemize}
Every state of length one is reached by exactly one motion, and the sum of two motions is always a real multiple of a motion. Conversely, in the two cases \textup{(S)} and \textup{(I)} are true.
\end{theorem}

In words, a body that can be in superposition of its own positions, and that hides nothing, has either one way of turning or three. There is no body with two ways, and there is no body with four. It is surprising that so little is left, and the proof is short enough to be followed completely. It has four steps, and each of them has a simple meaning.

\begin{proof}
\emph{Step 1. Every state can be reached.} By (S) the states are a vector space, hence they are all of $V$. Then a vector of length one is $g\psi_0$ or $-g\psi_0$ for some motion $g$. The two sets $G\psi_0$ and $-G\psi_0$ are closed, because $G$ is closed and bounded, and they are equal or disjoint, because they are two orbits of $G$. Together they fill the sphere $S^{d-1}$ of the vectors of length one, which is connected. Therefore they are equal, and $G\psi_0$ is the whole sphere.

\emph{Step 2. Every state is reached only once.} The motions that fix $\psi_0$ are a closed group, and by (I) it has no continuous part, so that it is finite. Hence the map $g\mapsto g\psi_0$ covers the sphere a finite number of times. If $d\geq3$ the sphere has no connected covering with more than one sheet. If $d=2$, the group $G$ is connected and moves the circle transitively, so that it is the group of all the rotations of the plane, and only the identity fixes a vector. In both cases exactly one motion brings $\psi_0$ to a given state of length one. The same is true if we start from another state $g\psi_0$, and we find that \emph{a motion different from the identity does not fix any state}.

\emph{Step 3. The slow motions.} Let $\mathfrak g$ be the space of the generators, i.e., of the antisymmetric matrices $X$ such that $e^{tX}$ is a motion for every $t$. Let $X\neq0$. Then $V$ is a sum of orthogonal planes, and in each of them $e^{tX}$ is a turn with a frequency $\mu>0$. The frequency zero does not appear, because its vectors would be fixed. After the time $2\pi/\mu$ the vectors of one of these planes are again in their place. By Step 2 the motion $e^{2\pi X/\mu}$ is then the identity, and all the other frequencies are integer multiples of $\mu$. But we can say this of each frequency, hence they are all equal, and
\begin{equation}\label{eq:sta:square} X^2=-\mu^2 . \end{equation}
We write $|X|=\mu$. For two generators $X,Y$ also $(X+Y)^2$ is a number, and so $XY+YX$ is a number, which we call $-2\langle X,Y\rangle$. This is a scalar product on $\mathfrak g$, with $\langle X,X\rangle=|X|^2$. Finally, the map $X\mapsto X\psi_0$ is a bijection from $\mathfrak g$ to the vectors orthogonal to $\psi_0$, i.e., to the directions in which the state can start to move. It is injective, because $X\psi_0=0$ would give motions that fix $\psi_0$, and it reaches all these vectors, because otherwise the states $G\psi_0$ would have a smaller dimension than the sphere, that they fill by Step 1. Hence $\dim\mathfrak g=d-1$.

\emph{Step 4. For a fourth there is no place.} If $\dim\mathfrak g=1$ and $X$ is a generator with $|X|=1$, the matrices $x+yX$ are the complex numbers, and $d=2$. Otherwise there are $X,Y$ in $\mathfrak g$, orthogonal and with $|X|=|Y|=1$. Orthogonal means that $XY=-YX$. Then
\[ Z=XY=\tfrac12(XY-YX) \]
is again a generator, because the commutator of two generators is a generator. We have $Z^2=XYXY=-X^2Y^2=-1$, and $Z$ anticommutes with $X$ and with $Y$, hence it is orthogonal to both. Two dimensions are not sufficient. Could there be a fourth generator $W\neq0$, orthogonal to $X$, $Y$ and $Z$? It would anticommute with $X$ and with $Y$, and so it would \emph{commute} with their product $Z$. But it is orthogonal to $Z$, hence it must also anticommute with it. Then $WZ=0$, and since $Z^2=-1$ we have $W=0$. Therefore $\mathfrak g$ has the basis $X,Y,Z$, which multiply as $i,j,k$, and $d=4$. The sums $q=x_0+x_1X+x_2Y+x_3Z$ are the quaternions, and $q\mapsto q\psi_0$ identifies them with $V$, because it is linear, it is injective since a quaternion different from zero has an inverse, and the dimensions are equal.

It remains to find the group. Each unit quaternion is $\cos t+N\sin t=e^{tN}$, where $N$ is a combination of $X,Y,Z$ with $|N|=1$, hence it is a motion. Conversely let $g$ be a motion. The state $g\psi_0$ is $q\psi_0$ for a unit quaternion $q$, which is a motion too, and by Step 2 we have $g=q$. For $d=2$ the argument is the same. A sum of motions is then a complex number or a quaternion, i.e., a multiple of one of length one, and the converse is immediate.
\end{proof}

The heart of the proof is the letter $W$. \emph{Two independent turns produce a third one, and for a fourth there is no place.} The third one is a gift that we cannot refuse, and the fourth one is destroyed by a conflict, because it should commute and anticommute with the same thing. This small argument about signs is the reason why, in this book, there are three directions of space.

\subsection*{What the sum means}
We can now answer the question of the chair. Let $g=\cos\frac\theta2+n\sin\frac\theta2$ be a unit quaternion, with $n$ a combination of $i,j,k$ of length one. We shall see in a moment that it is a turn by the angle $\theta$ around the axis $n$. From $1+\cos\alpha=2\cos^2\frac\alpha2$ and $\sin\alpha=2\sin\frac\alpha2\cos\frac\alpha2$ we find
\begin{equation}\label{eq:sta:half} 1+g=2\cos\tfrac\theta4\,\Bigl(\cos\tfrac\theta4+n\sin\tfrac\theta4\Bigr) . \end{equation}
On the right we have a number, and the turn by $\frac\theta2$ around the same axis. Hence \emph{the sum of ``do nothing'' and of a motion is the motion made half-way}, with a size that says how near the two were (Fig.~\ref{fig:sta:half}). For two motions $g,h$ we write $g+h=g\,(1+\bar gh)$, and the sentence is the same, i.e., the sum of two positions is the position that is half-way from the first to the second.\index{sum of two motions}

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.9]\draw[gray!55] (0,0) circle(1);\draw[gray!55,-{Stealth}] (-1.25,0)--(1.75,0);\draw[gray!55,-{Stealth}] (0,-1.2)--(0,1.3);\draw[densely dashed,bookgold!90!black] (1,0)--(1.105,0.995)--(0.105,0.995);\draw[-{Stealth[length=7pt]},line width=1.3pt,bookblue] (0,0)--(1,0);\draw[-{Stealth[length=7pt]},line width=1.3pt,bookblue] (0,0)--(0.105,0.995);\draw[-{Stealth[length=7pt]},line width=1.6pt,bookgold!90!black] (0,0)--(1.105,0.995);\fill[kA] (0.743,0.669) circle(.035);\draw[thick] (.33,0) arc(0:42:.33);\node[font=\footnotesize] at (0.42,0.161) {$\frac\theta4$};\draw[thick] (0.201,0.181) arc(42:84:.27);\node[font=\footnotesize] at (0.176,0.359) {$\frac\theta4$};\node[font=\small,below right] at (1,0) {$1$};\node[font=\small,above left] at (0.105,0.995) {$g$};\node[font=\small,right] at (1.105,0.995) {$1+g$};\node[font=\small,kA!80!black,anchor=west] at (1.0,.42) {half of $g$};\draw[kA!80!black,thin] (1.0,.45)--(0.773,0.696);\end{tikzpicture}
\caption{The sum of two motions. The unit quaternions that turn around one axis are a circle, where the turn by $\theta$ is at the angle $\frac\theta2$. The sum of $1$ and $g$ is the diagonal of the parallelogram. Its direction is the half of the motion $g$, and its length is $2\cos\frac\theta4$.}\label{fig:sta:half}
\end{figure}

In the example of the electron the axis of the body is $k$ in the reference position. The motion $1$ leaves it up. The motion $i$ is half a turn around a horizontal axis and brings it down. By \eqref{eq:sta:half} the sum $1+i$ is the quarter of a turn around the same axis, with the size $\sqrt2$, and the axis is horizontal. There is no mystery left in the picture, only in the fact that nature uses it. We could propose to the owner of the chair the same rule, i.e., the sum of two positions is the position half-way. He would find it reasonable, but he would soon meet a difficulty. Between a chair and the same chair turned by a complete turn, which is the position half-way? This brings us to the sign.

\section{Where is the space?}\label{sec:sta:space}
We did not put any space in the hypotheses. In the conclusions there is one. If the motions do not all commute we are in case (ii) of the theorem, and the slow motions $\mathfrak g$ are a space of dimension \emph{three}, with a scalar product, i.e., with lengths and angles. A motion $g$ acts on it by
\begin{equation}\label{eq:sta:rot} X\longmapsto g\,X\,\bar g , \end{equation}
that is the same slow motion, seen after the body has been moved by $g$. In Appendix~\ref{app:quat} we verify that for $g=\cos\frac\theta2+n\sin\frac\theta2$ this is the rotation by the angle $\theta$ around $n$, and that in this way we obtain all the rotations of $\RR^3$.\index{rotation!and quaternions} So the space of the ordinary directions is the space of the ways in which the smallest body can start to turn. A direction is an axis, and an axis is a slow turn.

This suggests a way of reading the theorem that we shall keep in mind through the whole book. We are used to think that there is a space, and that in it there are bodies that can turn. Here the turns come first, and the space is made of them. We do not claim that this is the true order. The theorem is an equivalence between two things, and it does not say which one is the cause. But it says that they cannot be separated.

\subsection*{The sign of a complete turn}
In \eqref{eq:sta:rot} the two motions $g$ and $-g$ give the same rotation, since the two signs cancel. A complete turn is the end of the path $\cos\frac\theta2+n\sin\frac\theta2$ for $\theta$ from $0$ to $2\pi$, and it is not $1$ but $-1$. Only after two complete turns the state is again what it was. We say for this reason that a motion is a rotation \emph{with a sign}.\index{complete turn, sign of} The sign was not put in by hand. It is the price of the sum. Between ``do nothing'' and a complete turn there is no privileged position half-way, because the half turns around all the axes have the same right, and in fact the sum is $1+(-1)=0$, which has no direction at all.

Is the sign only a way of speaking? In 1975 two groups verified it with neutrons, which have the same spin as the electron. A wave of neutrons is divided in two parts. One of them crosses a magnetic field and is turned, the other one is not, and then they are put together. When the first part has made one complete turn the bright places of the interference have become dark, and the picture is the initial one only after two complete turns. A small body that is turned once around itself is not back, with respect to another one that did not turn.

If we prefer to start from an ordinary space, we can take as motions the rotations of $\RR^n$ with their sign, acting on states in a way in which no turn is forgotten. They have $\frac12n(n-1)$ parameters, one for each plane in which we can turn. If they satisfy (S) and (I), by Theorem~\ref{thm:sta:main} this number must be $1$ or $3$, and we conclude that $n=2$ or $n=3$. In Chapter~\ref{ch:three} we shall see the same bound with our eyes, by means of mirrors.

\section{Which request does the work?}\label{sec:sta:table}
Neither (S) nor (I) is sufficient alone. In Table~\ref{tab:sta:groups} there are some groups that a physicist can meet, with the objects that they move.

\begin{table}[ht]\centering\small
\caption{Some groups of motions. The third column is the number of parameters of the motions that do not change a state. In the last two lines the state is a general one, and in the last one also a common phase is a motion.}\label{tab:sta:groups}
\smallskip
\begin{tabular}{@{}L{6.6cm}cccc@{}}\toprule
motions, and what they move & $d$ & hidden & (S) & (I)\\\midrule
turns of a circle, on $\CC$ & $2$ & $0$ & yes & yes\\
\textbf{rotations of $\RR^3$ with sign, on} $\HH$ & $4$ & $0$ & \textbf{yes} & \textbf{yes}\\\addlinespace
rotations of $\RR^n$, $n\geq3$, on the arrows & $n$ & $\frac{(n-1)(n-2)}2$ & yes & no\\
$\SU(3)$ on $\CC^3$ & $6$ & $3$ & yes & no\\\addlinespace
rotations of $\RR^3$ with sign, on spin $\frac32$ & $8$ & $0$ & no & yes\\
two spins $\frac12$, moved separately & $8$ & $1$ & no & no\\\bottomrule
\end{tabular}
\end{table}

The third line is the most instructive. The arrows of $\RR^n$ can be added in every dimension, and an arrow that has been turned is an arrow, so that (S) is satisfied for every $n$. But an arrow is a bottle. The turns around it are invisible as soon as $n\geq3$. Thus superposition alone does not know the number three. The complete list of the connected groups that move all the unit vectors into each other is known, and besides the arrows it contains several beautiful cases, among them the analogues of the spin in dimension seven and nine, which satisfy (S) and hide $14$ and $21$ parameters of motion, while in dimension ten both requests fail. On the other side, a general state of a particle with spin $\frac32$ hides nothing, but there are only three parameters of motion for a sphere of dimension seven, and most of the sums cannot be reached.

The two requests pull in opposite directions. (S) wants many motions, enough to reach every sum. (I) wants few of them, none more than the state can show. The number of the motions must be \emph{exactly} the number of the directions in which a state can change, and this equilibrium exists only for one and for three.

\section{The pole and the flag}\label{sec:sta:flag}
In the books on quantum mechanics a state of the spin is less than a moved body. It is a vector of $\CC^2$ up to a complex factor, and such an object is only a direction of space, the one of the axis. What is the rest, and why is it there?

We write $\psi=\lambda g$, and we choose an axis in the body, e.g., $k$. We call it the \emph{pole}.\index{pole and flag} After the motion it points to
\begin{equation}\label{eq:sta:pole} r=g\,k\,\bar g . \end{equation}
If before the motion we turn the body around its own axis, i.e., if we replace $g$ by $g\,e^{\alpha k}$, then $r$ is the same. To see the difference we must put on the axis a small flag, as in Fig.~\ref{fig:sta:updown}. The turn of the flag around the pole is what physicists call the \emph{phase}.\index{phase} The multiplication by the imaginary unit is $\psi\mapsto\psi k$, and it is half a turn of the body around its own axis. Could we forget the flag, and work with the poles alone?

\begin{proposition}[the flag is necessary]\label{prop:sta:flag}
There is no closed and connected group of motions that reaches each direction of $\RR^3$, seen as a state of the spin, exactly once.
\end{proposition}
\begin{proof}
If there were, the sphere $S^2$ would be itself a group with continuous parameters. On such a group there is a field of tangent arrows without zeros, i.e., we choose an arrow at the identity and we carry it everywhere with the motions. But every continuous field of arrows on the sphere $S^2$ vanishes somewhere, as it is well known to anybody who tried to comb a hairy ball.
\end{proof}

The directions of space are not a group. \emph{Hence a state that remembers its motion must be more than a direction, and the difference is a phase.}

The same vectors of $\HH$ can be compared in three ways. Given two states $\psi,\varphi$ of length one, we project $\varphi$ on the set of the multiples $\psi x$, where $x$ is a real number, or a complex number $a+bk$, or a quaternion, and we call $p$ the square of the length of the projection. The numbers $x$ are written on the right because the motions act from the left, and in this way a motion of the body and a multiplication by a number do not disturb each other.

\begin{proposition}[three ways to compare two bodies]\label{prop:sta:three}
Let $\theta$ be the angle of the rotation that brings the first body to the second one, and let $\beta$ be the angle between their poles. Then
\begin{equation}\label{eq:sta:p} p_\RR=\cos^2\tfrac\theta2 ,\qquad p_\CC=\cos^2\tfrac\beta2 ,\qquad p_\HH=1 . \end{equation}
\end{proposition}
\begin{proof}
Let $f=\bar\psi\varphi=\cos\frac\theta2+n\sin\frac\theta2$. This is the rotation that brings the first body to the second one, written with the axes of the body. The projection on the real multiples is the real part of $f$. The one on the complex multiples is the part of $f$ in $1$ and $k$, and its square is $\cos^2\frac\theta2+n_k^2\sin^2\frac\theta2$. The angle between the poles is the one between $k$ and $fk\bar f$. For a rotation by $\theta$ around $n$ we have $\cos\beta=\cos\theta+(1-\cos\theta)\,n_k^2$, hence $\frac12(1+\cos\beta)=\cos^2\frac\theta2+n_k^2\sin^2\frac\theta2$. Finally the quaternionic multiples of $\psi$ are all of $\HH$.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}\shade[ball color=bookblue!12,opacity=.5] (0,0) circle(1.1);\draw[gray!60] (0,0) circle(1.1);\draw[gray!70] (-1.1,0) arc(180:360:1.1 and 0.33);\draw[gray!45,densely dotted] (-1.1,0) arc(180:0:1.1 and 0.33);\fill[kA!85!black] (0.066,0.559)--(0.039,0.326)--(0.354,-0.012)--cycle;\draw[-{Stealth[length=6pt]},line width=1.5pt,bookblue] (0,0)--(0.068,0.57);\fill (0,0) circle(.045);\shade[ball color=bookblue!12,opacity=.5] (3.7,0) circle(1.1);\draw[gray!60] (3.7,0) circle(1.1);\draw[gray!70] (2.6,0) arc(180:360:1.1 and 0.33);\draw[gray!45,densely dotted] (2.6,0) arc(180:0:1.1 and 0.33);\draw[-{Stealth[length=6pt]},line width=1.5pt,bookblue] (3.7,0)--(3.768,0.57);\fill (3.7,0) circle(.045);\shade[ball color=bookblue!12,opacity=.5] (7.4,0) circle(1.1);\draw[gray!60] (7.4,0) circle(1.1);\draw[gray!70] (6.3,0) arc(180:360:1.1 and 0.33);\draw[gray!45,densely dotted] (6.3,0) arc(180:0:1.1 and 0.33);\fill (7.4,0) circle(.045);\node[align=center,font=\small] at (0,-1.75) {\textbf{real numbers}\\a pole with its flag};\node[align=center,font=\small] at (3.7,-1.75) {\textbf{complex numbers}\\the pole without the flag};\node[align=center,font=\small] at (7.4,-1.75) {\textbf{quaternions}\\nothing};\end{tikzpicture}
\caption{What remains of the position of a body, if we do not distinguish two states that differ by a real, a complex or a quaternionic number on the right. The spin of the electron is the case in the middle.}\label{fig:sta:flag}
\end{figure}

With real numbers only the sign is forgotten, and a state is the complete position of the body. With complex numbers also the turn of the flag is forgotten, and a state is a direction. With quaternions everything is forgotten, and there is only one state (Fig.~\ref{fig:sta:flag}). The formula in the middle is familiar. If we prepare a spin along one axis and we ask whether it is aligned with another one, at the angle $\beta$ from the first, the answer is \emph{yes} with probability $\cos^2\frac\beta2$. We must be careful here. The number $p_\CC$ is the theorem of Pythagoras. That this number is a \emph{probability} is the rule of Born,\index{Born, rule of} and nothing in (S) and (I) speaks of probabilities. The two are compatible, but we have not derived the second one, and in this book we take it from quantum mechanics.

\section{Two bodies and one phase}\label{sec:sta:two}
Why does nature choose the case in the middle, i.e., the complex numbers? One body alone cannot tell us. With two bodies we find at least a good reason, and we give it one page, because complex numbers will be used in all the second half of the book.

Two dancers hold each other and turn. A photograph taken from above, whose orientation we do not know, tells us how one is placed with respect to the other, but not where each of them is looking. If we describe two bodies with real numbers only, in the smallest possible way, we are in this situation. The space of the states is again $\HH$, where the first body moves from the left and the second one from the right, $M\mapsto g\,M\,\bar h$. Each state is, up to its size, a motion $M$, the one that brings the second body on the first. It is a relation, and nobody has a pole of his own. For two dancers who hold each other this is perfect. But two dancers in two different theatres should be \emph{independent}, and among these states there is none where one body has a pole and the other one does not feel it.

What must we ask, in order that independence is possible? For one body the turn around its own pole is only a phase. If the bodies are independent this must be true for each of them, and we ask that it is the same phase for all, so that the common state does not tell which of them has been turned. Let us call $J$ this common phase. A pole is a half turn, and a half turn made twice is $-1$, hence $J^2=-1$. \emph{The imaginary unit of quantum mechanics is the half turn of a body around its own pole, when no other body can see it.} The bodies are many and their clock is one. In Appendix~\ref{app:quat} we prove that then the space of their states is the usual one, i.e., the complex tensor product, entangled states included (Theorem~\ref{thm:sta:two}).

This is a reason and not a derivation from Principle~1. The existence of the common phase is a further request, and the theorem also uses the superposition for many bodies. We shall not count it among our principles. The spinor of Chapter~\ref{ch:law} has complex components, as in the usual quantum mechanics. When we need complex values also on the edges of a room, in Chapter~\ref{ch:forces}, we shall ask for them openly in a principle, and the reader can remember that behind them there are two dancers in two theatres.

\section{Where the idea stops}\label{sec:sta:stops}
Would it not be beautiful if \emph{every} state of nature were a moved body that hides nothing? It is false, and it is better to know it from the beginning.

\begin{proposition}[only the smallest thing]\label{prop:sta:large}
\textup{(i)} There is no closed group of motions, connected or not, for which the states of a system with $d>4$ satisfy \textup{(S)} and \textup{(I)}.

\textup{(ii)} Let two spins $\frac12$ be moved separately, and let also their common phase be a motion. For any reference state in $\CC^2\otimes\CC^2$ the moved states do not satisfy \textup{(S)}.
\end{proposition}
\begin{proof}
(i) If the group is connected this is Theorem~\ref{thm:sta:main}. Otherwise it has a finite number of connected parts, and by (S) the sphere is a finite union of closed orbits of the part $G_0$ that contains the identity, together with their opposites. They have all the same dimension, because the parts of the group and the sign carry one to another, hence at least one of them, and then each of them, is open. Since the sphere is connected there is only one orbit, and $G_0$ satisfies (S) and (I) alone.

(ii) We write a state as a complex matrix $M$ with two rows and two columns. A motion sends $M$ to $e^{i\alpha}g\,M\,h^t$, with $g,h$ in $\SU(2)$, and the ratio between $|\det M|$ and $|M|^2$ does not change. The sums of the moved states are a complex space preserved by all the pairs $g,h$, which is zero or everything, because the tensor product of the two spinors is irreducible. But on $\CC^2\otimes\CC^2$ the ratio is not constant. It is zero for ``up, up'', and it is not zero for the sum of ``up, up'' and ``down, down''.
\end{proof}

Hence the entanglement of two particles is not a consequence of Principle~1. A pair of electrons can be in states that are not a reference pair that has been moved. We consider this the strongest objection to our starting point. If the principle were a law for all things, it would hold for all of them, while it holds only for the smallest one.

How can we go on, then? We take the objection as an indication of the place where the principle belongs. It is a statement about the elementary bricks and not about the buildings. The motions of the smallest body can be added, and we want to see which world can be made with these sums. The number three has already appeared in them. In the next chapter we look at it from the side of the space, with two mirrors in our hands, in order to understand why four or five dimensions would not do.

\begin{status}
\textbf{Proved.} Under (S) and (I) the motions are the turns of a circle or the unit quaternions, each state is reached once, and the sum of two motions is a multiple of a motion (Theorem~\ref{thm:sta:main}). The sum is the motion half-way \eqref{eq:sta:half}. The phase is necessary (Proposition~\ref{prop:sta:flag}). One common phase and one independent state give the complex tensor product (Theorem~\ref{thm:sta:two}).

\textbf{Assumed.} Principle~1, i.e., states are vectors, motions form a closed connected group that respects sums and lengths, every state is a moved body, superposition, and no invisible motion. For more bodies, superposition again and a common phase.

\textbf{Not derived.} The rule of the probabilities and what happens in a measurement.

\textbf{False.} That (S) alone or (I) alone gives the number three, and that the principle holds for two particles.

\textbf{Open.} Why no motion should be invisible. Whether a weaker form of (I) holds for a pair of bodies and still selects three.
\end{status}

\section*{Notes and sources}
\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The ingredients of Theorem~\ref{thm:sta:main} are classical. The spheres that are groups were determined by Samelson \cite{Samelson1940}, and the groups that move a sphere transitively by Montgomery and Samelson \cite{Montgomery1943} and by Borel \cite{Borel1949}, from which the list behind Table~\ref{tab:sta:groups} is taken. For an expert the theorem is a corollary of these works. The last step of our proof is the one of the theorem of Frobenius on the division algebras \cite{Frobenius1878}. If the size is considered as a part of the motion one is led to the continuous near-fields, classified by Kalscheuer \cite{Kalscheuer1940}, where a change of size can be accompanied by a turn.

That a spinor is a rotation with a size, and that the imaginary unit of the electron is a turn in a plane related to the spin, is the point of view of Hestenes \cite{Hestenes1986}. The quaternionic nature of the spin $\frac12$ and the three kinds of quantum mechanics are discussed by Baez \cite{Baez2012}. In the reconstructions of quantum theory a continuous reversible motion between any two pure states is an axiom, e.g., in Hardy \cite{Hardy2001} and in Daki\'c and Brukner \cite{Dakic2011}. These works start from probabilities and derive much more than we do. The idea that the group of the simplest quantum alternative is the reason of the three dimensions is of von Weizs\"acker, see the review of Lyre \cite{Lyre2003}, and relations between the smallest quantum system and the dimension of space were proved by M\"uller and Masanes \cite{Mueller2013} and by Daki\'c and Brukner \cite{Dakic2016}.

The sign of the complete turn was observed with neutrons by Rauch et al. \cite{Rauch1975} and by Werner et al. \cite{Werner1975}. On the rule of Born the reader can see the theorem of Gleason \cite{Gleason1957}, which needs dimension at least three, and the one of Busch \cite{Busch2003}, which holds also in dimension two for a larger class of measurements.

An operator $J$ with $J^2=-1$ that commutes with all the observables was used by Stueckelberg \cite{Stueckelberg1960} to write quantum mechanics with real numbers. A phase common to all the systems appears in McKague, Mosca and Gisin \cite{McKague2009} and in Aleksandrova, Borish and Wootters \cite{Aleksandrova2013}, and the identification of the phases of the parts in Barrios Hita et al. \cite{Barrios2026} and in Bang, Cho and Baek \cite{Bang2026}. With real numbers and the real tensor product one finds predictions that differ from the usual ones, as shown by Renou et al. \cite{Renou2021}. There is no contradiction with Theorem~\ref{thm:sta:two}, where the space is real but it is not the real tensor product.
\chapter{Why Space Has Three Dimensions}\label{ch:three}
\begin{chapterabstract}
We start again, now from an ordinary space of any dimension, with a body in it. Every motion is made with mirrors. In our space two mirrors are always sufficient, and motions made with two mirrors can be added. In a larger space four mirrors are needed, four mirrors enclose a volume, and the volume destroys the sum. In the plane the sum is always possible, but no motion turns another one. Between too much and too little there is only the number three.
\end{chapterabstract}

\section{Two mirrors}\label{sec:thr:mirrors}
Open two mirrors like a book and stand in front of them. In each mirror you see your image with the right hand and the left hand exchanged. But in the corner, where the two mirrors meet, there is another image, which has been reflected twice, and in it the hands are in their place. When you raise the right hand it raises the right hand. It is not a reflected person. It is you, only turned.

If the angle between the mirrors is $\theta$, the turn is by $2\theta$ (Fig.~\ref{fig:thr:mirrors}, on the left). Two mirrors make a turn, and in our space every turn around a point can be made with two mirrors, because it has an axis, and it is sufficient to put the two mirrors through the axis with half of the angle between them.

\begin{figure}[ht]\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[line cap=round]\fill[bookblue!7] (0,0)--(2.13,1.491) arc(35:75:2.6)--cycle;\draw[bookblue,line width=2pt] (0,0)--(2.253,1.577) node[right,font=\small]{mirror $a$};\draw[bookblue,line width=2pt] (0,0)--(0.686,2.56) node[above right,font=\small]{mirror $b$};\draw[line width=1.5pt,kA] (1.485,0.209)--(2.228,0.313);\fill[kA] (2.228,0.313)--(2.189,0.59)--(1.922,0.553)--(1.961,0.276)--cycle;\draw[line width=1.5pt,gray!65] (0.704,1.324)--(1.056,1.987);\fill[gray!65] (1.056,1.987)--(1.304,1.855)--(1.177,1.617)--(0.93,1.748)--cycle;\draw[line width=1.5pt,kA] (0.052,1.499)--(0.079,2.249);\fill[kA] (0.079,2.249)--(-0.201,2.258)--(-0.211,1.989)--(0.069,1.979)--cycle;\draw[-{Stealth},thick,kA!80!black] (1.268,0.178) arc(8:88:1.28);\draw[thick] (0.508,0.356) arc(35:75:.62);\node[font=\small] at (0.488,0.696) {$\theta$};\node[font=\small,kA!80!black] at (1.409,0.569) {$2\theta$};\fill (0,0) circle(.05);\node[font=\small] at (1.3,-.5) {two mirrors make a turn};\draw[bookgold!90!black,thick,fill=bookgold!90!black,fill opacity=.12] (5.6,1.35) circle(1);\draw[-{Stealth[length=6pt]},line width=1.4pt,bookgold!90!black] (6.24,1.6) arc(20:200:.68);\fill (5.6,1.35) circle(.05);\node[font=\small] at (5.6,2.62) {plane $1,2$};\draw[kC,thick,fill=kC,fill opacity=.12] (8.1,1.35) circle(1);\draw[-{Stealth[length=6pt]},line width=1.4pt,kC] (8.74,1.6) arc(20:200:.68);\fill (8.1,1.35) circle(.05);\node[font=\small] at (8.1,2.62) {plane $3,4$};\node[font=\small,align=center] at (6.85,-.35) {two half turns made together:\\four mirrors are necessary};\end{tikzpicture}}
\caption{Left: a flag in front of the mirror $a$, its image (grey), and the image of the image in the mirror $b$. The last flag is the first one, turned by twice the angle between the mirrors. Right: in dimension four one can turn at the same time in two planes that have only one point in common, and two mirrors cannot do it.}\label{fig:thr:mirrors}
\end{figure}

In a space with four dimensions this is false. There are two planes, the one of the first two axes and the one of the last two, which have only a point in common, and one can turn in both at the same time, as somebody who winds two watches with two hands. For such a motion no direction stays still, there is no axis, and two mirrors are not sufficient. We need four.

It seems a detail for specialists of geometry. In this chapter we show that it is the whole story. The difference between two mirrors and four mirrors decides whether motions can be added.

In Chapter~\ref{ch:states} we did not speak of space, and the number three came out from the states of the smallest thing. Here we walk on the other side of the same mountain. The space is given, but nobody tells us its dimension, and we ask in which dimension its motions can be added. The hypotheses are different, and so are the pictures. At the end the two paths meet at the quaternions, so that they are not two confirmations. They are two ways of understanding the same fact.

\section{Vectors that can be multiplied}\label{sec:thr:clifford}
In order to add mirrors we must first be able to write them as numbers of some kind. There is a very economical way of doing it, which was found by Clifford. Let $\RR^n$ be the ordinary space of dimension $n\geq1$, with its lengths and angles. We multiply vectors, with the usual rules except for the order of the factors, and with one new rule only, i.e.,
\begin{equation}\label{eq:thr:rule} v^2=|v|^2 . \end{equation}
\emph{The square of a vector is the square of its length.} The rest is forced. From $(a+b)^2=|a+b|^2$ we obtain
\begin{equation}\label{eq:thr:cl} ab+ba=2\,a\cdot b , \end{equation}
and orthogonal vectors anticommute. If $e_1,\dots,e_n$ is an orthonormal basis, each product can be written with the ordered products $e_{i_1}e_{i_2}\cdots e_{i_m}$, with $i_1<\dots<i_m$, which are $2^n$, one for each subset of the axes. This is the \emph{algebra of Clifford}.\index{Clifford algebra} In Appendix~\ref{app:quat} we show that it exists, i.e., that the rule does not produce contradictions, and that the number $m$ of the factors, which we call the \emph{degree}, does not depend on the orthonormal basis.

The degrees have a meaning. A number has degree zero and a vector has degree one. The product of two vectors is $ab=a\cdot b+a\wedge b$, a number and a part of degree two, that represents the plane of $a$ and $b$ with its orientation and an area. In the same way the part of degree $m$ in a product $a_1a_2\cdots a_m$ of vectors is their \emph{volume}\index{volume of mirrors} $a_1\wedge\dots\wedge a_m$, which is zero if and only if the vectors are dependent, i.e., if they lie in a space of smaller dimension.

Now the mirrors. Let $a$ be a unit vector. The map $x\mapsto-a\,x\,a$ sends $a$ to $-a$, and it fixes each vector orthogonal to $a$. This is the mirror orthogonal to $a$, and with an abuse of language we shall call it the mirror $a$.\index{mirror} Two mirrors $a$ and then $b$ give
\begin{equation}\label{eq:thr:turn} x\longmapsto g\,x\,\bar g ,\qquad g=ba,\quad \bar g=ab , \end{equation}
where the two minus signs have disappeared.

\begin{definition}\label{def:thr:motion}
A \emph{motion}\index{motion!as product of mirrors} of $\RR^n$ around the origin is a product $g$ of an even number of unit vectors. We write $\bar g$ for the product in the opposite order, so that $g\bar g=1$.
\end{definition}

Every rotation of $\RR^n$ comes from exactly two motions, $g$ and $-g$ (Appendix~\ref{app:quat}), and thus a motion is again a rotation with a sign. If we turn the mirror $b$ gradually away from $a$, starting from $b=a$, after half a turn of the mirror we have $b=-a$ and $g=-1$, and the body has made a complete turn. The sign that in Chapter~\ref{ch:states} was the price of the sum is here before our eyes. The mirror has come back to its place, but it shows us its other face.

\section{Four mirrors have a volume}\label{sec:thr:add}
Motions are now elements of an algebra, and in an algebra everything can be added. The question is what the sum is.

\begin{theorem}[the space whose motions can be added]\label{thm:thr:add}
The sum of two motions of $\RR^n$ is always a real multiple of a motion if and only if $n\leq3$. In this case the same is true for all the sums with real coefficients.
\end{theorem}
\begin{proof}
Let $n\leq3$, and let $x$ be a sum of motions with real coefficients. It has only parts of even degree, i.e., it is a number $x_0$ plus a part of degree two. In dimension at most three two planes always have a common line, and we can write a sum $l\wedge u+l\wedge v$ as $l\wedge(u+v)$. Hence every part of degree two is a single product $\beta\,uv$, with $u,v$ orthogonal unit vectors. Then
\begin{equation}\label{eq:thr:two} x=x_0+\beta\,uv=u\,(x_0u+\beta v) , \end{equation}
because $u^2=1$. This is a product of \emph{two} vectors, i.e., a number times a motion made with two mirrors.

Let $n\geq4$. We take four independent unit vectors $a,b,c,d$ and the motion $g=abcd$. Suppose that $1+g=\lambda h$, where $h$ is a motion and $\lambda$ a number. Then
\begin{equation}\label{eq:thr:four} \lambda^2=(1+g)(1+\bar g)=2+g+\bar g , \end{equation}
and $g+\bar g$ must be a number. But the part of degree four of $g$ is the volume $a\wedge b\wedge c\wedge d$, which is not zero. In $\bar g$ the order is reversed. In order to reverse four factors that anticommute we need six exchanges, an even number, and the volume has the same sign. Hence the part of degree four of $g+\bar g$ is twice the volume, and it is not zero. This is a contradiction.
\end{proof}

In words, \emph{two mirrors can be added, and four mirrors cannot, because four mirrors have a volume}. In our space four mirrors are never independent. There is no room for their volume, and each of their products can be made again with two. We usually think that a space with more dimensions has more freedom. Here the space with three dimensions wins because it is small.

The simplest example is the motion $w=e_1e_2e_3e_4$ in dimension four, i.e., half a turn in a plane together with half a turn in the orthogonal one. If we repeat it we make two complete turns, one in each plane, and $w^2=(-1)(-1)=1$. Hence
\begin{equation}\label{eq:thr:zero} (1+w)(1-w)=0 . \end{equation}
The sum of ``do nothing'' and $w$ is not zero, but it cannot be a motion with a size, because a motion can always be undone, and here something different from zero is destroyed by the product. The same accident happens with a single mirror $a$, because $(1+a)(1-a)=0$, and in every dimension. For this reason a mirror and a motion cannot be added, and we considered only the products of an even number of mirrors. An image in a mirror is not a position of the body.

For $n\leq3$, on the contrary, each sum $x\neq0$ has an inverse, i.e., $\bar x/(x\bar x)$. We can say it in a sentence. \emph{The motions of a space can be added if and only if their sums can be divided.} The sums are the real numbers for $n=1$, the complex numbers for $n=2$ and the quaternions for $n=3$, and we recognise the three algebras of the theorem of Frobenius, the only ones that are associative, of finite dimension over the real numbers, and where one can always divide. The list of the good numbers and the list of the good spaces are the same list.

A concrete case shows what goes wrong. The simplex of dimension four, with five corners at the same distance, is the natural successor of the tetrahedron, and we shall call it the $5$-cell.\index{5-cell@$5$-cell} It has a motion $g$ that carries the five corners in a circle. This motion turns two orthogonal planes, one by $72^\circ$ and the other one by $144^\circ$, and we choose the sign such that $g^5=1$. Then $(1+g)(1+\bar g)=\frac12(3\pm\sqrt5\,w)$, where $w$ is the motion of \eqref{eq:thr:zero}. If $1+g$ were a motion with a size, this product would be the square of the size, a number. But $w^2=1$, so that $w$ acts on the spinors with the two values $1$ and $-1$, and the sum has two sizes, $2\cos36^\circ\approx1.618$ and $2\cos72^\circ\approx0.618$. In dimension four there are \emph{two independent things to turn}, and one number for the size cannot serve both.

\section{Another representation does not help}\label{sec:thr:rep}
The reader may suspect that we have put the number three in the choice of the algebra. A motion can be represented in many ways by matrices, e.g., by the ordinary matrices of the rotations, without the sign. Perhaps in some of them the bound is different. In the plane the ordinary matrices are sufficient, since the sum of two rotation matrices $2\times2$ is a multiple of a rotation. In dimension three they are not. If $R$ is half a turn, $1+R$ is not zero, but it sends to zero all the vectors that $R$ reverses, and a motion with a size does not do this. The next theorem says that no representation goes beyond three.

\begin{theorem}[every representation]\label{thm:thr:rep}
Let $n\geq2$, and let $\rho$ be a representation of the group of the motions of $\RR^n$ on a real or complex vector space of finite dimension, which does not send a whole group of motions with one parameter to the identity. If every sum $\rho(g)+\rho(h)$ is a real multiple of some $\rho(k)$, then $n\leq3$. If $n=3$ then $\rho$, over the complex numbers, consists of copies of the spinor of dimension two, and a complete turn is $-1$.
\end{theorem}
\begin{proof}
The group of the motions is closed and bounded, hence we can choose a scalar product for which the matrices $\rho(g)$ are unitary. Let $X$ be the matrix that generates a group with one parameter, so that $\rho(g)=e^{sX}$, and let $i\mu$ be its eigenvalues. The matrix $1+e^{sX}$ is a multiple of a unitary one, hence all the numbers $|1+e^{is\mu}|=2\,|\cos\frac{s\mu}2|$ are equal, for each $s$. For small $s$ this says that all the $|\mu|$ are equal, and $X^2=-\mu^2$ is a number.

Let $n\geq4$, and let $X$ and $Y$ generate the turns in the planes $1,2$ and $3,4$. They commute, and also $X+Y$ generates a group with one parameter. Hence the three matrices $X^2$, $Y^2$ and $(X+Y)^2=X^2+Y^2+2XY$ are real numbers, and so is $XY$. By hypothesis $X^2$ is not zero. From $X\,(XY)=X^2\,Y$ we see that $Y$ is a multiple of $X$. Then a combination of $X$ and $Y$, not trivial, is zero, and the group that it generates is sent to the identity, against the hypothesis.

For $n=3$ the representation is a sum of spins $j$, and for the spin $j$ the generator of the turns around an axis has the eigenvalues $\mu=-j,-j+1,\dots,j$. All of them must have the same modulus, different from zero, and this happens only if all the spins are $j=\frac12$.
\end{proof}

The condition on $\rho$ says that the representation does not forget any turn, and it is the relative of the request (I) of Principle~1. For $n=3$ and for $n\geq5$ it only means that $\rho$ is not trivial. For $n=4$ it is a real condition, and it is useful to see why.

\begin{remark}[one hand in dimension four]\label{rem:thr:hand}
The motions of $\RR^4$ are the pairs $(l,r)$ of unit quaternions, which act by $x\mapsto l\,x\,\bar r$. The map $(l,r)\mapsto l$ is a representation, and its sums are again the quaternions. It satisfies everything except the condition, because it does not see the motions $(1,r)$. Thus a particle with one hand, although it lives in dimension four, adds the motions of a space with \emph{three} dimensions. We shall meet such particles, and it will be good to remember that this is possible.
\end{remark}

We also note that for $n=3$ the spinor, i.e., the spin $\frac12$, is a consequence. Whoever wants to add the motions of our space is obliged to use the spin of the electron, and to accept that a complete turn is $-1$.

\section{Do nothing, and the directions}\label{sec:thr:places}
Now we look at the sums themselves. A motion $g$ sends another motion $h$ to $g\,h\,\bar g$, i.e., to the same motion seen after the turn $g$. A turn around the vertical, seen by somebody who is lying on his side, is a turn around a horizontal axis. In this way $g$ acts on every sum, by $x\mapsto g\,x\,\bar g$, and we say that \emph{$g$ turns the sum $x$} if $g\,x\,\bar g\neq x$. The motion $1$, which does nothing, is never turned.

\begin{theorem}[do nothing, and the directions]\label{thm:thr:places}
\textup{(i)} There is a linear bijection between the sums of the motions of $\RR^n$ and the space $\RR\oplus\RR^n$, which commutes with all the motions, if and only if $n=3$. We can choose it such that it sends the number $1$ to the motion that does nothing, and the unit vector $v$ to the half turn around $v$.

\textup{(ii)} Some motion turns some sum if and only if $n\geq3$.
\end{theorem}
\begin{proof}
(i) The sums are the part of even degree of the algebra of Clifford, and their dimension is $2^{n-1}$. The other dimension is $1+n$. They are $1$ and $2$ for $n=1$, they are $2$ and $3$ for $n=2$, and for $n\geq4$ the first one is larger. For $n=3$ let $E=e_1e_2e_3$. It commutes with each vector, because the exchange with $e_i$ gives two signs and one square, and hence it commutes with each motion. Then the map
\[ x_4+v\;\longmapsto\;x_4-v\,E \]
commutes with the motions, and it is a bijection. For instance $-e_1E=-e_2e_3=e_3e_2$, which is half a turn in the plane orthogonal to $e_1$, i.e., around $e_1$.

(ii) For $n\leq2$ the motions are the numbers $\pm1$, or the complex numbers of length one. They commute, and $g\,x\,\bar g=x$. For $n\geq3$ the turns in the planes $1,2$ and $2,3$ do not commute.
\end{proof}

The equation $2^{n-1}=n+1$ could be a numerical accident. The content of the theorem is that the two spaces are the same space, and that the motions act on them in the same way. It is a fact that we know since school without having noticed it. \emph{In dimension three, and only there, a plane is the same thing as an axis.} The planes $e_ie_j$ are $\frac12n(n-1)$, and this is equal to $n$ only for $n=3$. We say ``turn around the vertical'', while a being of dimension four would have to say ``turn in this plane''.

With the names
\begin{equation}\label{eq:thr:ijk} i=e_3e_2,\qquad j=e_1e_3,\qquad k=e_2e_1 \end{equation}
we find $i^2=j^2=k^2=-1$ and $ij=k$, and each sum of motions is a number and an arrow,\index{quaternions!as sums of motions}
\begin{equation}\label{eq:thr:q} x=x_4+x_1i+x_2j+x_3k . \end{equation}
The arrow lives in the ordinary space, where the body is. The number is the amount of the motion that does nothing, and we give it the last place, $x_4$. \emph{The sums of motions of our space have therefore four dimensions, the three directions and one more, which belongs to nobody.} We leave this sentence here for the moment. The reader will certainly have thought of something.

In Table~\ref{tab:thr:syn} we collect what we have found. The first request gives $n\leq3$ and the second one gives $n\geq3$.

\begin{table}[ht]\centering\small
\caption{Only in the column of the number three all the answers are good.}\label{tab:thr:syn}
\smallskip
\begin{tabular}{@{}lccccc@{}}\toprule
dimension $n$ of the space & $1$ & $2$ & $\mathbf3$ & $4$ & $5$\\\midrule
mirrors that are sufficient for a motion & $2$ & $2$ & $\mathbf2$ & $4$ & $4$\\
dimension of the sums, $2^{n-1}$ & $1$ & $2$ & $\mathbf4$ & $8$ & $16$\\
do nothing, and the directions, $1+n$ & $2$ & $3$ & $\mathbf4$ & $5$ & $6$\\\addlinespace
the sum of two motions is a motion & yes & yes & \textbf{yes} & no & no\\
a motion can turn a sum & no & no & \textbf{yes} & yes & yes\\\bottomrule
\end{tabular}
\end{table}

\section{A body that prefers no line}\label{sec:thr:body}
So far we considered all the motions of a space. A body, e.g., a crystal of salt or a die, has only some of them, the ones that bring it to itself, and usually they are a finite number. Could a body in dimension seven have a small set of motions that can be added, although the ones of the whole space cannot? The answer is almost no, and the word ``almost'' has a precise content.

\begin{lemma}[one plane]\label{lem:thr:plane}
Let $g\neq\pm1$ be a motion of $\RR^n$, and let $1+g$ be a real multiple of a motion. Then $g$ turns only one plane, i.e., $g=c+s\,e$, where $c,s$ are numbers and $e$ is the product of two orthogonal unit vectors.
\end{lemma}
\begin{proof}
The idea is to let $1+g$ act on a vector of one of the planes that $g$ turns. The result must be a vector, and a second plane would leave in it a part of degree five. A rotation turns some planes, orthogonal to each other, and it fixes the rest. We choose one of these planes, $E$, and we write $g=(c+s\,e)\,Q$. Here $e$ is the product of two orthogonal unit vectors of $E$, so that $e^2=-1$, we have $s\neq0$, and $Q$ is a motion of the space orthogonal to $E$. Let $1+g=\lambda h$, and let $v\neq0$ be a vector of $E$. It commutes with $Q$ and anticommutes with $e$, hence
\begin{equation}\label{eq:thr:one} (1+g)\,v\,(1+\bar g)=v\,\bigl[\,1+(c-se)^2+(c-se)(Q+\bar Q)\,\bigr] . \end{equation}
The left-hand side is $\lambda^2\,h\,v\,\bar h$, which is a vector. The sum $Q+\bar Q$ contains only the degrees $0,4,8,\dots$, because the reversal changes the sign of the degrees $2,6,\dots$. If its part $R$ of degree at least four were not zero, on the right there would be the term $(cv-s\,ve)\,R$, which has degree at least five and is not zero, since $v$ and $ve$ are orthogonal vectors of $E$ and $s\neq0$. Nothing else can cancel it. Hence $Q+\bar Q$ is a number.

Now we use \eqref{eq:thr:four}. Also $g+\bar g=c\,(Q+\bar Q)+s\,e\,(Q-\bar Q)$ is a number. The last term has degree at least four, hence it is zero and $Q=\bar Q$. Then $Q$ is a number, and from $Q\bar Q=1$ it is $\pm1$.
\end{proof}

In words, \emph{to add a motion to ``do nothing'' we must turn one thing only}. We say now that a body \emph{prefers no line}\index{line!preferred} if there is no line through the origin that all its motions send into itself. A bottle prefers its axis. A matchbox prefers three lines, the ones parallel to its edges. A cube prefers none, because its motions carry each axis to the others. This is a way of saying that the body is democratic without saying that it is regular, and without naming corners and faces.

\begin{theorem}[three dimensions]\label{thm:thr:main}
Let $G$ be a group of motions of $\RR^n$, where the dimension $n\geq1$ is free. Suppose that
\begin{itemize}
\item[\textup{(a)}] the sum of two motions of $G$ is always a real multiple of a motion of the space;
\item[\textup{(b)}] some motion of $G$ turns some sum of motions of $G$;
\item[\textup{(c)}] no line is sent into itself by all the motions of $G$.
\end{itemize}
Then $n=3$. None of the three requests can be omitted.
\end{theorem}
\begin{proof}
By (a) and Lemma~\ref{lem:thr:plane} each motion of $G$, different from $\pm1$, turns only one plane.

\emph{Two planes have a common line.} Suppose that the planes of $c+s\,e$ and $c'+s'f$ have only the origin in common. The product of the two motions is in $G$, and its part of degree four is $ss'$ times the volume of the two planes, which is not zero. Then it does not turn only one plane, and it is not $\pm1$. This is a contradiction.

\emph{All the planes are in a space of dimension three.} By (b) there are $g,h$ in $G$ that do not commute, hence their planes $E$ and $F$ are different. They have a common line $L$, and they are in a space $U$ of dimension three. Let $l$ be a unit vector of $L$, and let $lu$ and $lv$ be the products that represent $E$ and $F$, with $u,v$ orthogonal to $l$. Then $lu\,lv=-uv$, and so $gh$ contains a multiple, different from zero, of $u\wedge v$. Hence the plane $M$ of $gh$ is in $U$ and does not contain $L$, and the three planes $E,F,M$ have only the origin in common (Fig.~\ref{fig:thr:planes}). Let $K$ be the plane of another motion, and suppose that it is not in $U$. It has at most one line in $U$, and it must meet $E$, $F$ and $M$ in a line. This would be a line common to the three, which does not exist.

\emph{The end.} The vectors orthogonal to $U$ are fixed by all the motions of $G$. By (c) there are none except zero, and $n=3$.

\emph{Three examples.} Without (a) there is the $5$-cell in dimension four. Its motions do not commute, they prefer no line, and the sum of $1$ and of the motion of Sect.~\ref{sec:thr:add} has two sizes. Without (b) there is the equilateral triangle in the plane, whose turns commute and prefer no line. Without (c) there is a tetrahedron, or any other solid, inside a space of dimension four, where it prefers the line orthogonal to it.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.75]\filldraw[bookblue,fill opacity=.22,line width=.7pt] (0.883,-0.191)--(0.927,-0.152)--(0.961,-0.112)--(0.985,-0.071)--(0.998,-0.028)--(0.999,0.014)--(0.99,0.057)--(0.97,0.098)--(0.94,0.139)--(0.899,0.178)--(0.848,0.216)--(0.788,0.25)--(0.719,0.283)--(0.643,0.312)--(0.559,0.337)--(0.469,0.359)--(0.375,0.377)--(0.276,0.391)--(0.174,0.401)--(0.07,0.406)--(-0.035,0.406)--(-0.139,0.403)--(-0.242,0.395)--(-0.342,0.382)--(-0.438,0.366)--(-0.53,0.345)--(-0.616,0.321)--(-0.695,0.293)--(-0.766,0.261)--(-0.829,0.227)--(-0.883,0.191)--(-0.927,0.152)--(-0.961,0.112)--(-0.985,0.071)--(-0.998,0.028)--(-0.999,-0.014)--(-0.99,-0.057)--(-0.97,-0.098)--(-0.94,-0.139)--(-0.899,-0.178)--(-0.848,-0.216)--(-0.788,-0.25)--(-0.719,-0.283)--(-0.643,-0.312)--(-0.559,-0.337)--(-0.469,-0.359)--(-0.375,-0.377)--(-0.276,-0.391)--(-0.174,-0.401)--(-0.07,-0.406)--(0.035,-0.406)--(0.139,-0.403)--(0.242,-0.395)--(0.342,-0.382)--(0.438,-0.366)--(0.53,-0.345)--(0.616,-0.321)--(0.695,-0.293)--(0.766,-0.261)--(0.829,-0.227)--cycle;\filldraw[bookgold,fill opacity=.22,line width=.7pt] (-0.41,-0.643)--(-0.381,-0.719)--(-0.348,-0.787)--(-0.311,-0.847)--(-0.271,-0.897)--(-0.228,-0.938)--(-0.183,-0.968)--(-0.135,-0.987)--(-0.086,-0.996)--(-0.036,-0.994)--(0.014,-0.981)--(0.064,-0.957)--(0.114,-0.923)--(0.162,-0.879)--(0.208,-0.825)--(0.253,-0.762)--(0.294,-0.691)--(0.332,-0.612)--(0.367,-0.526)--(0.397,-0.435)--(0.423,-0.338)--(0.445,-0.239)--(0.462,-0.136)--(0.473,-0.032)--(0.48,0.072)--(0.481,0.176)--(0.477,0.277)--(0.468,0.376)--(0.453,0.47)--(0.434,0.56)--(0.41,0.643)--(0.381,0.719)--(0.348,0.787)--(0.311,0.847)--(0.271,0.897)--(0.228,0.938)--(0.183,0.968)--(0.135,0.987)--(0.086,0.996)--(0.036,0.994)--(-0.014,0.981)--(-0.064,0.957)--(-0.114,0.923)--(-0.162,0.879)--(-0.208,0.825)--(-0.253,0.762)--(-0.294,0.691)--(-0.332,0.612)--(-0.367,0.526)--(-0.397,0.435)--(-0.423,0.338)--(-0.445,0.239)--(-0.462,0.136)--(-0.473,0.032)--(-0.48,-0.072)--(-0.481,-0.176)--(-0.477,-0.277)--(-0.468,-0.376)--(-0.453,-0.47)--(-0.434,-0.56)--cycle;\filldraw[kC,fill opacity=.22,line width=.7pt] (-0.226,0.703)--(-0.278,0.629)--(-0.326,0.547)--(-0.371,0.46)--(-0.412,0.367)--(-0.448,0.271)--(-0.479,0.171)--(-0.506,0.07)--(-0.526,-0.032)--(-0.541,-0.134)--(-0.55,-0.234)--(-0.553,-0.332)--(-0.55,-0.426)--(-0.54,-0.515)--(-0.525,-0.599)--(-0.504,-0.676)--(-0.478,-0.746)--(-0.446,-0.808)--(-0.41,-0.861)--(-0.369,-0.904)--(-0.324,-0.937)--(-0.275,-0.961)--(-0.224,-0.973)--(-0.17,-0.975)--(-0.114,-0.967)--(-0.056,-0.947)--(0.001,-0.918)--(0.059,-0.878)--(0.116,-0.829)--(0.172,-0.77)--(0.226,-0.703)--(0.278,-0.629)--(0.326,-0.547)--(0.371,-0.46)--(0.412,-0.367)--(0.448,-0.271)--(0.479,-0.171)--(0.506,-0.07)--(0.526,0.032)--(0.541,0.134)--(0.55,0.234)--(0.553,0.332)--(0.55,0.426)--(0.54,0.515)--(0.525,0.599)--(0.504,0.676)--(0.478,0.746)--(0.446,0.808)--(0.41,0.861)--(0.369,0.904)--(0.324,0.937)--(0.275,0.961)--(0.224,0.973)--(0.17,0.975)--(0.114,0.967)--(0.056,0.947)--(-0.001,0.918)--(-0.059,0.878)--(-0.116,0.829)--(-0.172,0.77)--cycle;\draw[line width=1.1pt] (-0.469,-0.359)--(0.469,0.359);\node[font=\small] at (-0.526,-0.402) {$L$};\draw[line width=1.1pt] (-0.41,0.371)--(0.41,-0.371);\draw[line width=1.1pt] (0.168,0.975)--(-0.168,-0.975);\fill (0,0) circle(.03);\node[bookblue!80!black,font=\small] at (1.109,0.018) {$E$};\node[bookgold!80!black,font=\small] at (-0.097,1.065) {$F$};\node[kC!80!black,font=\small] at (0.388,1.027) {$M$};\end{tikzpicture}
\caption{Three planes that meet two by two in a line, but have only the origin in common. A fourth plane, which must meet each of them in a line, cannot leave their space, because outside of it it would have one line only at its disposal. This is the reason why a body whose motions can be added has three dimensions and not more.}\label{fig:thr:planes}
\end{figure}

It is a theorem of doors and corridors. Two planes that share a line open a space of dimension three. The product of their turns adds a third plane that closes the corridor, and nobody can go out any more. There is no crystal in these hypotheses, no regularity, and no assumption that the motions are a finite number.

The number three does not appear among the hypotheses either. Each request excludes something different. The first one excludes the large dimensions and the second one the small ones, while the third one says only that we have chosen the space of the body and not a larger one, i.e., it cuts away the directions that the body does not know.

\section{What kind of answer is this?}\label{sec:thr:answer}
A sceptical reader can now say that we have moved the question. Before we asked why space has three dimensions, and now we have to ask why motions should be added. We agree. But the second question is better than the first one in two respects. It does not contain a number, and it has something to do with experience, because the states of the smallest spin are added in every laboratory.

It is interesting to compare with other answers. The most famous one is of Ehrenfest. In a space with more than three dimensions the law of the force that comes from the equation of Poisson has no stable orbits, so that there the planets fall into the sun or escape, and something similar happens to the electrons in the atoms. It is a strong argument, but it starts from a law of force, and it tells us that in other dimensions \emph{we} would not be there. Our argument does not know anything about planets. The large dimensions are excluded because there the motions do not add, before any force and any inhabitant.

We must also say what we did not explain. The request (b) excludes the plane, and we would like to have a physical reason for it. Let us see what its negation would be. If all the motions commute, then $g\,x\,\bar g=x$ for all the sums. In such a world one can turn a body, but no motion can be turned by another one, and there are no directions among the motions. The request (b) says that \emph{the motions themselves can be seen from different sides}. We find it reasonable, but it is a request.

We have now the space, and in it a body without a form. We know only that it prefers no line. In the next chapter we ask one more thing, i.e., that the sums of its motions do not fill everything, and the body will show us its face.

\begin{status}
\textbf{Proved.} The motions of $\RR^n$ can be added if and only if $n\leq3$ (Theorem~\ref{thm:thr:add}), in every representation that does not forget turns (Theorem~\ref{thm:thr:rep}). The sums are ``do nothing'' and the directions only for $n=3$ (Theorem~\ref{thm:thr:places}). A body that prefers no line, whose motions can be added and can turn a sum, lives in dimension three (Theorem~\ref{thm:thr:main}).

\textbf{Assumed.} That motions can be added. For the smallest states this follows from Principle~1. That a motion can turn a sum, and that the body prefers no line. These two requests will be part of Principle~2.

\textbf{Not independent.} The bound of this chapter and the one of Chapter~\ref{ch:states} are two views of the quaternions and not two confirmations of the number three.

\textbf{Open.} A physical reason for the request that the motions do not commute.
\end{status}

\section*{Notes and sources}
\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
That the numbers which describe the rotations of space are four, and that they can be added and divided, is the discovery of Hamilton \cite{Hamilton1844}. The generalisation to every dimension is of Clifford \cite{Clifford1878}, and the theorem on the algebras where one can always divide is of Frobenius \cite{Frobenius1878}. Theorem~\ref{thm:thr:add} is near to these classical facts, and probably an expert would call it an exercise. The writing of the motions of the solids as products of mirrors, and the remark that their relation with dimension four is an accident of dimension three, can be found in Dechant \cite{Dechant2013}. For the $5$-cell and the other regular bodies see Coxeter \cite{Coxeter1973}.

The argument on the stability of the orbits is in Ehrenfest \cite{Ehrenfest1917}. The subject of the dimension of space is discussed by Barrow \cite{Barrow1983}, and by Tegmark \cite{Tegmark1997}, who considers also the number of the times. M\"uller and Masanes \cite{Mueller2013} obtain the number three from systems that carry the minimal information on a direction, and Daki\'c and Brukner \cite{Dakic2016} from the interaction of a small system with a large one. For the older idea of von Weizs\"acker see Lyre \cite{Lyre2003}. These arguments use a law of force, or observers, or probabilities. The one of this chapter uses mirrors, and the request that motions can be added.
\chapter{The Only Solid That Makes a Crystal}\label{ch:crystal}
\begin{chapterabstract}
We take a body in the space of three dimensions, and we add its motions as many times as we like. If the body is a cube the sums fill everything like a dust, and the same happens with an icosahedron. If it is a tetrahedron they are the points of a crystal, which has four dimensions and where each point has twenty-four neighbours. We assume that the sums are a crystal, that the body prefers no line, and that the sums are the places of the world. The tetrahedron is then a consequence.
\end{chapterabstract}

\section{A walk in the square}\label{sec:cry:walk}
A man walks in a very large square. All his steps are one metre long, and at each step he can choose among four directions, north, south, east and west. After a day of walking he is tired, and he is at a crossing of a grid, the same grid that he would find on a sheet of squared paper. If he can choose among six directions, regularly spaced, he walks on a floor of triangles, and again he can only be at one of its corners. Between one possible place and the next there is always at least one metre.

Now give him five directions, the ones that go from the centre to the corners of a regular pentagon. It seems a small change, and the set of the directions is as regular as before. But something is broken. With some patience he can come back as near as he wants to the starting point without ever touching it, and after a sufficient number of steps there is no place in the square that he cannot approach as much as he likes. The grid has disappeared, and in its place there is a dust (Fig.~\ref{fig:cry:walks}).

\begin{figure}[ht]\centering
\begin{tikzpicture}\draw[gray!50,fill=bookblue!3] (0,0) circle(1.55);\foreach \p in {{1.359,-0.453},{-1.359,0},{0.906,0.906},{0.453,0},{-0.453,-0.453},{-0.453,-0.906},{-0.906,-0.453},{-0.906,-0.906},{1.359,0},{0,-0.453},{0,-0.906},{0.453,0.906},{0.906,0.453},{-0.453,0},{-0.906,0},{-1.359,0.453},{0,0},{-0.906,0.906},{-0.453,0.906},{1.359,0.453},{0,0.906},{0.453,-1.359},{0.453,1.359},{-0.453,0.453},{-0.906,0.453},{0,0.453},{0.906,-0.453},{0.906,-0.906},{-0.453,-1.359},{-0.453,1.359},{-1.359,-0.453},{0,-1.359},{0.453,0.453},{0,1.359},{0.906,0},{0.453,-0.453},{0.453,-0.906}} \fill[bookblue] (\p) circle(0.032);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (0,0)--(0.453,0);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (0,0)--(0,0.453);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (0,0)--(-0.453,0);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (0,0)--(0,-0.453);\node[font=\small,align=center] at (0,-2.05) {four directions};\draw[gray!50,fill=bookblue!3] (3.75,0) circle(1.55);\foreach \p in {{2.391,0},{3.977,-1.177},{4.203,0},{4.656,-0.785},{3.297,0.785},{2.844,0.785},{5.109,0},{3.75,0.785},{3.977,0.392},{3.977,-0.392},{4.203,-0.785},{3.07,0.392},{3.297,0},{2.844,0},{3.75,0},{3.977,1.177},{3.07,1.177},{2.617,0.392},{2.617,-0.392},{3.297,-0.785},{2.844,-0.785},{3.523,0.392},{3.523,-0.392},{3.75,-0.785},{4.43,1.177},{3.07,-1.177},{3.523,1.177},{4.656,0.785},{4.883,0.392},{4.43,-1.177},{4.883,-0.392},{3.07,-0.392},{3.523,-1.177},{4.203,0.785},{4.656,0},{4.43,0.392},{4.43,-0.392}} \fill[bookblue] (\p) circle(0.032);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (3.75,0)--(4.203,0);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (3.75,0)--(3.977,0.392);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (3.75,0)--(3.523,0.392);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (3.75,0)--(3.297,0);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (3.75,0)--(3.523,-0.392);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (3.75,0)--(3.977,-0.392);\node[font=\small,align=center] at (3.75,-2.05) {six directions};\draw[gray!50,fill=bookblue!3] (7.5,0) circle(1.55);\foreach \p in {{6.993,-0.697},{7.78,1.395},{8.093,-0.431},{7.047,0.329},{7.133,-0.063},{8.773,-0.266},{6.454,0.76},{8.007,-0.165},{7.76,0.799},{6.82,-0.494},{6.96,-0.596},{8.266,0.964},{8.406,-0.329},{6.907,0.431},{8.007,0.697},{7.813,0.102},{6.993,1.23},{6.767,0.862},{6.68,0.596},{6.627,-0.964},{8.147,0.266},{6.907,0.964},{8.719,0.431},{6.12,-0.266},{7.5,0},{6.314,-0.533},{7.867,-0.266},{7.133,-1.128},{7.694,1.128},{7.813,-0.102},{8.266,-0.964},{8.46,-0.165},{7.306,0.799},{7.187,-0.102},{8.126,-0.533},{8.46,0.697},{6.454,0.634},{7.133,0.799},{7.64,1.293},{8.266,-0.431},{6.454,-0.634},{6.174,0.102},{8.06,0},{6.767,-0.533},{7.327,-1.191},{7.953,0.329},{6.94,-1.065},{7.834,0.697},{6.907,-0.431},{7.08,0.431},{7.047,0.862},{8.147,-1.128},{7.447,0.165},{7.447,-0.368},{7.694,-0.596},{7.36,0.102},{6.68,1.128},{6.82,-1.23},{8.719,-0.431},{8.913,0.165},{7.187,0.76},{7.92,0.431},{8.633,-0.165},{8.32,0.596},{8.859,0},{7.133,-0.596},{8.34,0},{6.4,0.266},{7.327,-0.533},{7.5,0.533},{8.633,0.697},{6.314,0},{6.454,-0.76},{6.82,0.697},{6.26,0.697},{7.187,-1.293},{6.96,0.596},{7.834,-0.697},{7.9,-0.165},{7.08,-0.964},{6.68,0.063},{8.126,0},{7.64,0.102},{8.04,-0.266},{7.047,-0.533},{8.18,-0.697},{7.9,0.697},{7.587,0.266},{8.287,-0.165},{8.48,0.431},{8.18,0.165},{8.773,0.266},{7.08,-0.431},{6.767,0},{7.467,0.431},{6.94,-0.533},{8.147,-0.596},{7.64,-0.102},{6.627,-0.102},{7.587,-0.063},{6.454,0.102},{7.413,-0.266},{6.82,-0.697},{8.406,-0.862},{6.26,-0.697},{8.093,0.76},{7.92,-0.431},{7.553,0.697},{8.493,-0.266},{6.12,0.266},{8.32,1.128},{6.96,-0.799},{7.273,-0.165},{6.54,0.368},{6.174,0.431},{6.82,1.23},{6.4,0.799},{7.327,0},{6.454,-0.227},{7.187,1.293},{6.314,0.533},{6.96,1.128},{8.287,-1.027},{7.587,-1.128},{6.853,-0.799},{8.06,-0.862},{7.467,-0.964},{6.54,-0.368},{8.48,-0.431},{7.953,-0.533},{8.513,0.862},{8.126,0.533},{7.187,-0.76},{7.36,0.431},{7.047,0},{7.587,0.799},{6.993,0.368},{6.573,-0.799},{7.467,-0.431},{7.553,-0.697},{7.133,0.596},{7.76,-0.799},{7.78,1.191},{7.36,0.964},{6.767,0.533},{7.64,-1.293},{6.96,0.063},{7.78,-1.191},{6.94,0},{8.32,-0.266},{7.273,-1.027},{8.653,0.431},{7.974,-1.128},{6.993,0.165},{6.993,-0.368},{8.233,0.862},{6.174,-0.431},{6.96,-0.266},{8.093,1.293},{8.373,0.431},{7.187,0.102},{6.627,0.634},{7.306,-0.799},{7.08,-0.102},{7.64,0.964},{7.587,-0.596},{7.327,0.533},{7.78,-0.533},{6.627,-0.634},{8.147,0.596},{6.82,0.494},{6.853,-0.266},{7.36,-0.431},{8.6,0.266},{6.454,0.431},{7.953,0},{7.393,-1.065},{7.047,0.533},{7.133,1.128},{6.573,-0.266},{7.447,0.368},{7.447,-0.165},{6.907,-0.964},{6.454,0.964},{8.007,-0.697},{7.76,-0.266},{7.327,1.191},{7.413,0.266},{8.653,-0.431},{6.767,1.065},{8.007,0.165},{8.913,-0.165},{6.94,0.533},{7.974,-0.596},{6.68,-0.799},{7.834,1.027},{7.273,-0.494},{7.64,-0.76},{7.327,-0.862},{6.314,0.203},{8.373,-0.431},{7.133,0.063},{8.093,0.102},{7.694,-0.266},{8.513,0},{7.22,-0.533},{7.727,-0.165},{7.467,-0.102},{8.46,-0.697},{8.406,0.329},{7.047,-0.862},{7.306,-0.266},{8.147,1.128},{8.213,0.266},{7.727,0.697},{8.46,0.165},{7.78,0},{6.454,-0.431},{6.82,1.027},{8.18,-0.165},{7.9,-1.23},{8.093,-0.102},{6.767,0.203},{6.96,0.925},{7.953,0.533},{7.413,-1.128},{7.08,0.634},{7.393,-0.533},{7.813,0.431},{6.627,0.102},{7.834,0.165},{7.08,-0.634},{7.187,0.431},{7.5,-1.395},{8.287,0.697},{7.587,0.596},{6.82,0.368},{7.813,0.964},{8.266,0.102},{8.773,0.596},{6.94,1.065},{6.68,-0.266},{7.467,0.76},{7.187,0.964},{7.5,-0.862},{8.633,-0.697},{7.327,-0.329},{8.147,-0.266},{6.487,-0.533},{7.273,-1.23},{7.553,1.027},{8.633,0.165},{8.6,-0.596},{7.467,-1.293},{6.82,0.165},{6.82,-0.368},{7.867,0.266},{6.26,0.165},{6.26,-0.368},{7.953,-0.862},{8.266,-0.102},{7.22,0},{6.853,0.266},{8.2,0.431},{6.54,-0.165},{7.813,-0.964},{8.213,0.799},{7.273,0.697},{8.406,0.862},{7.9,-0.697},{7.047,-0.329},{6.54,0.697},{7.92,1.293},{8.719,0.102},{7.78,0.533},{8.093,-1.293},{7.974,0.596},{7.9,0.165},{7.587,-0.799},{8.287,-0.697},{7.413,-0.596},{6.907,-0.102},{7.5,1.395},{6.573,0.266},{8.793,0},{7.813,-0.431},{7.9,1.23},{6.454,0.227},{7.187,-0.431},{7.393,0},{7.587,1.128},{8.719,-0.102},{8.546,0.431},{6.993,-0.165},{8.06,0.862},{6.993,0.697},{7.553,0.165},{8.513,-0.862},{7.867,-1.128},{7.273,-0.697},{8.406,-0.533},{8.34,-0.862},{7.694,0.266},{7.08,0.102},{7.467,1.293},{7.78,-0.862},{6.487,0},{7.5,-0.329},{8.2,-0.431},{7.64,0.431},{8.007,1.027},{6.627,0.431},{7.587,0.063},{7.273,1.23},{7.22,0.533},{6.853,0.799},{7.673,-0.533},{7.953,-0.329},{7.467,-0.76},{7.36,-0.964},{7.974,1.128},{6.627,0.964},{8.773,-0.596},{8.04,0.266},{7.133,-0.799},{7.587,-0.266},{8.826,0.431},{8.093,-0.76},{6.573,0.799},{6.767,-0.862},{8.546,-0.431},{6.96,-0.925},{7.447,-1.23},{7.393,0.533},{8.6,0.596},{8.46,1.027},{6.68,0.266},{7.694,-1.128},{7.64,-0.964},{7.327,-1.395},{7.867,-0.596},{7.447,0.697},{8.493,0.266},{7.467,0.102},{7.413,0.596},{8.406,0},{7.64,-0.431},{6.68,-0.063},{6.627,-0.431},{7.974,-0.266},{6.487,0.533},{7.78,-0.329},{6.314,-0.329},{6.454,-0.964},{7.5,0.329},{7.327,0.862},{8.579,-0.533},{7.673,0},{8.007,-1.027},{7.273,0.494},{8.826,-0.431},{7.834,-0.165},{7.133,-0.266},{6.68,-1.128},{7.327,1.395},{7.447,-0.697},{7.92,-1.293},{8.18,0.697},{6.767,-0.329},{7.393,1.065},{6.174,-0.102},{6.68,0.799},{8.32,0.266},{7.08,0.964},{7.447,1.23},{8.233,0},{8.46,-1.027},{8.287,1.027},{7.413,1.128},{6.82,-0.165},{6.26,0.368},{6.26,-0.165},{6.96,0.266},{8.406,0.533},{7.727,-0.697},{7.36,-0.102},{8.213,-0.799},{7.727,0.165},{7.834,-1.027},{6.4,-0.799},{7.9,0.368},{6.907,0.102},{7.78,0.329},{8.686,0},{6.314,0.329},{8.579,0},{6.314,-0.203},{6.96,-0.063},{7.673,0.533},{8.6,-0.266},{7.5,0.862},{7.867,0.596},{6.68,-0.596},{7.273,1.027},{7.187,-0.964},{7.9,-0.368},{8.32,-1.128},{7.953,0.862},{7.553,-0.165},{8.287,0.165},{6.993,-1.23},{7.76,0.266},{6.82,-1.027},{7.467,0.964},{8.093,0.431},{6.767,0.329},{6.96,-1.128},{6.767,-0.203},{7.273,0.368},{7.974,0.266},{7.78,-1.395},{8.093,0.964},{6.454,-0.102},{7.5,-0.533},{6.96,0.799},{6.54,-0.697},{6.767,-1.065},{7.273,0.165},{8.213,-0.266},{7.273,-0.368},{6.54,0.165},{7.306,0.266},{7.694,0.596},{6.4,-0.266},{7.64,0.76},{7.867,1.128},{7.327,0.329},{7.133,0.266},{8.579,0.533},{8.34,0.862},{7.78,0.862},{8.093,-0.964},{7.553,-1.027},{8.32,-0.596},{8.233,-0.862},{8.266,0.431}} \fill[bookblue] (\p) circle(0.018);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (7.5,0)--(7.953,0);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (7.5,0)--(7.64,0.431);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (7.5,0)--(7.133,0.266);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (7.5,0)--(7.133,-0.266);\draw[-{Stealth[length=4pt]},line width=1pt,kA] (7.5,0)--(7.64,-0.431);\node[font=\small,align=center] at (7.5,-2.05) {five directions,\\at most seven steps};\end{tikzpicture}
\caption{The places that can be reached with steps of the same length. With four and with six directions they are the points of a grid. With five directions new places appear continuously between the old ones. Here we draw only a disc around the starting point.}\label{fig:cry:walks}
\end{figure}

The sums of a few equal steps can be a crystal or a dust, and the difference is decided by arithmetic. In the previous chapters we have seen that also motions can be added. A body with its finite set of motions is like the man with his finite set of directions, and we can ask him to walk. The square is now the space of the quaternions, which has four dimensions, and the steps are the motions themselves.

Let us fix the words. The motions of a body in the space of three dimensions, taken with their sign, are a group $\Gamma$ of unit quaternions. We denote by
\begin{equation}\label{eq:cry:ZG} \ZZ\,\Gamma=\Bigl\{\,\sum_{g\in\Gamma}m_g\,g\ :\ m_g\in\ZZ,\ \text{a finite number of them not zero}\Bigr\} \end{equation}
the set of all their finite sums and differences. The coefficients are integers because we only repeat, add and subtract. The product of two sums is again a sum, because the product of two motions is a motion, so that $\ZZ\,\Gamma$ is a \emph{ring}.

\begin{definition}\label{def:cry:crystal}
The body, or its group $\Gamma$, \emph{makes a crystal}\index{crystal!made by a body} if $\ZZ\,\Gamma$ is discrete, i.e., if there is a ball around $0$ that does not contain other points of $\ZZ\,\Gamma$.
\end{definition}

Since the difference of two sums is a sum, around each point there is then an empty ball of the same radius.

\section{The second principle}\label{sec:cry:principle}
We are ready to say what we ask of the world. Until now we have spoken of the \emph{states} of the smallest body and of the \emph{motions} of a space. A physicist needs also \emph{places}, where the things are and where they meet. Where do the places come from?

\begin{principle}{2}{The sums form a crystal, and the body prefers no line}
There is a body, i.e., a group $\Gamma$ of motions in the sense of Principle~1. \emph{The places of the world are the sums and differences of its motions.} We ask three things.

\smallskip\noindent\textbf{(C) Crystal.} The sums of the motions are a discrete set.

\smallskip\noindent\textbf{(L) No preferred line.} In the space where the body turns, no line is sent into itself by all the motions of the body.

\smallskip\noindent\textbf{(T) Something is turned.} Some motion of the body turns some sum.

\smallskip\noindent The sentence in italics is the passage from states to places. It does not follow from Principle~1, and it is an assumption.
\end{principle}

We want to be very clear about the last lines of the frame, because a reader could pass over them without noticing that the ground has changed. Principle~1 explains why the states of a body can be added. It says nothing on the places. In the ordinary quantum mechanics a place is not a state of the spin. It is something that we measure on a particle, and the state of the particle is a function on the places. To say that a place \emph{is} a sum of motions is a new step, and it asks more than it seems. In quantum mechanics a state multiplied by a number is the same state. But $x$ and $2x$ will be two different places, and also $x$ and $-x$, and two sums that differ only by the turn of the flag around the pole (Sect.~\ref{sec:sta:flag}). A place is a moved body with everything that it carries, its size, its phase and its sign, while no measurement on a single particle shows all of them.

What can be said in favour of this step? Only its simplicity. If the motions can be added, their sums exist, whether we like it or not. They have distances and directions, and by Theorem~\ref{thm:thr:places} they contain the directions of the ordinary space and one direction more. A space with four dimensions is already there, before we go and look for it. We propose to live in it, instead of building another one next to it. The reader is free to refuse, and then the book ends here. If he accepts, he should do it as one accepts a rule at the beginning of a game, and judge at the end if the game was good.

The other requests are less delicate. The request (C) says that the world, at the smallest scale, is not a dust. We do not know a proof that it must be so. We shall see that a great part of what follows comes from it, and that without it also the cube and the icosahedron would be admitted. The request (L) says that the body does not already contain a special direction, that afterwards we would find in the world with false surprise. The space where the body turns is the one of the ordinary directions, if the motions are the unit quaternions, and it is a plane if they are the turns of a circle. The request (T) is there only to exclude this second possibility, which was left open by Theorem~\ref{thm:sta:main}. On a circle all the motions commute, and no sum is ever turned. In dimension three (T) is a consequence of (L), because motions that commute always have a common line.

\section{The five solids and their motions}\label{sec:cry:solids}
The bodies that come first to our mind are the regular ones. We draw them in Fig.~\ref{fig:cry:solids} with the number of their rotations. The cube and the octahedron have the same rotations, because the centres of the faces of a cube are the corners of an octahedron. For the same reason the dodecahedron and the icosahedron go together. The tetrahedron is alone, because the centres of its faces are the corners of another tetrahedron. The five solids of Euclid are only three groups.\index{Platonic solids!groups of}

\begin{figure}[ht]\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}\fill[bookgold!58,opacity=.75] (-0.17,0.806)--(0.17,0.286)--(0.799,-0.491)--cycle;\fill[bookgold!45,opacity=.75] (-0.799,-0.601)--(0.17,0.286)--(-0.17,0.806)--cycle;\fill[bookgold!36,opacity=.75] (0.799,-0.491)--(0.17,0.286)--(-0.799,-0.601)--cycle;\draw[bookgold!75!black,line width=.8pt,line join=round,line cap=round] (-0.799,-0.601)--(0.799,-0.491);\draw[bookgold!75!black,line width=.8pt,line join=round,line cap=round] (-0.799,-0.601)--(-0.17,0.806);\draw[bookgold!75!black,line width=.8pt,line join=round,line cap=round] (0.799,-0.491)--(-0.17,0.806);\draw[bookgold!75!black,line width=.8pt,line join=round,line cap=round] (0.17,0.286)--(-0.17,0.806);\draw[bookgold!75!black,line width=.8pt,line join=round,line cap=round] (0.17,0.286)--(0.799,-0.491);\draw[bookgold!75!black,line width=.8pt,line join=round,line cap=round] (0.17,0.286)--(-0.799,-0.601);\node[font=\small,align=center] at (0,-1.55) {tetrahedron\\$12$ rotations};\draw[gray!70,densely dotted] (3.129,-0.491)--(2.16,-0.286);\draw[gray!70,densely dotted] (2.16,0.806)--(2.16,-0.286);\draw[gray!70,densely dotted] (1.531,-0.601)--(2.16,-0.286);\fill[bookblue!26,opacity=.75] (2.5,-0.806)--(2.5,0.286)--(1.531,0.491)--(1.531,-0.601)--cycle;\fill[bookblue!38,opacity=.75] (3.129,0.601)--(2.5,0.286)--(2.5,-0.806)--(3.129,-0.491)--cycle;\fill[bookblue!46,opacity=.75] (1.531,0.491)--(2.5,0.286)--(3.129,0.601)--(2.16,0.806)--cycle;\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (2.5,0.286)--(2.5,-0.806);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (2.5,0.286)--(1.531,0.491);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (1.531,0.491)--(1.531,-0.601);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (2.5,-0.806)--(1.531,-0.601);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (3.129,0.601)--(2.16,0.806);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (3.129,0.601)--(3.129,-0.491);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (2.5,0.286)--(3.129,0.601);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (2.5,-0.806)--(3.129,-0.491);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (1.531,0.491)--(2.16,0.806);\node[font=\small,align=center] at (2.33,-1.55) {cube\\$24$ rotations};\draw[gray!70,densely dotted] (3.821,0.177)--(4.66,-0.946);\draw[gray!70,densely dotted] (5.205,0.273)--(4.66,-0.946);\draw[gray!70,densely dotted] (5.205,0.273)--(3.821,0.177);\fill[bookblue!20,opacity=.75] (4.66,0.946)--(4.115,-0.273)--(5.499,-0.177)--cycle;\fill[bookblue!36,opacity=.75] (5.499,-0.177)--(4.115,-0.273)--(4.66,-0.946)--cycle;\fill[bookblue!45,opacity=.75] (3.821,0.177)--(4.115,-0.273)--(4.66,0.946)--cycle;\fill[bookblue!58,opacity=.75] (5.499,-0.177)--(5.205,0.273)--(4.66,0.946)--cycle;\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (4.115,-0.273)--(4.66,0.946);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (4.115,-0.273)--(5.499,-0.177);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (5.499,-0.177)--(4.66,0.946);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (4.115,-0.273)--(4.66,-0.946);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (5.499,-0.177)--(4.66,-0.946);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (4.115,-0.273)--(3.821,0.177);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (3.821,0.177)--(4.66,0.946);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (5.205,0.273)--(5.499,-0.177);\draw[bookblue!75!black,line width=.8pt,line join=round,line cap=round] (5.205,0.273)--(4.66,0.946);\node[font=\small,align=center] at (4.66,-1.55) {octahedron\\$24$ rotations};\draw[gray!70,densely dotted] (7.184,-0.786)--(6.796,-0.981);\draw[gray!70,densely dotted] (7.184,-0.786)--(7.789,-0.491);\draw[gray!70,densely dotted] (7.798,0.192)--(7.2,0.318);\draw[gray!70,densely dotted] (7.2,0.318)--(6.82,0.806);\draw[gray!70,densely dotted] (6.207,-0.172)--(6.207,0.503);\draw[gray!70,densely dotted] (6.207,-0.172)--(6.191,-0.601);\draw[gray!70,densely dotted] (6.207,-0.172)--(6.82,-0.286);\draw[gray!70,densely dotted] (7.184,-0.786)--(6.82,-0.286);\draw[gray!70,densely dotted] (7.2,0.318)--(6.82,-0.286);\fill[kC!36,opacity=.75] (7.184,0.981)--(6.796,0.786)--(7.16,0.286)--(7.773,0.172)--(7.789,0.601)--cycle;\fill[kC!24,opacity=.75] (6.182,-0.192)--(6.78,-0.318)--(7.16,0.286)--(6.796,0.786)--(6.191,0.491)--cycle;\fill[kC!24,opacity=.75] (7.773,-0.503)--(7.773,0.172)--(7.16,0.286)--(6.78,-0.318)--(7.16,-0.806)--cycle;\fill[kC!59,opacity=.75] (6.82,0.806)--(6.207,0.503)--(6.191,0.491)--(6.796,0.786)--(7.184,0.981)--cycle;\fill[kC!38,opacity=.75] (6.191,-0.601)--(6.796,-0.981)--(7.16,-0.806)--(6.78,-0.318)--(6.182,-0.192)--cycle;\fill[kC!59,opacity=.75] (7.789,-0.491)--(7.798,0.192)--(7.789,0.601)--(7.773,0.172)--(7.773,-0.503)--cycle;\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (6.796,0.786)--(7.184,0.981);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.16,0.286)--(6.796,0.786);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.16,0.286)--(7.773,0.172);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.773,0.172)--(7.789,0.601);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.789,0.601)--(7.184,0.981);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (6.78,-0.318)--(6.182,-0.192);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.16,0.286)--(6.78,-0.318);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (6.796,0.786)--(6.191,0.491);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (6.191,0.491)--(6.182,-0.192);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.773,0.172)--(7.773,-0.503);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.16,-0.806)--(6.78,-0.318);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.16,-0.806)--(7.773,-0.503);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.773,-0.503)--(7.789,-0.491);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.16,-0.806)--(6.796,-0.981);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.184,0.981)--(6.82,0.806);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.798,0.192)--(7.789,0.601);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (6.191,-0.601)--(6.182,-0.192);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (6.191,0.491)--(6.207,0.503);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (6.82,0.806)--(6.207,0.503);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (6.191,-0.601)--(6.796,-0.981);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (7.798,0.192)--(7.789,-0.491);\node[font=\small,align=center] at (6.99,-1.55) {dodecahedron\\$60$ rotations};\draw[gray!70,densely dotted] (8.879,-0.711)--(8.32,0.007);\draw[gray!70,densely dotted] (8.879,-0.711)--(8.857,-0.729);\draw[gray!70,densely dotted] (9.783,-0.265)--(9.761,-0.898);\draw[gray!70,densely dotted] (10.32,-0.007)--(9.783,-0.265);\draw[gray!70,densely dotted] (8.893,0.294)--(9.783,0.729);\draw[gray!70,densely dotted] (8.893,0.294)--(8.879,0.898);\draw[gray!70,densely dotted] (8.879,-0.711)--(9.783,-0.265);\draw[gray!70,densely dotted] (8.879,-0.711)--(8.893,0.294);\draw[gray!70,densely dotted] (9.783,-0.265)--(8.893,0.294);\draw[gray!70,densely dotted] (8.893,0.294)--(8.32,0.007);\draw[gray!70,densely dotted] (8.879,-0.711)--(9.761,-0.898);\draw[gray!70,densely dotted] (9.783,-0.265)--(9.783,0.729);\fill[kC!20,opacity=.75] (9.747,-0.294)--(9.761,0.711)--(8.857,0.265)--cycle;\fill[kC!36,opacity=.75] (9.761,-0.898)--(9.747,-0.294)--(8.857,-0.729)--cycle;\fill[kC!45,opacity=.75] (8.32,0.007)--(8.857,0.265)--(8.879,0.898)--cycle;\fill[kC!58,opacity=.75] (9.783,0.729)--(9.761,0.711)--(10.32,-0.007)--cycle;\fill[kC!34,opacity=.75] (10.32,-0.007)--(9.761,0.711)--(9.747,-0.294)--cycle;\fill[kC!35,opacity=.75] (8.857,0.265)--(9.761,0.711)--(8.879,0.898)--cycle;\fill[kC!21,opacity=.75] (9.747,-0.294)--(8.857,0.265)--(8.857,-0.729)--cycle;\fill[kC!44,opacity=.75] (10.32,-0.007)--(9.747,-0.294)--(9.761,-0.898)--cycle;\fill[kC!59,opacity=.75] (8.879,0.898)--(9.761,0.711)--(9.783,0.729)--cycle;\fill[kC!36,opacity=.75] (8.857,-0.729)--(8.857,0.265)--(8.32,0.007)--cycle;\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (9.761,0.711)--(9.747,-0.294);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (9.761,0.711)--(8.857,0.265);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (8.857,0.265)--(9.747,-0.294);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (9.747,-0.294)--(9.761,-0.898);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (9.747,-0.294)--(8.857,-0.729);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (9.761,-0.898)--(8.857,-0.729);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (8.857,0.265)--(8.32,0.007);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (8.857,0.265)--(8.879,0.898);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (8.32,0.007)--(8.879,0.898);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (8.32,0.007)--(8.857,-0.729);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (9.761,0.711)--(9.783,0.729);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (9.761,0.711)--(10.32,-0.007);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (10.32,-0.007)--(9.783,0.729);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (10.32,-0.007)--(9.761,-0.898);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (9.783,0.729)--(8.879,0.898);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (10.32,-0.007)--(9.747,-0.294);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (9.761,0.711)--(8.879,0.898);\draw[kC!75!black,line width=.8pt,line join=round,line cap=round] (8.857,0.265)--(8.857,-0.729);\node[font=\small,align=center] at (9.32,-1.55) {icosahedron\\$60$ rotations};\end{tikzpicture}}
\caption{The five regular solids with the number of their rotations. Solids of the same colour have the same rotations.}\label{fig:cry:solids}
\end{figure}

If each rotation is counted with its two signs, the groups are called $2T$, $2O$ and $2I$, and they have $24$, $48$ and $120$ elements.\index{2T@$2T$}\index{2O@$2O$}\index{2I@$2I$} The rotations of the tetrahedron can be described in one breath. There is the identity. There are three half turns, around the lines that join the middle points of two opposite edges. And there are eight turns by a third, clockwise and anticlockwise, around the four lines through a corner and the centre. With the three axes of the half turns along $i,j,k$, and with the signs, the motions are
\begin{equation}\label{eq:cry:2T} \TT=\Bigl\{\pm1,\ \pm i,\ \pm j,\ \pm k,\ \tfrac12(\pm1\pm i\pm j\pm k)\Bigr\} , \end{equation}
where the signs are free, so that they are $8+16=24$. The cube has in addition the quarters of a turn, e.g., $\frac1{\sqrt2}(1+i)$, and the icosahedron has the fifths of a turn. The lists are in Appendix~\ref{app:quat}, together with the proof of Klein that there are no other finite groups of rotations except the ones of a pyramid and of a prism.

These two families, the pyramid and the prism, always have a preferred line. So, if we accept (L) and the motions are a finite number, the regular solids come back without being called. We did not ask for a regular body. We asked for a body without preferences, and only the five of Euclid remain, with whatever has the same motions.

\section{Whole numbers}\label{sec:cry:theorem}
Which of them makes a crystal? The answer depends on a number that can be computed for each motion. The \emph{trace}\index{trace of a motion} of a quaternion $q$ is $\mathrm{tr}(q)=q+\bar q$, i.e., twice its real part. For a motion $g$ that turns by the angle $\theta$ it is
\begin{equation}\label{eq:cry:trace} \mathrm{tr}(g)=g+\bar g=2\cos\tfrac\theta2 . \end{equation}
But $\bar g$ is the inverse of $g$, and it is a motion of the body too. Hence \emph{the trace is a sum of motions that is a real number}, i.e., it is one of the points of $\ZZ\,\Gamma$, on the line of the motion that does nothing.

\begin{lemma}[integer traces]\label{lem:cry:trace}
Let $\Gamma$ be a group of unit quaternions. If the sums of its motions are discrete, all the traces are integers.
\end{lemma}
\begin{proof}
Let $t=\mathrm{tr}(g)$. The real numbers of $\ZZ\,\Gamma$ are a discrete set, closed under sums and differences, which contains $1$, hence they are the multiples of $\frac1m$ for some integer $m\geq1$. The ring contains also all the powers of $t$, so that $m\,t^r$ is an integer for every $r$. Then $t$ is a rational number whose powers have bounded denominators, i.e., an integer.
\end{proof}

\begin{theorem}[the crystal]\label{thm:cry:crystal}
Let $\Gamma$ be a finite group of unit quaternions. The following properties are equivalent.
\begin{itemize}
\item[\textup{(i)}] $\Gamma$ makes a crystal.
\item[\textup{(ii)}] The trace of each motion of $\Gamma$ is an integer.
\item[\textup{(iii)}] The rotations of $\Gamma$ are the identity, half turns and thirds of a turn.
\end{itemize}
In particular, among the regular solids only the tetrahedron makes a crystal. For the others the sums are dense in $\RR^4$.
\end{theorem}
\begin{proof}
\emph{\textup{(i)} and \textup{(ii)}.} One direction is Lemma~\ref{lem:cry:trace}. Conversely let the traces be integers, and let $x\neq0$ be a sum of motions. The number $\mathrm{tr}(x\bar x)$ is made of sums and differences of traces of the elements $g\bar h$ of $\Gamma$, hence it is an integer. But $\mathrm{tr}(x\bar x)=2|x|^2$, and it is positive. Therefore $|x|^2\geq\frac12$, and around $0$ there is an empty ball.

\emph{\textup{(ii)} and \textup{(iii)}.} The number $2\cos\frac\theta2$ is an integer if and only if it is $0,\pm1,\pm2$. The corresponding rotations are the half turn, the turn by $120^\circ$ in one sense or in the other, and the identity.

\emph{The solids.} The tetrahedron has only half turns and thirds of a turn. The cube has quarters of a turn, with $t=\pm\sqrt2$, and the icosahedron has fifths, with traces $\pm\frac{1+\sqrt5}2$ and $\pm\frac{1-\sqrt5}2$. The combinations with integer coefficients of $1$ and of an irrational number are dense in $\RR$, and here they belong to $\ZZ\,\Gamma$. We multiply them by $1,i,j,k$, which are motions of every solid in a suitable position, and we see that $\ZZ\,\Gamma$ is dense in $\RR^4$.
\end{proof}

The theorem says that \emph{a crystal of motions exists when the traces are whole numbers}. In Fig.~\ref{fig:cry:line} we look only at the sums that are real numbers. For the tetrahedron they are the integers. For the cube we find among them all the numbers $a+b\sqrt2$, and for the icosahedron all the numbers $a+b\,\frac{1+\sqrt5}2$, where $a,b$ are integers. The diagonal of the square and the golden section,\index{golden number} two of the glories of Greek geometry, are the reason why these solids are excluded. A Pythagorean who believed that everything is made of whole numbers, and who was disturbed by $\sqrt2$, would have chosen the tetrahedron.

\begin{figure}[ht]\centering
\begin{tikzpicture}[x=2.9cm]\draw[gray!70] (0,0)--(3.05,0);\node[anchor=east,font=\small] at (-.12,0) {tetrahedron};\foreach \x in {0,1,2,3} {\draw[bookgold!90!black,line width=1.6pt] (\x,-.24)--(\x,.24);}\draw[gray!70] (0,-1.05)--(3.05,-1.05);\node[anchor=east,font=\small] at (-.12,-1.05) {cube};\foreach \x in {0,0.071,0.172,0.243,0.343,0.414,0.485,0.515,0.586,0.657,0.757,0.828,0.929,1,1.071,1.172,1.243,1.343,1.414,1.485,1.515,1.586,1.657,1.757,1.828,1.929,2,2.071,2.172,2.243,2.343,2.414,2.485,2.515,2.586,2.657,2.757,2.828,2.929,3} \draw[bookblue,line width=.7pt] (\x,-1.25)--(\x,-0.85);\draw[gray!70] (0,-2.1)--(3.05,-2.1);\node[anchor=east,font=\small] at (-.12,-2.1) {icosahedron};\foreach \x in {0,0.09,0.146,0.236,0.292,0.382,0.472,0.528,0.618,0.708,0.764,0.854,0.91,1,1.09,1.146,1.236,1.292,1.382,1.472,1.528,1.618,1.708,1.764,1.854,1.91,2,2.09,2.146,2.236,2.292,2.382,2.472,2.528,2.618,2.708,2.764,2.854,2.91,3} \draw[kC,line width=.7pt] (\x,-2.3)--(\x,-1.9);\foreach \x in {0,1,2,3} \node[font=\small] at (\x,-2.6) {$\x$};\end{tikzpicture}
\caption{Sums of motions that are real numbers, between $0$ and $3$. For the cube and for the icosahedron we draw only the numbers $a+bt$ with $|b|\leq6$, where $t$ is $\sqrt2$ or the golden number. With larger $b$ they fill the line.}\label{fig:cry:line}
\end{figure}

It is curious that the judgement is the opposite of the usual one. In the crystals of nature the cube is at home, as everybody knows who has looked at salt, and its quarters of a turn are perfectly allowed. Here they are forbidden, because we do not ask that the motions preserve a crystal, but that they \emph{are} its points. The angle that counts is the half of the angle of the turn, the one between two mirrors, and for the cube this is $45^\circ$.

The sign is decisive, and we should not hide it. If we add the ordinary matrices $3\times3$ of the $24$ rotations of a cube, we obtain matrices with integer elements, and this is a discrete set. But they live in a space of dimension nine, and they are not motions with a size. Already for a half turn $R$ the matrix $1+R$ destroys a plane. By Theorem~\ref{thm:thr:rep} whoever wants a sum of motions that is a motion is obliged to use the sign, and then the cube is lost.

\section{The body shows its face}\label{sec:cry:main}
Now we can collect the two principles. We write the sums as\index{coordinates $x_1,\dots,x_4$}
\begin{equation}\label{eq:cry:coord} x=x_4+x_1i+x_2j+x_3k , \end{equation}
where the first three coordinates are the directions of space and the fourth one belongs to the motion that does nothing.

\begin{theorem}[the body is a tetrahedron]\label{thm:cry:main}
Suppose Principles~1 and~2. Then the space where the body turns has dimension three, and $\Gamma$ is, up to the choice of the axes, the group $\TT$ of the $24$ motions of a tetrahedron. The places are the points of
\begin{equation}\label{eq:cry:Hur} \Hur=\ZZ\,\TT=\Bigl\{x:\ x_1,x_2,x_3,x_4\ \text{all in }\ZZ,\ \text{or all in }\ZZ+\tfrac12\Bigr\} . \end{equation}
Conversely $\TT$ satisfies \textup{(C)}, \textup{(L)} and \textup{(T)}, and none of the three can be omitted. Neither can Principle~1, because without it the $5$-cell of dimension four is admitted (Theorem~\ref{thm:cry:simplex}).
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:sta:main} the motions are the ones of a circle or the unit quaternions. In the first case they commute, against (T). Hence $\Gamma$ is a group of unit quaternions, and it turns the space of the slow motions, which has dimension three. The elements of $\Gamma$ are points of $\ZZ\,\Gamma$ on the sphere of radius one, and by (C) they are a finite number. By the classification of the finite groups of rotations (Theorem~\ref{thm:quat:klein}) and by (L) the rotations of $\Gamma$ are the ones of a tetrahedron, of a cube or of an icosahedron. By Theorem~\ref{thm:cry:crystal} only the tetrahedron is left. It has a half turn, whose square is $-1$ for both the signs. Hence $-1$ is in $\Gamma$, each rotation appears with both signs, and $\Gamma$ is the whole $\TT$.

The sums of the elements \eqref{eq:cry:2T} are contained in the right-hand side of \eqref{eq:cry:Hur}, which is closed under sums and differences. Conversely an element with integer components is a sum of the motions $\pm1,\pm i,\pm j,\pm k$, and one with half-integer components becomes integer if we subtract $\frac12(1+i+j+k)$.

For the converse, $\TT$ satisfies (iii) of Theorem~\ref{thm:cry:crystal}, no line is sent into itself by its rotations (Theorem~\ref{thm:quat:klein}), and $j\,i\,\bar j=-i$. Without (C) there is the cube. Without (L) there is a matchbox, whose motions $\pm1,\pm i,\pm j,\pm k$ give the crystal $\ZZ^4$ and preserve three lines. Without (T) there is the equilateral triangle in the plane, whose six motions with sign give the floor of triangles.
\end{proof}

This is the centre of the first part of the book. \emph{Neither the number three nor the tetrahedron is in the hypotheses.} We asked that the smallest thing hides nothing and can be added, that the sums are not a dust, that there is no preference, and that something turns. We did not say how many dimensions there are, nor how many faces, edges and corners. The simplest solid, the fire of Plato, came by itself.

The reader who prefers to start from the space can use Theorem~\ref{thm:thr:main} instead of Theorem~\ref{thm:sta:main}. If the sum of two motions of a body in $\RR^n$ is always a multiple of a motion, with (C), (L) and (T), then $n=3$ and the body is a tetrahedron. The proof is the same. The two roads have different landscapes, and they arrive in the same square.

\section{The crystal of the motions}\label{sec:cry:hurwitz}
The ring $\Hur$ is known as the ring of the integer quaternions of Hurwitz,\index{Hurwitz quaternions} and in this book it is the set of all the sums of the motions of a tetrahedron. Let us look at it without hurry, because we shall live in it.

\begin{proposition}[the first look]\label{prop:cry:look}
\textup{(i)} For $x$ in $\Hur$ the number $|x|^2$ is an integer, and the elements with $|x|=1$ are the $24$ motions.

\textup{(ii)} Each point of $\Hur$ has $24$ nearest neighbours, at the distance one, and they are the point plus the $24$ motions.

\textup{(iii)} The equation $x^2=-1$ has in $\Hur$ exactly six solutions, $\pm i,\pm j,\pm k$, i.e., the half turns.

\textup{(iv)} The points with $|x|^2=2$ are $24$, and they are $\sqrt2$ times the motions of the cube that are not motions of the tetrahedron.
\end{proposition}
\begin{proof}
(i) For integer components it is evident. The square of a half-integer number is $\frac14(2m+1)^2=m(m+1)+\frac14$, hence the sum of four of them is an integer, and it is one only if all of them are $\frac14$. (ii) The difference of two points is a point. (iii) If $x^2=-1$ then $|x|=1$ and $x^{-1}=-x$. But $x^{-1}=\bar x$, hence $x$ has no real part, and among the $24$ motions this leaves the six. (iv) If the components are integers, two of them are $\pm1$ and the others are zero, and there are $6\cdot4=24$ possibilities. For half-integer components the squares are $\frac14$ plus an even number, and their sum is odd. The elements $\frac1{\sqrt2}(\pm1\pm i)$ and the similar ones are the $24$ motions of $2O$ outside $2T$ (Appendix~\ref{app:quat}).
\end{proof}

So the cube, which was expelled by the door, comes back by the window, as the second circle of neighbours. A solid whose motions cannot be the points of the crystal can still be the shape of what is a little farther.

The point (iii) contains something that every child knows. A motion that, made twice, is a complete turn can be chosen in six ways, and they are up and down, front and back, right and left.\index{six directions} Four corners can be divided into two pairs in three ways, each division is a half turn, and each half turn has two signs. \emph{The six directions in which we learned to name the space are the six half turns of a tetrahedron.}

\subsection*{The $24$-cell}
The $24$ motions, as points of $\RR^4$, are the corners of a regular body of dimension four, the \emph{$24$-cell}.\index{24-cell@$24$-cell} Among the regular bodies of all the dimensions it is the great solitary. It is not a relative of the simplex, nor of the cube, and it has no analogue in any other dimension, not even in ours. In Fig.~\ref{fig:cry:slices} we cut it in slices, sorting the motions by their real part, i.e., by the amount of ``do nothing'' that they contain. We find a point, a cube, an octahedron, a cube and a point.

\begin{figure}[ht]\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[line cap=round,line join=round]\shade[ball color=kA] (0,0) circle(0.105);\draw[gray!65] (2.438,0.323)--(2.438,-0.777);\draw[gray!65] (2.438,0.323)--(1.422,0.48);\draw[gray!65] (2.438,0.323)--(2.978,0.619);\draw[gray!65] (2.438,-0.777)--(1.422,-0.619);\draw[gray!65] (2.438,-0.777)--(2.978,-0.48);\draw[gray!65] (1.422,0.48)--(1.422,-0.619);\draw[gray!65] (1.422,0.48)--(1.962,0.777);\draw[gray!65] (1.422,-0.619)--(1.962,-0.323);\draw[gray!65] (2.978,0.619)--(2.978,-0.48);\draw[gray!65] (2.978,0.619)--(1.962,0.777);\draw[gray!65] (2.978,-0.48)--(1.962,-0.323);\draw[gray!65] (1.962,0.777)--(1.962,-0.323);\shade[ball color=bookgold] (1.962,-0.323) circle(0.089);\shade[ball color=bookgold] (1.962,0.777) circle(0.095);\shade[ball color=bookgold] (2.978,-0.48) circle(0.098);\shade[ball color=bookgold] (2.978,0.619) circle(0.104);\shade[ball color=bookgold] (1.422,-0.619) circle(0.106);\shade[ball color=bookgold] (1.422,0.48) circle(0.112);\shade[ball color=bookgold] (2.438,-0.777) circle(0.115);\shade[ball color=bookgold] (2.438,0.323) circle(0.121);\fill[bookblue!35,opacity=.16] (4.61,-0.297)--(6.165,-0.158)--(5.15,1.1)--cycle;\fill[bookblue!35,opacity=.16] (4.61,-0.297)--(6.165,-0.158)--(5.15,-1.1)--cycle;\fill[bookblue!35,opacity=.16] (4.61,-0.297)--(4.135,0.158)--(5.15,1.1)--cycle;\fill[bookblue!35,opacity=.16] (4.61,-0.297)--(4.135,0.158)--(5.15,-1.1)--cycle;\fill[bookblue!35,opacity=.16] (5.69,0.297)--(6.165,-0.158)--(5.15,1.1)--cycle;\fill[bookblue!35,opacity=.16] (5.69,0.297)--(6.165,-0.158)--(5.15,-1.1)--cycle;\fill[bookblue!35,opacity=.16] (5.69,0.297)--(4.135,0.158)--(5.15,1.1)--cycle;\fill[bookblue!35,opacity=.16] (5.69,0.297)--(4.135,0.158)--(5.15,-1.1)--cycle;\draw[bookblue!55] (4.61,-0.297)--(6.165,-0.158);\draw[bookblue!55] (4.61,-0.297)--(4.135,0.158);\draw[bookblue!55] (4.61,-0.297)--(5.15,1.1);\draw[bookblue!55] (4.61,-0.297)--(5.15,-1.1);\draw[bookblue!55] (5.69,0.297)--(6.165,-0.158);\draw[bookblue!55] (5.69,0.297)--(4.135,0.158);\draw[bookblue!55] (5.69,0.297)--(5.15,1.1);\draw[bookblue!55] (5.69,0.297)--(5.15,-1.1);\draw[bookblue!55] (6.165,-0.158)--(5.15,1.1);\draw[bookblue!55] (6.165,-0.158)--(5.15,-1.1);\draw[bookblue!55] (4.135,0.158)--(5.15,1.1);\draw[bookblue!55] (4.135,0.158)--(5.15,-1.1);\shade[ball color=bookblue] (5.69,0.297) circle(0.088);\shade[ball color=bookblue] (4.135,0.158) circle(0.096);\shade[ball color=bookblue] (5.15,-1.1) circle(0.099);\shade[ball color=bookblue] (5.15,1.1) circle(0.111);\shade[ball color=bookblue] (6.165,-0.158) circle(0.114);\shade[ball color=bookblue] (4.61,-0.297) circle(0.122);\node[font=\footnotesize] at (4.39,-0.497) {$i$};\node[font=\footnotesize] at (6.435,-0.158) {$j$};\node[font=\footnotesize] at (5.37,1.2) {$k$};\node[font=\footnotesize] at (5.99,0.447) {$-i$};\node[font=\footnotesize] at (3.805,0.158) {$-j$};\node[font=\footnotesize] at (5.48,-1.15) {$-k$};\draw[gray!65] (8.338,0.323)--(8.338,-0.777);\draw[gray!65] (8.338,0.323)--(7.322,0.48);\draw[gray!65] (8.338,0.323)--(8.878,0.619);\draw[gray!65] (8.338,-0.777)--(7.322,-0.619);\draw[gray!65] (8.338,-0.777)--(8.878,-0.48);\draw[gray!65] (7.322,0.48)--(7.322,-0.619);\draw[gray!65] (7.322,0.48)--(7.862,0.777);\draw[gray!65] (7.322,-0.619)--(7.862,-0.323);\draw[gray!65] (8.878,0.619)--(8.878,-0.48);\draw[gray!65] (8.878,0.619)--(7.862,0.777);\draw[gray!65] (8.878,-0.48)--(7.862,-0.323);\draw[gray!65] (7.862,0.777)--(7.862,-0.323);\shade[ball color=bookgold] (7.862,-0.323) circle(0.089);\shade[ball color=bookgold] (7.862,0.777) circle(0.095);\shade[ball color=bookgold] (8.878,-0.48) circle(0.098);\shade[ball color=bookgold] (8.878,0.619) circle(0.104);\shade[ball color=bookgold] (7.322,-0.619) circle(0.106);\shade[ball color=bookgold] (7.322,0.48) circle(0.112);\shade[ball color=bookgold] (8.338,-0.777) circle(0.115);\shade[ball color=bookgold] (8.338,0.323) circle(0.121);\shade[ball color=kA] (10.3,0) circle(0.105);\node[font=\small,align=center] at (0,1.85) {a complete\\turn};\draw[gray] (0,-1.72)--(0,-1.88);\node[font=\small] at (0,-2.15) {$-1$};\node[font=\small,align=center] at (2.2,1.85) {eight thirds\\of a turn};\draw[gray] (2.2,-1.72)--(2.2,-1.88);\node[font=\small] at (2.2,-2.15) {$-\frac12$};\node[font=\small,align=center] at (5.15,1.85) {six\\half turns};\draw[gray] (5.15,-1.72)--(5.15,-1.88);\node[font=\small] at (5.15,-2.15) {$0$};\node[font=\small,align=center] at (8.1,1.85) {eight thirds\\of a turn};\draw[gray] (8.1,-1.72)--(8.1,-1.88);\node[font=\small] at (8.1,-2.15) {$\frac12$};\node[font=\small,align=center] at (10.3,1.85) {do\\nothing};\draw[gray] (10.3,-1.72)--(10.3,-1.88);\node[font=\small] at (10.3,-2.15) {$1$};\draw[-{Stealth},gray,thick] (-.5,-1.8)--(11.1,-1.8);\node[font=\small,gray!70!black] at (10.2,-2.55) {the part in $1$};\end{tikzpicture}}
\caption{The $24$ motions of the tetrahedron, sorted by their component along the motion that does nothing. Each slice is drawn in the space of the directions. The octahedron in the middle is made of the six half turns.}\label{fig:cry:slices}
\end{figure}

The scalar product of two motions $u,v$ is the real part of $\bar uv$, i.e., half of a trace, and hence it can only be $\pm1$, $\pm\frac12$ or $0$. The angle between two motions is a multiple of $60^\circ$ or of $90^\circ$. Each motion is at the distance one from $8$ others, i.e., from the ones at an angle of $60^\circ$, and it is orthogonal to $6$. If we ask for orthogonal motions we find a structure that will accompany us to the end.

\begin{proposition}[three frames]\label{prop:cry:frames}
Each of the $24$ motions belongs to exactly one set of eight motions of the form $\pm f_1,\pm f_2,\pm f_3,\pm f_4$, with $f_1,\dots,f_4$ orthogonal to each other. The sets are three. One is $\{\pm1,\pm i,\pm j,\pm k\}$, and the other two contain the motions $\frac12(\pm1\pm i\pm j\pm k)$ with an even and with an odd number of minus signs.
\end{proposition}
\begin{proof}
The motions orthogonal to $1$ are the six with zero real part, that together with $\pm1$ form a frame. The multiplication by a motion $v$ is a rotation of $\RR^4$ that carries $\TT$ to $\TT$ and $1$ to $v$, hence the same is true for $v$. The frames are $24/8=3$. For a motion $\frac12(\pm1\pm i\pm j\pm k)$ the six orthogonal ones are obtained by changing two signs, and the parity of the number of minus signs is conserved.
\end{proof}

In Fig.~\ref{fig:cry:cell} the three frames have three colours. The multiplication by $\frac12(1+i+j+k)$, i.e., by a turn by a third around a corner of the tetrahedron, exchanges them in a circle. The reader who already knows that matter comes in three families will raise his head. It is early, but we shall come back to these colours in Chapter~\ref{ch:kinds}.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=2.35]\draw[gray!50,line width=.35pt] (-0.366,0.366)--(0.134,0.5);\draw[gray!50,line width=.35pt] (-0.366,0.366)--(0.134,-0.5);\draw[gray!50,line width=.35pt] (-0.366,0.366)--(-0.866,0.5);\draw[gray!50,line width=.35pt] (-0.366,0.366)--(-0.866,-0.5);\draw[gray!50,line width=.35pt] (-0.366,0.366)--(0.5,0.866);\draw[gray!50,line width=.35pt] (-0.366,0.366)--(0.5,-0.134);\draw[gray!50,line width=.35pt] (-0.366,0.366)--(-0.5,0.866);\draw[gray!50,line width=.35pt] (-0.366,0.366)--(-0.5,-0.134);\draw[gray!50,line width=.35pt] (0.366,-0.366)--(0.5,0.134);\draw[gray!50,line width=.35pt] (0.366,-0.366)--(0.5,-0.866);\draw[gray!50,line width=.35pt] (0.366,-0.366)--(-0.5,0.134);\draw[gray!50,line width=.35pt] (0.366,-0.366)--(-0.5,-0.866);\draw[gray!50,line width=.35pt] (0.366,-0.366)--(0.866,0.5);\draw[gray!50,line width=.35pt] (0.366,-0.366)--(0.866,-0.5);\draw[gray!50,line width=.35pt] (0.366,-0.366)--(-0.134,0.5);\draw[gray!50,line width=.35pt] (0.366,-0.366)--(-0.134,-0.5);\draw[gray!50,line width=.35pt] (-0.366,-0.366)--(0.134,0.5);\draw[gray!50,line width=.35pt] (-0.366,-0.366)--(0.134,-0.5);\draw[gray!50,line width=.35pt] (-0.366,-0.366)--(-0.866,0.5);\draw[gray!50,line width=.35pt] (-0.366,-0.366)--(-0.866,-0.5);\draw[gray!50,line width=.35pt] (-0.366,-0.366)--(0.5,0.134);\draw[gray!50,line width=.35pt] (-0.366,-0.366)--(0.5,-0.866);\draw[gray!50,line width=.35pt] (-0.366,-0.366)--(-0.5,0.134);\draw[gray!50,line width=.35pt] (-0.366,-0.366)--(-0.5,-0.866);\draw[gray!50,line width=.35pt] (0.366,0.366)--(0.5,0.866);\draw[gray!50,line width=.35pt] (0.366,0.366)--(0.5,-0.134);\draw[gray!50,line width=.35pt] (0.366,0.366)--(-0.5,0.866);\draw[gray!50,line width=.35pt] (0.366,0.366)--(-0.5,-0.134);\draw[gray!50,line width=.35pt] (0.366,0.366)--(0.866,0.5);\draw[gray!50,line width=.35pt] (0.366,0.366)--(0.866,-0.5);\draw[gray!50,line width=.35pt] (0.366,0.366)--(-0.134,0.5);\draw[gray!50,line width=.35pt] (0.366,0.366)--(-0.134,-0.5);\draw[gray!50,line width=.35pt] (1,0)--(0.134,0.5);\draw[gray!50,line width=.35pt] (1,0)--(0.134,-0.5);\draw[gray!50,line width=.35pt] (1,0)--(0.5,0.866);\draw[gray!50,line width=.35pt] (1,0)--(0.5,-0.134);\draw[gray!50,line width=.35pt] (1,0)--(0.5,0.134);\draw[gray!50,line width=.35pt] (1,0)--(0.5,-0.866);\draw[gray!50,line width=.35pt] (1,0)--(0.866,0.5);\draw[gray!50,line width=.35pt] (1,0)--(0.866,-0.5);\draw[gray!50,line width=.35pt] (-1,0)--(-0.866,0.5);\draw[gray!50,line width=.35pt] (-1,0)--(-0.866,-0.5);\draw[gray!50,line width=.35pt] (-1,0)--(-0.5,0.866);\draw[gray!50,line width=.35pt] (-1,0)--(-0.5,-0.134);\draw[gray!50,line width=.35pt] (-1,0)--(-0.5,0.134);\draw[gray!50,line width=.35pt] (-1,0)--(-0.5,-0.866);\draw[gray!50,line width=.35pt] (-1,0)--(-0.134,0.5);\draw[gray!50,line width=.35pt] (-1,0)--(-0.134,-0.5);\draw[gray!50,line width=.35pt] (0,1)--(0.134,0.5);\draw[gray!50,line width=.35pt] (0,1)--(-0.866,0.5);\draw[gray!50,line width=.35pt] (0,1)--(0.5,0.866);\draw[gray!50,line width=.35pt] (0,1)--(-0.5,0.866);\draw[gray!50,line width=.35pt] (0,1)--(0.5,0.134);\draw[gray!50,line width=.35pt] (0,1)--(-0.5,0.134);\draw[gray!50,line width=.35pt] (0,1)--(0.866,0.5);\draw[gray!50,line width=.35pt] (0,1)--(-0.134,0.5);\draw[gray!50,line width=.35pt] (0,-1)--(0.134,-0.5);\draw[gray!50,line width=.35pt] (0,-1)--(-0.866,-0.5);\draw[gray!50,line width=.35pt] (0,-1)--(0.5,-0.134);\draw[gray!50,line width=.35pt] (0,-1)--(-0.5,-0.134);\draw[gray!50,line width=.35pt] (0,-1)--(0.5,-0.866);\draw[gray!50,line width=.35pt] (0,-1)--(-0.5,-0.866);\draw[gray!50,line width=.35pt] (0,-1)--(0.866,-0.5);\draw[gray!50,line width=.35pt] (0,-1)--(-0.134,-0.5);\draw[gray!50,line width=.35pt] (0.134,0.5)--(0.134,-0.5);\draw[gray!50,line width=.35pt] (0.134,0.5)--(-0.866,0.5);\draw[gray!50,line width=.35pt] (0.134,0.5)--(0.5,0.866);\draw[gray!50,line width=.35pt] (0.134,0.5)--(0.5,0.134);\draw[gray!50,line width=.35pt] (0.134,-0.5)--(-0.866,-0.5);\draw[gray!50,line width=.35pt] (0.134,-0.5)--(0.5,-0.134);\draw[gray!50,line width=.35pt] (0.134,-0.5)--(0.5,-0.866);\draw[gray!50,line width=.35pt] (-0.866,0.5)--(-0.866,-0.5);\draw[gray!50,line width=.35pt] (-0.866,0.5)--(-0.5,0.866);\draw[gray!50,line width=.35pt] (-0.866,0.5)--(-0.5,0.134);\draw[gray!50,line width=.35pt] (-0.866,-0.5)--(-0.5,-0.134);\draw[gray!50,line width=.35pt] (-0.866,-0.5)--(-0.5,-0.866);\draw[gray!50,line width=.35pt] (0.5,0.866)--(0.5,-0.134);\draw[gray!50,line width=.35pt] (0.5,0.866)--(-0.5,0.866);\draw[gray!50,line width=.35pt] (0.5,0.866)--(0.866,0.5);\draw[gray!50,line width=.35pt] (0.5,-0.134)--(-0.5,-0.134);\draw[gray!50,line width=.35pt] (0.5,-0.134)--(0.866,-0.5);\draw[gray!50,line width=.35pt] (-0.5,0.866)--(-0.5,-0.134);\draw[gray!50,line width=.35pt] (-0.5,0.866)--(-0.134,0.5);\draw[gray!50,line width=.35pt] (-0.5,-0.134)--(-0.134,-0.5);\draw[gray!50,line width=.35pt] (0.5,0.134)--(0.5,-0.866);\draw[gray!50,line width=.35pt] (0.5,0.134)--(-0.5,0.134);\draw[gray!50,line width=.35pt] (0.5,0.134)--(0.866,0.5);\draw[gray!50,line width=.35pt] (0.5,-0.866)--(-0.5,-0.866);\draw[gray!50,line width=.35pt] (0.5,-0.866)--(0.866,-0.5);\draw[gray!50,line width=.35pt] (-0.5,0.134)--(-0.5,-0.866);\draw[gray!50,line width=.35pt] (-0.5,0.134)--(-0.134,0.5);\draw[gray!50,line width=.35pt] (-0.5,-0.866)--(-0.134,-0.5);\draw[gray!50,line width=.35pt] (0.866,0.5)--(0.866,-0.5);\draw[gray!50,line width=.35pt] (0.866,0.5)--(-0.134,0.5);\draw[gray!50,line width=.35pt] (0.866,-0.5)--(-0.134,-0.5);\draw[gray!50,line width=.35pt] (-0.134,0.5)--(-0.134,-0.5);\shade[ball color=kB] (-0.366,0.366) circle(.042);\shade[ball color=kB] (0.366,-0.366) circle(.042);\shade[ball color=kB] (-0.366,-0.366) circle(.042);\shade[ball color=kB] (0.366,0.366) circle(.042);\shade[ball color=kB] (1,0) circle(.042);\shade[ball color=kB] (-1,0) circle(.042);\shade[ball color=kB] (0,1) circle(.042);\shade[ball color=kB] (0,-1) circle(.042);\shade[ball color=kC] (0.134,0.5) circle(.042);\shade[ball color=kD] (0.134,-0.5) circle(.042);\shade[ball color=kD] (-0.866,0.5) circle(.042);\shade[ball color=kC] (-0.866,-0.5) circle(.042);\shade[ball color=kD] (0.5,0.866) circle(.042);\shade[ball color=kC] (0.5,-0.134) circle(.042);\shade[ball color=kC] (-0.5,0.866) circle(.042);\shade[ball color=kD] (-0.5,-0.134) circle(.042);\shade[ball color=kD] (0.5,0.134) circle(.042);\shade[ball color=kC] (0.5,-0.866) circle(.042);\shade[ball color=kC] (-0.5,0.134) circle(.042);\shade[ball color=kD] (-0.5,-0.866) circle(.042);\shade[ball color=kC] (0.866,0.5) circle(.042);\shade[ball color=kD] (0.866,-0.5) circle(.042);\shade[ball color=kD] (-0.134,0.5) circle(.042);\shade[ball color=kC] (-0.134,-0.5) circle(.042);\end{tikzpicture}
\caption{The $24$-cell, projected on a plane. The points are the $24$ motions of the tetrahedron, and each line joins two motions at an angle of $60^\circ$. The three colours are the three frames of orthogonal motions.}\label{fig:cry:cell}
\end{figure}

\section{The motion that does nothing}\label{sec:cry:nothing}
The sums of the motions have four dimensions. Three of them are the directions of the space where the solid is. The fourth one is the axis of the number $1$, the motion that leaves everything as it was. It is a strange axis. We obtained it without asking for it, and we cannot remove it, because without it the products do not close, since $i\cdot i=-1$. A half turn made twice is not a direction of space. It is on the fourth axis.\index{identity, axis of the}

Does the crystal know that this axis is special? It depends on what we mean.

\begin{proposition}[the axis of the identity]\label{prop:cry:axis}
\textup{(i)} As a set of points $\Hur$ does not distinguish the direction of $1$ from the ones of the other motions, i.e., for each motion $v$ there is a symmetry of $\Hur$ around $0$ that sends $1$ to $v$.

\textup{(ii)} As a ring $\Hur$ distinguishes it. The elements that commute with all the others are the integers.

\textup{(iii)} The symmetries of $\Hur$ around $0$ that fix $1$ are $48$, and on the space of the directions they are all the symmetries of a cube, reflections included.
\end{proposition}
\begin{proof}
(i) It is the multiplication by $v$. (ii) An element that commutes with $i$ and with $j$ has only the real part. (iii) A symmetry that fixes $0$ and $1$ preserves the set of the points at distance one from $0$, i.e., the $24$ motions, and among them the six orthogonal to $1$, which are the octahedron $\pm i,\pm j,\pm k$. Hence it permutes $i,j,k$ and changes some signs, and there are $3!\cdot2^3=48$ ways to do it, the symmetries of a cube. All of them preserve $\Hur$, because the four components remain all integers or all halves of odd integers. By (i) the symmetries around $0$ are then $24\cdot48=1152$.
\end{proof}

If we only add, all the motions have the same dignity, and doing nothing is one of the twenty-four. If we also compose, it is unique. This is a small theorem, and perhaps the most philosophical one of the chapter. \emph{Among the motions of the body, up to the sign, there is exactly one that no other motion can turn}, the one in which the body stays as it is. We can add it to itself, once, twice, three times, and we walk along a line on which nothing happens to the body.

The reader has been thinking of the time for some pages. We have been thinking of it too, and it is right to resist a little longer. That the fourth direction is there is a theorem, and that it is marked by the product is a theorem. That it is the time is not. Nothing here distinguishes the past from the future, all the distances are the ones of Euclid, and we do not know the sign that makes the time different from a length. The question will be taken up in Chapter~\ref{ch:time}, where we ask what a mirror of the time is.

\section{The regular bodies of all the dimensions}\label{sec:cry:polytopes}
Is the tetrahedron alone also among the regular bodies of the other dimensions? In the plane there are the regular polygons, in the space the five solids, in dimension four there are six regular bodies, and from dimension five on there are only three, i.e., the simplex, the cube and the cross, which is the generalisation of the octahedron. The motions of these bodies are products of mirrors, and they can always be summed in the algebra of Clifford, although the sum is not always a motion. Which of them make a crystal?

\begin{theorem}[only the simplex]\label{thm:cry:simplex}
Let $P$ be a convex regular body in $\RR^n$, with $n\geq2$. The sums of its motions, taken with their sign, are discrete if and only if $P$ is a simplex, and then they are a crystal of dimension $2^{n-1}$. For all the others the sums are dense.
\end{theorem}
\begin{proof}
The symmetries of $P$ are generated by $n$ mirrors $a_1,\dots,a_n$, which are independent unit vectors. Two of them that are not consecutive are orthogonal, and $a_i\cdot a_{i+1}=-\cos\frac\pi{p_i}$, where the integers $p_i\geq3$ are the symbol $\{p_1,\dots,p_{n-1}\}$ of Schl\"afli. The body is a simplex if and only if all the $p_i$ are $3$. By \eqref{eq:thr:cl}
\begin{equation}\label{eq:cry:rel} a_i^2=1,\qquad a_ia_{i+1}+a_{i+1}a_i=-2\cos\tfrac\pi{p_i},\qquad a_ia_j+a_ja_i=0\ \text{ otherwise} . \end{equation}
The motions of $P$ are the products of an even number of the $a_i$, with both signs.

\emph{The simplex.} All the numbers in \eqref{eq:cry:rel} are integers. With these rules every product of the $a_i$ becomes a combination with integer coefficients of the ordered products $a_{i_1}\cdots a_{i_m}$, with $i_1<\dots<i_m$, and the parity of $m$ does not change. The $2^{n-1}$ ordered products with $m$ even are motions of $P$, and they are a basis of the space of the sums, because the $a_i$ are independent. Hence the sums are all the integer combinations of a basis.

\emph{The others.} If some $p_i\geq4$, the number $t=2\cos\frac\pi{p_i}$ is a sum of motions, because it is $-(g+\bar g)$ with $g=a_ia_{i+1}$. We have $1<t<2$. The sums are closed under the product, hence they contain all the powers of $t-1$, which are positive and arrive as near to zero as we want. Then the real numbers among the sums are dense in $\RR$. If we multiply them by the ordered products, we see that the sums are dense in their space.
\end{proof}

We can compare the requests in one sentence. The simplices are the only regular bodies that make a crystal, dimension at most three is necessary for the sum of two motions to be a motion, and dimension at least three is necessary for a motion to turn a sum. Only the tetrahedron satisfies all of them. Its two neighbours in the family are worth a glance. The $5$-cell makes a crystal of dimension eight, but the points of that crystal are not all motions with a size. The triangle makes the floor of triangles, which is a perfect crystal, but there nothing is ever turned.

\begin{remark}[Calculation]\label{rem:cry:neigh}
We computed the points nearest to the origin in the crystals of the triangle, of the tetrahedron and of the $5$-cell. They are $6$, $24$ and $120$, i.e., in these three cases they are exactly the motions of the body.
\end{remark}

We have reached the end of the first climb. From a sentence on the smallest things, that their states are moved bodies and can be added, and from a sentence on the places, that they are sums and form a crystal without preferences, we have obtained three directions, one solid, and a world of dimension four where each point has twenty-four neighbours. No particle has appeared yet, and no force. The crystal is still empty. In the next chapters we look at its structure, first at the colours of its points and then at the mirrors that cut it into rooms, and we ask where in this palace somebody could live.

\begin{status}
\textbf{Proved.} A finite group of motions makes a crystal if and only if its traces are integers, and among the solids only the tetrahedron does it (Theorem~\ref{thm:cry:crystal}). Principles~1 and~2 give three directions, the tetrahedron and the ring $\Hur$ (Theorem~\ref{thm:cry:main}). There are $24$ neighbours in three frames, and the crystal has $1152$ symmetries around a point (Propositions~\ref{prop:cry:frames}, \ref{prop:cry:axis}). Among the regular bodies of all the dimensions only the simplices make a crystal (Theorem~\ref{thm:cry:simplex}).

\textbf{Assumed.} Principle~2, i.e., that places are sums of motions, that they are a crystal, that no line is preferred, and that something is turned. The passage from states to places is the heaviest of these assumptions.

\textbf{Not claimed.} That the axis of the motion that does nothing is the time. The number of the frames is three, but no particle is attached to them yet.

\textbf{Open.} Why a place should be a state with its size, its phase and its sign. Why the sums should not be dense, since without (C) also the cube and the icosahedron are admitted.
\end{status}

\section*{Notes and sources}
\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The ring \eqref{eq:cry:Hur} was studied by Hurwitz \cite{Hurwitz1919}, and it is described together with the finite groups of quaternions in Conway and Smith \cite{Conway2003} and in Du Val \cite{DuVal1964}. The finite groups that are compatible with a ring of quaternions over the integers are classified, see Voight \cite{Voight2021}, and among them the only one of a solid is $2T$, so that the uniqueness in Theorem~\ref{thm:cry:crystal} is essentially known. We gave a direct proof. The sums of the motions of the icosahedron, that here are a dust, are used in the theory of the quasicrystals, see Moody and Patera \cite{Moody1993}.

The $24$-cell and the other regular bodies are in Coxeter \cite{Coxeter1973}, and the relation between the solids and the bodies of dimension four in Dechant \cite{Dechant2013}. The motions with sign of a simplex are the double covering of the group of the even permutations, studied by Schur \cite{Schur1911}. If we fill $\RR^n$ with cubes of unit edge and we add the centre of each cube, for $n=4$ we find again the crystal \eqref{eq:cry:Hur}. The centre has the distance $\frac12\sqrt n$ from the corners, which is one only for $n=4$, and only then the crystal has more symmetries than the cubes, $1152$ instead of $384$, see Conway and Sloane \cite{Conway1999}. If the $24$ motions are read as states of the spin and the flag is forgotten, the directions of the pole are the six corners of an octahedron or the four corners of a tetrahedron, when the pole passes through the middle of an edge or through a corner. The states of the second type are related to the \emph{magic} states of Bravyi and Kitaev \cite{Bravyi2005}, and the relation between the two figures is studied in Beneduci et al. \cite{Beneduci2013}.

\part{The Crystal}
\chapter{Four Kinds}\label{ch:kinds}
\begin{chapterabstract}
Each motion of the tetrahedron puts its mirrors in the space of four dimensions. We look for the points where every motion reads an integer number, and we call them the corners. The mirrors carry corners to corners, but they never carry a corner to all the others. The corners are divided into four kinds, and the four kinds can be added and multiplied. They are the field with four elements. For the other solids nothing similar exists. We prove that there is only one way to paint the crystal with four colours, and we find three waves that take the values $+1$ and $-1$ on the four kinds. In Chapter~\ref{ch:families} they will become the three families of matter.
\end{chapterabstract}

\section{The two colours of a chessboard}\label{sec:kin:chess}
Everybody knows that odd plus odd is even, and that odd times odd is odd. We can forget the numbers and keep only the two words, and the sums and the products still make sense. A chessboard is the picture of this fact. We give to each square the parity of the sum of its two coordinates, and the board is painted with two colours. A step of the rook to the next square adds an odd number, so that it changes the colour, while a step of the bishop adds an even one and never leaves the colour from which it starts. A whole arithmetic with two elements is hidden in an object that a child can draw.

The crystal that we built in Chapter~\ref{ch:crystal} is richer than a chessboard. It has four dimensions, and its points are the sums of the motions of a tetrahedron. We may ask the same question. Does this crystal have colours? How many are they? Can they be added and multiplied, as the words \emph{even} and \emph{odd}?

We shall not choose the colours. We shall let the mirrors of the crystal decide which points are equal and which are different, and then we shall count.

\section{A mirror for each motion}\label{sec:kin:mirrors}
We write a point of $\RR^4$ as a vector $x=(x_1,x_2,x_3,x_4)$, or as the quaternion $x=x_4+x_1i+x_2j+x_3k$. The axis $e_4$ is then the one of the number $1$, i.e., of the motion that does nothing. We recall that $\Hur$ is the ring of all the sums of the motions of the tetrahedron, whose components are all integers or all halves of odd integers, and that the $24$ motions $n\in\TT$ are its elements of length one, i.e.,
\begin{equation}\label{eq:kin:units} \pm e_1,\ \pm e_2,\ \pm e_3,\ \pm e_4,\qquad \tfrac12(\pm1,\pm1,\pm1,\pm1) . \end{equation}
The norm $N(x)=x\bar x$ is the square of the length, and the scalar product of two quaternions is the real part of $\bar nx$. We write it $n\cdot x$, and we say that it is the number that the motion $n$ \emph{reads} at the point $x$.

A motion $n$ is a step in the crystal, which goes from $0$ to $n$. It is natural to put a mirror at the departure and one at the arrival, both orthogonal to the step. They are the hyperplanes $n\cdot x=0$ and $n\cdot x=1$. Two parallel mirrors have infinitely many images, as everybody has seen at the barber, and the images are all the hyperplanes at integer distance.

\begin{definition}[mirrors]\label{def:kin:mirrors}
The \emph{mirrors}\index{mirror} are the hyperplanes
\begin{equation}\label{eq:kin:mirror} \{x\in\RR^4:\ n\cdot x=k\},\qquad n\in\TT,\quad k\in\ZZ . \end{equation}
The group generated by the reflections in all the mirrors is denoted by $\Mir$.\index{group of the mirrors}
\end{definition}

Since $n$ and $-n$ give the same mirrors, there are twelve families of parallel ones. The reflection in the mirror \eqref{eq:kin:mirror} is
\begin{equation}\label{eq:kin:refl} x\longmapsto x-2(n\cdot x-k)\,n , \end{equation}
and it carries mirrors to mirrors. To see it, we take a second mirror $m\cdot x=l$. Its image is the hyperplane
\begin{equation}\label{eq:kin:image} m'\cdot x=l-2k\,(n\cdot m),\qquad m'=m-2(n\cdot m)n=-n\bar mn . \end{equation}
The vector $m'$ is again a motion, because it is a product of motions up to the sign, and $2(n\cdot m)$ is the trace of $\bar nm$, which is an integer because the tetrahedron makes a crystal. This is the first point in which the traces of Chapter~\ref{ch:crystal} are used again. The mirrors form one closed system, where each mirror sees itself and all the others.

\begin{definition}[corners]\label{def:kin:corners}
A \emph{corner}\index{corner} is a point where every motion reads an integer. The set of the corners is
\begin{equation}\label{eq:kin:corners} \La=\{x\in\RR^4:\ n\cdot x\in\ZZ\ \text{for every } n\in\TT\} . \end{equation}
\end{definition}

In other words, a corner is a point through which there passes one mirror of each of the twelve families. We have not assumed that the corners are sums of motions. This is a result, and the corners turn out to be exactly one quarter of the sums.

\begin{theorem}[the corners]\label{thm:kin:corners}
The following sets coincide with $\La$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the vectors of $\ZZ^4$ whose sum of the components is even;
\item the elements of $\Hur$ with even norm;
\item the ideal $(1+i)\Hur$.
\end{enumerate}
There is one corner for each four elements of $\Hur$. The corners nearest to a given one are $24$, at the distance $\sqrt2$, and the differences are the vectors $(1+i)n$ with $n\in\TT$, i.e., $\pm e_a\pm e_b$ with $a\neq b$.
\end{theorem}
\begin{proof}
If all the motions read integers at $x$, the motions $e_a$ say that the components are integers, and the motion $\frac12(1,1,1,1)$ says that their sum is even. If this is true, the other motions $\frac12(\pm1,\pm1,\pm1,\pm1)$ also read integers, because a change of sign changes the sum by an even number. This is (a).

If the components of $x\in\Hur$ are halves of odd integers, then $4N(x)$ is a sum of four odd squares, which is $4$ modulo $8$, and $N(x)$ is odd. If they are integers, $N(x)$ has the parity of their sum. Hence (a) and (b) are the same set. Since the norm is multiplicative and $N(1+i)=2$, the ideal $(1+i)\Hur$ is contained in (b). Conversely, let $x$ be a vector of integers with even sum. The components of $(1-i)x$ are, up to the order,
\[ x_4+x_1,\quad x_1-x_4,\quad x_2+x_3,\quad x_3-x_2 . \]
They all have the same parity, because $x_4+x_1$ and $x_2+x_3$ have an even sum. Hence $y=\frac12(1-i)x$ is in $\Hur$, and $(1+i)y=x$.

The multiplication by $1+i$ is a rotation composed with a dilation by $\sqrt2$, hence it multiplies the volumes by $4$, and this gives the density. Finally the smallest positive even norm is $2$, and the elements $(1+i)y$ with norm $2$ are the ones with $N(y)=1$.
\end{proof}

Two corners at the distance $\sqrt2$ will be called \emph{linked}\index{link}. The points of $\Hur$ that are not corners have odd norm, and all the motions are among them. We shall meet them soon with the name of holes.

\begin{remark}[the unit of length]\label{rem:kin:unit}
We put the mirrors at the departure and at the arrival of each step, and not in the middle. If we add the mirrors in the middle, i.e., if we allow $k$ to be an integer or half of an odd integer, we obtain the same figure reduced by a factor two, and nothing that we say about its shape changes. What changes is the relation with the sums of the motions, which would all be corners. The choice of the integers is thus a choice of the unit of length, and we shall keep it in the whole book.
\end{remark}

\section{The same story in a flat world}\label{sec:kin:plane}
Before we look at four dimensions, it is useful to live for a moment in a plane. There the simplest body is a triangle, and its motions are the turns by $0^\circ$, $120^\circ$ and $240^\circ$. With the sign they are the six complex numbers of modulus one $\pm1,\pm w,\pm w^2$, where $w=e^{2\pi i/3}$. We put the mirrors $n\cdot x=k$ for these six motions. There are three families of parallel lines, and they divide the plane as in Fig.~\ref{fig:kin:plane}. The points where the three motions read integers are the vertices of a floor of equilateral triangles, with side $2/\sqrt3$.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=.98,line cap=round]
\clip (-.35,-.45) rectangle (9.7,4.05);
\begin{scope}
\foreach \j in {0,...,4}{\draw[gray!60] (-.3,{.866*\j})--(5.3,{.866*\j});}
\foreach \i in {-3,...,6}{\draw[gray!60] ({\i-.5*.3},{-.866*.3})--({\i+.5*4.3},{.866*4.3});\draw[gray!60] ({\i+.5*.3},{-.866*.3})--({\i-.5*4.3+0},{.866*4.3});}
\fill[white] (5.32,-.5) rectangle (12,4.6);
\draw[bookgold,line width=2.2pt] (-.3,1.732)--(5.3,1.732);
\foreach \j in {0,...,4}{\foreach \i in {-2,...,5}{
 \pgfmathsetmacro{\xx}{\i+.5*\j}\pgfmathsetmacro{\yy}{.866*\j}
 \pgfmathtruncatemacro{\cc}{mod(\i+2*\j+30,3)}
 \pgfmathtruncatemacro{\ok}{and(\xx>-.1,\xx<5.1)}
 \ifnum\ok=1
 \ifnum\cc=0\shade[ball color=kA] (\xx,\yy) circle(.13);\fi
 \ifnum\cc=1\shade[ball color=kB] (\xx,\yy) circle(.13);\fi
 \ifnum\cc=2\shade[ball color=kC] (\xx,\yy) circle(.13);\fi
 \fi}}
\draw[<->,>=Stealth,very thick,bookgold!80!black] (1.5,1.06)--(1.5,2.4);
\draw[<->,>=Stealth,very thick,bookgold!80!black] (3,.2)--(3,3.26);
\end{scope}
\begin{scope}[xshift=7.5cm,yshift=1.9cm]
\foreach \a in {30,90,...,330}{\draw[->,>=Stealth,thick,bookblue] (0,0)--(\a:1.25);}
\foreach \a/\t in {90/$1$,150/$-w^2$,210/$w$,270/$-1$,330/$w^2$,30/$-w$}{\node[font=\small] at (\a:1.62) {\t};}
\end{scope}
\end{tikzpicture}
\caption{The flat world. On the right, the six motions of a triangle, with their sign, where the number $1$ points upwards. On the left, their mirrors and the corners. Each mirror is orthogonal to a motion. A mirror, as the golden one, sends each corner to a corner of the same colour, and with all the mirrors we can reach every corner of that colour. There are three kinds, and a triangle has one corner of each of them.}\label{fig:kin:plane}
\end{figure}

Now we choose a corner and we look at its images in all the mirrors. We obtain other corners, but not all of them. In the figure the corners are painted with three colours, and no mirror ever changes a colour. This is easy to check for the golden mirror, and all the mirrors are equal. The corners are of three kinds, and each triangle has one corner of each kind. In the plane also the arithmetic is simple. The three kinds are the numbers $0,1,2$ with the sums and the products modulo three, i.e., the field with three elements.

The chessboard gives two colours, the triangle gives three. We can guess what the tetrahedron will give.

\section{What the mirrors cannot change}\label{sec:kin:kinds}
\begin{definition}[kinds]\label{def:kin:kinds}
Two corners are of the same \emph{kind}\index{kind of a corner} if a finite number of mirrors carries one to the other.
\end{definition}

Let $\Lap$ be the set of the corners of the same kind as the origin.

\begin{theorem}[four kinds]\label{thm:kin:four}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two corners $x$ and $y$ are of the same kind if and only if $x-y\in 2\Hur$. In particular $\Lap=2\Hur$, i.e., the vectors of integers that are all even or all odd.
\item There are exactly four kinds. They are represented by the corners
\begin{equation}\label{eq:kin:reps} 0,\qquad e_1+e_4,\qquad e_1+e_2,\qquad e_1+e_3 , \end{equation}
that are linked with one another.
\item Two linked corners are always of different kinds.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Let $x$ be a corner. In \eqref{eq:kin:refl} the number $n\cdot x-k$ is an integer, hence the reflection moves $x$ by an integer multiple of $2n$, which is in $2\Hur$. Conversely, let us apply the mirror $n\cdot x=0$ and then the mirror $n\cdot x=1$. The result is the translation by $2n$. The vectors $2n$ generate $2\Hur$, so that we can reach every point $x+2h$ with $h\in\Hur$.

(ii) Since $(1+i)^2=2i$ and $i$ is a motion, we have $2\Hur=(1+i)\La$. The multiplication by $1+i$ multiplies the volumes by four, hence $\La$ has four classes modulo $2\Hur$. The differences of the corners \eqref{eq:kin:reps} have length $\sqrt2$, while the shortest vectors of $2\Hur$ have length $2$. Hence the four corners are in four different classes, and (iii) follows in the same way.
\end{proof}

This small theorem carries a large part of the book, and its proof is one line, i.e., a corner moves by an integer number of times $2n$ because every motion reads an integer there. The corners were defined by the integers, and the integers forbid the mirrors to mix them. Later we shall give different properties to the four kinds, as one paints a building, and the mirrors will not notice it. This is one of the reasons why the light will remain round also when the families of matter are different (Chapter~\ref{ch:light}).

\section{The field with four elements}\label{sec:kin:field}
The kinds are the classes of $\La$ modulo $\Lap$, hence they can be added. The class of a sum depends only on the classes of the two terms. We now see that they can also be multiplied. The multiplication by $1+i$ carries $\Hur$ to $\La$ and $\La$ to $\Lap$, up to a unit that does not change these sets. Therefore the four kinds are a copy of the four classes of $\Hur$ modulo $\La$, and here there is a product.

We set
\begin{equation}\label{eq:kin:omega} \omega=\tfrac12(-1+i+j+k),\qquad \omega^2=\bar\omega=\tfrac12(-1-i-j-k),\qquad\omega^3=1 . \end{equation}
It is the turn by one third around the diagonal of a cube.

\begin{theorem}[the field]\label{thm:kin:field}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The set $\La$ is an ideal of the ring $\Hur$ on both sides, and the quotient $\Hur/\La$ is the field\index{field with four elements}
\begin{equation}\label{eq:kin:F4} \FF=\{0,1,\omega,\omega^2\},\qquad 1+1=0,\qquad \omega^2=\omega+1 . \end{equation}
\item The $24$ motions are divided into the three classes $1,\omega,\omega^2$, with eight motions in each of them. The class of $1$ is the group $Q_8=\{\pm1,\pm i,\pm j,\pm k\}$. Each class is one of the three frames of Proposition~\ref{prop:cry:frames}, i.e., it consists of four orthogonal axes.
\item If the quotient of $\Hur$ by an ideal on both sides, different from $\Hur$, is commutative, then the ideal is $\La$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) The set $\La$ contains the elements of even norm. It is closed under the sum by Theorem~\ref{thm:kin:corners}(a), and under the product by any element of $\Hur$, on the left and on the right, because the norm is multiplicative. The quotient has four elements. If $x$ and $y$ are not in $\La$ their norms are odd, thus also $xy$ is not in $\La$. A finite ring without divisors of zero is a field. Since $2\in\La$ we have $1+1=0$, and $\omega^2+\omega+1=0$ is true already in $\Hur$. The norms of $1,\omega,\omega^2$ and of their differences $1-\omega$, $1-\omega^2$, $\omega-\omega^2$ are $1$ and $3$, hence $0,1,\omega,\omega^2$ are in four different classes.

(ii) Two motions $u,v$ are in the same class if and only if $u\bar v$ is in the class of $1$, i.e., if $N(u\bar v-1)=2-2\,u\cdot v$ is even. This means that $u\cdot v$ is $0$ or $\pm1$, i.e., that $u$ and $v$ are orthogonal, equal or opposite. In $\RR^4$ a set of this type has at most eight unit vectors. Since the classes are three and the motions $24$, each class has eight of them. The eight elements of $Q_8$ are orthogonal or opposite to $1$, and they are one class.

(iii) If the quotient by the ideal $I$ is commutative, $I$ contains
\begin{equation}\label{eq:kin:comm} i\omega-\omega i=k-j=(1+i)k , \end{equation}
and since $k$ is invertible it contains $(1+i)$, hence, multiplying on the right, the whole $\La=(1+i)\Hur$. An ideal between $\La$ and $\Hur$ gives an ideal of the field $\FF$, which has only the trivial ones.
\end{proof}

The third part says that we did not choose this arithmetic. The product of the motions depends on the order, and it is the reason why space is difficult. If we decide to forget the order, there is only one way to do it, and what remains is $\FF$. The tables of the field are small enough to be learned by heart.
\begin{equation}\label{eq:kin:tables}
\begin{array}{c|cccc} +&0&1&\omega&\omega^2\\\hline 0&0&1&\omega&\omega^2\\1&1&0&\omega^2&\omega\\\omega&\omega&\omega^2&0&1\\\omega^2&\omega^2&\omega&1&0\end{array}
\qquad\qquad
\begin{array}{c|ccc} \times&1&\omega&\omega^2\\\hline 1&1&\omega&\omega^2\\\omega&\omega&\omega^2&1\\\omega^2&\omega^2&1&\omega\end{array}
\end{equation}

Now we can give a name to each kind.

\begin{definition}[the name of a kind]\label{def:kin:kappa}
For a corner $x$ we call $\kappa(x)\in\FF$ the class of $(1+i)^{-1}x$ in $\Hur/\La$.
\end{definition}

By Theorem~\ref{thm:kin:four} two corners have the same kind if and only if they have the same $\kappa$, and moreover
\begin{equation}\label{eq:kin:add} \kappa(x+y)=\kappa(x)+\kappa(y) . \end{equation}
The corners \eqref{eq:kin:reps} have the names $0,1,\omega,\omega^2$, in this order. If $x$ and $y$ are linked, then $x-y=(1+i)n$ and $\kappa(x)-\kappa(y)$ is the class of a motion. This gives a new reason for the third part of Theorem~\ref{thm:kin:four}. \emph{Two linked corners are different because a motion is not zero.} The $24$ corners linked with the origin are of the three kinds that are not zero, eight for each, and they are
\begin{equation}\label{eq:kin:links}
\begin{array}{ll}
\text{kind }1:&\pm e_1\pm e_4,\ \ \pm e_2\pm e_3,\\
\text{kind }\omega:&\pm e_1\pm e_2,\ \ \pm e_3\pm e_4,\\
\text{kind }\omega^2:&\pm e_1\pm e_3,\ \ \pm e_2\pm e_4 .
\end{array}
\end{equation}
They are the three ways to divide four axes in two pairs, and we shall see many disguises of this fact.

The names are not completely canonical. The kind $0$ depends on the choice of the origin, and if we replace $1+i$ by another element of norm two the names $1,\omega,\omega^2$ can turn cyclically. What does not depend on any choice is that the kinds are four, that they can be added, and that the product of $\FF$ comes from the composition of the motions.

\section{Why the other solids have no kinds}\label{sec:kin:others}
In Chapter~\ref{ch:crystal} we saw that only the tetrahedron makes a crystal. We ask now what remains of the motions of the other solids, when the order is forgotten. As in \eqref{eq:cry:ZG}, we denote by $\ZZ G$ the ring of all the finite sums of elements of $G$, where $G$ is the group of the motions of a solid, with their signs, written as unit quaternions.

\begin{theorem}[what remains without the order]\label{thm:kin:shadow}
Let $S$ be a commutative ring and $\ZZ G\to S$ a homomorphism of rings onto $S$. If $G$ is the group of the cube, of the octahedron, of the dodecahedron or of the icosahedron, then $S$ is the zero ring. If $G$ is the group of the tetrahedron, then $S$ is zero or $\FF$.
\end{theorem}
\begin{proof}
In a commutative ring every product $ghg^{-1}h^{-1}$ of motions becomes $1$. Each solid has two half turns around orthogonal axes, which we can call $i$ and $j$, and $iji^{-1}j^{-1}=-1$. Hence $-1=1$ in $S$, i.e., $2=0$.

The rotations of the cube are the permutations of its four diagonals, and the rotations of the icosahedron are the even permutations of five objects (Appendix~\ref{app:quat}). In the first group let $g$ exchange the first object with the second one, and let $h$ exchange the first with the third. Then $ghg^{-1}h^{-1}$ is a cycle of these three objects. In the second group we multiply both $g$ and $h$ by the exchange of the other two objects, and the result is the same. Thus there is a motion $v$ that is a turn by $120^\circ$, and that becomes $1$ in $S$. As a quaternion it satisfies $v^2+v+1=0$ or $v^2-v+1=0$. In $S$ the first equation gives $3=0$ and the second one $1=0$. Since $2=0$, in both cases $1=0$, and $S$ is the zero ring. The dual solids have the same groups.

For the tetrahedron $\ZZ G=\Hur$, and the kernel of the homomorphism is an ideal on both sides with a commutative quotient. By Theorem~\ref{thm:kin:field}(iii) it is $\La$ or the whole $\Hur$.
\end{proof}

If we forget the order in which the motions are made, a cube and an icosahedron leave nothing, and a tetrahedron leaves four objects. The two properties of the tetrahedron, i.e., that its sums are a crystal and that they leave something when the order is forgotten, look like two different gifts. In reality the second one is a consequence of the first.

\begin{theorem}[a crystal must have kinds]\label{thm:kin:why}
Let $G$ be the group of a solid, and let the sums $\ZZ G$ be a crystal, i.e., a discrete set. Then there is a homomorphism of rings from $\ZZ G$ onto $\FF$, and it carries the motions onto the three elements that are not zero.
\end{theorem}

The proof does not examine the solids one by one. It uses only that a solid has a turn by one third and two half turns around orthogonal axes, and that the sums are discrete. It is in Appendix~\ref{app:lattice}. Its idea is geometric. A crystal of dimension four where the traces are integers cannot be too dense, by a classical theorem of Minkowski. Hence the integer that measures the volume of its cell is larger than one, and it is divisible by a prime number. At this prime the crystal has a defect, i.e., a quotient that is a small ring, and it is so small that it has a commutative image different from zero. In an irrational world, as the one of the cube with $\sqrt2$ or of the icosahedron with the golden number, there is no crystal, and nothing obliges the motions to become commutative.

\section{Only one way to paint}\label{sec:kin:unique}
We have found four kinds by means of the mirrors. We could have forgotten the mirrors, and asked the question of the chessboard. Can we paint the corners with four colours, so that two linked corners always have different colours? In how many ways? For the floor of triangles with three colours the answer is known to whoever has tried it with real tiles. As soon as one triangle is painted, all the others follow. In our crystal it is the same.

We need the points of $\Hur$ that are not corners. We call them \emph{holes}\index{hole}. Let $c$ be a hole. Its norm is odd, and its class in $\FF$ is not zero. The point $c+f$, with $f$ a motion, is a corner if and only if the classes of $c$ and of $f$ are equal, because in $\FF$ a sum is zero only if the two terms are the same. Hence around each hole there are eight corners at distance one, i.e.,
\begin{equation}\label{eq:kin:hole} c\pm f_1,\quad c\pm f_2,\quad c\pm f_3,\quad c\pm f_4 , \end{equation}
where $f_1,\dots,f_4$ is one of the three frames of Theorem~\ref{thm:kin:field}.

\begin{theorem}[only one painting]\label{thm:kin:unique}
There is one and only one way, up to the names of the colours, to paint the corners with four colours so that two linked corners always have different colours. The colours are the four kinds.
\end{theorem}
\begin{proof}
The kinds have the property by Theorem~\ref{thm:kin:four}(iii). Conversely, let a painting with the property be given, and let $c$ be a hole. The corners $c+f_1,\dots,c+f_4$ are linked with one another, hence they have the four different colours. The corner $c-f_1$ is linked with $c+f_2$, $c+f_3$ and $c+f_4$, thus it can only have the colour of $c+f_1$. In words, two corners that are opposite around a hole have the same colour.

Now let $x$ be a corner and $f$ a motion. Then $x+f$ is a hole, and $x$ and $x+2f$ are opposite around it. Hence they have the same colour. The vectors $2f$ generate $2\Hur$, so that all the corners of the same kind have the same colour, and the four corners \eqref{eq:kin:reps} have four different ones.
\end{proof}

The proof shows that the holes keep the order in the crystal. Each of them joins eight corners in four axes, and the two ends of an axis are equal. We can see this with our eyes, if we cut the space of dimension four with ordinary spaces.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line join=round,line cap=round,scale=1.0]
\coordinate (O) at (0,0);\coordinate (A) at (2.35,-.55);\coordinate (B) at (1.05,.75);\coordinate (Z) at (0,2.35);
\coordinate (p000) at (0,0);\coordinate (p100) at (2.35,-.55);\coordinate (p010) at (1.05,.75);\coordinate (p110) at (3.4,.2);
\coordinate (p001) at (0,2.35);\coordinate (p101) at (2.35,1.8);\coordinate (p011) at (1.05,3.1);\coordinate (p111) at (3.4,2.55);
\draw[gray!55] (p000)--(p100)--(p110)--(p111)--(p011)--(p001)--(p000) (p100)--(p101)--(p111) (p101)--(p001);
\draw[gray!55,dashed] (p000)--(p010)--(p110) (p010)--(p011);
\fill[bookblue!9] (p000)--(p110)--(p101)--cycle;\fill[bookblue!14] (p000)--(p101)--(p011)--cycle;\fill[bookblue!6] (p101)--(p110)--(p011)--cycle;
\draw[bookblue,thick] (p000)--(p101)--(p011)--(p000) (p101)--(p110)--(p011);\draw[bookblue,thick,dashed] (p000)--(p110);
\shade[ball color=kA] (p000) circle(.14);\shade[ball color=kC] (p110) circle(.14);\shade[ball color=kD] (p101) circle(.14);\shade[ball color=kB] (p011) circle(.14);
\draw[kA,line width=1.4pt,fill=white] (p111) circle(.11);\draw[kC,line width=1.4pt,fill=white] (p001) circle(.11);\draw[kD,line width=1.4pt,fill=white] (p010) circle(.11);\draw[kB,line width=1.4pt,fill=white] (p100) circle(.11);
\node[font=\small] at (1.7,-1.15) {full: $x_4=0$, \ empty: $x_4=1$};
\begin{scope}[xshift=5.6cm,yshift=-.25cm]
\coordinate (a) at (0,0);\coordinate (b) at (3.3,-.15);\coordinate (c) at (2.35,1.15);\coordinate (d) at (1.55,3);
\draw[bookblue,line width=1.5pt] (a)--(b) (c)--(d);
\draw[bookblue,line width=1.5pt,dash pattern=on 5pt off 4pt] (a)--(c) (b)--(d);
\draw[bookblue,line width=1.9pt,dash pattern=on 0pt off 4pt] (a)--(d) (b)--(c);
\shade[ball color=kA] (a) circle(.17);\shade[ball color=kB] (b) circle(.17);\shade[ball color=kC] (c) circle(.17);\shade[ball color=kD] (d) circle(.17);
\node[below left] at (a) {$0$};\node[below right] at (b) {$1$};\node[left=5pt] at (c) {$\omega$};\node[right=4pt] at (d) {$\omega^2$};
\node[font=\small] at (1.65,-.9) {the kinds and their sums};
\end{scope}
\end{tikzpicture}
\caption{Left: a cube of space with the hole $\frac12(1,1,1,1)$ in its middle. Four corners of the cube belong to the crystal at the height $x_4=0$, and they form a regular tetrahedron. The other four belong to it at the height $x_4=1$. The two ends of each diagonal have the same kind. Right: the tetrahedron of the kinds. Two edges with the same style are opposite, and the sum of the two ends is the same, i.e., $1$ for the full lines, $\omega$ for the dashed ones and $\omega^2$ for the dotted ones.}\label{fig:kin:cube}
\end{figure}

\begin{example}[the four diagonals of a cube]\label{ex:kin:cube}
At the height $x_4=0$ the corners of the crystal are the integer points of space with even sum, i.e., half of the vertices of a floor of cubes. At the height $x_4=1$ they are the other half. We take the cube $[0,1]^3$. Its middle, with $x_4=\frac12$, is the hole $c=\frac12(1,1,1,1)$, and the eight corners \eqref{eq:kin:hole} are the eight vertices of the cube, each at the height where it is present. Opposite corners around $c$ are the two ends of a diagonal. Hence \emph{the four kinds are the four diagonals of the cube}. The vertices that are present together are four, one for each diagonal, and they form one of the two tetrahedra that Kepler inscribed in the cube. The picture is in Fig.~\ref{fig:kin:cube}.
\end{example}

\section{The tetrahedron of the kinds}\label{sec:kin:tetra}
Four objects that are all linked with one another are the vertices of a tetrahedron. We obtain a second tetrahedron, which is not the body from which we started, but a tetrahedron of names. Let us see how it can be moved.

The crystal has more symmetries than its mirrors. We call \emph{motion of the crystal}\index{motions of the crystal} an isometry of $\RR^4$ that carries the set of the mirrors to itself. It carries also corners to corners, and by Definition~\ref{def:kin:kinds} two corners of the same kind to two corners of the same kind. Hence it permutes the four kinds. The translations by the corners and the products $x\mapsto lx$ by a motion $l\in\TT$ are of this type. There are also the mirrors that are orthogonal to a link. If $r=(1+i)u$, with $u$ a motion, the mirror
\begin{equation}\label{eq:kin:linkmirror} x\longmapsto x-(x\cdot r-1)\,r \end{equation}
exchanges the two linked corners $0$ and $r$. It carries mirrors to mirrors, because every motion $n$ reads an integer at $r$ and $n-(n\cdot r)r$ is again a sum of motions of length one, i.e., a motion. It is not one of the mirrors \eqref{eq:kin:mirror}, because $r$ is not a multiple of a motion of the tetrahedron.

\begin{proposition}[sum, product, square]\label{prop:kin:ops}
The motions of the crystal act on the names of the kinds as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The translation by a corner $t$ is the sum $z\mapsto z+\kappa(t)$.
\item The product by $l\in\TT$ on the left is $z\mapsto a^{-1}z$, where $a$ is the class of $l$ in $\FF$.
\item The mirror \eqref{eq:kin:linkmirror} is $z\mapsto u+u^2z^2$. It exchanges the kinds $0$ and $u$ and it leaves each of the other two in its place.
\end{enumerate}
The maps $z\mapsto az+b$ with $a\neq0$ are the $12$ even permutations of the four kinds, i.e., the rotations of their tetrahedron, and the maps $z\mapsto az^2+b$ are the $12$ odd ones. Hence all the $24$ permutations are obtained.
\end{proposition}
\begin{proof}
(i) is \eqref{eq:kin:add}. For the rest we write $x=(1+i)y$. (ii) We have $l(1+i)y=(1+i)\,l'y$ with $l'=(1+i)^{-1}l(1+i)$. This conjugation is a quarter of a turn around the axis of $i$. It preserves $Q_8$, and it carries $\omega$ to $\frac12(-1+i+j-k)$, which differs from $\omega^2$ by $i+j\in\La$. Hence it exchanges the classes of $\omega$ and of $\omega^2$, and the class of $l'$ is $a^{-1}$.

(iii) On $y$ the map is $y\mapsto y-2(y\cdot u)u+u=u-u\bar yu$. In the field the sign disappears, and $\bar y$ becomes $y^2$, because the conjugation exchanges $\omega$ and $\omega^2$ as the square does. For $z=0$ and $z=u$ we find $u$ and $u+u^4=u+u=0$. For $z=au$ with $a=\omega$ or $a=\omega^2$ we find $u+a^2u^4=(1+a^2)u=au$, because $1+a^2=a$.

The $12$ maps $az+b$ and the $12$ maps $az^2+b$ are all different. The sums exchange two pairs, and the product by $\omega$ is a cycle of three kinds. Both are even. The square is one exchange, and it is odd.
\end{proof}

The four numbers know then how to make all the motions of a solid. The sums are the three half turns of the tetrahedron, the products are the turns by one third that keep the vertex $0$, and the square is the reflection, that a solid tetrahedron cannot make in space. In the picture of the cube the $24$ permutations are the $24$ rotations of the cube, which exchange its four diagonals in all the ways.

There is a contrast that we shall use again and again. The mirrors of the motions never change a kind. The mirrors of the links exchange exactly two of them. In the first case the mirror is orthogonal to a step of the ring $\Hur$, in the second one to a step between corners. In Appendix~\ref{app:lattice} we prove that the first ones generate all the motions of the crystal that respect the four kinds.

\begin{remark}[four is a boundary]\label{rem:kin:boundary}
In a field with $q=p^f$ elements, $p$ prime, we can form the maps $z\mapsto az^{p^m}+b$. They are $q(q-1)f$, while the permutations are $q!$. The two numbers are equal only if $(q-2)!=f$, which is true for $q=2,3,4$ and for no other field, because $f\leq\log_2q$. The field with four elements is then the last one in which every permutation has this form, i.e., a symmetry of the field, a product by a number and a sum. After four these maps are too few to give all the exchanges.
\end{remark}

\section{Three waves}\label{sec:kin:waves}
A chessboard has one wave, which is $+1$ on the white squares and $-1$ on the black ones. If we listen to the crystal, how many waves of this type do we hear?

A \emph{wave}\index{wave on the corners} on the corners is a function $x\mapsto e^{iK\cdot x}$, where $K\in\RR^4$ is its momentum. Two momenta give the same function if they differ by $2\pi$ times a vector that has an integer product with all the corners. These vectors are the elements of $\Hur$, by the same calculation of Theorem~\ref{thm:kin:corners}. We look for the waves that have the same value on all the corners of the same kind.

\begin{theorem}[three waves]\label{thm:kin:waves}
The waves that depend only on the kind are four, i.e., the constant one and three waves $\chi_1,\chi_2,\chi_3$, with the momenta
\begin{equation}\label{eq:kin:K} K_1=\pi(e_2+e_3),\qquad K_2=\pi(e_1+e_3),\qquad K_3=\pi(e_1+e_2) \end{equation}
and the values
\begin{equation}\label{eq:kin:values}
\begin{array}{c|rrrr} \text{kind}&0&1&\omega&\omega^2\\\hline
\chi_1&+1&+1&-1&-1\\ \chi_2&+1&-1&-1&+1\\ \chi_3&+1&-1&+1&-1 \end{array}
\end{equation}
The sum of the values of each of them on the four kinds is zero. More generally, if $y$ is a corner of kind $b\neq0$, the wave with momentum $\pi y$ is $+1$ on the kinds $0$ and $b$, and $-1$ on the other two.
\end{theorem}
\begin{proof}
A wave depends only on the kind if and only if $e^{iK\cdot2n}=1$ for every motion $n$, i.e., if every motion reads an integer at $K/\pi$. This is the definition of the corners. Hence $K=\pi y$ with $y\in\La$. Two of these momenta give the same wave if the two corners differ by an element of $2\Hur=\Lap$, i.e., if they are of the same kind. There are thus four waves, one for each kind.

Let $x=(1+i)p$ and $y=(1+i)q$. The rotation by $1+i$ gives $x\cdot y=2\,p\cdot q$, and $2\,p\cdot q=\bar pq+\bar qp$. We read this integer in the field, where it is $p^2q+q^2p=pq(p+q)$. It is zero if $p=0$, or $q=0$, or $p=q$, and otherwise it is the product of the three elements that are not zero, i.e., $1\cdot\omega\cdot\omega^2=1$. Thus the integer $x\cdot y$ is odd if and only if the two kinds are different and both are not zero, and $e^{i\pi y\cdot x}=(-1)^{x\cdot y}$ has the values of the statement. By \eqref{eq:kin:links} the corners $e_2+e_3$, $e_1+e_3$ and $e_1+e_2$ are of the kinds $1$, $\omega^2$ and $\omega$, and we obtain the table.
\end{proof}

The proof contains a small surprise. The momenta of the waves are again the corners, multiplied by $\pi$, and the waves are labelled by the same four kinds. Each wave recognises the kind from which it comes, and the origin, and it does not distinguish the other two. The crystal and the space of its waves are the same figure.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line join=round,line cap=round]
\foreach \s/\lab/\pa/\pb/\pc/\pd in {0/$\chi_1$/1/1/0/0,3.7/$\chi_2$/1/0/0/1,7.4/$\chi_3$/1/0/1/0}{
\begin{scope}[xshift=\s cm]
\coordinate (a) at (0,0);\coordinate (b) at (2.2,-.1);\coordinate (c) at (1.57,.8);\coordinate (d) at (1.03,2);
\draw[gray!60] (a)--(b)--(d)--(a) (a)--(c)--(d) (b)--(c);
\ifnum\pb=1\draw[bookgold,line width=2.2pt] (a)--(b);\draw[bookgold,line width=2.2pt] (c)--(d);\fi
\ifnum\pc=1\draw[bookgold,line width=2.2pt] (a)--(c);\draw[bookgold,line width=2.2pt] (b)--(d);\fi
\ifnum\pd=1\draw[bookgold,line width=2.2pt] (a)--(d);\draw[bookgold,line width=2.2pt] (b)--(c);\fi
\foreach \q/\v in {a/\pa,b/\pb,c/\pc,d/\pd}{\ifnum\v=1\node[circle,draw=bookblue,fill=bookblue,text=white,inner sep=1pt,font=\scriptsize] at (\q) {$+$};\else\node[circle,draw=bookblue,fill=white,inner sep=1pt,font=\scriptsize] at (\q) {$-$};\fi}
\node at (1.1,-.75) {\lab};
\node[font=\scriptsize,left=4pt] at (a) {$0$};\node[font=\scriptsize,right=4pt] at (b) {$1$};\node[font=\scriptsize,right=4pt] at (d) {$\omega^2$};
\end{scope}}
\node[font=\scriptsize,right=5pt] at (1.57,.88) {$\omega$};\node[font=\scriptsize,right=5pt] at (5.27,.88) {$\omega$};\node[font=\scriptsize,right=5pt] at (8.97,.88) {$\omega$};
\end{tikzpicture}
\caption{The three waves on the tetrahedron of the kinds. Each of them divides the four kinds in two pairs, i.e., it chooses two opposite edges (gold). Four objects can be divided in two pairs in exactly three ways.}\label{fig:kin:waves}
\end{figure}

The number three that appears here is $4-1$, i.e., the number of the elements of $\FF$ that are not zero, or of the waves that are not constant. It is also the number of ways to divide four objects in two pairs, as in Fig.~\ref{fig:kin:waves}, and the number of the frames of Theorem~\ref{thm:kin:field}. They are not many coincidences that support each other, but one fact that is seen from different sides. The motions of the crystal exchange the three waves as they exchange the three pairs of opposite edges, up to a sign that depends on the origin.

In Chapter~\ref{ch:families} we shall prove that for free matter with a wall, and with the mass of the wall in a chosen interval, the light particles are exactly these three waves. We say already here what the field alone does not do. It gives three waves, and a wave is a pattern of signs, not a particle. That matter exists, that it obeys a law and that the law keeps these three patterns and not the constant one are questions of the next chapters, and there we shall need some principles.

\begin{status}
\emph{Proved.} The points where every motion reads an integer are the integer vectors with even sum, i.e., the ideal $(1+i)\Hur$. The mirrors divide them into exactly four kinds, and never change a kind. The kinds are a copy of the field with four elements, which is the only commutative image, different from zero, of the sums of the motions, and for the other solids there is none. The painting with four colours is unique. The motions of the crystal permute the kinds in all the $24$ ways, and there are exactly three waves, besides the constant one, that depend only on the kind.

\emph{Assumed.} Nothing new. The crystal comes from the first two principles. The mirrors are put at the integer distances, and this is a choice of the unit of length. The names of the kinds depend on the origin and on the choice of $1+i$.

\emph{Open.} Why nature should use these waves. The number three is here a property of the crystal, and not yet of matter.
\end{status}

\section*{Notes and sources}\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The ring $\Hur$ and its arithmetic are due to Hurwitz \cite{Hurwitz1919}. A modern exposition, with the ideal of the elements of even norm, is in Conway and Smith \cite{Conway2003}, and the general theory of the orders in the algebras of quaternions is in Voight \cite{Voight2021}. The quotient by $2$, which has $16$ elements and whose invertible elements are the $12$ rotations of the tetrahedron, was used by Davis and Occhipinti \cite{Davis2013}. The lattice of the corners is called $D_4$, and the sums $\Hur$ are its dual lattice. Its properties are in the book of Conway and Sloane \cite{Conway1999}. The $24$ motions are the vertices of the $24$-cell, for which the classical reference is Coxeter \cite{Coxeter1973}. That the finite groups of quaternions compatible with the integers are few is known \cite{Voight2021}, and Theorem~\ref{thm:kin:why} can be obtained also from the parity of the number of the ramified places of an algebra of quaternions, which is explained in the same book. The proof of Appendix~\ref{app:lattice} uses only the crystal.

The idea that a set of four objects, or the group of the tetrahedron, can be the origin of the families and of the charges has a long history. We mention Lampe \cite{Lampe2009}, Wilson \cite{Wilson2023} and Ali \cite{Ali2025}, which use it in ways different from ours.
\chapter{Mirrors and Rooms}\label{ch:rooms}
\begin{chapterabstract}
The mirrors of the motions divide the space of four dimensions into equal rooms. A room is a tetrahedron with one corner of each kind, and a hole that looks at the four corners from the same distance, along four orthogonal directions. It has five doors, and every step through a door crosses one mirror, straight, along a motion of the tetrahedron. We learn to see this body and to walk from one room to the next. Then we state the third principle, i.e., that a place is a room. The mirrors never change the kind of a corner, and therefore the corners, the doors and the edges have the same names in the whole crystal.
\end{chapterabstract}

\section{In the middle of a room}\label{sec:roo:museum}
In a museum we can stay in a corner where several rooms meet, or in the middle of one of them. From the corner we see more things at the same time, but it is not a comfortable place. We are inside the walls, and a guard who asks in which room we are does not receive an answer. From the middle of a room the situation is simpler. We are in one room, we go to the next one through a door, and if the door is well made we cross the wall straight.

In Chapter~\ref{ch:kinds} we looked at the corners. They have a beautiful arithmetic, and it is natural to think that matter lives there. In physics the points of a crystal are where the atoms are. But the mirrors that generate our crystal pass exactly through the corners, all the twelve families of them, and whoever lives in a corner lives on twelve mirrors at the same time. He is his own image. In this chapter we do what the visitor of the museum does. We leave the corners and we go to the middle of the rooms.

The flat world of Section~\ref{sec:kin:plane} shows what we can expect. The mirrors of the triangle divide the plane into equilateral triangles. The segment between two neighbouring corners runs inside a wall. The segment between the centres of two neighbouring triangles crosses one wall, in the middle and at a right angle (Fig.~\ref{fig:roo:plane}).

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.12,line cap=round]
\newcommand{\floorT}{%
\foreach \j in {0,...,3}{\foreach \i in {0,...,3}{\pgfmathsetmacro{\xx}{\i+.5*mod(\j,2)}\pgfmathsetmacro{\yy}{.866*\j}
 \draw[gray!65,line width=.7pt] (\xx,\yy)--({\xx+1},\yy);}}
\foreach \j in {0,1,2}{\foreach \i in {0,...,4}{\pgfmathtruncatemacro{\m}{mod(\j,2)}\pgfmathsetmacro{\xx}{\i+.5*\m}\pgfmathsetmacro{\yy}{.866*\j}
 \pgfmathtruncatemacro{\l}{(\xx-.5>-.1)?1:0}\pgfmathtruncatemacro{\r}{(\xx+.5<4.6)?1:0}
 \ifnum\l=1\draw[gray!65,line width=.7pt] (\xx,\yy)--({\xx-.5},{\yy+.866});\fi
 \ifnum\r=1\draw[gray!65,line width=.7pt] (\xx,\yy)--({\xx+.5},{\yy+.866});\fi}}
\foreach \j in {0,...,3}{\foreach \i in {0,...,4}{\pgfmathtruncatemacro{\m}{mod(\j,2)}\pgfmathsetmacro{\xx}{\i+.5*\m}\pgfmathsetmacro{\yy}{.866*\j}
 \pgfmathtruncatemacro{\cc}{mod(\i-(\j-\m)/2+2*\j+30,3)}
 \ifnum\cc=0\shade[ball color=kA] (\xx,\yy) circle(.095);\fi
 \ifnum\cc=1\shade[ball color=kB] (\xx,\yy) circle(.095);\fi
 \ifnum\cc=2\shade[ball color=kC] (\xx,\yy) circle(.095);\fi}}}
\begin{scope}\floorT
\draw[->,>=Stealth,bookgold!85!black,line width=1.9pt] (.12,0)--(.88,0);
\draw[->,>=Stealth,bookgold!85!black,line width=1.9pt] (1.06,.104)--(1.44,.762);
\draw[->,>=Stealth,bookgold!85!black,line width=1.9pt] (1.62,.866)--(2.38,.866);
\draw[->,>=Stealth,bookgold!85!black,line width=1.9pt] (2.56,.97)--(2.94,1.628);
\node[font=\small] at (2.2,-.5) {from corner to corner};\end{scope}
\begin{scope}[xshift=5.25cm]
\fill[bookblue!10] (1,0)--(2,0)--(1.5,.866)--cycle;
\floorT
\foreach \a/\b/\c/\d in {.5/.289/1/.577,1/.577/1.5/.289,1.5/.289/2/.577,2/.577/2/1.155,2/1.155/2.5/1.443,2.5/1.443/2.5/2.021}{\draw[->,>=Stealth,bookblue,line width=1.5pt] (\a,\b)--(\c,\d);}
\foreach \a/\b in {.5/.289,1/.577,1.5/.289,2/.577,2/1.155,2.5/1.443,2.5/2.021}{\shade[ball color=gray!25] (\a,\b) circle(.07);}
\node[font=\small] at (2.2,-.5) {from room to room};\end{scope}
\end{tikzpicture}
\caption{Two ways to walk on the same floor. On the left, the steps go from corner to corner, and they run along the walls. On the right, they go from the middle of a room to the middle of the next one. Every step crosses exactly one mirror, in the middle of a door and at a right angle, and the two rooms are the image of each other. Each room has one corner of each of the three kinds.}\label{fig:roo:plane}
\end{figure}

\section{What a room looks like}\label{sec:roo:room}
\begin{definition}[rooms]\label{def:roo:rooms}
The \emph{rooms}\index{room} are the regions into which the mirrors $n\cdot x=k$, with $n\in\TT$ and $k\in\ZZ$, divide $\RR^4$, together with their boundary. The faces of dimension three of a room are its \emph{doors}\index{door}.
\end{definition}

It is not evident that these regions are equal, and that they are simple. In order to see one of them we climb from the dimensions that we know.

We take a square, and we cut one of its corners with the segment that joins the two neighbouring vertices. The piece that we obtain is a triangle with a right angle. From the vertex that was cut away two orthogonal unit vectors go to the other two vertices. We do the same with a cube. The knife passes through the three neighbours of a vertex, and the piece has one special vertex, with three orthogonal edges of length one, and in front of it an equilateral triangle. Now we take a cube of dimension four, and we cut one of its sixteen vertices in the same way. The piece has a special vertex with four orthogonal edges of length one. In front of it there is a face, that this time is a solid body, i.e., a regular tetrahedron with edges of length $\sqrt2$. This piece is our room. We cannot see the four orthogonal directions together, but we can draw the tetrahedron as we see it in space, and imagine that the special vertex is above it in the fourth direction, at the same distance from the four corners (Fig.~\ref{fig:roo:climb}).

\begin{figure}[ht]\centering
\begin{tikzpicture}[line join=round,line cap=round]
\begin{scope}[yshift=-.2cm]
\fill[bookblue!10] (0,0)--(1.7,0)--(0,1.7)--cycle;
\draw[gray!50] (1.7,0)--(1.7,1.7)--(0,1.7);
\draw[bookblue,line width=1.5pt] (1.7,0)--(0,1.7);\draw[gray!80,line width=1pt] (0,0)--(1.7,0) (0,0)--(0,1.7);
\draw[gray!80] (.17,0)--(.17,.17)--(0,.17);
\shade[ball color=kA] (1.7,0) circle(.11);\shade[ball color=kB] (0,1.7) circle(.11);\draw[thick,fill=white] (0,0) circle(.1);
\node[font=\small] at (.85,-.75) {two dimensions};
\end{scope}
\begin{scope}[xshift=3.7cm]
\coordinate (O) at (0,0);\coordinate (A) at (-.75,-.72);\coordinate (B) at (1.65,-.3);\coordinate (C) at (0,1.65);
\coordinate (AB) at (.9,-1.02);\coordinate (AC) at (-.75,.93);\coordinate (BC) at (1.65,1.35);\coordinate (ABC) at (.9,.63);
\draw[gray!45] (A)--(AB)--(B) (A)--(AC)--(C) (B)--(BC)--(C) (AB)--(ABC)--(AC) (ABC)--(BC);
\fill[bookblue!12] (A)--(B)--(C)--cycle;\draw[bookblue,line width=1.5pt] (A)--(B)--(C)--cycle;
\draw[gray!80,line width=1pt,dashed] (O)--(A) (O)--(B) (O)--(C);
\shade[ball color=kA] (A) circle(.11);\shade[ball color=kB] (B) circle(.11);\shade[ball color=kC] (C) circle(.11);\draw[thick,fill=white] (O) circle(.1);
\node[font=\small] at (.45,-1.55) {three dimensions};
\end{scope}
\begin{scope}[xshift=8.8cm,yshift=-.05cm]
\coordinate (H) at (0,2.45);\coordinate (a) at (-1.6,-.5);\coordinate (b) at (-.3,-1.1);\coordinate (c) at (1.6,-.35);\coordinate (d) at (.28,.35);
\fill[bookblue!12] (a)--(b)--(c)--(d)--cycle;
\draw[gray!80,line width=1pt] (H)--(a) (H)--(b) (H)--(c);\draw[gray!80,line width=1pt,dashed] (H)--(d);
\draw[bookblue,line width=1.5pt] (a)--(b)--(c)--cycle;\draw[bookblue,line width=1.2pt,dashed] (a)--(d) (b)--(d) (c)--(d);
\draw[->,>=Stealth,bookgold!85!black,line width=1.2pt] (0,2.28)--(0,.05) node[pos=.45,right=1pt,font=\small] {$\sigma$};
\shade[ball color=kA] (a) circle(.13);\shade[ball color=kB] (b) circle(.13);\shade[ball color=kC] (c) circle(.13);\shade[ball color=kD] (d) circle(.13);
\draw[thick,fill=white] (H) circle(.12);\node[right=3pt,font=\small] at (H) {hole};
\node[font=\small] at (0,-1.6) {four dimensions: a room};
\end{scope}
\end{tikzpicture}
\caption{A room is the cut vertex of a cube, one dimension above our space. In each drawing the white vertex sees the coloured ones along orthogonal edges of length one. In four dimensions the face in front of it is a regular tetrahedron. The white vertex is the hole, and the unit vector $\sigma$ goes from the hole towards the middle of the tetrahedron.}\label{fig:roo:climb}
\end{figure}

\begin{theorem}[the rooms]\label{thm:roo:rooms}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each room has five vertices, i.e., one hole $c$ and four corners $c+s_1,\dots,c+s_4$, where $s_1,\dots,s_4$ are orthonormal. The four corners are the vertices of a regular tetrahedron with edges of length $\sqrt2$.
\item The four corners are one of each kind.
\item For any two rooms there is one and only one element of the group $\Mir$ that carries the first to the second. In particular all the rooms are equal.
\item There are $48$ rooms for each corner of the crystal.
\end{enumerate}
\end{theorem}
\begin{proof}
We look at one room, and then we let the mirrors do the work. Let $c=e_1$, which is a hole because its norm is odd, and let $\Delta$ be the simplex with vertices
\begin{equation}\label{eq:roo:example} e_1\,;\qquad 0,\quad e_1+e_4,\quad e_1+e_2,\quad e_1+e_3 . \end{equation}
The four corners are the ones of \eqref{eq:kin:reps}, one of each kind, and their vectors from $e_1$ are $-e_1,e_4,e_2,e_3$, which are orthonormal. We claim that no mirror passes through the interior of $\Delta$. The motions $\pm e_a$ have on the five vertices the values $0$ and $1$, or $0$ and $-1$. For the motion $n=\frac12(1,\pm1,\pm1,\pm1)$ the value is $\frac12$ at $e_1$, $0$ at the origin and $\frac12(1\pm1)$, i.e., $0$ or $1$, at the other three. In all the cases the values on $\Delta$ are in an interval between two consecutive integers, and in the interior they are not integers. On the other hand the five faces of $\Delta$ are contained in the mirrors
\begin{equation}\label{eq:roo:walls} x_1=1,\qquad x_2=0,\qquad x_3=0,\qquad x_4=0,\qquad \tfrac12(x_1-x_2-x_3-x_4)=0 . \end{equation}
Hence $\Delta$ is a room.

Each reflection carries mirrors to mirrors, hence rooms to rooms. The room on the other side of a door of $\Delta$ is the image of $\Delta$ in the mirror of that door. If we continue through the doors we reach every room, because two generic points can be joined by a path that crosses one mirror at a time. Therefore every room is the image of $\Delta$ in a finite number of mirrors. The mirrors preserve the lengths, the kinds of the corners by Theorem~\ref{thm:kin:four}, and the set of the holes, because a reflection moves a point of $\Hur$ by an integer number of times $n$. Thus (i) and (ii) are true for every room.

For (iii) it remains to see that the element is unique, i.e., that an element of $\Mir$ that carries a room to itself is the identity. It preserves the kinds, and the room has only one corner of each kind. Hence it leaves the four corners in their places, and also the hole, which is the only other vertex. Five points that are not in a hyperplane determine the isometry.

(iv) The volume of $\Delta$ is $\frac1{4!}$, since its edges from the hole are orthonormal. By Theorem~\ref{thm:kin:corners} the elements of $\ZZ^4$ are two for each corner, and hence the volume for each corner is $2$. The number of the rooms is $2\cdot24=48$.
\end{proof}

The proof of (iii) is worth a second look. In general it requires some work to prove that a group generated by mirrors acts on its regions in only one way. Here the kinds do it in one line. A room is a body whose vertices have all different names, and nobody can turn it without being noticed.

A room contains one corner of each kind, thus the tetrahedron of the kinds, which in Section~\ref{sec:kin:tetra} was a tetrahedron of names, is now a real body. In four dimensions there are infinitely many copies of it, and every place of the space is inside one of them.

\section{Around a hole and around a corner}\label{sec:roo:around}
The sums of the motions have now two roles. One quarter of the points of $\Hur$ are corners, and the other three quarters are holes. A room contains one hole and four corners among its vertices, and no other point of $\Hur$. In this sense the rooms are spanned by the sums of the motions.

How many rooms meet around a hole? The corners around the hole $c$ are $c\pm f_1,\dots,c\pm f_4$, by \eqref{eq:kin:hole}. We obtain a room when we choose one end for each of the four axes, i.e., the vertices $c+\varepsilon_jf_j$ with four signs $\varepsilon_j=\pm1$. The rooms around a hole are then $2^4=16$, and they correspond to the orthants of the space seen from the hole. Together they form the body with the eight vertices $c\pm f_j$, which is the analogue of the octahedron in dimension four (Fig.~\ref{fig:roo:hole}). We should imagine a window with its horizontal bar and its vertical one, that divide it in four panes. In space three planes divide an octahedron in eight pieces. In dimension four the four mirrors through the hole divide the body in sixteen rooms.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line join=round,line cap=round]
\begin{scope}
\fill[bookblue!14] (0,0)--(1.4,0)--(0,1.4)--cycle;
\draw[bookblue,thick] (1.4,0)--(0,1.4)--(-1.4,0)--(0,-1.4)--cycle;\draw[gray!75] (-1.4,0)--(1.4,0) (0,-1.4)--(0,1.4);
\foreach \p/\q in {{(1.4,0)}/kA,{(-1.4,0)}/kA,{(0,1.4)}/kB,{(0,-1.4)}/kB}{\shade[ball color=\q] \p circle(.11);}
\draw[thick,fill=white] (0,0) circle(.09);\node[font=\small] at (0,-2.15) {4 rooms};
\end{scope}
\begin{scope}[xshift=4cm]
\coordinate (x) at (1.45,-.22);\coordinate (X) at (-1.45,.22);\coordinate (y) at (.62,.42);\coordinate (Y) at (-.62,-.42);\coordinate (z) at (0,1.5);\coordinate (Z) at (0,-1.5);
\fill[bookblue!14] (0,0)--(x)--(z)--cycle;\fill[bookblue!20] (0,0)--(Y)--(x)--cycle;\fill[bookblue!10] (Y)--(x)--(z)--cycle;
\draw[gray!75] (x)--(X) (y)--(Y) (z)--(Z);
\draw[bookblue,thick] (z)--(x)--(Z)--(X)--(z)--(Y)--(Z) (X)--(Y)--(x);\draw[bookblue,dashed] (X)--(y)--(x) (z)--(y)--(Z);
\foreach \p/\q in {x/kA,X/kA,y/kB,Y/kB,z/kC,Z/kC}{\shade[ball color=\q] (\p) circle(.11);}
\draw[thick,fill=white] (0,0) circle(.09);\node[font=\small] at (0,-2.15) {8 rooms};
\end{scope}
\begin{scope}[xshift=8.15cm]
\foreach \k in {0,...,7}{\coordinate (v\k) at ({22.5+45*\k}:1.62);}
\fill[bookblue!14] (v0)--(v1)--(v2)--(v3)--cycle;
\foreach \a/\b in {0/1,0/2,0/3,0/5,0/6,0/7,1/2,1/3,1/4,1/6,1/7,2/3,2/4,2/5,2/7,3/4,3/5,3/6,4/5,4/6,4/7,5/6,5/7,6/7}{\draw[bookblue!45,line width=.5pt] (v\a)--(v\b);}
\foreach \a/\b in {0/1,0/2,0/3,1/2,1/3,2/3}{\draw[bookblue,line width=1.3pt] (v\a)--(v\b);}
\foreach \a in {0,1,2,3}{\draw[bookgold!85!black,line width=1.3pt] (0,0)--(v\a);}
\foreach \a/\q in {0/kA,4/kA,1/kB,5/kB,2/kC,6/kC,3/kD,7/kD}{\shade[ball color=\q] (v\a) circle(.12);}
\draw[thick,fill=white] (0,0) circle(.1);\node[font=\small] at (0,-2.15) {16 rooms};
\end{scope}
\end{tikzpicture}
\caption{The rooms around a hole, in dimension two, three and four. The two ends of each axis have the same kind. To choose a room means to choose one end of each axis, and one of the choices is marked. The drawing on the right is a projection, where the eight corners around the hole are on an octagon. The golden lines are the vectors $s_1,\dots,s_4$ of the marked room, which in the space are orthogonal.}\label{fig:roo:hole}
\end{figure}

There are three holes for each corner, and $3\cdot16=48$ gives again the number of Theorem~\ref{thm:roo:rooms}. Around a corner the rooms are many more. Since each room has four corners, the rooms that have a given corner as a vertex are $4\cdot48=192$. A corner is a crowded place.

\section{Five doors}\label{sec:roo:doors}
The five vertices of a room have five faces in front of them. We call \emph{door $i$} the door opposite to the corner $c+s_i$, with $i=1,\dots,4$, and \emph{fifth door}\index{fifth door} the one opposite to the hole. The door $i$ contains the hole and the three other corners. The fifth door contains the four corners, i.e., it is the regular tetrahedron. We set
\begin{equation}\label{eq:roo:sigma} \sigma=\tfrac12(s_1+s_2+s_3+s_4) . \end{equation}
It is a unit vector, and it goes from the hole to the middle of the fifth door.

\begin{proposition}[the doors]\label{prop:roo:doors}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The unit vectors orthogonal to the doors, that point outside, are
\begin{equation}\label{eq:roo:normals} n_i=-s_i\quad(i=1,\dots,4),\qquad n_0=\sigma , \end{equation}
and they are motions of the tetrahedron.
\item The fifth door is twice as large as each of the others. If we give to the doors the weights\index{weight of a door} $w_0=2$ and $w_1=\dots=w_4=1$, then
\begin{equation}\label{eq:roo:balance} \sum_{d}w_d\,n_d=0 . \end{equation}
\item The point
\begin{equation}\label{eq:roo:centre} \frac16\Bigl(2c+\sum_{i=1}^4(c+s_i)\Bigr)=c+\tfrac13\sigma \end{equation}
is at the distance $\frac16$ from all the five doors. We call it the \emph{centre}\index{centre of a room} of the room.
\item The room behind a door is the image of the room in the mirror of that door. The step from the centre of a room to the centre of the next one is $\frac13n$, where $n$ is the vector \eqref{eq:roo:normals} of the door. It crosses one mirror, along its normal, and no other one.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The door $i$ is the part of the boundary where the coordinate along $s_i$, measured from the hole, is zero, and the room is on the side where it is positive. The fifth door is where the sum of the four coordinates is one, i.e., where $\sigma\cdot(x-c)=\frac12$. The doors are on mirrors, thus their unit normals are motions. (ii) The door $i$ is the cut vertex of a cube of space, with volume $\frac16$. The fifth door is a regular tetrahedron with edge $\sqrt2$, which is what remains of a unit cube when we cut four vertices, with volume $1-\frac46=\frac13$. The sum \eqref{eq:roo:balance} is $2\sigma-\sum s_i=0$.

(iii) The coordinate of $c+\frac13\sigma$ along each $s_i$ is $\frac16$. Along $\sigma$ it is $\frac13$, and the fifth door is at $\frac12$. (iv) The first statement is in the proof of Theorem~\ref{thm:roo:rooms}. The image of the centre is the centre of the image, and it is on the other side at the same distance, so that the step is $2\cdot\frac16\,n$. The segment is in the first room before the door and in the second one after it.
\end{proof}

The equation \eqref{eq:roo:balance} is an equilibrium. If a gas fills the room, it pushes each door with a force proportional to its size, and the room does not move, whatever its form is. The weights are then not a decoration that we add. They are the sizes of the doors, and they are determined by \eqref{eq:roo:balance} up to a common factor, because four of the five normals are independent. They will appear in the law of motion of Chapter~\ref{ch:law}.

The fourth part closes a circle. We began with the motions of a tetrahedron, which are the steps from the origin to its $24$ nearest sums. Now the steps from a room to the next one are again motions of the tetrahedron, reduced by a factor three. In a given room only five of the $24$ motions are possible, one for each door. In another room the five can be different, and in the whole crystal all the $24$ appear.

\begin{example}\label{ex:roo:steps}
The room \eqref{eq:roo:example} has the centre $\frac16(5,1,1,1)$. The five steps are
\[ \tfrac13e_1,\qquad-\tfrac13e_4,\qquad-\tfrac13e_2,\qquad-\tfrac13e_3,\qquad\tfrac16(-1,1,1,1) , \]
where the first four go through the doors opposite to the corners $0$, $e_1+e_4$, $e_1+e_2$ and $e_1+e_3$, and the last one through the fifth door. Twice the last one cancels the sum of the others.
\end{example}

When we go through a door the five vectors of the room change. Since we shall do it many times, we write the rule. Let $s_1,\dots,s_4$ be always ordered by the kind of the corner, i.e., they go to the corners of the kinds $0,1,\omega,\omega^2$, in this order. When we use the kinds as indices, $\chi_j(i)$ is then the value of the wave $\chi_j$ on the $i$-th kind.

\begin{proposition}[through a door]\label{prop:roo:through}
Behind the door $i$ the vector $s_i$ becomes $-s_i$, and the other three do not change. Behind the fifth door every $s_i$ becomes $s_i-\sigma$, and $\sigma$ becomes $-\sigma$.
\end{proposition}
\begin{proof}
The new room is the image of the old one, and the mirror keeps the kinds, hence the order. The reflection acts on the vectors as $v\mapsto v-2(v\cdot n)n$. For $n=-s_i$ this is the first statement. For $n=\sigma$ we have $s_i\cdot\sigma=\frac12$ and $\sigma\cdot\sigma=1$.
\end{proof}

Through the door $i$ we go around the hole, which remains the same, and the corner of the kind $i$ is replaced by the opposite one. Through the fifth door we keep the four corners, and we pass to the hole on the other side of the tetrahedron. A long walk is made of these two movements.

\section{The third principle}\label{sec:roo:principle}
The second principle told us that the sums of the motions form a crystal and that they are places. It gave the skeleton of the space. It did not say where in this skeleton something can live. We have found marked points of two types, the corners and the holes, and the regions between the mirrors. We must now choose.

\begin{principle}{3}{A place is a room}
Matter lives in the rooms, i.e., in the regions between the mirrors of the motions. Each room carries one copy of the same space of states, and matter can go from a room to another one only through a door.
\end{principle}

In the second principle the word \emph{place} was used for the sums of the motions. From now on a place where matter can be is a room, and the sums are the marked points of the crystal, i.e., the corners and the holes. The space of the states of a room, which is the same everywhere, will be described in the next chapters. We do not derive this principle from the first two. What we can do is to say why it is natural, and to show, later in the book, what happens if we take the other choice.

The first reason is that a room is the only place that is not special. A corner is on twelve mirrors, and a hole is on four of them. A mirror has two sides, and we can say that something is on one side or on the other only if it is not on the mirror. In Chapter~\ref{ch:time} time will be a direction orthogonal to a mirror, the two sides will be the past and the future, and the probabilities will be positive for every mirror, with no exception. That nobody lives on the mirrors will be essential for it.

The second reason is the straight step. From room to room each step crosses one mirror along its normal. From corner to corner the steps are the vectors $\pm e_a\pm e_b$. They run inside some of the mirrors, and they meet others at an angle.

The third reason can be seen only at the end. If matter lives on the corners, the crystal must choose between a light that has the same speed in all the directions and three families that are different and mix. In Chapter~\ref{ch:light} we shall tell this road and prove that it fails. In the rooms the two things are possible together. A reader who prefers the corners is then invited to try them, and to meet us again in that chapter.

There is also a price, and we do not hide it. The rooms are $48$ for each corner, thus the crystal of the rooms has many more states than the one of the corners. Almost all of them will be heavy. The rooms are not an economic solution, but a simple one.

\section{Going around}\label{sec:roo:loops}
If we go out of a room through a door, then through a second one, and we continue, when do we come back? The shortest closed walks tell how the rooms are glued. Later they will be the places where a force has an energy, exactly as the small squares of a net.

Two doors of a room meet in a triangle, whose vertices are the three vertices of the room that are in both of them. A walk around this triangle crosses only mirrors that contain it.

\begin{proposition}[the two loops]\label{prop:roo:loops}
A room has ten triangles. Six of them contain the hole, and around each of them there are four rooms. The other four have three corners as vertices, and around each of them there are six rooms.\index{loops of rooms}
\end{proposition}
\begin{proof}
A triangle is determined by the two doors that contain it. If the doors are $i$ and $j$, opposite to two corners, the triangle contains the hole. The normals $-s_i$ and $-s_j$ are orthogonal, the angle of the room at the triangle is $90^\circ$, and four equal angles make a complete turn. If one of the doors is the fifth one, the triangle does not contain the hole. The normals $\sigma$ and $-s_i$ have the scalar product $-\frac12$, hence the angle of the room is $60^\circ$, and six rooms make a complete turn. All the rooms around the triangle have the same angle, because each of them is the image of the previous one in a mirror that contains the triangle.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round]
\begin{scope}
\fill[bookblue!12] (0,0)--(0:1.75) arc(0:90:1.75)--cycle;
\foreach \a in {0,90,180,270}{\draw[gray!75,line width=1pt] (0,0)--(\a:1.75);}
\foreach \a in {45,135,225,315}{\draw[->,>=Stealth,bookblue,line width=1.3pt] (\a:1.1)--({\a+90}:1.1);}
\foreach \a in {45,135,225,315}{\shade[ball color=gray!25] (\a:1.1) circle(.1);}
\draw[thick,fill=white] (0,0) circle(.09);
\node[font=\small,right] at (0:1.75) {door $i$};\node[font=\small,above] at (90:1.75) {door $j$};
\node[font=\small,align=center] at (0,-2.35) {four rooms,\\the triangle has the hole};
\end{scope}
\begin{scope}[xshift=6.3cm]
\fill[bookblue!12] (0,0)--(0:1.75) arc(0:60:1.75)--cycle;
\foreach \a in {0,60,...,300}{\draw[gray!75,line width=1pt] (0,0)--(\a:1.75);}
\foreach \a in {30,90,...,330}{\draw[->,>=Stealth,bookblue,line width=1.3pt] (\a:1.2)--({\a+60}:1.2);}
\foreach \a in {30,90,...,330}{\shade[ball color=gray!25] (\a:1.2) circle(.1);}
\fill[bookgold] (0,0) circle(.09);
\node[font=\small,right] at (0:1.75) {door $i$};\node[font=\small,above right] at (60:1.7) {fifth door};
\node[font=\small,align=center] at (0,-2.35) {six rooms,\\the triangle has three corners};
\end{scope}
\end{tikzpicture}
\caption{Two closed walks, seen in the plane orthogonal to a triangle, which appears as the point in the middle. On the left, we alternate two doors opposite to two corners. On the right, we alternate the fifth door with another one. Each step crosses a mirror at a right angle.}\label{fig:roo:loops}
\end{figure}

In the first case we change a corner, then another one, then we put back the first one and the second one, and we have never left the hole. In the second case we visit three holes, that look at the same triangle from three sides. For each corner of the crystal there are $120$ doors, $72$ loops of four rooms and $32$ loops of six rooms. The count is in Appendix~\ref{app:lattice}, and we shall use it for the strength of the forces.

\section{The mirrors and the other motions}\label{sec:roo:group}
Now we can compare the group $\Mir$ of the mirrors with the group of all the motions of the crystal, i.e., of the isometries that carry mirrors to mirrors.

\begin{theorem}[the two groups]\label{thm:roo:groups}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The translations of $\Mir$ are the vectors of $\Lap=2\Hur$. The translations of the crystal are the vectors of $\La$, i.e., the corners.
\item The elements of $\Mir$ that leave the origin in its place are $192$, and $96$ of them are rotations. They are the maps
\begin{equation}\label{eq:roo:96} x\longmapsto l\,x\,r^{-1},\qquad l,r\in\TT,\quad [l]\,[r]=1 , \end{equation}
where $[l]\in\FF$ is the class of $l$. Here $(l,r)$ and $(-l,-r)$ are the same map.
\item The motions of the crystal that leave the origin in its place are $1152$, and $576$ of them are rotations.
\item A motion of the crystal is in $\Mir$ if and only if it does not change any kind. All the $24$ permutations of the kinds are obtained, and the quotient of the two groups is the group $S_4$ of the permutations.
\end{enumerate}
\end{theorem}

The proof is in Appendix~\ref{app:lattice}, and it uses only the rooms. The second statement explains the number $192$, which we have already met. The rooms around the origin are $192$, and $\Mir$ has one element for each of them, by Theorem~\ref{thm:roo:rooms}(iii). For the fourth one, the idea is that a room can be put on another room in $24$ ways, i.e., the permutations of its corners. The mirrors choose the only way in which the names are respected.

The $96$ rotations \eqref{eq:roo:96} will be the guardians of the laws of physics when the kinds become different. They are few if we compare them with the infinitely many rotations of the space, but they contain something precious. Both $l$ and $r$ take all the $24$ values, and if we choose $r=1$ there remain for $l$ the eight elements of $Q_8$, which turn a vector on the left without touching its right side. In Chapter~\ref{ch:light} we shall see that the two facts together are enough to keep the light round.

\section{The names of the edges}\label{sec:roo:edges}
A room has ten edges. Four of them go from the hole to the corners, and they have length one. The other six are the edges of the tetrahedron, with length $\sqrt2$. An edge of the tetrahedron joins the corners of two different kinds $i$ and $j$, and we call it $ij$. In Chapter~\ref{ch:family} the internal properties of matter, i.e., the charges, will be functions on these six edges. But the edges of a room are not the ones of the next room. If something is written on an edge, how do we carry it through a door? Do we need a new agreement for each door?

\begin{theorem}[the names are global]\label{thm:roo:names}\index{names of the edges}
Each room has exactly one edge for each of the six names. The mirror of a door carries each edge of a room to the edge with the same name of the next room. Two rooms with the fifth door in common have the same six edges, and two rooms with the door $i$ in common have three common edges, i.e., the ones that do not contain $i$. If we carry an edge along any closed walk through the rooms, by means of the names, it comes back to itself.
\end{theorem}
\begin{proof}
A room has one corner of each kind, and this gives the first statement. The mirrors do not change the kinds, and this gives the second one. The third one is a list of the edges that are contained in a door. For the last statement, the edge $ij$ of a room goes to the edge $ij$ of the next one at each step, thus also at the end of the walk.
\end{proof}

It is an almost trivial proof, but the statement is not empty. If we walk on the surface of the earth with an arrow, and we take care not to turn it, after a closed walk we can find it turned. This is how the curvature is discovered. For the names of the edges there is no such effect. The crystal has a common language, and two rooms, near or far, agree on what is the edge $1\omega$. When we introduce the forces, we shall allow each room to speak its own dialect, and the state without forces will be the one where the dialects can be reduced to the common language. If the crystal is finite and closed on itself, we ask that its periods are in $\Lap$, because the other translations would change the names.

\subsection*{The three axes of a room}
The three waves of Theorem~\ref{thm:kin:waves} have the values $\pm1$ on the four kinds. In a room each kind is a corner, i.e., a vector $s_i$, and we can form with the waves three vectors,
\begin{equation}\label{eq:roo:u} u_j=\tfrac12\sum_{i=1}^4\chi_j(i)\,s_i\qquad(j=1,2,3),\qquad\sigma=\tfrac12\sum_{i=1}^4s_i . \end{equation}
The vector $\sigma$ belongs in the same way to the constant wave.

\begin{proposition}[the axes and the edges]\label{prop:roo:axes}\index{axes of a room}
The four vectors $\sigma,u_1,u_2,u_3$ are orthonormal. The middle of the edge $ij$, seen from the hole, is $\frac12(\sigma\pm u_a)$, where $\chi_a$ is the wave that has the same value on the kinds $i$ and $j$, and the sign is this value. Opposite edges have the same axis and opposite signs, and the six middles are the vertices of a regular octahedron. Behind the door $i$ the vector $u_j$ becomes $u_j-\chi_j(i)s_i$, and behind the fifth door it does not change.
\end{proposition}
\begin{proof}
The rows of the table \eqref{eq:kin:values}, with the row of the constant wave, are four orthogonal vectors of length two, hence \eqref{eq:roo:u} is an orthogonal change of basis, and its inverse is $s_i=\frac12\bigl(\sigma+\sum_j\chi_j(i)u_j\bigr)$. The middle of the edge is
\[ \tfrac12(s_i+s_j)=\tfrac12\sigma+\tfrac14\sum_a\bigl(\chi_a(i)+\chi_a(j)\bigr)u_a . \]
Each wave divides the kinds in two pairs, and the kinds $i,j$ are in the same pair for one wave only. For this wave the coefficient is $\pm\frac12$, for the other two it is zero. On the opposite edge the same wave has the opposite value, because the sum of its values is zero. The rule for the doors follows from Proposition~\ref{prop:roo:through}. For the fifth one, each $s_i$ changes by the same vector, and $\sum_i\chi_j(i)=0$.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[line join=round,line cap=round,scale=1.0]
\tikzset{pa/.style={bookblue,line width=1.8pt},pb/.style={bookblue,line width=1.8pt,dash pattern=on 5pt off 4pt},pc/.style={bookblue,line width=2.2pt,dash pattern=on 0pt off 4pt}}
\coordinate (a) at (1.561,1.234);\coordinate (b) at (0.458,-1.560);\coordinate (c) at (-0.458,-0.637);\coordinate (d) at (-1.561,0.963);\coordinate (h) at (-.6,2.9);
\foreach \p in {a,b,c,d}{\draw[gray!55] (h)--(\p);}
\draw[pa] (a)--(b) (c)--(d);\draw[pb] (a)--(c) (b)--(d);\draw[pc] (a)--(d) (b)--(c);
\shade[ball color=kA] (a) circle(.14);\shade[ball color=kB] (b) circle(.14);\shade[ball color=kC] (c) circle(.14);\shade[ball color=kD] (d) circle(.14);
\draw[thick,fill=white] (h) circle(.12);\node[right=3pt,font=\small] at (h) {hole};
\node[font=\small,right=4pt] at (a) {$0$};\node[font=\small,below=4pt] at (b) {$1$};\node[font=\small,below left=2pt] at (c) {$\omega$};\node[font=\small,left=4pt] at (d) {$\omega^2$};
\node[font=\small] at (0,-2.55) {six edges, three pairs};
\begin{scope}[xshift=6.3cm]
\draw[gray!55,very thin] (a)--(b)--(c)--(d)--(a)--(c) (b)--(d);
\coordinate (m1) at (1.009,-.163);\coordinate (M1) at (-1.009,.163);\coordinate (m2) at (.551,.298);\coordinate (M2) at (-.551,-.298);\coordinate (m3) at (0,1.099);\coordinate (M3) at (0,-1.099);
\foreach \p in {m1,M1}{\foreach \q in {m2,M2,m3,M3}{\draw[bookgold!80!black,thin] (\p)--(\q);}}
\foreach \p in {m2,M2}{\foreach \q in {m3,M3}{\draw[bookgold!80!black,thin] (\p)--(\q);}}
\draw[pa] (M1)--(m1);\draw[->,>=Stealth,bookblue,line width=1.2pt] (m1)--(1.85,-.299) node[right,black,font=\small] {$u_1$};
\draw[pb] (M2)--(m2);\draw[->,>=Stealth,bookblue,line width=1.2pt] (m2)--(1.15,.622) node[right=1pt,black,font=\small] {$u_3$};
\draw[pc] (M3)--(m3);\draw[->,>=Stealth,bookblue,line width=1.2pt] (m3)--(0,1.95) node[above,black,font=\small] {$u_2$};
\foreach \p in {m1,m2,m3}{\fill[bookblue] (\p) circle(.1);}
\foreach \p in {M1,M2,M3}{\draw[bookblue,line width=1.2pt,fill=white] (\p) circle(.1);}
\node[font=\small] at (0,-2.55) {the middles of the edges, on three axes};
\end{scope}
\end{tikzpicture}
\caption{Left: the edges of a room, in the space of the three directions $u_1,u_2,u_3$. Opposite edges have the same style, and the hole is outside of this space, along $\sigma$. Right: the middles of the six edges are the vertices of an octahedron (gold). The full circles are the middles where the wave of the axis is $+1$, the empty ones those where it is $-1$.}\label{fig:roo:axes}
\end{figure}

A room has then two natural descriptions. The first one uses the four corners $s_1,\dots,s_4$, i.e., the kinds. The second one uses the four waves $\sigma,u_1,u_2,u_3$, i.e., one direction towards the hole and three axes in the space of the tetrahedron. The passage from one to the other is a small Fourier transform, and in this case it is a rotation of the room. It is rare that a transformation between things and waves can be made with the hands.

On these three axes there will be much traffic. The three families of matter will be the three vectors $u_1,u_2,u_3$ (Chapter~\ref{ch:families}), and the three colours of the quarks will be three functions on the ends of the same axes (Chapter~\ref{ch:family}). For now we have only a room with its furniture. In the next chapter somebody comes to live in it, and we must say how he moves.

\begin{status}
\emph{Proved.} The mirrors divide the space into equal rooms. Each room is a simplex with one hole and four corners, one of each kind, that see the hole along orthogonal directions. The doors are orthogonal to motions of the tetrahedron, their weights $2;1,1,1,1$ are their sizes, and a step from centre to centre is $\frac13n$ and crosses one mirror straight. The shortest loops have four or six rooms. The mirrors generate exactly the motions of the crystal that respect the kinds, with $96$ rotations around a corner. The names of the six edges are the same in the whole crystal.

\emph{Assumed.} The third principle, i.e., that matter lives in the rooms and passes through the doors, with one copy of the same space of states in each room. The corners are another possible choice, which is discussed in Chapter~\ref{ch:light}.

\emph{Open.} A reason for the third principle that does not look at its consequences.
\end{status}

\section*{Notes and sources}\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The theory of the groups generated by mirrors is classical, and a standard reference is Humphreys \cite{Humphreys1990}. In that language $\Mir$ is the affine group of type $D_4$, the rooms are its alcoves, and the group of all the motions around a corner is the one of type $F_4$. The general theorems of the theory imply most of Theorems~\ref{thm:roo:rooms} and \ref{thm:roo:groups}. We preferred a direct proof, because here the four kinds make it short. The body made of the $16$ rooms around a hole is the cross-polytope of dimension four, or $16$-cell, and the bodies around the holes fill the space without leaving gaps. This is one of the regular honeycombs described by Coxeter \cite{Coxeter1973}. The lattice of the corners and its holes are in Conway and Sloane \cite{Conway1999}.

The idea of putting a fermion in the regions between the mirrors is due to Cox \cite{Cox2026}. He puts one spinor in each chamber of the larger group of type $F_4$, where each of our rooms is divided in $24$ parts, and in a remark he considers also the $48$ chambers for each corner that we use here, with the same five weights. He showed the importance of crossing the mirrors straight, which we take as the second reason for the third principle.
\chapter{Turn by the Step, and Add}\label{ch:law}
\begin{chapterabstract}
Matter lives in the rooms and goes from one room to the next through a door. The step that it makes is a motion of the tetrahedron, and we ask what happens if matter is turned by the step that it makes and if all that arrives in a room is added. The answer is one equation. Seen from far away it is the equation of Weyl for each hand, and the equation of Dirac for the two hands together. We see which parts of the law are forced and by what, why only the spin one half gives a law of the first order, what a force does to the spin, and why a law that contains only the turn would give too many particles.
\end{chapterabstract}

\section{A ball on a table}\label{sec:law:ball}
Put a ball on a table and roll it without slipping. When the ball moves it turns, and the turn is decided by the road. If we roll it to the right, then away from us, then to the left and back towards us, it returns to the point from which it started, but it does not show us the same face. The place of the ball remembers only the sum of the steps. The orientation remembers also their order.

In the preceding chapters we have built a world where a similar thing can happen in the most natural way. The crystal is made of the sums of the motions of a tetrahedron, its mirrors are orthogonal to these motions, and between the mirrors there are the rooms. When something goes from a room to the next one, it crosses one mirror along its normal $n$, and $n$ is one of the $24$ elements of $\TT$. The ball needs a rule that associates a turn to each step. Here the rule is not needed, because \emph{the step is already a turn}. It is enough to take the sentence seriously: matter is turned by the step that it makes.

The second half of the rule is the one of Chapter~\ref{ch:states}. States can be added. Something that is in a room now can have arrived through any of the five doors, and quantum mechanics does not choose among the possibilities but takes their sum. Turn by the step, and add. This chapter explores how much physics is contained in these six words, and it tries to be exact about the few things that they do not contain.

\section{What is turned}\label{sec:law:spinor}
We need an object that can be turned by a unit quaternion. The simplest one is a vector $\varphi\in\CC^2$, on which the quaternions act by
\begin{equation}\label{eq:law:rep} 1\mapsto\begin{pmatrix}1&0\\0&1\end{pmatrix},\qquad (i,j,k)\mapsto-\sqrt{-1}\,(\sigma_1,\sigma_2,\sigma_3), \end{equation}
where $\sigma_1,\sigma_2,\sigma_3$ are the matrices of Pauli,\index{Pauli matrices} that have nothing to do with the vector $\sigma$ of a room. In the formulas with waves, as $e^{ip\cdot x}$, the letter $i$ is the imaginary unit $\sqrt{-1}$. This is the state of the electron of Chapter~\ref{ch:states}. But a rotation of $\RR^4$ has two halves, i.e., it is $x\mapsto l\,x\,r^{-1}$ with two unit quaternions $l$ and $r$, and an object that feels only one of the two halves cannot be reflected in a mirror, because every mirror exchanges them. We saw in Chapter~\ref{ch:rooms} that the crystal is made by its mirrors. We therefore take one vector for each half,
\begin{equation}\label{eq:law:pair} \psi=\begin{pmatrix}\psi_+\\\psi_-\end{pmatrix}\in\CC^2\oplus\CC^2,\qquad \psi_+\mapsto l\,\psi_+,\quad\psi_-\mapsto r\,\psi_-, \end{equation}
and we call $\psi$ a \emph{spinor}\index{spinor} and its two halves the two \emph{hands}.\index{hand} The number that distinguishes them is $\gamma_5=\diag(1,1,-1,-1)$. How can a step $n$ act on such a pair? If $\psi_-$ feels $r$, then $n\psi_-$ feels $l$ when $n$ is moved to $lnr^{-1}$. Hence a step turns one hand into the other one, and this is the only thing that it can do without breaking the symmetry between the two halves. For a vector $v\in\RR^4=\HH$ we write
\begin{equation}\label{eq:law:gamma} \g v=\begin{pmatrix}0&v\\\bar v&0\end{pmatrix}=\sum_{\mu}v_\mu\gamma_\mu . \end{equation}
These are the matrices of Dirac,\index{Dirac matrices} and in this book they are nothing else but the turn associated to a step. They are Hermitian if $v$ is real.

\begin{lemma}\label{lem:law:clifford}
For $v,v'\in\RR^4$ we have $\g v\,\g{v'}+\g{v'}\,\g v=2\,v\cdot v'$ and $\g v\,\gamma_5=-\gamma_5\,\g v$. If $\theta$ is the reflection in the unit vector $m$, and $S_m=\gamma_5\,\g m$, then
\begin{equation}\label{eq:law:mirror} S_m\,\g v\,S_m^{-1}=\g{(\theta v)},\qquad S_m\gamma_5S_m^{-1}=-\gamma_5 . \end{equation}
\end{lemma}
\begin{proof}
The product $\g v\,\g{v'}$ has the blocks $v\bar v'$ and $\bar vv'$, and $v\bar v'+v'\bar v=2\,v\cdot v'$. The second statement is evident from the form of the matrices. If $v$ is orthogonal to $m$, then $\g m$ anticommutes with $\g v$ and $S_m$ commutes with it. If $v=m$, then $S_m$ anticommutes with $\g m$, because $\gamma_5$ does. This is the first formula, and the last one holds because $\g m$ anticommutes with $\gamma_5$.
\end{proof}

The last formula says that \emph{a single mirror exchanges the two hands}, and that two mirrors, i.e., a rotation, leave them in their place. We shall have to remember it in Chapters~\ref{ch:families} and~\ref{ch:action}, where the two hands are treated differently.

\begin{figure}[t]\centering
\begin{tikzpicture}[line cap=round,line join=round,scale=1.12]
\foreach \y in {0,1,2}{\foreach \x in {0,1,2,3}{
 \draw[black!22,line width=.5pt] ($(\x,0)+\y*(0.5,0.866)$)--++(1,0);
 \ifnum\y<2 \draw[black!22,line width=.5pt] ($(\x,0)+\y*(0.5,0.866)$)--++(.5,.866) ($(\x,0)+\y*(0.5,0.866)+(1,0)$)--++(-.5,.866);\fi}}
\coordinate (a) at (.5,.289);\coordinate (b) at (1,.577);\coordinate (c) at (1.5,.289);\coordinate (d) at (2,.577);\coordinate (e) at (2,1.155);\coordinate (f) at (2.5,1.443);
\foreach \p/\q in {a/b,b/c,c/d,d/e,e/f}\draw[->,>=Stealth,bookblue,line width=1.1pt,shorten >=5pt,shorten <=5pt] (\p)--(\q);
\foreach \p/\t in {a/90,b/30,c/90,d/30,e/90,f/30}{\shade[ball color=bookgold!55] (\p) circle(.15);\draw[line width=.9pt] (\p)--++(\t:.15);}
\node[font=\small] at (2.4,-.5) {the place is the sum, the turn is the product};
\begin{scope}[xshift=7.3cm,yshift=1.2cm]
\coordinate (O) at (0,0);
\draw[->,>=Stealth,line width=2.2pt,bookgold] (O)--(0,-2.2);
\node[font=\small,right] at (.05,-1.75) {$2\,n_0$};
\draw[->,>=Stealth,line width=1.2pt,kA] (O)--(-1.25,.55) node[left,font=\small,black]{$n_1$};
\draw[->,>=Stealth,line width=1.2pt,kB] (O)--(-.42,.98) node[above,font=\small,black]{$n_2$};
\draw[->,>=Stealth,line width=1.2pt,kC] (O)--(.48,.62) node[above,font=\small,black]{$n_3$};
\draw[->,>=Stealth,line width=1.2pt,kD] (O)--(1.2,.05) node[right,font=\small,black]{$n_4$};
\shade[ball color=bookgold!55] (O) circle(.16);
\node[font=\small] at (0,-2.5) {five doors in balance};
\end{scope}
\end{tikzpicture}
\caption{Left: the idea in the plane, where the rooms are triangles. Matter goes from the middle of a room to the middle of the next one, each step crosses one mirror along its normal, and the state is turned by the step. Right: the outgoing normals of the five doors of a true room, projected from dimension four. The fifth door is opposite to the hole and it has weight two. The four doors in front of the corners pull with weight one, and their sum exactly balances the fifth.}\label{fig:law:ball}
\end{figure}

\section{The law in the rooms}\label{sec:law:law}
\subsection{Three requests} Let a field $\psi$ give a spinor $\psi_x$ for each room $x$. We look for a linear law that connects a room with itself and with its five neighbours,
\begin{equation}\label{eq:law:gen} (D\psi)_x=M\,\psi_x-\sum_{d}X_d\,\psi_y=0 , \end{equation}
where the sum is over the doors $d$ of $x$ and $y$ is the room behind the door. As in Prop.~\ref{prop:roo:doors}, the normal $n_d$ points out of the room $x$, the normals of the four doors in front of the corners are $n_i=-s_i$, where $s_1,\dots,s_4$ are the orthonormal vectors from the hole to the corners, and the normal of the fifth door is $n_0=\frac12\sum_is_i$. A priori the law contains many free numbers, i.e., the sixteen elements of each matrix. We make three requests, and we look at each of them separately, since we want to know what each one gives.
\begin{enumerate}[label=(\alph*)]
\item \emph{Only the step counts.} The number $M$ is the same in all the rooms, because where there is no step there is no turn. The matrix of a step is $X_d=w_d\,X(n_d)$, where $w_d>0$ depends only on the type of the door, i.e., on the one of the five doors that it is, and $X(n)$ depends only on the motion $n\in\TT$. The mirrors respect it, i.e., $X(\theta n)=S_mX(n)S_m^{-1}$ if $\theta$ is the reflection in a motion $m$.
\item \emph{Rest is possible.} If the state is the same spinor in all the rooms, for any spinor, the law is satisfied.
\item \emph{What arrives has been turned by the step.} The states that arrive through a door with normal $n$ have $\psi_+=n\,\psi_-$, i.e., one hand is the other one, turned by the step.
\end{enumerate}

\begin{lemma}[two matrices for a step]\label{lem:law:two}
The request (a) holds if and only if there are two complex numbers $\alpha,\beta$, the same for all the steps, with
\begin{equation}\label{eq:law:ab} X(n)=\alpha+\beta\,\g n . \end{equation}
\end{lemma}
\begin{proof}
The matrices \eqref{eq:law:ab} have the property, by Lemma~\ref{lem:law:clifford}. Conversely let $n\in\TT$. The three motions $m_1=ni$, $m_2=nj$, $m_3=nk$ are orthogonal to $n$ and to each other, hence the reflections in them fix $n$ and $X(n)$ commutes with $S_1,S_2,S_3$, where $S_a=\gamma_5\,\g{m_a}$. These matrices anticommute with each other and their squares are $-1$. Their product $S_1S_2S_3$ is, up to the sign, $\g n$, because the product of the four matrices $\g{m_1},\g{m_2},\g{m_3},\g n$ is $\pm\gamma_5$. Therefore $X(n)$ commutes with $\g n$ and it preserves the two spaces, of dimension two, where $\g n=1$ and $\g n=-1$. On each of them three anticommuting matrices with square $-1$ generate all the matrices of order two. A matrix that commutes with all of them is a number, and we obtain \eqref{eq:law:ab} for this $n$. If $n,n'\in\TT$ form an angle of $60^\circ$, then $n-n'$ is again a motion, since $n-n'=n(1-\bar nn')$ and $1-u=\bar u$ for a unit quaternion with real part $\frac12$. The mirror of $n-n'$ exchanges $n$ and $n'$, so that $\alpha$ and $\beta$ are the same for both. The $24$ motions are connected by such pairs, i.e., by the edges of the $24$-cell.
\end{proof}

A step can therefore do only two things. It can turn the state, with strength $\beta$, or it can carry the state without any turn, with strength $\alpha$. This is already a strong consequence of the symmetry, and it holds because the solid has enough mirrors around each of its motions.

\begin{theorem}[the law]\label{thm:law:law}
Let $D$ satisfy (a).
\begin{enumerate}[label=(\roman*)]
\item If $\beta\neq0$, the request (b) holds if and only if the weights of the four doors in front of the corners are equal, the one of the fifth door is twice as large, and $M=\alpha\sum_dw_d$. We choose the unit in which the weights are $2;1,1,1,1$, and then $M=6\alpha$.
\item The request (c) holds if and only if $\alpha=\beta$.
\item With (a), (b), (c) and $\beta\neq0$ the law is, up to a constant factor,
\begin{equation}\label{eq:law:D} \boxed{\;(D\psi)_x=6\,\psi_x-\sum_{\text{doors of }x}w\,(1+\g n)\,\psi_y=0\;} \end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
(i) On a constant spinor $D\psi=\bigl(M-\alpha\sum w_d\bigr)\psi-\beta\,\g v\,\psi$ with $v=\sum_dw_dn_d$. If this is zero for every $\psi$, then $\g v$ is a number. It anticommutes with $\gamma_5$, hence the number is zero, and $|v|^2=(\g v)^2=0$. In a room $v=\sum_i\bigl(\frac{w_0}2-w_i\bigr)s_i$, and the $s_i$ are independent. (ii) The states with $\psi_+=n\psi_-$ are the ones with $\g n\,\psi=\psi$. The image of $\alpha+\beta\,\g n$ is contained in this space if and only if $(1-\g n)(\alpha+\beta\,\g n)=(\alpha-\beta)(1-\g n)$ is zero. (iii) is the sum of the two.
\end{proof}

The equation $\sum wn=0$, which we met in \eqref{eq:roo:balance} as a property of the figure, has now a mechanical meaning. A room is in balance, and a state that is the same everywhere feels no wind. The balance fixes the weights of the doors, and it leaves no number to choose. The third request fixes the part without the turn. It is instructive to write a step in quaternions,
\begin{equation}\label{eq:law:arr} (1+\g n)\begin{pmatrix}\psi_+\\\psi_-\end{pmatrix}=\begin{pmatrix}n\,\varphi\\\varphi\end{pmatrix},\qquad\varphi=\psi_-+\bar n\,\psi_+ . \end{equation}
The door collects from the neighbour one vector $\varphi$, which is half of a spinor, and it delivers the pair $(n\varphi,\varphi)$, where the two hands differ exactly by the motion $n$. \emph{This is the meaning of ``turn by the step''}. A state with $\psi_+=-n\,\psi_-$ has $\varphi=0$, and it cannot pass.

We can now write the fourth principle. The second half of it is the subject of Chapter~\ref{ch:time}.

\begin{principle}{4}{Turn by the step, and add}
At each step matter is turned by the step that it makes, and what arrives through the doors of a room is added. One of the directions of the crystal is time, and in this direction the probabilities are positive.
\end{principle}

What is assumed in the first sentence is the list of requests (a), (b), (c), together with the hypothesis that a step goes only from a room to its neighbours. We insist on (c), because it is the most delicate one. The word ``turn'' alone would be satisfied also by the law with $\alpha=0$, where the state is multiplied by $\g n$ and nothing else happens. In that law everything passes through the door, and what arrives has been moved from one hand to the other, but the two hands of the result have no relation with $n$. In Sec.~\ref{sec:law:doubles} we shall see that this weaker reading leads to a world with too many particles. In Chapter~\ref{ch:time} we shall see that the positivity of the probabilities allows, for real $\alpha$ and $\beta>0$, all the values $|\alpha|\leq\beta$, and that the law \eqref{eq:law:D} sits exactly at the border. The positivity does not derive (c), but it says that (c) is the extreme choice that is permitted.

\begin{remark}\label{rem:law:sign}
The conjugation with $\gamma_5$ changes $\g n$ into $-\g n$, so that $6-\sum w(1-\g n)$ is the same law with the names of the hands changed in the sign. Also the choice of the outgoing normal, and not of the incoming one, is therefore a convention.
\end{remark}

\subsection{With a force} When there are forces, matter has also an internal space, and the frame of this space can be chosen in each room as we like. To add the states that arrive from two neighbours we must first bring them to the same frame. This is done by a unitary matrix $U_{xy}$ for each door, which carries the internal states of $y$ to those of $x$, with $U_{yx}=U_{xy}^{-1}$. The law becomes
\begin{equation}\label{eq:law:DU} (D\psi)_x=6\,\psi_x-\sum_{\text{doors of }x}w\,(1+\g n)\,U_{xy}\,\psi_y , \end{equation}
i.e., matter is turned by the step in both the spaces. Which group the matrices $U$ belong to is the question of Chapter~\ref{ch:forces}. Here any group is good.

\section{The turn and the toll}\label{sec:law:RA}
The operator \eqref{eq:law:DU} has two parts with a very different character. We write
\begin{equation}\label{eq:law:split} D=R+A,\qquad (R\psi)_x=6\psi_x-\sum wU_{xy}\psi_y,\qquad (A\psi)_x=-\sum w\,\g n\,U_{xy}\psi_y . \end{equation}

\begin{proposition}[two parts]\label{prop:law:RA}
The operator $R$ is Hermitian and commutes with $\gamma_5$. The operator $A$ is anti-Hermitian and anticommutes with $\gamma_5$. For every field that vanishes far away
\begin{equation}\label{eq:law:R} \langle\psi,R\psi\rangle=\sum_{\text{doors}}w\,\bigl|\psi_x-U_{xy}\psi_y\bigr|^2\geq0 , \end{equation}
where each door is counted once. Without forces, a bounded field that repeats itself along the translations of a sublattice of $\Lap$ of finite index satisfies $D\psi=0$ only if it is constant.
\end{proposition}
\begin{proof}
The same door, seen from the other room, has the opposite normal and the inverse matrix $U$. Hence the two steps through a door have the matrices $w(1+\g n)U_{xy}$ and $w(1-\g n)U_{xy}^\dagger$. The parts with $1$ are adjoint to each other, and the parts with $\g n$ are adjoint up to the sign. In \eqref{eq:law:R} each room has the weight $\sum w=6$ in front of $|\psi_x|^2$, and this gives the formula. For a periodic field the same formula holds for the sums over one period. If $D\psi=0$, then the real part of $\langle\psi,D\psi\rangle$, which is $\langle\psi,R\psi\rangle$, is zero. Hence $\psi_x=\psi_y$ through every door, and all the rooms are connected.
\end{proof}

The part $A$ contains the turns. The part $R$ is a \emph{toll},\index{toll, the part $R$ of the law} that a field pays when it changes from a room to the next one. Only a field that does not change is free. In the literature $R$ is the term of Wilson.\index{Wilson term} There it is added in order to remove unwanted particles. Here it is the number $1$ in $1+\g n$, which we need if a step has to turn the whole state, and we have not added anything.

\section{Seen from far away}\label{sec:law:far}
\subsection{The slope} The rooms are very small. Matter that we can observe changes only a little from a room to the next one, and we ask what the law says to it. Let $\psi_x=e^{ip\cdot c_x}f_x$, where $c_x$ is the centre of the room and $f$ is periodic along $\Lap$. Since the step between two centres is $n/3$, the law without forces acts on $f$ as $D(p)$, where the door with normal $n$ takes the factor $e^{ip\cdot n/3}$.

\begin{theorem}[the law from far away]\label{thm:law:far}
Let $P$ be the projection of the periodic fields on the constant ones. For small $p$ the equation $D(p)f=0$ is equivalent to an equation for the constant spinor $\eta=Pf$, i.e.,
\begin{equation}\label{eq:law:slope} \Bigl(-\frac i2\,\g p+O(p^2)\Bigr)\eta=0 . \end{equation}
Hence on the slow fields the operator $D$ is $-\frac12\sum_\mu\gamma_\mu\partial_\mu$ at the first order, with the same slope in all the directions.
\end{theorem}
\begin{proof}
At $p=0$ both $R$ and $A$ vanish on the constant fields, hence $D(0)$ and its adjoint $R-A$ have the constants as their whole kernel, by Prop.~\ref{prop:law:RA}. The operator $D(p)$ is a finite matrix, analytic in $p$, and it is invertible for small $p$ on the orthogonal complement of the constants. We solve the equation there, and we find for $\eta$ the matrix $PD(p)P-PD(p)Q\,(QD(p)Q)^{-1}QD(p)P$ with $Q=1-P$. The second term has two factors of order $p$, thus the first order is the mean over the rooms of
\begin{equation}\label{eq:law:mean} -\sum_dw_d\,(1+\g{n_d})\,\frac i3\,p\cdot n_d . \end{equation}
The part without $\g n$ is zero in each room, because $\sum wn=0$. For the other part we observe that the mean of $\sum_dw_d\,n_{d\mu}n_{d\nu}$ is a quadratic form that is preserved by the mirrors. The mirrors of $\pm1,\pm i,\pm j,\pm k$ change the sign of one coordinate, thus the form is diagonal, and the mirrors of the other motions make its elements equal. Its trace is $\sum w=6$, hence it is $\frac64\,\delta_{\mu\nu}$. The first order is therefore $-\frac i3\cdot\frac32\,\g p$.
\end{proof}

In the mean over the rooms all the $24$ motions appear with the same total weight, since the mirrors exchange them. A room shows five of them at a time, but a wave that is long enough meets all of them, and it sees a direction as good as another one. \emph{The law becomes round not because the room is round, but because nobody can see one room.}

\subsection{Weyl and Dirac} We write the equation $\sum_\mu\gamma_\mu\partial_\mu\psi=0$ in quaternions. By \eqref{eq:law:gamma} it consists of two separate equations,
\begin{equation}\label{eq:law:fueter} \partial\,\psi_-=0,\qquad\bar\partial\,\psi_+=0,\qquad\partial=\partial_4+i\partial_1+j\partial_2+k\partial_3 . \end{equation}
The operator $\partial$ is the analogue in dimension four of the operator of Cauchy and Riemann, and it was studied by Fueter.\index{Fueter operator} Until now the four directions were equal. Let us choose the direction of the motion $1$ as the time, and let us read the coordinate $x_4$ as an imaginary time, $x_4=\sqrt{-1}\,t$. Chapter~\ref{ch:time} explains why this is legitimate. With \eqref{eq:law:rep} the first equation becomes
\begin{equation}\label{eq:law:weyl} \frac{\partial\psi_-}{\partial t}=-\sigma\cdot\nabla\,\psi_-,\qquad\text{i.e.,}\qquad E=\sigma\cdot\mathbf p , \end{equation}
and the second one is the same with the other sign, $E=-\sigma\cdot\mathbf p$. These are the two equations of Weyl,\index{Weyl equation} for a particle without mass that spins along its motion or against it. A massless particle can live with one hand only.

If we want a mass we must join the two hands. The simplest way is a number, i.e., the law $(D+\mu)\psi=0$. From far away it is $\sum\gamma_\mu\partial_\mu\psi=2\mu\,\psi$, which is the equation of Dirac.\index{Dirac equation} We apply the operator twice and we obtain
\begin{equation}\label{eq:law:mass} \sum_\mu\partial_\mu^2\,\psi=4\mu^2\,\psi,\qquad\text{i.e.,}\qquad E^2=\mathbf p^2+(2\mu)^2 . \end{equation}
The mass is a toll that is paid also at rest. The simplest law has $\mu=0$, because it was asked that rest is possible for free, and thus the masses must come from something else. We shall meet it in Chapter~\ref{ch:masses}.

\section{Why the spin is one half}\label{sec:law:half}
We took for $\psi$ the two halves of a rotation, i.e., the state of an electron. Could matter be turned in another way? The group $\TT$ has seven irreducible representations. Suppose that a field with values in the space of a representation $\rho$ is turned by $\rho(u)$ in the step $u$. A long wave meets all the $24$ steps with the same weight, as we have just seen, and therefore the turns are felt through the sum
\begin{equation}\label{eq:law:rho} \sum_{u\in\TT}\rho(u)\,\psi(x+u) . \end{equation}
We study this sum by itself, without asking whether it comes from a law in the rooms.

First we note that it has no freedom. A sum over the steps with arbitrary matrices $A_u$, such that a motion of the steps is the same motion of the result, i.e., $A_{lu}=\rho(l)A_u$ for all $l\in\TT$, has $A_u=\rho(u)A_1$. \emph{If we know what happens in the step where nothing turns, we know everything}. The proof takes one line because the steps are a group. For the other solids the motions form a group as well, but they are not the steps of a crystal.

Second, there is a drawing that says how fast the sum sees a change of the field. We put one vertex for each irreducible representation, and we join two of them if one is contained in the product of the other one with the spinor $\mathbf2$. This is the graph of McKay\index{McKay graph} (Fig.~\ref{fig:law:mckay}). For $\TT$ the vertices are $\mathbf1,\mathbf1',\mathbf1''$, $\mathbf2,\mathbf2',\mathbf2''$ and $\mathbf3$, by the table of Appendix~\ref{app:quat}, and the graph has three equal arms that meet in $\mathbf3$.

\begin{figure}[t]\centering
\begin{tikzpicture}[line cap=round,scale=1.0]
\coordinate (c) at (0,0);
\foreach \an in {180,60,-60}{\draw[line width=1.1pt,black!55] (0,0)--(\an:2.6);}
\foreach \an/\col in {180/bookblue,60/bookgold,-60/bookgold}{\fill[\col] (\an:1.3) circle(.24);\fill[\col] (\an:2.6) circle(.24);}
\fill[kC] (0,0) circle(.24);
\node[white,font=\sffamily\bfseries\small] at (0,0) {2};
\node[white,font=\sffamily\bfseries\small] at (180:1.3) {1};\node[white,font=\sffamily\bfseries\small] at (180:2.6) {0};
\foreach \an in {60,-60}{\node[white,font=\sffamily\bfseries\small] at (\an:1.3) {3};\node[white,font=\sffamily\bfseries\small] at (\an:2.6) {4};}
\node[above=8pt,font=\small] at (180:2.6) {$\mathbf1$};\node[above=8pt,font=\small] at (180:1.3) {$\mathbf2$};
\node[right=9pt,font=\small] at (0,0) {$\mathbf3$};
\node[right=9pt,font=\small] at (60:1.3) {$\mathbf2'$};\node[right=9pt,font=\small] at (60:2.6) {$\mathbf1'$};
\node[right=9pt,font=\small] at (-60:1.3) {$\mathbf2''$};\node[right=9pt,font=\small] at (-60:2.6) {$\mathbf1''$};
\node[below=9pt,font=\small,align=center] at (180:1.3) {the spinor:\\first order};
\node[below=9pt,font=\small,align=center] at (180:2.75) {nothing\\turns};
\end{tikzpicture}
\caption{The seven ways of being turned by the motions of a tetrahedron, i.e., the graph of McKay of $\TT$. The number in each circle is the distance from the representation $\mathbf1$, and it is the number of derivatives of the first term that survives in the sum over the $24$ steps. Only one vertex is at distance one.}\label{fig:law:mckay}
\end{figure}

\begin{theorem}[spin one half]\label{thm:law:half}
On a field that varies slowly the first term of the sum \eqref{eq:law:rho} that is not zero has as many derivatives as the distance of $\rho$ from $\mathbf1$ in the graph, i.e., $0$ for $\mathbf1$, $1$ for $\mathbf2$, $2$ for $\mathbf3$, $3$ for $\mathbf2'$ and $\mathbf2''$, and $4$ for $\mathbf1'$ and $\mathbf1''$. In particular the law is of first order if and only if $\rho$ is the spinor.
\end{theorem}
\begin{proof}
The term with $k$ derivatives is $\frac1{k!}\sum_u\rho(u)(u\cdot\partial)^k$. For all $p\in\RR^4$ the functions $u\mapsto(u\cdot p)^k$ span the homogeneous polynomials of degree $k$ in the four coordinates of $u$. The four elements of the matrix of $u$ on $\CC^2$ are a basis of the linear functions with complex coefficients, thus these polynomials are exactly the combinations of the matrix elements of $\mathbf2^{\otimes k}$. By the orthogonality of the matrix elements of a finite group, the sum with $\rho$ vanishes for all $p$ if and only if the dual of $\rho$ is not contained in $\mathbf2^{\otimes k}$. Since $\mathbf2$ is its own dual, the same can be said of $\rho$. Now $\rho$ is contained in $\mathbf2^{\otimes k}$ if and only if there is a walk of $k$ steps on the graph from $\mathbf1$ to $\rho$, and the smallest such $k$ is the distance.
\end{proof}

If nothing turns, the sum starts with the field itself, and after the subtraction of $24\,\psi$ it is $3\sum\partial_\mu^2\psi$, the equation of a scalar wave. If the state is turned as a vector of space, the law is of second order. A law of the first order, where the present state decides the next one without any knowledge of its velocity, asks for the spinor. This does not derive the spin from nothing, because the first order is a request, and the representations $\mathbf2'$ and $\mathbf2''$ are excluded only for waves that are slow on all the rooms. Still, we find it remarkable that among the seven ways of being turned by a tetrahedron there is exactly one that gives a law of motion of the kind that matter obeys, and that it is the one with the electron sign of Chapter~\ref{ch:states}.

\section{How round is a tetrahedron?}\label{sec:law:round}
Theorem~\ref{thm:law:far} says that the slope is the same in all the directions, although the crystal has only finitely many symmetries. The reason is so simple that it can be explained with a solid in space. Suppose that some unknown dynamics in dimension three has only the symmetry of a tetrahedron. A state with two components and momentum $\mathbf k$ has an energy given by a Hermitian matrix $H(\mathbf k)$, and the symmetry says that $H(g\mathbf k)=uH(\mathbf k)u^{-1}$, where $g$ is one of the $12$ rotations of the tetrahedron and $u$ is one of the two unit quaternions above it.

\begin{theorem}[a tetrahedron is round enough]\label{thm:law:round}
If $H(\mathbf k)$ is analytic near $\mathbf k=0$, then
\begin{equation}\label{eq:law:H} H(\mathbf k)=E_0+c\;\sigma\cdot\mathbf k+O(k^2) , \end{equation}
with two real numbers $E_0$ and $c$. If $c\neq0$, the long waves obey an equation of Weyl.
\end{theorem}
\begin{proof}
A Hermitian matrix of order two is $h+\sigma\cdot\mathbf v$, with $h$ and $\mathbf v$ real. The symmetry says that $h(g\mathbf k)=h(\mathbf k)$ and $\mathbf v(g\mathbf k)=g\,\mathbf v(\mathbf k)$. We put the tetrahedron on alternate corners of a cube. Its rotations contain the half turns around the three axes of the cube, and the rotations of order three that permute the axes cyclically. A vector fixed by the half turns is zero, hence $h$ has no linear term and $\mathbf v$ has no constant term. The linear term of $\mathbf v$ is a matrix that commutes with the half turns, thus it is diagonal, and that commutes with the cyclic permutation, thus its three elements are equal.
\end{proof}

No relativity has been put in the hypotheses, not even in a hidden form. A state with two components and with the symmetry of a tetrahedron has only one way to depend linearly on its momentum, and this way is relativistic. The solid is not a sphere, and sooner or later it must show it. For a function on space the first quantity that is invariant under the $12$ rotations and not under all of them has degree three, i.e., $xyz$. For the octahedron the degree is four, and for the icosahedron it is six. But the equations of motion of a slow field look only at the first two degrees, and here \emph{a tetrahedron is already as round as a ball}. In four dimensions the $24$ motions of the tetrahedron do even better, since one finds
\begin{equation}\label{eq:law:mom} \sum_{u\in\TT}(u\cdot p)^2=6\,|p|^2,\qquad\sum_{u\in\TT}(u\cdot p)^4=3\,|p|^4 , \end{equation}
and the first power that sees the solid is the sixth. The first formula is the one that we used above. For the second one we add $2\sum_ip_i^4$, which comes from the motions $\pm1,\pm i,\pm j,\pm k$, to the mean of $(\pm p_1\pm p_2\pm p_3\pm p_4)^4$ over the signs, which is $\sum_ip_i^4+6\sum_{i<j}p_i^2p_j^2$. We return to these formulas in Chapter~\ref{ch:light}, because light cares about them.

\section{Two steps in two orders}\label{sec:law:orders}
The ball on the table has a different orientation if we change the order of its steps. What about matter? Consider two doors $i$ and $j$ of a room $x$, both in front of a corner. Their normals are orthogonal, and they meet in a triangle around which there are four rooms (Prop.~\ref{prop:roo:loops}). Hence we can go from $x$ to the room $z$ on the opposite side of the triangle in two ways, through $i$ and then $j$, or through $j$ and then $i$ (Fig.~\ref{fig:law:orders}). Let $U_{ij}$ and $U_{ji}$ be the products of the matrices $U$ along the two roads.

\begin{theorem}[the difference of two orders]\label{thm:law:orders}
In $A^2\psi$, at the room $x$, the two roads to the room $z$ contribute
\begin{equation}\label{eq:law:two} \g{n_i}\,\g{n_j}\,\bigl(U_{ij}-U_{ji}\bigr)\,\psi_z . \end{equation}
Without forces they cancel. With forces, the difference of the two roads acts on the spin.
\end{theorem}
\begin{proof}
When we cross the door $i$, the normal $n_j$ of the room $x$ becomes its mirror image $n_j-2(n_i\cdot n_j)n_i=n_j$. The normals along the first road are therefore $n_i,n_j$, and along the second one $n_j,n_i$. With the weights $w=1$ the sum is $\g{n_i}\,\g{n_j}\,U_{ij}\psi_z+\g{n_j}\,\g{n_i}\,U_{ji}\psi_z$, and the two products of matrices are opposite, because the normals are orthogonal.
\end{proof}

\begin{figure}[t]\centering
\begin{tikzpicture}[line cap=round,line join=round,scale=1.0]
\fill[bookgold!10] (-1.7,-1.7) rectangle (1.7,1.7);
\draw[kA,line width=1.4pt] (0,-1.9)--(0,1.9);\draw[kB,line width=1.4pt] (-1.9,0)--(1.9,0);
\node[font=\small,kA] at (0,2.12) {mirror of $n_i$};\node[font=\small,kB,right] at (1.9,0) {mirror of $n_j$};
\coordinate (x) at (-1,-1);\coordinate (z) at (1,1);\coordinate (a) at (1,-1);\coordinate (b) at (-1,1);
\draw[->,>=Stealth,line width=1.3pt,bookblue,shorten <=6pt,shorten >=6pt] (x)--(a);\draw[->,>=Stealth,line width=1.3pt,bookblue,shorten <=6pt,shorten >=6pt] (a)--(z);
\draw[->,>=Stealth,line width=1.3pt,bookgold!90!black,shorten <=6pt,shorten >=6pt] (x)--(b);\draw[->,>=Stealth,line width=1.3pt,bookgold!90!black,shorten <=6pt,shorten >=6pt] (b)--(z);
\foreach \p in {x,z,a,b}\shade[ball color=black!25] (\p) circle(.15);
\node[below left=2pt,font=\small] at (x) {$x$};\node[above right=2pt,font=\small] at (z) {$z$};
\fill (0,0) circle(.07);
\node[font=\small] at (0,-2.25) {four rooms around a triangle};
\begin{scope}[xshift=5.6cm]
\draw[->,>=Stealth,line width=1.2pt] (-.9,1.0)--(0,1.0);\draw[->,>=Stealth,line width=1.2pt] (0,1.0)--(0,1.8);
\fill[bookgold] (0,1.0) circle(.09);\node[right,font=\small] at (.75,1.3) {bend of $90^\circ$: factor $\frac1{\sqrt2}$};
\draw[->,>=Stealth,line width=1.2pt] (-.9,-.35)--(0,-.35);\draw[->,>=Stealth,line width=1.2pt] (0,-.35)--(.45,.43);
\fill[bookgold] (0,-.35) circle(.09);\node[right,font=\small] at (.75,-.05) {bend of $60^\circ$: factor $\frac{\sqrt3}2$};
\draw[->,>=Stealth,line width=1.2pt] (-.9,-1.45)--(0,-1.45);\draw[->,>=Stealth,line width=1.2pt] (0,-1.55)--(-.9,-1.55);
\fill[bookgold] (0,-1.5) circle(.09);\node[right,font=\small] at (.75,-1.5) {turning back: factor $0$};
\end{scope}
\end{tikzpicture}
\caption{Left: the two roads from a room $x$ to the room $z$ behind two orthogonal doors. The turns along the two roads are opposite, and the roads cancel if no force distinguishes them. Right: what happens at each bend of a path. The state is turned by the angle of the bend, with the factor written on the right.}\label{fig:law:orders}
\end{figure}

This is the discrete origin of a famous fact. From far away the matrices $U$ give the covariant derivatives $\nabla_\mu=\partial_\mu+A_\mu$, with the curvature $F_{\mu\nu}=[\nabla_\mu,\nabla_\nu]$, and the square of the first-order operator is
\begin{equation}\label{eq:law:pauli} \Bigl(\sum_\mu\gamma_\mu\nabla_\mu\Bigr)^2=\sum_\mu\nabla_\mu^2+\frac12\sum_{\mu,\nu}\gamma_\mu\gamma_\nu\,F_{\mu\nu} , \end{equation}
because the symmetric part of $\gamma_\mu\gamma_\nu$ is $\delta_{\mu\nu}$ and its antisymmetric part sees only the commutator. The first term is a wave without spin. The second one is the action of the force on the spin, and for the electron in a magnetic field it is the magnetic moment with the factor $g=2$.\index{magnetic moment} In words, \emph{two orders of two steps cancel in the empty space, and a force is what makes the order visible}. The ball on the table has taught us something also about magnetism.

\section{What goes out of a room enters the next one}\label{sec:law:current}
A good law should not lose anything on the way. We consider together with $\psi$ a second field $\varphi$, whose values are rows, and we let the law act on it from the right, i.e.,
\begin{equation}\label{eq:law:phiD} (\varphi D)_x=6\,\varphi_x-\sum_{\text{doors of }x}w\,\varphi_y\,(1-\g n)\,U_{yx} . \end{equation}
For a door between $x$ and $y$, with the normal $n$ from $x$ to $y$, we define the \emph{current}\index{current}
\begin{equation}\label{eq:law:J} J(x\to y)=w\Bigl[\varphi_x(1+\g n)U_{xy}\,\psi_y-\varphi_y(1-\g n)U_{yx}\,\psi_x\Bigr] . \end{equation}

\begin{theorem}[a theorem of Cauchy for the rooms]\label{thm:law:cauchy}
Let $\Omega$ be a finite set of rooms. For any two fields
\begin{equation}\label{eq:law:cauchy} \sum_{x\in\Omega}\bigl[(\varphi D)_x\psi_x-\varphi_x(D\psi)_x\bigr]=\sum J(x\to y) , \end{equation}
where the sum on the right is over the doors from a room $x\in\Omega$ to a room $y\notin\Omega$. If $D\psi=0$ and $\varphi D=0$ in $\Omega$, the total current through the surface of $\Omega$ is zero. In particular, without forces, if $D\psi=0$ in $\Omega$,
\begin{equation}\label{eq:law:cauchy1} \sum w\,\bigl[(1+\g n)\,\psi_y-(1-\g n)\,\psi_x\bigr]=0 , \end{equation}
with the sum over the same doors.
\end{theorem}
\begin{proof}
In the left-hand side the terms with $6$ cancel, and what remains in the room $x$ is the sum of $J(x\to y)$ over its five doors. Seen from the other side, the same door has the opposite normal, and \eqref{eq:law:J} gives $J(y\to x)=-J(x\to y)$. Hence the doors with both sides in $\Omega$ cancel. For \eqref{eq:law:cauchy1} we take $\varphi$ constant, which satisfies $\varphi D=0$ because $\sum wn=0$.
\end{proof}

In the complex plane the integral of a holomorphic function along a closed curve is zero. The theorem is the analogue for the rooms, where the closed curve is a surface made of doors, and it says that a room is like a node of an electric circuit. If $\varphi$ is taken for the conjugate field $\bar\psi$, the current is the one of the electric charge, when matter has one.

\section{The sum over the paths}\label{sec:law:paths}
We come back to the ball. Let us follow a particle from door to door, and let us ask with which factor a path contributes. We write a step as $w\,(1+\g n)=2w\,v_nv_n^\dagger$, where $v_n$ is the $4\times2$ matrix
\begin{equation}\label{eq:law:v} v_n=\frac1{\sqrt2}\begin{pmatrix}n\\1\end{pmatrix},\qquad v_n^\dagger v_{n'}=\tfrac12\bigl(1+\bar nn'\bigr) . \end{equation}

\begin{proposition}[bends]\label{prop:law:bends}
Let $H\psi=\sum w(1+\g n)U\psi$ be the part of the law that contains the steps. For $\mu>6$ the inverse of $D+\mu$ is $\sum_{k\geq0}(6+\mu)^{-k-1}H^k$, and $H^k$ is the sum over the paths with $k$ steps of
\begin{equation}\label{eq:law:bend} \Bigl(\prod_{a=1}^k2w_a\Bigr)\;v_{n_1}\Bigl[\prod_{a=1}^{k-1}\tfrac12\bigl(1+\bar n_an_{a+1}\bigr)\Bigr]v_{n_k}^\dagger\;U_{\text{path}} , \end{equation}
where $n_1,\dots,n_k$ are the normals of the doors that are crossed and $U_{\text{path}}$ is the ordered product of the matrices $U$. If $\vartheta$ is the angle between two consecutive normals, the factor in the bracket is $\cos\frac\vartheta2$ multiplied by a unit quaternion that is a rotation by the angle $\vartheta$. In the crystal of the rooms $\vartheta$ is $60^\circ$, $90^\circ$ or $180^\circ$, and the last case gives zero.
\end{proposition}
\begin{proof}
A door contributes $1+\g n$, whose norm is $2$, thus $H$ has norm at most $12$ and the series converges for $6+\mu>12$. The product formula is \eqref{eq:law:v}. For two unit quaternions $\bar nn'=\cos\vartheta+q\sin\vartheta$ with an imaginary unit $q$, and $\frac12(1+\bar nn')=\cos\frac\vartheta2\,(\cos\frac\vartheta2+q\sin\frac\vartheta2)$. We have now to find the angles. We leave a room through a door with normal $n$. In the next room the normal of this door is $-n$, and the others are the mirror images of the ones of the first room (Prop.~\ref{prop:roo:through}). If the two doors are in front of corners their normals are orthogonal and nothing changes. If one of them is the fifth door, the scalar product of the two normals in the room is $-\frac12$, and the image $n'-2(n\cdot n')n$ has with $n$ the scalar product $+\frac12$.
\end{proof}

The amplitude of a particle is a sum over its paths, as in the picture of Feynman,\index{Feynman, sum over paths} and each path contributes the product of its turns. The spinor is turned by the same angle by which the path bends. A path that turns back does not contribute at all, for the reason that we saw in \eqref{eq:law:arr}, since a state that has been turned by $n$ cannot pass where only states turned by $-n$ are admitted. The factors less than one say that a path with many bends counts less. The rule of the ball is recovered with one difference. The ball is turned by the road, while matter is turned by the bends of the road.

\section{The doubles}\label{sec:law:doubles}
We go back to the request (c). What would happen if we kept only the turn, i.e., the law $A\psi=0$? From far away it is the same equation of Weyl, and it is simpler. Unfortunately it describes too many particles, and it is easy to see why.

Each mirror changes the orientation of a room. We can therefore paint the rooms in black and white, in such a way that each door joins two rooms of different colours. Let $\epsilon_x=1$ in the white rooms and $\epsilon_x=-1$ in the black ones.

\begin{proposition}[doubles]\label{prop:law:doubles}
For every field and all the forces
\begin{equation}\label{eq:law:dbl} A(\epsilon\psi)=-\epsilon\,A\psi,\qquad R(\epsilon\psi)=\epsilon\,(12-R)\psi . \end{equation}
Hence the solutions of $A\psi=0$ come in pairs, $\psi$ and $\epsilon\psi$. If one of them is slow, the other one changes its sign at each door, and the toll distinguishes them, because where $R$ has the value $\lambda$ on $\psi$, it has the value $12-\lambda$ on $\epsilon\psi$.
\end{proposition}
\begin{proof}
The operators $A$ and $6-R$ contain only steps through a door, and a step changes the sign of $\epsilon$.
\end{proof}

A field that changes its sign at each step is as wild as a field can be, but a law that contains only the turn does not notice it. This is the phenomenon of the \emph{doubling}\index{doubling} that every discrete theory of matter must face. In the example of a line, where a massless wave satisfies $\sin p=0$, it is the second zero at $p=\pi$. In the crystal of the rooms there are not only two waves. A calculation at the momenta $0$, $K_1$, $K_2$, $K_3$ of the three waves of Chapter~\ref{ch:kinds} gives $16$ waves of Dirac with $A\psi=0$, and $R$ takes on them the values
\begin{equation}\label{eq:law:sixteen} 0,\ 2,2,2,\ 4,4,4,\ 6,6,\ 8,8,8,\ 10,10,10,\ 12 . \end{equation}
The law \eqref{eq:law:D} pays the toll $R$, and by Prop.~\ref{prop:law:RA} only the first wave remains massless. The others are heavy, with masses of the order of the inverse size of a room. The number $1$ in $1+\g n$ is therefore doing an important work. It says that a state must be turned completely by its step, and as a consequence it distinguishes the slow wave from its doubles.

The reader will look at the list \eqref{eq:law:sixteen} with some curiosity, since after the zero there is a level with exactly three waves. In Chapter~\ref{ch:families} a wall in a fifth direction will choose this level, and the three waves will become the three families of matter. The symmetry between $\lambda$ and $12-\lambda$, which is visible in the list, is Prop.~\ref{prop:law:doubles}.

\begin{status}
\textbf{Proved.} If the matrix of a step depends only on the step and the mirrors respect it, it is $\alpha+\beta\,\g n$ (Lemma~\ref{lem:law:two}). If rest is possible, the weights of the doors are $2;1,1,1,1$ and $M=6\alpha$. If what arrives has been turned by the step, then $\alpha=\beta$, and the law is \eqref{eq:law:D} (Theorem~\ref{thm:law:law}). From far away it is the equation of Weyl for each hand (Theorem~\ref{thm:law:far}). Among the seven representations of $\TT$ only the spinor has a law of first order in the sum over the steps (Theorem~\ref{thm:law:half}). The two orders of two steps, the current, the bends and the doubles are also proved.

\textbf{Calculated.} The $16$ waves in \eqref{eq:law:sixteen}.

\textbf{Assumed.} Matter is a spinor with two hands. A step goes only to the neighbouring rooms. The three requests (a), (b), (c), which are the content of the first half of Principle 4. The request (c) is the strong form of ``turn by the step''. The weak form, with the turn alone, gives $\alpha=0$ and the doubles.

\textbf{Open.} A reason for (c) that is not a request. The masses, which are not in the law.
\end{status}

\section*{Notes and sources}
\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The operator $\partial$ and its functions were studied by Fueter \cite{Fueter1934}, and a clear modern account is the one of Sudbery \cite{Sudbery1979}. Discrete versions of quaternionic analysis on the hypercubic lattice, with theorems of the type of Cauchy, are in G\"urlebeck and Spr\"ossig \cite{Gurlebeck1989} and in Ren and Zhu \cite{Ren2021}. That a path is a rotation is an idea of Feynman, in a letter of 1947 published by Jacobson \cite{Jacobson2025}, and sums over paths with a factor of spin are in \cite{Jacobson1984,Ambjorn1990,Foster2003}. For the Wilson fermion the weight zero of a path that turns back is well known, and its expansion in walks is discussed in \cite{Vyas1997}. The equation of Weyl was obtained from simple requirements on a lattice by Bialynicki-Birula \cite{Bialynicki1994} and by D'Ariano and Perinotti \cite{DAriano2014}, and a quantum walk on tetrahedra that leads to the equation of Dirac is in \cite{Nzongani2024}. The graph is due to McKay \cite{McKay1981}. The doubling is the subject of the theorem of Nielsen and Ninomiya \cite{Nielsen1981}, to which we return in Chapter~\ref{ch:mirrorfam}.

A spinor in the chambers of a group generated by mirrors, with steps that cross the walls along the normals and with the weights that satisfy $\sum wn=0$, was considered by Cox \cite{Cox2026}, who studies the $1152$ chambers of the group $F_4$ and, in a remark, the $48$ rooms that we use here. Up to the normalisation and to the sign of the matrices $\gamma$, the operator \eqref{eq:law:D} without forces is his. The list \eqref{eq:law:sixteen}, the slope and the angles of the bends were computed numerically.
\chapter{One Time and Positive Probabilities}\label{ch:time}
\begin{chapterabstract}
Until now the four directions of the crystal have been equal, and the world of this book has no time. To find it we need a mirror of a special type, such that a state and its own image have always a positive product. We explain what this means, we prove that in a world that is round from far away such a mirror can reverse only one direction, and we see that it exchanges the two hands of matter. Then we ask when the mirrors of the crystal have this property. A step must cross them straight, the part of the step without turn cannot be larger than the turn, and the rooms satisfy both the requests for all the $24$ directions.
\end{chapterabstract}

\section{The film played backwards}\label{sec:time:film}
Let us look at a film played backwards. If we see a ball that goes up and comes down, we do not notice anything strange, since the film has a mirror in time and the ball is equal to its own image. In our ordinary life time is so different from space that we never think of it as a direction. In the crystal the situation is the opposite one. There are four directions, all of them of the same nature, and we have to understand how one of them can become a time.

The way is known, and it passes through quantum mechanics. Consider a system with an energy $H\geq0$ and with a state of rest $\Omega$, where $H\Omega=0$. If we measure quantities $a_1,a_2,\dots$ at the imaginary times $0<t_1<t_2<\dots$, i.e., if we replace the evolution $e^{-itH}$ with $e^{-tH}$, the correlations are the numbers
\begin{equation}\label{eq:time:qm} \langle a_1(t_1)\,a_2(t_2)\cdots\rangle=\bigl(\Omega,\ a_1\,e^{-(t_2-t_1)H}\,a_2\cdots\Omega\bigr) . \end{equation}
In the world of these correlations nothing flows. They are similar to the correlations of a crystal in equilibrium at a finite temperature, and all the directions can enter in the same way. Now let $F$ be a product of quantities at positive times, and let $\theta F$ be its image, i.e., the product of the conjugate quantities at the opposite times and in the opposite order. Formula \eqref{eq:time:qm} says that $\langle\theta(F)\,F\rangle$ is the square of the length of a vector, the one that is obtained when $F$ acts on $\Omega$ and we wait until its first time. Hence
\begin{equation}\label{eq:time:rp} \langle\theta(F)\,F\rangle\geq0 . \end{equation}
This is the trace that quantum mechanics leaves in a world without time. Osterwalder and Schrader discovered that the trace is enough to go back. If a world of correlations has a mirror with the property \eqref{eq:time:rp}, there is a quantum mechanics of which it is the image, and the direction that the mirror reverses is the time.

\begin{definition}\label{def:time:rp}
Let $\theta$ be the reflection in a hyperplane, extended to the fields as an antilinear map that reverses the products. Let $\mathcal A_+$ be the algebra generated by the fields on one side of the hyperplane, the \emph{future}. The theory is \emph{reflection positive}\index{reflection positivity} for $\theta$ if $\langle\theta(F)F\rangle\geq0$ for all $F\in\mathcal A_+$.
\end{definition}

The states are then the elements of $\mathcal A_+$, with the product $(F,G)=\langle\theta(F)G\rangle$, where we identify two of them if their difference has length zero. The probabilities of quantum mechanics are squares of lengths, and this is why we speak of \emph{positive probabilities}. A theory without this property may have beautiful correlations, but nobody can be an observer in it.

\begin{figure}[t]\centering
\begin{tikzpicture}[line cap=round,scale=1.0]
\fill[bookblue!7] (-2.6,0) rectangle (2.6,1.9);\fill[black!4] (-2.6,-1.9) rectangle (2.6,0);
\draw[line width=1.6pt,bookgold] (-2.7,0)--(2.7,0) node[right,font=\small,black]{mirror};
\foreach \x/\y in {-1.4/.7,-.3/1.2,.9/.55}{\shade[ball color=bookblue!70] (\x,\y) circle(.12);\draw[bookblue!70,line width=.8pt] (\x,-\y) circle(.12);\draw[black!30,densely dotted] (\x,\y-.14)--(\x,-\y+.14);}
\node[font=\small] at (1.9,1.5) {$F$, future};\node[font=\small] at (1.85,-1.5) {$\theta(F)$, past};
\node[font=\small] at (0,-2.3) {a state and its image};
\begin{scope}[xshift=5.7cm]
\foreach \y/\t in {-1.2/$n\cdot x=0$,0/$n\cdot x=1$}{\draw[line width=1.4pt,bookgold] (-1.1,\y)--(1.3,\y) node[right,font=\small,black]{\t};}
\shade[ball color=bookblue!70] (-.6,-.75) circle(.12);\draw[bookblue!70,line width=.8pt] (-.6,-1.65) circle(.12);\shade[ball color=kD] (-.6,1.65) circle(.12);
\draw[->,>=Stealth,black!60] (-.8,-.8) to[bend right=45] (-.8,-1.6);\draw[->,>=Stealth,black!60] (-.4,-1.6) to[bend right=25] (-.4,1.55);
\draw[->,>=Stealth,line width=1.1pt,kD] (.5,-.75)--(.5,1.65) node[above,font=\small,black]{$\tau$};
\node[font=\small] at (.3,-2.3) {two mirrors make a clock};
\end{scope}
\end{tikzpicture}
\caption{Left: positivity compares a set of fields in the future with its own image in the past. Right: if we reflect in a mirror, and then in the next parallel one, we obtain a translation by $2n$. Since both the mirrors are positive, the translation is a positive operation.}\label{fig:time:mirror}
\end{figure}

\subsection*{Two mirrors make a clock} In quantum mechanics time is also what makes the states evolve. The crystal has no motion, but it has many parallel mirrors, and this is enough.

\begin{proposition}[the clock]\label{prop:time:clock}
Let $\langle\cdot\rangle$ be a linear functional on the fields of the whole crystal that is reflection positive for the two mirrors $n\cdot x=0$ and $n\cdot x=1$, with $\langle\theta(X)\rangle=\overline{\langle X\rangle}$ for both the reflections. Let $\tau$ be the translation by $2n$. On the states of the first mirror $\tau$ is symmetric and
\begin{equation}\label{eq:time:clock} (F,\tau F)\geq0 . \end{equation}
If $(F,\tau^jF)$ is bounded in $j$ for each $F$, then $0\leq\tau\leq1$. Hence $\tau=e^{-2E}$ with an energy $E\geq0$, which can be also infinite.
\end{proposition}
\begin{proof}
Let $\theta_0,\theta_1$ be the two reflections. Their product $\theta_1\theta_0$ sends $x$ to $x+2n$, and it is linear, because it is the product of two antilinear maps. Hence it is $\tau$. In particular $\langle\cdot\rangle$ is invariant under $\tau$. Moreover $\theta_1(\tau F)=\theta_1\theta_1\theta_0F=\theta_0F$, thus
\[ (F,\tau F)=\langle\theta_0(F)\,\tau F\rangle=\langle\theta_1(\tau F)\,\tau F\rangle\geq0 , \]
because $\tau F$ is made of fields with $n\cdot x\geq2$, which are in the future of the second mirror. The symmetry follows from $\theta_0\tau=\tau^{-1}\theta_0$. If $\|F\|^2=(F,F)$, the inequality of Cauchy and Schwarz gives $\|\tau F\|^2=(F,\tau^2F)\leq\|F\|\,\|\tau^2F\|$. We iterate it and we find $\|\tau F\|\leq\|F\|^{1-2^{-j}}\|\tau^{2^j}F\|^{2^{-j}}$, where the last norm is bounded in $j$. Hence $\|\tau F\|\leq\|F\|$.
\end{proof}

An energy that is never negative is what makes matter stable. Here it is a consequence of the fact that the mirrors come in parallel families. We have used only reflections, i.e., the same objects of which the rooms are made.

\section{At most one time}\label{sec:time:one}
Why should a mirror reverse only one direction? We could take a corner between two orthogonal mirrors and the image that is formed in the corner, which is reversed in two directions. If this image had the property \eqref{eq:time:rp}, the world would have two times. The following small fact of geometry says that this is impossible.

Two friends stand side by side in front of a mirror. Each of them is nearer to his own image than to the image of the other. Now they move to the corner between two mirrors, at the same distance from it, and they look at the image that is reversed twice. The situation is inverted, and each of them is nearer to the image of the friend than to his own (Fig.~\ref{fig:time:tri}). But positivity says that the correlation between a point and the image of a companion is never larger than the correlations of the two points with their own images, in the sense of the geometric mean. Then a shorter distance would have a smaller correlation. In a world where distant things are independent this cannot happen.

\begin{figure}[t]\centering
\begin{tikzpicture}[scale=.95,line cap=round]
\draw[line width=1.6pt,bookgold] (-2.0,0)--(2.0,0);
\draw[dashed,line width=.9pt,kD] (-.95,1.2)--(.95,-1.2);
\draw[line width=1.3pt,bookblue] (-.95,1.2)--(-.95,-1.2) (.95,1.2)--(.95,-1.2);
\foreach \x/\l in {-.95/P,.95/Q}{\fill (\x,1.2) circle(.07) node[above]{$\l$};\draw[fill=white] (\x,-1.2) circle(.07) node[below]{$\l'$};}
\node[font=\small,left] at (-.95,.45){$r$};\node[font=\small,fill=white,inner sep=1pt] at (.12,.42){$>r$};
\node[font=\small] at (0,-2.2) {one direction is reversed};
\begin{scope}[xshift=6.2cm]
\draw[line width=1.6pt,bookgold] (-1.9,0)--(1.9,0) (0,-1.7)--(0,1.7);\draw[black!30] (0,0) circle(1.5);
\fill[kD!18] (0,0)--(-.923,1.182)--(-.923,-1.182)--cycle;
\draw[dashed,line width=.9pt,kD] (-.923,1.182)--(-.923,-1.182);
\draw[line width=1.3pt,bookblue] (-.923,1.182)--(.923,-1.182) (.923,1.182)--(-.923,-1.182);
\draw (52:.45) arc(52:128:.45);\node[font=\small] at (78:.68){$\phi$};
\fill (-.923,1.182) circle(.07) node[above left]{$P$};\fill (.923,1.182) circle(.07) node[above right]{$Q$};
\draw[fill=white] (.923,-1.182) circle(.07) node[below right]{$P'$};\draw[fill=white] (-.923,-1.182) circle(.07) node[below left]{$Q'$};
\node[font=\small,right] at (.55,.62){$r$};\node[font=\small,left] at (-.95,.35){$<r$};
\node[font=\small] at (0,-2.2) {two directions are reversed};
\end{scope}
\end{tikzpicture}
\caption{Two points $P$, $Q$ and their images. On the right, in the corner, $P$ is nearer to the image of $Q$ than to its own. The coloured triangle has two sides equal to $r/2$, and the third one is $r\cos\frac\phi2$.}\label{fig:time:tri}
\end{figure}

To be precise, let $\theta$ reverse $k$ of the $d$ directions of space. We write $z=(y,x)$ with $y\in\RR^k$ reversed and $x\in\RR^{d-k}$ fixed. Let $S(z-z')=\langle\psi(z)\bar\psi(z')\rangle$ be the correlation of two fields, a matrix of order $N$, and let $C$ be an open convex cone of $\RR^k$, that plays the role of the future. For $k=1$ it is a half line. We say that $S$ is positive on $C$ if there is an invertible matrix $\Gamma$ with
\begin{equation}\label{eq:time:S} \sum_{i,j}u_i^\dagger\,S(y_i+y_j,\,x_i-x_j)\,\Gamma\,u_j\geq0 \end{equation}
for all the finite sets of points in $C\times\RR^{d-k}$ and of vectors $u_i\in\CC^N$. This is \eqref{eq:time:rp} for the fields that are linear in $\psi$ or in $\bar\psi$.

\begin{proposition}[the triangle]\label{prop:time:tri}
Let $k\geq2$. For a scalar field let $S(y,0)=f(|y|)$, with $f(r)\to0$ for $r\to\infty$. If $S$ is positive on $C$, then $f(r)=0$ for every $r>0$.
\end{proposition}
\begin{proof}
We include the number $\Gamma$ in $f$. Let $y,y'\in C$ have the length $r/2$ and form the angle $\phi$. The condition on these two points says that $f(r)\geq0$ and
\[ f\bigl(r\cos\tfrac\phi2\bigr)^2=f(|y+y'|)^2\leq f(|2y|)\,f(|2y'|)=f(r)^2 . \]
Since $C$ is open, $\phi$ takes all the values of an interval $[0,\phi_0]$ that does not depend on $r$. Then $f(s)\leq f(r)$ if $s\leq r$ and $s$ is near to $r$, i.e., $f$ never decreases. It is not negative and it tends to zero, hence it is zero.
\end{proof}

Matter has a spin, and when we turn it its components are mixed. The triangle can be replaced by a rotation of an imaginary angle.

\begin{theorem}[one mirror, one time]\label{thm:time:one}
Let $k\geq2$ and let $S$ be continuous outside the origin. Suppose that
\begin{enumerate}[label=(\alph*)]
\item for the rotations $R_\alpha$ of a plane of reversed directions that meets $C$ we have $S(R_\alpha z)=e^{i\alpha B}S(z)e^{-i\alpha B'}$, with two Hermitian matrices $B$, $B'$;
\item $S(z)\to0$ for $|z|\to\infty$;
\item $S$ is positive on $C$.
\end{enumerate}
Then all the vectors of the states of one field have length zero. If all the rotations of $\RR^d$ are symmetries, $S=0$ outside the origin.
\end{theorem}
\begin{proof}
\emph{The translations are contractions.} Let $T(y)=S(y,0)\Gamma$. The kernel $T(y+y')$ defines a Hilbert space, generated by the vectors $[y,u]$ with $y\in C$, $u\in\CC^N$ and $([y,u],[y',v])=u^\dagger T(y+y')v$. For $a$ in $C$ the operator $V_a[y,u]=[y+a,u]$ is symmetric and $V_aV_b=V_{a+b}$. By (b) the norms of $V_{ja}[y,u]$ are bounded in $j$, and as in Prop.~\ref{prop:time:clock} we have $|V_a|\leq1$. Moreover $V_a=(V_{a/2})^2\geq0$. We replace $C$ with a smaller cone, generated by a basis $a_1,\dots,a_k$ of $\RR^k$ and still meeting the plane of (a). Then $V_{ta_i}=e^{-tH_i}$, where the operators $H_i\geq0$ commute with each other. Hence $T$ extends to a holomorphic function on $C+i\RR^k$, and since the translations by imaginary vectors are unitary,
\begin{equation}\label{eq:time:bd} \|T(y+i\eta)\|\leq\|T(y)\|,\qquad y\in C,\ \eta\in\RR^k . \end{equation}

\emph{The imaginary angle.} Let $n\in C$ and $v$ be orthogonal unit vectors of the plane, and let $y(\alpha)=r(n\cos\alpha+v\sin\alpha)$. For $\alpha=s+i\tau$ the real part of $y(\alpha)$ is $r\cosh\tau\,(n\cos s+v\sin s)$, which is in $C$ for $|s|$ small and for every real $\tau$. By (a) we have $T(y(\alpha))=e^{i\alpha B}S(rn,0)e^{-i\alpha B'}\Gamma$ for real $\alpha$, and then for all these complex $\alpha$, since both sides are holomorphic. We take $\alpha=i\tau$, and by \eqref{eq:time:bd}
\begin{equation}\label{eq:time:boost} \bigl\|e^{-\tau B}S(rn,0)\,e^{\tau B'}\bigr\|\leq c\,\|S(r\cosh\tau\,n,0)\| , \end{equation}
where $c$ depends only on $\Gamma$. In bases of eigenvectors of $B$ and $B'$, with eigenvalues $b_j$ and $b'_l$, the element $S_{jl}$ is multiplied on the left by $e^{-\tau(b_j-b'_l)}$. We choose the sign of $\tau$ such that this factor is at least one, and we let $|\tau|\to\infty$. By (b) the right-hand side tends to zero, hence $S_{jl}=0$.

\emph{Conclusion.} We have found $T(2y)=0$, i.e., $[y,u]=0$, for all $y\in C$ in the plane. If $b$ is any point of the original cone, we choose $y$ in the plane so small that $b-y\in C$, and $[b,u]=V_{b-y}[y,u]=0$. By the inequality of Cauchy and Schwarz all the products \eqref{eq:time:S} are zero. If all the rotations are symmetries, each point outside the origin can be moved into $C\times\RR^{d-k}$.
\end{proof}

The theorem does not need a mass, and it does not need that the fields are free. It needs a two-point function that is round and that vanishes at infinity. Hence, \emph{in a world that is round from far away and where distant things are independent, a mirror of time reverses exactly one direction}, or no direction at all.

\begin{remark}[a crystal with four times]\label{rem:time:four}
One could think that the uniqueness of time comes from the symmetry of the crystal. It is not so. Let $v$ run over the $12$ axes of the motions of $\TT$, and let
\begin{equation}\label{eq:time:four} S(z)=e^{-\sum_v|v\cdot z|},\qquad z\in\RR^4 . \end{equation}
This function has all the symmetries of the $24$-cell and it vanishes at infinity. On an open cone where the signs of all the $v\cdot z$ are constant the exponent is linear, thus $S(z+z')=S(z)S(z')$, which is a positive kernel for the mirror $z\mapsto-z$. This world has \emph{four} times. In it the distances are measured as in a city of square blocks, where going first to the east and then to the north is as short as any other way, and the triangle of Fig.~\ref{fig:time:tri} is flat. No finite symmetry can forbid several times. Only the roundness at large distance does it, i.e., the same property that gives to matter its light cone.
\end{remark}

\section{The mirror exchanges the hands}\label{sec:time:hands}
If no direction is reversed there is no time. Is this a possible world? For a scalar field it is, since a field without spin can be an ordinary random quantity. For matter it is not.

\begin{proposition}[matter wants a mirror]\label{prop:time:want}
Let the Fourier transform of $S$ in dimension four be $-i\alpha\,\g p+\beta$, where $\alpha\neq0$ and $\beta$ are functions of $p^2$, real up to a common phase, as for the free field of Dirac. Then there is no invertible matrix $\Gamma$ such that $S(z-z')\Gamma$ is a positive kernel.
\end{proposition}
\begin{proof}
Positivity means that $(-i\alpha\,\g p+\beta)\Gamma\geq0$ for almost all $p$, and hence also for $-p$. If $\beta=0$, the matrix $i\alpha\,\g p\,\Gamma$ is both $\geq0$ and $\leq0$, thus it is zero, which is absurd because $(\g p)^2=p^2$. Otherwise we take $p$ with $\beta\neq0$ and we include the common phase in $\Gamma$. The sum of the two conditions gives $\beta\Gamma\geq0$, i.e., $\Gamma=\pm H$ with $H>0$, and the difference says that $i\,\g p\,H$ is Hermitian, i.e., $\g p\,H=-H\,\g p$. Then $(\g p)^{-1}H\,\g p=-H$ and the trace of $H$ is zero, which is impossible.
\end{proof}

Matter cannot live without a mirror, and a mirror reverses one direction. What does this mirror do to the two halves of a rotation?

\begin{proposition}[left and right]\label{prop:time:lr}
Let $\theta(x)=-n\bar xn$ be the reflection in the unit quaternion $n$. If $g$ is the rotation $x\mapsto lxr^{-1}$, then $\theta g\theta$ is the rotation with the pair $(n\,r\,\bar n,\ \bar n\,l\,n)$. When the direction $n=1$ becomes a real time, the rotations of $\RR^4$ become the pairs $(l,(l^\dagger)^{-1})$ with $l\in SL(2,\CC)$, i.e., the group of Lorentz.\index{Lorentz group}
\end{proposition}
\begin{proof}
Since $\overline{l\,y\,\bar r}=r\,\bar y\,\bar l$, we have $\theta(l\,\theta(x)\,\bar r)=n\,r\,\overline{(n\bar xn)}\,\bar l\,n=(n r\bar n)\,x\,(\bar n\,\bar l\,n)$. This is the first statement. For the second one we allow $l$ and $r$ to be any complex matrices of determinant one. The matrix of $x=x_4+\dots$ is $x_4-i\,\sigma\cdot\mathbf x$, and with $x_4=it$ it is $i(t-\sigma\cdot\mathbf x)$, i.e., $i$ multiplied by a Hermitian matrix $X$ whose determinant is $t^2-\mathbf x^2$. The map $X\mapsto lXr^{-1}$ preserves the Hermitian matrices if $r^{-1}=l^\dagger$, and these pairs give all the transformations of Lorentz that are connected with the identity.
\end{proof}

In the world without time the two hands had nothing to do with each other. The time makes them conjugate. \emph{A left-handed particle needs a right-handed antiparticle, but it does not need a right-handed particle.} This is why the weak force can act on one hand only, and we shall use this freedom in Part III. Note also that the crystal has only finitely many rotations. The group of Lorentz is not inside a room. It is what remains when the rooms are too small to be seen and one direction has become a time.

\section{How to cross a mirror}\label{sec:time:cross}
We go back to the crystal. Its mirrors are the hyperplanes $n\cdot x=k$, with $n\in\TT$ and $k\in\ZZ$. For the mirror with $k$ and the normal $\nu$, which goes to the future, we define $\theta$ on the matter fields by
\begin{equation}\label{eq:time:theta} \theta\psi_x=\bar\psi_{\theta x}\,\g\nu,\qquad\theta\bar\psi_x=\g\nu\,\psi_{\theta x} . \end{equation}
The fields $\psi$ and $\bar\psi$ are here independent variables that anticommute, as always for fermions in the imaginary time, and the weight of a configuration is $e^{-\mathcal S}$ with $\mathcal S=\sum_x\bar\psi_x(D\psi)_x$. Nobody lives on a mirror, and a mirror does not cut any room, because the rooms are the regions between the mirrors. A room is in the future or in the past. The only terms of $\mathcal S$ that know both sides are the steps through the doors that lie on the mirror.

\begin{lemma}[what crosses]\label{lem:time:cross}
Let the action be such that $-\mathcal S=\mathcal A+\theta(\mathcal A)+\sum_{i,j}\theta(f_i)\,C_{ij}\,f_j$, where $\mathcal A$ is an even polynomial in the matter fields of the future, the $f_i$ are all the independent matter fields of the future, and the integral $Z$ of $e^{-\mathcal S}$ is not zero. Then the theory is reflection positive if and only if the matrix $C$ is non-negative.
\end{lemma}

The proof is short and it is in Appendix~\ref{app:positivity}. The meaning is clear. The past and the future can communicate only through $C$, and $C$ must behave as a correlation between a thing and its image.

\begin{theorem}[how much can cross without being turned]\label{thm:time:a}
Let $a$ be a real number, and let $D_a$ be the law of the rooms where a step has the matrix $w\,(a+\g n)$ and the diagonal term is any real number. In each finite set of rooms that is symmetric under a mirror, and that contains at least one door on it, the theory without forces is reflection positive for this mirror if and only if
\begin{equation}\label{eq:time:a} -1\leq a\leq1 . \end{equation}
\end{theorem}
\begin{proof}
Let $y$ be a room of the future with a door on the mirror. The room behind the door is $\theta y$, and the step from it to $y$ is along $\nu$, because two rooms with a common door are mirror images. The two steps through the door contribute to $-\mathcal S$
\begin{equation}\label{eq:time:steps} w\,\bar\psi_{\theta y}(a+\g\nu)\psi_y+w\,\bar\psi_y(a-\g\nu)\psi_{\theta y} . \end{equation}
From \eqref{eq:time:theta} we have $\bar\psi_{\theta y}=\theta(\psi_y)\,\g\nu$ and $\psi_{\theta y}=\g\nu\,\theta(\bar\psi_y)$. The first term becomes $w\,\theta(\psi_y)(1+a\,\g\nu)\psi_y$. The second one is $-w\,\bar\psi_y(1-a\,\g\nu)\theta(\bar\psi_y)$, and when we exchange the two anticommuting factors the sign disappears. Hence $C$ consists of the blocks $w(1+a\,\g\nu)$ and of the transposed of $w(1-a\,\g\nu)$, one pair for each door on the mirror. The eigenvalues of $\g\nu$ are $\pm1$, and $C\geq0$ if and only if $|a|\leq1$. The other terms of the action are exchanged by $\theta$, as one sees with $\g\nu\,\g n\,\g\nu=-\g{(\theta n)}$, and Lemma~\ref{lem:time:cross} gives the result.
\end{proof}

Now we can say which parts of the law of Chapter~\ref{ch:law} come from the positivity. The weights of the doors come from the balance $\sum wn=0$. Positivity says that the part of a step that does not turn cannot be larger than the part that turns. It does not say that they are equal. The value $a=0$, i.e., the law with the turn only, is positive as well. But the two values $a=\pm1$ are special, because there the matrix $C$ has eigenvalues zero, i.e., one half of the spinor does not cross the mirror at all. This is the request that what arrives has been completely turned by the step. \emph{The law of the rooms uses all the freedom that positivity leaves to it}. The two signs are equivalent, since $D_{-a}=-\gamma_5D_a\gamma_5$ if the diagonal terms are $\pm6a$.

\begin{proposition}[straight crossing]\label{prop:time:straight}
Suppose that in a law between neighbours, which is respected by $\theta$, a field $\psi_y$ of the future is joined with some fields of the past, but not with its own image $\bar\psi_{\theta y}$. Then the theory is not reflection positive for $\theta$.
\end{proposition}
\begin{proof}
The diagonal block of $C$ for the field $\psi_y$ is zero. In a non-negative matrix, if a diagonal block is zero, its row and its column are zero, and then $\psi_y$ is not joined with the past.
\end{proof}

Think of a turnstile, where we can pass only if we face it. If each point can go through the mirror only obliquely, i.e., towards the image of another point, the norm of some state is negative. In the rooms the problem does not exist, because each step crosses exactly one mirror and it crosses it along the normal. This is the last statement of Prop.~\ref{prop:roo:doors}, and now we see what it is good for. In a crystal where matter lives on the corners a step is oblique with respect to many mirrors. We shall see in Chapter~\ref{ch:light} what this costs.

\begin{lemma}[two mirrors share no spinor]\label{lem:time:share}
Let $n\neq n'$ be unit vectors. If $\g n\,v=v$ and $\g{n'}\,v=v$, then $v=0$.
\end{lemma}
\begin{proof}
We have $\g{(n-n')}\,v=0$, and the square of this matrix is $|n-n'|^2\neq0$.
\end{proof}

If a step crossed two different mirrors, it could satisfy both of them only with a state that is turned at the same time by $n$ and by $n'$, and there is none. This is the deeper reason why a door is a piece of a single mirror.

\section{The theorem for matter}\label{sec:time:thm}
Matter without forces is a poor world. In the next chapters we shall put on the doors the matrices $U$ of the forces and a Higgs field, in the rooms the masses, and we shall add a fifth direction with a wall. It would be sad if one of these guests destroyed the positivity. We state here the result, which will be used when the guests arrive. The complete action is in Chapter~\ref{ch:action}, and it is described again, with the proof, in Appendix~\ref{app:positivity}.

\begin{theorem}[positivity in the rooms]\label{thm:time:pos}
Consider the theory of matter in the rooms, with the forces on the doors, the Higgs field on the doors, a real field on the corners, any number of layers in the fifth direction, and masses on the doors and on the edges of the rooms. Suppose that the coefficients $\beta_\ell$ of the forces are not negative, and that on each door the norm of the matrix of the masses is at most equal to the weight $w$ of the door. Then the theory is reflection positive for every mirror $n\cdot x=k$, in each finite set of rooms that is symmetric under this mirror and has open ends, for every value of the mass of the wall and for every value of the masses on the edges. The same is true if we add in each room an even polynomial in the matter fields of that room, of any degree, provided that $\theta$ sends the polynomial of a room to the one of its image.
\end{theorem}

The idea of the proof can be explained without formulas. The mirror divides the world in two halves, and everything that is inside a room belongs to one half. Three things touch the mirror. The steps through its doors have a matrix $C\geq0$, as in Theorem~\ref{thm:time:a}, where the masses on the doors are added to the weight $w$ and they must not make it negative. The loops of the forces around a triangle that lies on the mirror are cut by the mirror in two equal halves, i.e., in a road $V$ and its own image. Finally there are the bosons that live on the mirror itself. They are equal to their images, and when we keep them fixed the past and the future become independent. The average over their values is a sum of squares with positive weights.

\begin{corollary}\label{cor:time:24}
Each of the $24$ motions of $\TT$ is a possible direction of the time, and the mirrors do not distinguish them.
\end{corollary}
\begin{proof}
There is a mirror for each motion and each integer, and the motions $n$ and $-n$ have the same mirrors with the opposite future. The group $\Mir$ exchanges the $24$ motions.
\end{proof}

In Principle 4 we said that one of the directions is time. The theorem says that the crystal offers $24$ equivalent choices, and Theorem~\ref{thm:time:one} says that, if the world is round from far away, we can take only one of them. We \emph{choose} the motion that does nothing, $n=1$. It was the most neglected element of the group of the tetrahedron, and in Chapter~\ref{ch:crystal} we saw that it generates the fourth dimension. The choice is a matter of name, because the others are equivalent. That there is a mirror at all, i.e., that the world is quantum mechanical, is an assumption.

\section{Why the extreme choice is a good one}\label{sec:time:extreme}
We close with a result that connects the bound \eqref{eq:time:a} with the number of the families. It uses the wall of Chapter~\ref{ch:families}, thus the reader may prefer to come back to it later. A wall in a fifth direction, with a mass $m$, selects some of the waves of the law. For the law $D=R+A$ of the rooms the light waves on the wall are the common waves of the two parts, with $R\psi=\lambda\psi$ and $A\psi=0$, and with $m-2<\lambda<m$. The value $\lambda=0$ belongs to the constant wave, $\lambda=2$ to three waves, and the next value is $4$. For $2<m<4$ the wall keeps the three waves and nothing else.

\begin{proposition}[why not less]\label{prop:time:window}
For $0<a\leq1$ let $D_a=aR+A$, with the diagonal term $6a$. On a wall of mass $m$ the light waves are exactly the three waves with $\lambda=2$, and the bulk of the fifth direction has a gap, if and only if $a>\frac12$ and $2<m<4a$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:wal:square} we have $D^\dagger D=R^2+G$ with $G=RA-AR-A^2\geq0$. Hence $D_a^\dagger D_a=a^2R^2+G_a$, where
\begin{equation}\label{eq:time:Ga} G_a=a(RA-AR)-A^2=a\,G+(1-a)(-A^2)\geq0 , \end{equation}
because $-A^2=A^\dagger A\geq0$. Moreover $G_a\psi=0$ implies $G\psi=0$. The proofs of Theorem~\ref{thm:wal:sieve} and of Prop.~\ref{prop:wal:gap} use only these facts, thus they hold with $aR$ in the place of $R$ and $G_a$ in the place of $G$. By Theorem~\ref{thm:wal:three} the values of $\lambda$ are even numbers. The light waves are the common waves with $m-2<a\lambda<m$, and there is a gap if and only if $m$ is different from all the numbers $a\lambda$ and $a\lambda+2$. The constant wave must be absent, hence $m>2$. The three waves must be present, hence $2a<m<2a+2$. The waves with $\lambda=4$, which appear in the list \eqref{eq:law:sixteen}, must be absent, hence $m<4a$ or $m>4a+2$, and the second case is excluded by $m<2a+2$. If $m<4a$ the larger values of $\lambda$ are absent too. Since $4a\leq2a+2$, there remains $2<m<4a$.
\end{proof}

The interval has length $4a-2$ (Fig.~\ref{fig:time:window}). If the turn is accompanied by too little of the rest, i.e., for $a\leq\frac12$, no wall can separate the three waves from the others. When $a$ grows the interval becomes larger, and it is the largest possible exactly at $a=1$, where the positivity stops us. This is not a derivation of $a=1$. But the two halves of Principle 4, that seemed to have little in common, agree on the same number.

\begin{figure}[t]\centering
\begin{tikzpicture}[scale=1.0,line cap=round]
\fill[bookgold!35] (2.5,1.7)--(5,1.7)--(5,3.4)--cycle;
\fill[black!10] (5,0) rectangle (6.4,3.75);
\draw[->,>=Stealth] (0,0)--(6.8,0) node[right]{$a$};\draw[->,>=Stealth] (0,0)--(0,4.0) node[above]{$m$};
\draw[bookblue,line width=1.1pt] (0,1.7)--(5,1.7);\draw[bookblue,line width=1.1pt] (0,0)--(5,3.4);
\draw[kA,line width=1.2pt] (5,0)--(5,3.75);
\node[left,font=\small] at (0,1.7){$2$};\node[left,font=\small] at (0,3.4){$4$};\draw (-.06,3.4)--(.06,3.4);
\draw (2.5,.06)--(2.5,-.06) node[below,font=\small]{$\frac12$};\node[below,font=\small] at (5,-.02){$1$};\node[below left,font=\small] at (0,0){$0$};
\node[font=\small] at (4.22,2.12){three waves};
\node[font=\small,rotate=34] at (1.35,1.15){$m=4a$};\node[font=\small] at (1.0,1.92){$m=2$};
\node[font=\small,align=center] at (5.72,1.2){negative\\norms};
\end{tikzpicture}
\caption{The mass $m$ of the wall for which three waves, and no others, are light, as a function of the part $a$ of the step that does not turn. The positivity stops $a$ at the value $1$, where the interval is the largest.}\label{fig:time:window}
\end{figure}

\enlargethispage{3\baselineskip}
\begin{status}
\textbf{Proved.} In a world whose correlations are round and vanish at infinity, a positive mirror reverses at most one direction, for fields of any spin (Theorem~\ref{thm:time:one}), and matter needs a mirror (Prop.~\ref{prop:time:want}). Two parallel positive mirrors give a positive translation, and an energy that is not negative if the correlations are bounded (Prop.~\ref{prop:time:clock}). For the steps $w(a+\g n)$ positivity is equivalent to $|a|\leq1$ (Theorem~\ref{thm:time:a}). The theory of matter with forces, Higgs field and masses is positive for all the mirrors, in finite sets of rooms with open ends (Theorem~\ref{thm:time:pos}, Appendix~\ref{app:positivity}).

\textbf{Assumed.} That the world has a mirror of time, i.e., that it is quantum mechanical. That the correlations are round from far away and that distant things are independent, when we use Theorem~\ref{thm:time:one}. The bound on the masses of the doors. The choice of one of the $24$ equivalent directions.

\textbf{Not derived.} The value $a=1$. Positivity allows an interval, and $a=1$ is its end.

\textbf{Open.} The limit of large distances with the forces, where the roundness is not proved but only expected, by the arguments of Chapter~\ref{ch:light}. Why there is a mirror.
\end{status}

\section*{Notes and sources}
\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The positivity under reflections and the way back to quantum mechanics are due to Osterwalder and Schrader \cite{Osterwalder1973}. For the passage from the rotations to the group of Lorentz see Klein and Landau \cite{Klein1983} and Fr\"ohlich, Osterwalder and Seiler \cite{Frohlich1983}, and for the general mathematical theory the book of Neeb and \'Olafsson \cite{Neeb2018}. For gauge theories on a hypercubic lattice with the fermions of Wilson the positivity was proved by L\"uscher \cite{Luscher1977} and by Osterwalder and Seiler \cite{Osterwalder1978}, see also Menotti and Pelissetto \cite{Menotti1987}. That the matrix of the couplings through the mirror decides the positivity is known, in similar settings, from Jaffe and Janssens \cite{Jaffe2016,Jaffe2017}.

The functions of the sum of two vectors that are positive and depend only on the length were studied by Nussbaum \cite{Nussbaum1972}, so that the scalar case of the triangle should be considered as known. The question of why there is only one time has a long history, with different hypotheses and different answers \cite{vanDam2001,Mankoc2002,Greensite1993,Craig2009,Bars1998,Thrussell2026}.

The positivity of a spinor in the chambers between the mirrors, with the forces integrated, and the importance of the straight crossing are in Cox \cite{Cox2026}, who includes the case of the $48$ rooms. In his work the forces live on the bonds between the points of the lattice, while here they live on the doors. Kulkarni \cite{Kulkarni2026} studies positive fermions on the points of the same lattice, and the loss of symmetry that they require.

\part{Matter and Light}
\chapter{Three Families}\label{ch:families}
\begin{chapterabstract}
Matter exists in three copies, and nobody knows why. In this chapter we put the rooms next to a wall, in a direction that is not a direction of our space, and we ask which waves remain attached to it. The answer is decided by the square of the law of motion. When the mass of the wall is between $2$ and $4$, and without forces, the waves are three. They are the three axes of a room that remain when the direction of the hole is taken away.
\end{chapterabstract}

\section{The copies}\label{sec:wal:copies}
The things that we touch are made of three particles, i.e., of two quarks, called $u$ and $d$, and of the electron. If we add the neutrino, which is emitted when a nucleus decays, we have a complete family, and one could think that nature had everything it needed. Instead there is a second family and there is a third one. The muon has the same charge as the electron and the same spin, it feels the same forces, and it is two hundred times heavier. The tau is heavier again. The same happens to the quarks. The copies live for a very short time, and then they become members of the first family, as if the world remembered three drafts of the same text and used only one.

In the Standard Model the number three is written by hand. It could be one or five, and the equations would be equally good. We look for a reason, and our crystal suggests where to look. In Chapter~\ref{ch:kinds} we found that a corner can be of four kinds, and that there are exactly three waves with the values $\pm1$ on the kinds, besides the constant one. Four minus one is three. But a wave on the kinds is not yet a particle. At the end of Chapter~\ref{ch:law} we saw the difficulty. The law of motion pays a toll $R$, and of the sixteen waves on which the turn $A$ vanishes only the constant one travels for free. The three waves that we would like to call families are there, on the second step of the stairs, with the value $\lambda=2$ of the toll. Their mass is of the order of the inverse size of the crystal, and nobody will ever see them.

Hence we need a device that lets the second step pass and stops the first one. Such a device has been known in physics since 1992. It is a wall.

\section{A wall, for a reader who has never seen one}\label{sec:wal:toy}
Let us forget the crystal for a moment. A particle moves on a line with coordinate $s$, and it has a mass $M(s)$ that changes from place to place. We look for a state at rest, i.e., for a solution of
\begin{equation}\label{eq:wal:toy} \Bigl(\gamma_5\frac{d}{ds}+M(s)\Bigr)\psi(s)=0 ,\qquad\gamma_5^2=1 . \end{equation}
The matrix $\gamma_5$ has the eigenvalues $+1$ and $-1$, which we call the two hands. On a state with a definite hand $\gamma_5=\pm1$ the equation is elementary, and its solution is
\begin{equation}\label{eq:wal:toysol} \psi(s)=\exp\Bigl(\mp\int_0^sM(s')\,ds'\Bigr)\psi(0) . \end{equation}
If $M$ is a positive constant, the solution grows without limit in one of the two directions, for both hands. It cannot be a state. A massive particle cannot be at rest for free, and we knew it.

Now let the mass change its sign, negative on the left and positive on the right (Fig.~\ref{fig:wal:kink}). For $\gamma_5=+1$ the solution decreases on both sides of the point where $M=0$, and it is a good state, which lives near this point and nowhere else. For $\gamma_5=-1$ it grows on both sides, and there is no state. \emph{The place where a mass changes its sign holds a massless particle, and it holds only one of the two hands.}\index{domain wall} The particle is free to move in all the other directions, those along the wall, and there it is massless. Someone who lives on the wall and cannot leave it would see a world with a definite handedness, and he would not find in his world any reason for it.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round,>=Stealth,scale=.93]
\begin{scope}
\fill[bookblue!6] (0,-1.5) rectangle (2.6,2);
\draw[->] (-2.6,0)--(2.75,0) node[right] {$s$};
\draw[bookblue,line width=1.3pt] plot[domain=-2.5:2.5,samples=60] (\x,{1.15*tanh(1.6*\x)});
\node[bookblue,font=\small] at (1.75,1.5) {$M(s)$};
\draw[bookgold,line width=1.8pt] plot[domain=-2.5:2.5,samples=80] (\x,{1.75*(1/cosh(1.6*\x))});
\node[font=\small,text=bookgold!80!black] at (-1.3,1.5) {$\gamma_5=+1$};
\node[font=\small,align=center] at (0,-2.05) {a mass that changes sign};
\end{scope}
\begin{scope}[xshift=6.3cm]
\foreach \n/\t in {1/14,2/6,3/6,4/6,5/6}{\fill[bookblue!\t] ({-2.4+.85*(\n-1)},-1.5) rectangle ({-2.52+.85*\n},1.75);\node[font=\scriptsize] at ({-2.03+.85*(\n-1)},-1.28) {$n=\n$};}
\draw[line width=2.2pt,bookblue] (-2.5,-1.5)--(-2.5,1.75);
\foreach \n/\h in {1/2.3,2/1.15,3/.575,4/.2875,5/.144}{\fill[bookgold] ({-2.25+.85*(\n-1)},-1.05) rectangle ({-1.82+.85*(\n-1)},{-1.05+\h});}
\node[font=\small,align=center] at (0,-2.05) {the same thing with layers};
\node[font=\small] at (2.15,.1) {$\cdots$};
\end{scope}
\end{tikzpicture}
\caption{On the left, the mass (blue) is negative on one side and positive on the other, and a state with one hand (gold) lives where it vanishes. On the right, the line is replaced by layers, and beyond the first layer there is nothing. The end of the layers plays the role of the change of sign, and a wave on the wall is multiplied by the same factor at each layer. In the drawing the factor is $\frac12$, which is the one of the three families for $m=\frac52$. For $m=3$ it is zero, and the three waves live in the first layer only.}\label{fig:wal:kink}
\end{figure}

In a crystal the line becomes a sequence of layers $n=1,2,3,\dots$, and we do not even need two regions. It is enough that the layers end. A state that is multiplied by a number $\mu$ at each layer, $\psi_{n+1}=\mu\psi_n$, exists near the end if $|\mu|<1$ and it does not exist if $|\mu|\geq1$. All the rest of this chapter is contained in this remark, together with a question. How large is $\mu$ for each wave of the crystal of the rooms?

\section{The fifth principle}\label{sec:wal:principle}
We take many copies of the crystal, i.e., the layers, and in each room of each layer there is a spinor $\psi_n$. The layers are not a new dimension for the forces, which will be the same in all the layers. We can think of them as pages of the same map. A particle goes from a page to the next with the same rule that it uses inside a page. In Chapter~\ref{ch:law} a step with normal $n$ carries the matrix $w\,(1+\g n)$. Along the layers the role of $\g n$ is played by $\pm\gamma_5$, which is the fifth matrix with square one which anticommutes with the other four, and the weight is $w=\frac12$. We set\index{layers}\index{mass of the wall}
\begin{equation}\label{eq:wal:P} P_\pm=\tfrac12(1\pm\gamma_5) . \end{equation}
There are two more steps, thus the number $6$ of the law becomes $6+\frac12+\frac12$. Then we subtract a number $m$, and we obtain
\begin{equation}\label{eq:wal:five} (D+1-m)\,\psi_n-P_+\,\psi_{n+1}-P_-\,\psi_{n-1}=0\qquad(n\geq1),\qquad\psi_0=0 . \end{equation}
The condition $\psi_0=0$ says that there is nobody before the first layer. In all this chapter the number of the layers is infinite. In Chapter~\ref{ch:mirrorfam} we shall pay the bill for this simplification.

\begin{principle}{5}{There is a wall}
The rooms exist in many layers, that end at a wall. Matter goes from a layer to the next as it goes from a room to the next, with $\gamma_5$ in the place of the normal and with the weight $\frac12$, and it has a constant negative mass $-m$, with
\[ 2<m<4 . \]
The side on which the layers end, and with it the hand of the matter on the wall, is chosen.
\end{principle}

This is the least noble of our principles, and we say it openly. The first four ask something natural, and here we ask for an object. The solid does not tell us that there is a wall, it does not tell us the interval, and it does not prefer one hand. What the principle has in its favour is an economy. We make one choice in a short list of intervals, all of length two, and we receive from it a number of particles, their hands and their momenta. As we shall see, with the interval $0<m<2$ the same crystal has one family. An inhabitant of the crystal who counts three families can therefore exclude some of the intervals, but he cannot explain the one in which he lives. The weight $\frac12$ is also a choice. With a weight $\frac\rho2$ the window that we find below would have length $2\rho$ instead of $2$.

\section{The square of the law}\label{sec:wal:square}
The operator of the law is $D=R+A$, where $R$ is the toll and $A$ is the turn. We recall from Prop.~\ref{prop:law:RA} that $R$ is hermitian and commutes with $\gamma_5$, that $A$ is antihermitian and anticommutes with $\gamma_5$, and that $R\geq0$. In the continuum the square of the operator of Dirac is the one of a wave, and the spin disappears. What is the square of $D$? We compute
\begin{equation}\label{eq:wal:G} D^\dagger D=(R-A)(R+A)=R^2+G,\qquad G=RA-AR-A^2 , \end{equation}
and a pessimist would say that $G$ can be anything, since it contains a product with no definite sign. The crystal is kinder than this.

\begin{theorem}[the square]\label{thm:wal:square}
Without forces $G\geq0$. More precisely, there are orthogonal projectors $\Pi_1,\dots,\Pi_4$, one for each kind, with
\begin{equation}\label{eq:wal:G12} D^\dagger D=R^2+12\sum_{i=1}^4\Pi_i . \end{equation}
As a consequence, for every real number $a$ and every $\psi$,
\begin{equation}\label{eq:wal:pyth} \norm{(D-a)\psi}^2=\norm{(R-a)\psi}^2+\langle\psi,G\psi\rangle . \end{equation}
If $D\psi=a\psi$ then $R\psi=a\psi$ and $A\psi=0$. Moreover $R$ preserves the space of the solutions of $A\psi=0$.\index{square of the law}
\end{theorem}
\begin{proof}
In $G$ there are the products of two steps. For two doors $i$ and $j$, both opposite to a corner, the products that come from $A^2$ give $\g{n_i}\,\g{n_j}+\g{n_j}\,\g{n_i}$, which vanishes because the normals are orthogonal, and those that come from $RA$ and $AR$ cancel each other, because without forces the order of the two steps is not important. Hence only the products with the fifth door survive, and these products turn around a triangle with six rooms. Two steps are one third of the walk, and the spin comes with them, turned by $120^\circ$. The computation is in Appendix~\ref{app:waves}, and it gives
\begin{equation}\label{eq:wal:GC} G=2\sum_{i=1}^4\bigl(1-\g{\nu_i}\bigr)\bigl(1+C_i+C_i^{-1}\bigr),\qquad\nu_i=\sigma-s_i , \end{equation}
where $C_i$ is the unitary operator that makes these two steps. It satisfies $C_i^3=1$, and it commutes with $\g{\nu_i}$. The sum $1+C_i+C_i^{-1}$ is three times a projector, $1-\g{\nu_i}$ is twice a projector because $\nu_i$ is a unit vector, and the product of two projectors that commute is a projector. This is \eqref{eq:wal:G12}. We do not ask that the four $\Pi_i$ commute with each other, because a sum of projectors is in any case not negative.

For \eqref{eq:wal:pyth} it is enough to write $(D-a)^\dagger(D-a)=D^\dagger D-2aR+a^2$. If $D\psi=a\psi$ both terms on the right of \eqref{eq:wal:pyth} are zero, thus $R\psi=a\psi$ and $A\psi=D\psi-R\psi=0$. Finally, let $A\psi=0$. Then $\langle\psi,G\psi\rangle=-\langle\psi,AR\psi\rangle=\langle A\psi,R\psi\rangle=0$, and since $G\geq0$ we have $G\psi=0$, i.e., $AR\psi=0$.
\end{proof}

The theorem of Pythagoras says that two orthogonal quantities do not help each other and do not disturb each other. Formula \eqref{eq:wal:pyth} is of this type. The toll and the turn, which act together in $D$, separate in the square, and a wave that wants to satisfy the law must satisfy the two parts one by one. \emph{There is no compensation between the toll and the turn.} The reason is the number three hidden in the triangles of the crystal, i.e., $1+C+C^{-1}$ is never negative, because the sum of the three cube roots of one is zero.

\section{The wall is a sieve}\label{sec:wal:sieve}
Without forces it is enough to study waves, i.e., fields with $\psi_{x+t}=e^{ip\cdot t}\psi_x$ for all the translations $t\in\La$. The momentum $p$ is real, and for each $p$ the field in one layer has $48\cdot4=192$ components. A \emph{light wave on the wall}\index{light wave} is a solution of \eqref{eq:wal:five} with $\sum_n\norm{\psi_n}^2<\infty$, i.e., with a finite norm along the layers.

\begin{theorem}[the sieve]\label{thm:wal:sieve}
Without forces, the light waves on the wall with momentum $p$ have $\gamma_5=+1$ in all the layers. They correspond to the vectors $v$ with $\gamma_5v=v$ and
\begin{equation}\label{eq:wal:win} Av=0,\qquad Rv=\lambda v,\qquad m-2<\lambda<m , \end{equation}
and to their sums. The wave of $v$ is $\psi_n=(\lambda+1-m)^{n-1}v$.
\end{theorem}
\begin{proof}
Let $u_n$ and $v_n$ be the parts of $\psi_n$ with $\gamma_5=1$ and $\gamma_5=-1$, and let $B=R+1-m$. Since $B$ commutes with $\gamma_5$ and $A$ exchanges the two hands, \eqref{eq:wal:five} becomes
\begin{equation}\label{eq:wal:mix} u_{n+1}=Bu_n+Av_n,\qquad v_{n-1}=Bv_n+Au_n,\qquad v_0=0 . \end{equation}
We bring all the terms to one side, we take the squares of the norms and we sum over $n\geq1$. By \eqref{eq:wal:pyth}, with $a=m-1$, the terms that contain only $\psi_n$ give $\norm{B\psi_n}^2+\langle\psi_n,G\psi_n\rangle$. In the mixed terms $A$ appears in
\begin{multline*} -2\,\Real\sum_{n\geq1}\bigl(\langle u_{n+1},Av_n\rangle+\langle v_{n-1},Au_n\rangle\bigr)\\=-2\,\Real\sum_{n\geq1}\bigl(\langle u_{n+1},Av_n\rangle+\langle v_n,Au_{n+1}\rangle\bigr) , \end{multline*}
where we used $v_0=0$. This is zero, because $A$ is antihermitian and hence $\langle v_n,Au_{n+1}\rangle$ is minus the conjugate of $\langle u_{n+1},Av_n\rangle$. There remains
\begin{equation}\label{eq:wal:sumsq} 0=\sum_{n\geq1}\Bigl(\langle\psi_n,G\psi_n\rangle+\norm{u_{n+1}-Bu_n}^2+\norm{v_{n-1}-Bv_n}^2\Bigr) . \end{equation}
A sum of terms that are not negative is zero only if each of them is zero. Thus $u_{n+1}=Bu_n$ and $v_{n-1}=Bv_n$, and by \eqref{eq:wal:mix} $Av_n=0$ and $Au_n=0$. The two hands do not speak to each other any more.

For the hand $-1$ we have $Bv_1=0$ and $Bv_2=v_1$, hence $B^2v_2=0$. But $B$ is hermitian, and so $\norm{Bv_2}^2=\langle v_2,B^2v_2\rangle=0$, i.e., $v_1=0$. Now we can repeat the argument from the second layer, and all the $v_n$ vanish.

For the hand $+1$ we have $Au_1=0$ and $u_n=B^{n-1}u_1$. By Theorem~\ref{thm:wal:square} the operator $R$ preserves the space where $A$ vanishes, and we can write $u_1$ as a sum of orthogonal vectors with $Rv=\lambda v$. Each of them is multiplied by $\lambda+1-m$ at each layer, and the norm is finite if and only if all these factors are smaller than one in modulus, i.e., $m-2<\lambda<m$.
\end{proof}

The mechanism is the one of the layers in Fig.~\ref{fig:wal:kink}, and the theorem adds that nothing else can happen. For the hand that survives, a wave with toll $\lambda$ has on the layers the mass $M=m-\lambda$ of Section~\ref{sec:wal:toy}. If $\lambda>m$ the mass has the wrong sign, and the wave grows when it goes away from the wall. If $\lambda<m-2$ the factor $\lambda+1-m$ is smaller than $-1$, and the wave grows while it changes its sign at each layer. This second limit exists only because there are layers instead of a line. A wave is accepted by the wall if it solves the equation of Dirac exactly, $Av=0$, and if its toll $\lambda$ falls in a window of length two whose upper end is $m$. \emph{The wall is a sieve for the values of the toll, and $m$ is the hand that moves the sieve.}

\section{Why exactly three}\label{sec:wal:three}
Now we must know the waves with $Av=0$, and their tolls. For the constant wave $\lambda=0$, and it is light on the wall for $0<m<2$. When $m$ grows beyond $2$ it leaves the wall. Who comes in its place?

\begin{theorem}[exactly three]\label{thm:wal:three}
Without forces, let $v\neq0$ be a wave with $Av=0$ and $Rv=\lambda v$.\index{three families}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The number $\lambda$ is one of $0,2,4,6,8,10,12$.
\item If $\lambda=0$ the wave is constant. The waves with $\lambda=2$ are exactly the sums of the fields
\begin{equation}\label{eq:wal:waves} \psi_x=\g{u_j(x)}\;\eta,\qquad u_j=\tfrac12\sum_{i=1}^4\chi_j(i)\,s_i\qquad(j=1,2,3) , \end{equation}
with a constant spinor $\eta$. Their momenta are $K_1,K_2,K_3$.
\end{enumerate}
Hence for $2<m<4$ there are three light waves on the wall, one for each axis $u_j$ of the room, and no other one.
\end{theorem}

The complete proof is in Appendix~\ref{app:waves}. We explain here how it goes, because it is a small journey in the crystal and it uses all that we know of the rooms.

\subsection{Around one hole} There are $16$ rooms around a hole $c$, and they are obtained from one of them by changing the sign of some of the vectors $s_1,\dots,s_4$. The four doors opposite to the corners connect these rooms among themselves, and the fifth door goes out. It is therefore difficult to study the sixteen rooms alone. But the equation $A\psi=0$ says
\begin{equation}\label{eq:wal:fifth} \psi_{\text{behind the fifth door}}=\tfrac12\,\g\sigma\sum_{i=1}^4\g{s_i}\,\psi_{\text{behind the door }i} . \end{equation}
\emph{The fifth door is decided by the other four.} We can use this equation to eliminate it, and the toll becomes an operator on sixteen rooms, i.e., a finite matrix. On these rooms any field is a combination of products of different matrices $\g{s_i}$, which act on constant spinors. The products with $k$ factors behave as the forms of degree $k$ in four dimensions, and the steps become reflections, i.e., the ones in the directions $s_1,\dots,s_4$ and the one in the direction $\sigma$. The first four, together, have the value $4-2k$ on the forms of degree $k$, the last one has the values $\pm1$, and it counts twice. Therefore
\begin{equation}\label{eq:wal:lam} \lambda=6-(4-2k)\mp2=\begin{cases}2k&\text{for the forms without }\sigma,\\2k+4&\text{for the forms that contain }\sigma,\end{cases} \end{equation}
and this is part (a). The toll of a wave is an integer because it is a count, i.e., it counts mirrors.

\subsection{From hole to hole} For $\lambda=2$ we have $k=1$, and the form does not contain $\sigma$. Thus around each hole
\begin{equation}\label{eq:wal:loc} \psi_x=\sum_{i=1}^4\g{s_i}\,a_i(c),\qquad\sum_{i=1}^4a_i(c)=0 , \end{equation}
with four spinors $a_i(c)$, and $\psi$ does not change through the fifth door. We have to glue these solutions, which at the beginning could be different around each hole. We walk around a triangle with six rooms. In such a walk three of the four corners of the room remain at their place, and the fourth one, which has always the same kind, visits the vertices of an equilateral triangle and comes back. Since $\psi$ comes back to itself, the sum of its three changes is zero. All the smallest triangles made by corners of one kind appear in this way, and they generate all the closed walks among these corners. This is the condition for a potential, and we conclude that there is a function $G$ on the corners, which has nothing to do with the operator $G$ of the square, with
\begin{equation}\label{eq:wal:pot} \psi_x=\sum_{P\in x}G(P) , \end{equation}
where the sum is over the four corners of the room. \emph{A wave with toll $2$ is made by something that lives on the corners.} If its momentum is different from $0,K_1,K_2,K_3$, then $G(P)=e^{ip\cdot P}g$ with a constant spinor $g$, and the condition $\sum a_i=0$ becomes $\g\tau\,g=0$ with a real vector $\tau$. But $(\g\tau)^2=\abs\tau^2$, hence $g=0$ unless $\tau=0$. The vector vanishes for the three types of holes only if the momentum is one of the four that we have excluded. There remain these four, where $G$ is linear in $P$, multiplied by a character of the kinds. Three frames of axes, one for each type of hole, are enough to fix the linear function up to a spinor $\eta$, and we find $G(P)=\chi_j(P)\,\g P\,\eta$, which is \eqref{eq:wal:waves} up to a factor two.

\subsection{Three from four} The proof has a simple moral. The four kinds have four characters. The constant one is the wave with $\lambda=0$, and the other three have $\lambda=2$. The wall with $0<m<2$ keeps the constant and throws away the three, and the one with $2<m<4$ does the opposite.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round,>=Stealth,x=.69cm]
\fill[bookgold!30] (1,-.45) rectangle (3,2.15);
\draw[bookgold!80!black,line width=.8pt] (1,-.45)--(1,2.15) (3,-.45)--(3,2.15);
\draw[bookgold!80!black,<->] (1,2.35)--(3,2.35);\node[above,font=\small] at (2,2.35) {window for $m=3$};
\draw[->,thick] (-.8,0)--(13.2,0) node[right] {$\lambda$};
\foreach \l in {0,2,...,12}{\draw[thick] (\l,.08)--(\l,-.08) node[below,font=\small] {$\l$};}
\shade[ball color=gray!45] (0,.45) circle(.15cm);
\shade[ball color=kA] (2,.45) circle(.15cm);\shade[ball color=kB] (2,.95) circle(.15cm);\shade[ball color=kC] (2,1.45) circle(.15cm);
\foreach \y in {.45,.95,1.45}{\shade[ball color=gray!45] (4,\y) circle(.15cm);\shade[ball color=gray!45] (8,\y) circle(.15cm);\shade[ball color=gray!45] (10,\y) circle(.15cm);}
\shade[ball color=gray!45] (6,.45) circle(.15cm);\shade[ball color=gray!45] (6,.95) circle(.15cm);\shade[ball color=gray!45] (12,.45) circle(.15cm);
\foreach \l/\h in {0/+,2/-,4/+,6/-,8/+,10/-,12/+}{\node[font=\small] at (\l,-.95) {$\h$};}
\node[font=\small,anchor=east] at (-.6,-.95) {hand};
\end{tikzpicture}
\caption{The sixteen waves on which the turn $A$ vanishes, and their tolls. The wall accepts the ones in a window of length two, which moves with $m$. For $m=3$ the three waves of the families are in the middle of the window, and the others are outside. The sign in the last line is the handedness on the wall, relative to the one of the constant wave.}\label{fig:wal:ladder}
\end{figure}

\section{The three axes of a room}\label{sec:wal:axes}
The waves \eqref{eq:wal:waves} can be seen (Fig.~\ref{fig:wal:axes}). In each room there are the four orthonormal vectors $s_i$ from the hole to the corners, and in Prop.~\ref{prop:roo:axes} we replaced them by another orthonormal frame, made of
\begin{equation}\label{eq:wal:frame} \sigma=\tfrac12(s_1+s_2+s_3+s_4),\quad u_1,\ u_2,\ u_3 . \end{equation}
The vector $\sigma$ goes from the hole towards the tetrahedron of the corners. The vector $u_j$ is the difference between the middles of two opposite edges of the tetrahedron, since $\chi_j$ is $+1$ on two corners and $-1$ on the other two. \emph{The three families are the three axes of the room that remain when we take away the direction of the hole.} We can also say that a family is a way to divide four corners in two pairs, or a pair of opposite edges of a tetrahedron. All these are the same three objects.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line join=round,line cap=round,>=Stealth]
\begin{scope}
\draw[gray!40] (-1.844,-1.427)--(-1.844,1.204)--(-0.494,1.730)--(1.844,1.427)--(1.844,-1.204)--(0.494,-1.730)--cycle (0.494,-1.730)--(0.494,0.901)--(1.844,1.427) (0.494,0.901)--(-1.844,1.204);
\draw[gray!40,densely dashed] (-1.844,-1.427)--(-0.494,-0.901)--(-0.494,1.730) (-0.494,-0.901)--(1.844,-1.204);
\fill[bookblue,opacity=.07] (-1.844,1.204)--(0.494,-1.730)--(1.844,1.427)--cycle;
\draw[black!55,line width=.8pt] (-1.844,1.204)--(-0.494,-0.901)--(0.494,-1.730)--(1.844,1.427)--cycle (-1.844,1.204)--(0.494,-1.730) (-0.494,-0.901)--(1.844,1.427);
\draw[->,kA,line width=1.9pt] (-1.169,0.152)--(1.169,-0.152);\draw[->,kB,line width=1.9pt] (-0.675,-0.263)--(0.675,0.263);\draw[->,kC,line width=1.9pt] (0,-1.315)--(0,1.315);
\node[kA,below=3pt,font=\small] at (.8,-.12) {$u_1$};\node[kB,above=1pt,font=\small] at (.6,.25) {$u_2$};\node[kC,left,font=\small] at (0,.9) {$u_3$};
\foreach \x/\y in {-1.844/1.204,-0.494/-0.901,0.494/-1.730,1.844/1.427}{\shade[ball color=gray!70] (\x,\y) circle(.13);}
\draw[bookgold,line width=1.6pt,->] (-3.0,2.31)--(-2.2,1.7);\draw[bookgold,line width=1.2pt,densely dotted] (-2.2,1.7)--(-.2,.15);
\draw[thick,fill=white] (-3.05,2.35) circle(.11);\node[left,font=\small] at (-3.15,2.35) {hole};\node[font=\small,text=bookgold!75!black] at (-2.85,1.75) {$\sigma$};
\end{scope}
\begin{scope}[xshift=4.0cm,yshift=-.1cm]
\node[font=\small] at (.7,1.75) {$\sigma,u_1,u_2,u_3$ orthonormal};
\node[font=\small,align=center] at (.7,.95) {through the fifth door\\$u_j\mapsto u_j$};
\node[font=\small,align=center] at (.7,-.15) {through the door $i$\\$u_j\mapsto u_j-\chi_j(i)\,s_i$};
\node[draw=bookblue!50,rounded corners,font=\small,inner sep=6pt] at (.7,-1.35) {family $j$:\quad$\psi_x=\g{u_j(x)}\,\eta$};
\end{scope}
\end{tikzpicture}
\caption{The four corners of a room are alternate vertices of a cube, and the three axes $u_1,u_2,u_3$ join the middles of opposite edges of the tetrahedron. The hole is outside of the space of the cube, along $\sigma$. A family is a spinor turned by one of the axes.}\label{fig:wal:axes}
\end{figure}

It is instructive to verify \eqref{eq:wal:waves} by hand. By Prop.~\ref{prop:roo:axes} the vector $u_j$ does not change through the fifth door, and it becomes $u_j-\chi_j(i)s_i$ behind the door $i$. The toll of the wave is then
\[ 6\,u_j-2\,u_j-\sum_i\bigl(u_j-\chi_j(i)s_i\bigr)=\sum_i\chi_j(i)s_i=2\,u_j . \]
The toll $2$ is the length of the vector of the four signs, i.e., $\sqrt{1+1+1+1}$. In the same way, with $\hat v=\g v$, the turn is
\[ -2\hat\sigma\hat u_j+\sum_i\hat s_i\bigl(\hat u_j-\chi_j(i)\hat s_i\bigr)=-2\hat\sigma\hat u_j+2\hat\sigma\hat u_j-\sum_i\chi_j(i)=0 . \]
The two lines use only that $\sum_is_i=2\sigma$ and that $\chi_j$ has zero sum.

\subsection{The complete list} The same computation, with more axes, gives all the levels of the ladder in Fig.~\ref{fig:wal:ladder}.

\begin{proposition}[sixteen waves]\label{prop:wal:sixteen}
Let $S$ be a subset of the three axes, and let $\hat u_S$ be the product of the $\hat u_j$ with $j\in S$. Then $A$ vanishes on the waves $\hat u_S\,\eta$ and $\hat\sigma\hat u_S\,\eta$, and the values of $R$ are
\begin{equation}\label{eq:wal:sixteen} \lambda=2\,\abs S\quad\text{for }\hat u_S\,\eta,\qquad\lambda=2\,\abs S+6\quad\text{for }\hat\sigma\hat u_S\,\eta . \end{equation}
The momentum of both is the sum of the $K_j$ with $j\in S$. Their numbers, for $\lambda=0,2,\dots,12$, are
\begin{equation}\label{eq:wal:seq} 1,\ 3,\ 3,\ 2,\ 3,\ 3,\ 1 . \end{equation}
\end{proposition}
The proof is in Appendix~\ref{app:waves}. The sequence is $1,3,3,1$ written twice, the second time three places further, and the two copies overlap in the middle. The three axes are a small set of tools, and each wave uses some of them. The families are the waves that use exactly one. The theorem above says that the list is complete for $\lambda=0$ and $\lambda=2$. For the other values we know by calculation that at the momenta $0,K_1,K_2,K_3$ there is nothing else, and in a search on other momenta we did not find other waves. The number sixteen should not be confused with the sixteen members of a family, which we shall meet in Chapter~\ref{ch:family} and that come from the edges.

If we move $m$, the wall holds one, three, three, two, three, three and one waves. Is three then so special? It appears four times in the list, and only in the first of them are the waves the simple ones, which carry one axis each. But we do not claim that the interval is derived.

\section{Three equal cones}\label{sec:wal:cones}
A light wave deserves its name if it moves as light, i.e., with the same speed in all the directions, and the three families should have the same speed.

\begin{proposition}[three equal cones]\label{prop:wal:cones}
Let the momentum be $p=K_j+q$ with $q$ small. At the first order in $q$ the operator $D$ acts on the waves $\hat u_j\,\eta$ as
\begin{equation}\label{eq:wal:cone} 2+\tfrac i2\,\g q , \end{equation}
where the matrix acts on $\eta$. On the constant wave it is $-\frac i2\,\g p$. Hence the three cones are round, with the slope of the constant wave. On the wall the three waves have the same hand, which is opposite to the one of the constant wave.
\end{proposition}
The proof is in Appendix~\ref{app:waves}. On the wall $\gamma_5\psi=\psi$, and since $\hat u_j$ anticommutes with $\gamma_5$ the slow spinor has $\gamma_5\eta=-\eta$. The massless wave satisfies $\g q\,\eta=0$, thus it obeys an equation of Weyl for one hand only, the same for the three. When we read the time in the crystal we find a particle that spins always in the same sense with respect to its motion. This is what the weak force of our world requires.

\emph{What distinguishes the three families?} Nothing, for the moment. There is no label of family in the law, and a field has only one spinor in each room. The motions of the crystal that exchange the kinds exchange the three waves, as the symmetries of a tetrahedron exchange its three axes, and all the $24$ permutations of the kinds come from symmetries of the crystal. The three families differ as the three axes of a cube differ. To give them different masses we must make the four kinds different, and it will be the task of a field $\phi$, with one value on each corner, in Chapters~\ref{ch:action} and \ref{ch:masses}. In Chapter~\ref{ch:light} we shall see that this can be done without any danger for the light, but only because matter lives in the rooms.

\section{When the forces are switched on}\label{sec:wal:forces}
All of this is for free matter. The reader can object that a theorem on free particles is not a theorem on nature, and he is right. What can be said when the matrices $U_{xy}$ of Chapter~\ref{ch:law}, which are also called link variables, are not trivial?

Let us think of three knots on a rope. We can shake the rope and the knots will move, but they do not fade away little by little, because there is no half of a knot. The waves on the wall are protected in a similar way. Far from the wall, inside the layers, the fifth direction must have a \emph{gap}\index{gap}, i.e., no wave can travel along it for free. The gap protects an integer, which belongs to the whole crystal and that cannot change with continuity as long as the gap is open. We make this precise in Prop.~\ref{prop:mir:gap}. This integer is not the number three. Without forces it is zero, because a mirror changes its sign. We expect that it sees the families only in a field with a topological charge, and that there one half of it is, up to the sign, three for each unit of charge. We have not proved it for the rooms, but in an example the calculation gives this number (Section~\ref{sec:mir:strong}). Here we see that the gap exists, and that small forces do not close it. On a wave with momentum $\vartheta$ along the layers the operator is $D+1-m-e^{i\vartheta\gamma_5}$.

\begin{proposition}[the gap]\label{prop:wal:gap}
Without forces the fifth direction has a gap for every $m$ different from $0,2,4,\dots,14$, i.e., there is $g_0(m)>0$ with $\norm{(D+1-m-e^{i\vartheta\gamma_5})\psi}\geq g_0(m)\norm\psi$ for all $\psi$ and $\vartheta$.
\end{proposition}
\begin{proof}
With $B=R+1-m$ the operator is $(B-\cos\vartheta)+A-i\gamma_5\sin\vartheta$. The operators $(B-\cos\vartheta)\gamma_5$ and $A\gamma_5$ are hermitian, thus the mixed terms with $\sin\vartheta$ are zero in the square, and by \eqref{eq:wal:pyth}
\begin{multline}\label{eq:wal:gapsq} \norm{(D+1-m-e^{i\vartheta\gamma_5})\psi}^2\\=\norm{(B-\cos\vartheta)\psi}^2+\sin^2\vartheta\,\norm\psi^2+\langle\psi,G\psi\rangle . \end{multline}
On a wave this vanishes only if $\cos\vartheta=\pm1$, $R\psi=(m-1\pm1)\psi$ and $G\psi=0$. Then $\norm{(D-\lambda)\psi}=0$ with $\lambda=m$ or $\lambda=m-2$, and by Theorems~\ref{thm:wal:square} and \ref{thm:wal:three}(a) $m$ is one of the excluded numbers. For the other values of $m$ the smallest value is positive, because $\vartheta$ and the momenta form a compact set.
\end{proof}

On the three waves themselves $R=2$ and $G=0$, and the smallest value of \eqref{eq:wal:gapsq}, at $\vartheta=0$ or $\vartheta=\pi$, is the square of the distance of $m$ from the nearest end of the interval. The gap is not larger than this distance. For $m=3$ we have calculated $g_0=1$, which is the largest possible value.

\begin{theorem}[weak forces]\label{thm:wal:weak}
Let $2<m<4$, and let the link variables be unitary matrices of any group. There is a number $\varepsilon(m)>0$ such that, if the product $U$ along each loop of four and of six rooms satisfies $\norm{1-U}\leq\varepsilon(m)$, the fifth direction has a gap of at least $\frac12g_0(m)$. The number $\varepsilon(m)$ does not depend on the size of the crystal, provided that the crystal is larger than a length that depends only on $m$.\index{weak forces}
\end{theorem}
The idea is that a weak field is almost trivial in a small window, where we can carry all the spinors to the centre of the window along fixed paths. In the window the particle is almost free, and it feels the free gap. Then we cover the crystal with windows. The proof is in Appendix~\ref{app:waves}.

The theorem says that around the free theory there is a complete neighbourhood in which the fifth direction keeps its gap. This is the condition for the protection of the three families, and it is not yet a proof that on the wall there are three light waves in each weak field. We want to be clear also on the rest. We did not compute $\varepsilon(m)$, that with this method is certainly very small. The theorem cannot be true for all the fields, because the integer must change when the topology of the forces changes, and then the gap must close. We must expect that the forces also push the ends of the interval of $m$, by an amount that we have not calculated for the rooms. If the parameter does not follow, a family can fall from the end of the rope. At the strength that the forces have in nature the survival of the three waves is an open question, for which one needs a simulation.

\begin{status}
\textbf{Proved, without forces.} The square $D^\dagger D=R^2+G$ with $G\geq0$ (Theorem~\ref{thm:wal:square}). The light waves on the wall are the common solutions of $Av=0$ and $Rv=\lambda v$ with $m-2<\lambda<m$, and they have one hand (Theorem~\ref{thm:wal:sieve}). The values of $\lambda$ are even, and for $2<m<4$ the light waves are exactly three (Theorem~\ref{thm:wal:three}). The sixteen waves exist (Prop.~\ref{prop:wal:sixteen}). The three cones are round and equal (Prop.~\ref{prop:wal:cones}).

\textbf{Proved, with forces.} The gap remains open for weak forces, uniformly in the size of the crystal, with a constant that we do not compute (Theorem~\ref{thm:wal:weak}).

\textbf{Calculated.} At the momenta $0,K_1,K_2,K_3$ there are only the sixteen waves. The hands of the waves with $\lambda\geq4$ in Fig.~\ref{fig:wal:ladder}. The gap $g_0=1$ for $m=3$, found by a search on the momenta. The index in a field with charge one, on a small crystal.

\textbf{Assumed.} Principle 5, i.e., the wall, the weight of the steps between the layers, the interval $2<m<4$ and the hand. An infinite number of layers.

\textbf{Open.} A reason for the interval. The three waves when the forces are strong. The other wall, with three waves of the opposite hand, which is the subject of Chapter~\ref{ch:mirrorfam}.
\end{status}

\section*{Notes and sources}
\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
That a massless fermion with one hand lives on a wall in a fifth direction, and that this can be used on a lattice, is due to Kaplan \cite{Kaplan1992}. The form with an end of the layers is the one of Shamir \cite{Shamir1993}. Jansen and Schmaltz \cite{Jansen1992} noted that the number of the waves depends on the mass of the wall, and on the hypercubic lattice the numbers are $1,4,6,4,1$, see also Golterman, Jansen and Kaplan \cite{Golterman1993}. The idea that the three families are waves of this type was proposed by Kaplan and Sun \cite{Kaplan2012}, with a suitable motion in the fifth direction, and in a theory with a continuous time the numbers $1,3,3,1$ appear in the topological insulators of dimension four \cite{Qi2008}. A relation between the three families and the axes of space is in Schmelzer \cite{Schmelzer2009}.

One spinor in each chamber of a group generated by mirrors is an idea of Cox \cite{Cox2026}, who proves that at zero mass there is one light wave of Dirac, also for the $48$ rooms, and who considers walls in a fifth direction.

The method of Theorem~\ref{thm:wal:weak} belongs to a family of known results. For one particle on the hypercubic lattice the gap for small loops was proved by Hern\'andez, Jansen and L\"uscher \cite{Hernandez1999}, and other bounds are due to Neuberger \cite{Neuberger2000}. The relation between the walls and an operator with an exact chiral symmetry is due to Neuberger \cite{Neuberger1998a,Neuberger1998b}, and the symmetry was found by L\"uscher \cite{Luscher1998} in the relation of Ginsparg and Wilson \cite{Ginsparg1982}. The numbers of this chapter were checked numerically, as described in Appendix~\ref{app:waves}.
\chapter{Why Light Is Round}\label{ch:light}
\begin{chapterabstract}
A crystal has a finite number of rotations and light seems to have them all. We prove that the $96$ rotations of the rooms are enough to make light round, also when the four kinds of corners are different, and that every other particle then has the same cone. We also tell the story of a road that fails. If matter lives on the corners, the solid can protect the light only in a world where the quarks do not mix.
\end{chapterabstract}

\section{A quiet experiment}\label{sec:lig:exp}
Every night some light arrives on the Earth that left its galaxy billions of years ago. It is polarised, i.e., its electric field oscillates in a definite direction. If the two polarisations travelled with speeds slightly different, one of them would arrive late, the two oscillations would lose their agreement, and after such a long way we would receive a confused light. Instead it arrives in order. From this silence one deduces that the two speeds are equal to about one part in $10^{35}$, a precision that no instrument on the Earth can dream of. The distance has made the measure for us.

This is a serious matter for a theory where the space is a crystal. In the crystals that we find in the mountains light does exactly what it does not do in the sky. In a piece of calcite a ray is divided in two, each with its polarisation and its speed, and a word written under the stone is read twice. The reason is that calcite is not equal in all the directions. Our crystal also is not equal in all the directions, since it has edges and mirrors. Why do we not see the stars twice?

One could answer that the crystal is very small, and that light is too long to feel it. We used this argument in Chapter~\ref{ch:law} and it is correct, but it is not sufficient. When the wavelength is long we can neglect the terms with many derivatives. We cannot neglect the terms of the lowest order, if they are not round, and no wavelength makes them small. A long wave of light in calcite is divided as a short one. The question is therefore precise. Among the terms that remain at large distances, is there any one that sees the solid?

\section{How a finite symmetry makes a circle}\label{sec:lig:ellipse}
Let us begin in the plane. We take a quadratic form $Q(x)=ax_1^2+2bx_1x_2+cx_2^2$, and we draw the curve $Q=1$, which is an ellipse. Suppose that the ellipse is preserved by a rotation of $90^\circ$. The long axis must go to the long axis, but it goes to the short one, hence the two axes are equal and the ellipse is a circle (Fig.~\ref{fig:lig:ellipse}). \emph{A square has only four rotations, and they are enough to make an ellipse round.} An ellipse has little imagination, i.e., it has only one long axis. If we took a curve of the fourth degree, the square would be able to preserve something that is not round, e.g., $x_1^4+x_2^4=1$.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round,>=Stealth]
\begin{scope}
\draw[gray!55] (-1.25,-1.25) rectangle (1.25,1.25);
\draw[bookblue,line width=1.4pt] (0,0) ellipse (1.15 and .62);\draw[bookblue,densely dashed,line width=1pt] (0,0) ellipse (.62 and 1.15);
\draw[->,bookgold,line width=1.1pt] (18:1.5) arc (18:72:1.5);
\node[font=\small] at (0,-1.7) {not allowed};
\end{scope}
\begin{scope}[xshift=4cm]
\draw[gray!55] (-1.25,-1.25) rectangle (1.25,1.25);
\draw[bookblue,line width=1.4pt] (0,0) circle (.88);
\node[font=\small] at (0,-1.7) {second degree};
\end{scope}
\begin{scope}[xshift=8cm]
\draw[gray!55] (-1.25,-1.25) rectangle (1.25,1.25);
\draw[bookblue,line width=1.4pt] plot[domain=0:360,samples=181,smooth] (\x:{.95/((cos(\x))^4+(sin(\x))^4)^.25});
\node[font=\small] at (0,-1.7) {fourth degree};
\end{scope}
\end{tikzpicture}
\caption{The rotation of the square exchanges the two axes of an ellipse, and only the circle survives. A curve of the fourth degree can have the symmetry of the square without being round. The laws of nature at large distances are of low degree, and for this reason a finite symmetry is often sufficient.}\label{fig:lig:ellipse}
\end{figure}

Everything in this chapter is a variation on this drawing. The laws that survive at large distances are forms of low degree, and we must compare their degree with the ability of the solid to imitate a sphere. The language for this comparison is the one of the spin. A rotation of $\RR^4$ is $x\mapsto lx\bar r$ with two unit quaternions, and what it can turn is a sum of pieces $(j_1,j_2)$\index{spin}, which have the spin $j_1$ for the left factor $l$ and the spin $j_2$ for the right factor $r$. A vector is $(\frac12,\frac12)$. A form is round if it contains only the piece $(0,0)$. If we have only a finite number of rotations, a form is allowed if it is invariant under them, and it may be not round if a piece $(j_1,j_2)\neq(0,0)$ contains an invariant vector.

\begin{lemma}[what small groups can see]\label{lem:lig:inv}
The number of independent invariant vectors in the spin $j$ is
\begin{center}\small
\begin{tabular}{lcccccccc}\toprule
$j$ & $0$ & $\frac12$ & $1$ & $\frac32$ & $2$ & $\frac52$ & $3$\\\midrule
for $Q_8$ & $1$ & $0$ & $0$ & $0$ & $2$ & $0$ & $1$\\
for $\TT$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$\\\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
Both groups contain $-1$, which acts as $-1$ on the half-integer spins, and there is no invariant. For $j$ integer the spin $j$ is the space of the harmonic polynomials of degree $j$ in three variables. $Q_8$ acts by the half turns around the three axes, which change two signs. In degree $1$ nothing is invariant. In degree $2$ the invariant polynomials are combinations of $x^2,y^2,z^2$, and the harmonic ones are those with zero sum of the coefficients, i.e., two. In degree $3$ only $xyz$ is invariant, and it is harmonic. The group $\TT$ has also the cyclic permutation of $x,y,z$. It preserves $xyz$, and among the combinations of $x^2,y^2,z^2$ it preserves only the sum, which is not harmonic.
\end{proof}

\begin{corollary}\label{cor:lig:mom}
For every $p\in\RR^4$
\begin{equation}\label{eq:lig:mom} \sum_{u\in\TT}(u\cdot p)^2=6\,\abs p^2,\qquad\sum_{u\in\TT}(u\cdot p)^4=3\,\abs p^4 . \end{equation}
\end{corollary}
\begin{proof}
The sums do not change if we replace $p$ by $lp\bar r$ with $l,r\in\TT$. A polynomial of degree $2$ in $p$ contains the pieces $(0,0)$ and $(1,1)$, and one of degree $4$ contains also $(2,2)$. By the lemma $\TT\times\TT$ has no invariant in $(1,1)$ and in $(2,2)$, hence the sums are proportional to $\abs p^2$ and $\abs p^4$. For $p=1$ the motions $\pm1$ contribute $2$, the $16$ motions $\frac12(\pm1\pm i\pm j\pm k)$ contribute $16\cdot\frac14=4$ or $16\cdot\frac1{16}=1$, and the others nothing.
\end{proof}
These are the formulas \eqref{eq:law:mom}, which we met with a computation by coordinates. Here we see their reason. The first place where a tetrahedron can be recognised is the spin $3$, with the polynomial $xyz$, which gives the sixth degree in $p$. \emph{Up to the fifth degree $24$ motions are a sphere.}

\section{The rotations that survive}\label{sec:lig:96}
If the four kinds of corners are equal, the crystal has $576$ rotations around a corner, and they include all the pairs $(l,r)$ in $\TT\times\TT$. In our world the kinds are different, because the families are different. We shall describe this with a field $\phi$ that has one value for each kind (Chapter~\ref{ch:action}), and here its four values are arbitrary numbers. The rotations that remain are those that preserve the kinds. By Theorem~\ref{thm:roo:groups} they are the $96$ rotations generated by the mirrors,
\begin{equation}\label{eq:lig:96} x\longmapsto lxr^{-1},\qquad l,r\in\TT,\qquad[l][r]=1\ \text{in }\FF . \end{equation}
We need to know only two things on them.\index{96 rotations@$96$ rotations}
\begin{enumerate}[label=(\roman*)]
\item They contain the pairs with $l\in Q_8$ and $r\in Q_8$, chosen independently, because these have $[l]=[r]=1$.
\item The left factor $l$ takes all the $24$ values of $\TT$, and the right factor $r$ too, although not independently.
\end{enumerate}
The names of the kinds are the four elements of a field, and the rotations that do not touch the names are the pairs with an opposite class. The three classes of $\TT$ modulo $Q_8$ are the three motions of a triangle. Therefore $l$ alone can turn the triangle, provided that $r$ turns it in the opposite sense. It is this freedom that saves the light. A pair of dancers turns, and somebody who looks only at one of them sees a complete dance.

\section{The theorem}\label{sec:lig:thm}
Now we say what a law at large distances is. We consider an action that is an integral of local terms, built with gauge fields, spinors with a definite hand and scalars, and with their covariant derivatives. The energy counts one for each derivative and for each scalar, $\frac32$ for each spinor and two for each field strength $F$. A term with total dimension\index{dimension of a term} larger than four is multiplied by a positive power of the size $a$ of the crystal, i.e., of the length of a motion in ordinary units, and it disappears at large distances. The terms with dimension at most four remain, and they are the ones to be feared, because the quantum corrections produce all those that the symmetry does not forbid.

We recall that $F$ has two halves, i.e., $F_+$ with spin $(1,0)$ and $F_-$ with spin $(0,1)$, and that a spinor with a definite hand is $(\frac12,0)$ or $(0,\frac12)$. Under a rotation the fields turn with the matrices of their spin, and nothing else happens to them.

\begin{theorem}[the solid protects the light]\label{thm:lig:round}
Let a local gauge invariant action of gauge fields, spinors and scalars, with constant coefficients, be invariant under the $96$ rotations \eqref{eq:lig:96}, and let all its terms have dimension at most four. Then, up to total derivatives, it is invariant under all the rotations of $\RR^4$.
\end{theorem}
\begin{proof}
A term with $n_D$ derivatives, $n_F=n_++n_-$ field strengths, $n_\psi$ spinors and $n_s$ scalars has
\begin{equation}\label{eq:lig:dim} n_D+2n_F+\tfrac32n_\psi+n_s\leq4 . \end{equation}
We decompose the product of the fields in pieces $(j_1,j_2)$. Each derivative is a vector $(\frac12,\frac12)$, thus the largest spins are bounded by
\begin{equation}\label{eq:lig:j} 2j_1\leq n_D+2n_++n_\psi,\qquad2j_2\leq n_D+2n_-+n_\psi . \end{equation}
By (i) the coefficients of the term are invariant under $Q_8\times Q_8$. The invariants of a product of two groups on the piece $(j_1,j_2)$ are the products of the invariants of $Q_8$ in the spin $j_1$ and in the spin $j_2$. By Lemma~\ref{lem:lig:inv} a piece different from $(0,0)$ can contribute only if $j_1\geq2$ or $j_2\geq2$.

Let $j_1\geq2$. Then $n_D+2n_++n_\psi\geq4$, and with \eqref{eq:lig:dim} we find $n_\psi=n_s=n_-=0$ and $n_D+2n_+=4$. If $n_+=0$ there are only derivatives and nothing to be derived. If $n_+=1$ there are two derivatives of a single field, and the term is a total derivative. There remains $n_+=2$, i.e., $F_+F_+$ without derivatives, with the piece $(2,0)$. Here only the left factor acts. By (ii) the coefficient must be invariant under all the $24$ values of $l$, and by the second line of the lemma it is zero. For $j_2\geq2$ the argument is the same with $r$.

There is one more type of term, which is gauge invariant only up to a total derivative and is not written with $F$ alone, i.e., $\sum k_\mu\varepsilon_{\mu\nu\rho\sigma}\Tr(A_\nu\partial_\rho A_\sigma+\dots)$ of dimension three. Its coefficient $k$ is a vector, i.e., a piece $(\frac12,\frac12)$, and by (i) it is zero.

Thus only the pieces $(0,0)$ survive, and they are invariant under all the rotations.
\end{proof}

The reader can follow the proof with the fingers. Spinors and scalars are protected already by $Q_8$ on the two sides, since they do not reach the spin two. Light is the only one that reaches it, because in $F_+F_+$ there are two objects of spin one on the same side. The invariants that $Q_8$ would allow are
\begin{equation}\label{eq:lig:bad} \sum_{i=1}^3c_i\,(F_+^i)^2,\qquad c_1+c_2+c_3=0 , \end{equation}
and two other ones for $F_-$. They say that the three axes $i,j,k$ are different. The motions of the triangle exchange cyclically the three axes, and a law that is equal to itself after a cyclic exchange has $c_1=c_2=c_3$. \emph{Light is round because a tetrahedron has rotations of order three.}

\subsection{One cone for everybody}
What does a round law look like? For one gauge field it is a combination of $F^2$ and of $F\tilde F$, the second being invisible for the motion in the vacuum. For the scalars it is $\sum Z_{ab}\,\partial_\mu s_a^*\,\partial_\mu s_b$, and for the spinors with one hand
\begin{equation}\label{eq:lig:Z} \sum_{a,b}Z_{ab}\;\bar\psi_a\,\bar\sigma\cdot\partial\,\psi_b , \end{equation}
with a hermitian matrix $Z$, which must be positive, plus masses and interactions. A change of basis of the fields brings $Z$ to the identity. The mass can be arbitrary, and there remains one quadratic form for the derivatives, which is $p^2$ for all the fields.

\begin{corollary}[one speed]\label{cor:lig:speed}
Under the hypotheses of the theorem, when we read the time along any axis, light, the particles that carry the other forces, the scalars and the three families have the same maximal speed.
\end{corollary}
That a muon and a photon, which have nothing else in common, share a limiting speed is normally explained by saying that space-time is made in this way. Here it is explained by the fact that in the crystal there is only one ellipsoid for all, and it is a sphere. Note that we did not ask that the families be equal. The matrix $Z$ and the masses can mix them as they like.

\subsection{The theorem in the rooms}
We must verify that the hypotheses are the ones of our theory. The $96$ rotations are symmetries of the action for any four values of $\phi$ (Theorem~\ref{thm:act:sym}). But the light waves of the families are not a simple spinor in each room, since they contain the axes of the room. Does a rotation act on them as in the theorem?

\begin{proposition}[the families turn as spinors]\label{prop:lig:eta}
Under each of the $96$ rotations the three light waves $\g{u_j(x)}\,\eta_j$ go into themselves, with $\eta_j$ replaced by $\mathsf S\eta_j$, where $\mathsf S$ is the matrix of the rotation on the spinors. There are no signs and no exchanges of families.
\end{proposition}
\begin{proof}
Let $g$ be the rotation and $\mathsf S\,\g v\,\mathsf S^{-1}=\g{gv}$. The field in the room $gx$ is $\mathsf S\,\g{u_j(x)}\,\eta_j=\g{gu_j(x)}\,\mathsf S\eta_j$. The rotation carries the corners of $x$ to corners of $gx$ of the same kind, thus $gs_i(x)=s_i(gx)$. The axis $u_j$ is a combination of the $s_i$ with coefficients that depend only on the kinds, hence $gu_j(x)=u_j(gx)$.
\end{proof}

In this proof there is the reason of the success of the rooms. The three waves are distinguished by the kinds, and the rotations that survive are by definition the ones that do not touch the kinds. The families can become different, they can have different masses and they can mix, and the rotations do not know it.

What we assume is the usual thing in this type of argument, i.e., that at large distances the theory is described by a local action of its light fields, with the same symmetries. For a free theory it can be verified. For the interacting one it is a hypothesis, which is made for every theory on a lattice, and nobody has proved it here.

\emph{Calculation.} The theorem can be put to the test on the light alone. We gave to the loops of the crystal ten different coefficients, i.e., one for each type of triangle, that is, for each pair of kinds with the hole and for each triple of kinds, chosen at random. Then we calculated the small waves of the fields on the $480$ doors that belong to a cell. There are $192$ waves without energy, which are the gauge transformations, and three massless waves, whose energy is the same in all the directions that we tried and for the three waves. All the other waves are heavy. The crystal had ten reasons to divide the light, and it did not do it.

\section{The road that fails}\label{sec:lig:fail}
In Chapter~\ref{ch:rooms} we decided that matter lives in the rooms, and we promised to say why the corners are a bad place. A corner seems a more natural home for a particle, i.e., it is a point, and a crystal is usually made of points. The three waves are already there. On the corners the functions
\begin{equation}\label{eq:lig:corn} e^{iK_j\cdot x}=\chi_j(x)\qquad(j=1,2,3) \end{equation}
are three waves with the values $\pm1$ on the kinds, and a wall can select them as in Chapter~\ref{ch:families}. It is a natural road, and one can follow it for a long time. Let us see where it ends.

The first price is paid to the time. A step from a corner to a corner is oblique for many mirrors, and by Prop.~\ref{prop:time:straight} the positivity of the norms requires also steps that go straight through the mirror of the time. A frame of four orthogonal axes is privileged, because one of them is the time and its straight steps are not equivalent any more to the oblique ones. What remains are the rotations of the hypercube\index{hypercube} built on this frame, which are $192$, together with the translations. We take this as the hypothesis of the section.
\begin{equation}\label{eq:lig:hyp}
\begin{minipage}{.82\textwidth}\small Matter lives on the corners, the law has the translations of $\La$ and the $192$ rotations of the hypercube, and the three families are the waves \eqref{eq:lig:corn}. They become different because some fields have constant values on the four kinds.\end{minipage}
\end{equation}
The rotations of the hypercube permute the four axes, up to signs, and the $K_j$ are the three ways to divide the four axes in two pairs. Hence each rotation gives a permutation of the three families. Together with the translations they give all the $24$ permutations of the four kinds. Let $\mathsf K\subset S_4$ be the group of the permutations of the kinds that are still symmetries when the families are different, where a constant phase of each matter field, equal for the three families, may be used to compensate a change. Let $\mathsf H\subset S_3$ be the group of the permutations of the families that come from $\mathsf K$.

\begin{proposition}[what the hypercube protects]\label{prop:lig:count}
Under the hypothesis \eqref{eq:lig:hyp} the number of the surviving rotations, and the number of the independent terms \eqref{eq:lig:bad} that are allowed for each force, for $F_+$ and $F_-$ together, are
\begin{center}\small
\begin{tabular}{lcc}\toprule
$\mathsf H$ & rotations & terms that are not round\\\midrule
$S_3$ & $192$ & $0$\\
$\ZZ_3$ & $96$ & $0$\\
$\ZZ_2$ & $64$ & $2$\\
$1$ & $32$ & $4$\\\bottomrule
\end{tabular}
\end{center}
Matter and scalars have a round cone in all the cases.
\end{proposition}
\begin{proof}
A rotation $x\mapsto lxr^{-1}$ of the hypercube preserves each of the three divisions of the axes in two pairs if and only if $l$ and $r$ are both in $Q_8$. These are $8\cdot8/2=32$ rotations. Since $192=32\cdot6$, all the six permutations are obtained, and the rotations that survive are $32$ times the order of $\mathsf H$, because a translation can always correct the signs of the waves. With $Q_8\times Q_8$ the proof of Theorem~\ref{thm:lig:round} works up to the last step, and there remain only the terms \eqref{eq:lig:bad}, which are $2+2$. The index $i$ of $F_+^i$ and of $F_-^i$ is again a way to divide the axes in two pairs, i.e., the plane of $e_4,e_i$ and the orthogonal one, and the rotations permute the three indices as they permute the families, on both sides. If $\mathsf H$ contains a cyclic permutation the three coefficients are equal, and with zero sum they vanish. If $\mathsf H$ is generated by an exchange two of the three are equal, and one term remains on each side.
\end{proof}

Here is the trap. On the corners the rotations that make the light round are \emph{the same} that exchange the families. In the rooms they were different.

\begin{theorem}[light or mixing]\label{thm:lig:mix}
Under the hypothesis \eqref{eq:lig:hyp}, the symmetry forbids all the terms \eqref{eq:lig:bad} if and only if $\mathsf H$ contains a cyclic permutation of the three families. In this case the three masses of each type of quark can be arbitrary, but the mixing matrix is a permutation, i.e., the quarks do not mix. Conversely, if the masses of each type are different and the mixing matrix has no zeros, then $\mathsf K=1$ and all the four terms are allowed.\index{light or mixing}
\end{theorem}
\begin{proof}
The first statement is in the table. An element of $\mathsf K$ acts on the three waves with a matrix $\rho$, which is a permutation with signs. It is the same matrix for the quarks of the two types and of the two hands, because they are all the same three waves. The mass matrices $M_u$ and $M_d$ then satisfy $\rho M\rho^{-1}=e^{i\alpha}M$, with a phase for each of them, and the hermitian matrices $M_uM_u^\dagger$ and $M_dM_d^\dagger$, that decide the masses and the vectors of the left-handed quarks, commute with $\rho$.

If $\rho$ is a cyclic permutation with signs, $\rho^3=\pm1$ and its three eigenvalues are different. The three eigenvectors of $\rho$ are then eigenvectors of both hermitian matrices, whatever the masses are. The mixing matrix compares the eigenvectors of the first with those of the second. They are the same vectors, possibly in another order, and the matrix is a permutation up to phases.

For the converse, let $\mathsf K$ contain an element different from $1$. The three waves are a faithful representation of $S_4$, i.e., the group of the symmetries of the tetrahedron acting on its three axes, and its only elements proportional to the identity are trivial. Hence $\rho$ has at least two different eigenvalues, and both hermitian matrices preserve its eigenspaces. If the masses are different, each eigenvector belongs to one eigenspace. A left-handed quark of the first type in one eigenspace is orthogonal to a quark of the second type in another one, and the mixing matrix has a zero.
\end{proof}

The mixing matrix that is measured in nature has no zeros. The smallest element is about four thousandths, and it is not zero. Hence with matter on the corners, under the hypothesis \eqref{eq:lig:hyp}, nothing remains of the protection, and the same angles that mix the quarks give permission to the light to be divided. Fig.~\ref{fig:lig:roads} compares the two roads.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round,line join=round,>=Stealth,font=\small,
 bx/.style={draw=#1,fill=#1!8,rounded corners=2pt,align=center,text width=4.3cm,inner sep=4pt}]
\begin{scope}
\coordinate (a) at (-.95,2.55);\coordinate (b) at (.95,2.55);\coordinate (c) at (.25,2.05);\coordinate (d) at (0,3.75);
\draw[black!60] (a)--(b)--(d)--cycle (a)--(c)--(b) (c)--(d);
\foreach \p/\k in {a/kA,b/kB,c/kC,d/kD}{\shade[ball color=\k] (\p) circle(.17);}
\node[font=\small\bfseries] at (0,4.35) {matter on the corners};
\node[bx=gray] (r1) at (0,1.1) {$192$ rotations, which exchange the families};
\node[bx=kA] (r2) at (0,-.35) {different families:\\ $32$ remain, $l$ and $r$ in $Q_8$};
\node[bx=kA] (r3) at (0,-1.8) {$4$ terms for each force:\\ light or mixing};
\draw[->,thick] (r1)--(r2);\draw[->,thick] (r2)--(r3);
\end{scope}
\begin{scope}[xshift=5.6cm]
\coordinate (a) at (-.95,2.55);\coordinate (b) at (.95,2.55);\coordinate (c) at (.25,2.05);\coordinate (d) at (0,3.75);
\fill[bookgold!35] (a)--(c)--(b)--(d)--cycle;\draw[black!60] (a)--(b)--(d)--cycle (a)--(c)--(b) (c)--(d);
\foreach \p/\k in {a/kA,b/kB,c/kC,d/kD}{\shade[ball color=\k] (\p) circle(.1);}
\node[font=\small] at (.02,2.86) {$\psi$};
\node[font=\small\bfseries] at (0,4.35) {matter in the rooms};
\node[bx=gray] (r1) at (0,1.1) {$576$ rotations,\\ $96$ made by the mirrors};
\node[bx=bookblue] (r2) at (0,-.35) {different families:\\ $96$ remain, $l$ in all $\TT$};
\node[bx=bookblue] (r3) at (0,-1.8) {no term:\\ light and mixing};
\draw[->,thick] (r1)--(r2);\draw[->,thick] (r2)--(r3);
\end{scope}
\end{tikzpicture}
\caption{The two roads. On the corners the rotations of order three, that protect the light, are those that exchange the families, and they are lost when the families become different. In the rooms the mirrors make rotations of order three that leave the four kinds at their place.}\label{fig:lig:roads}
\end{figure}

\subsection{How bad is it?}
The theorem says that the terms are allowed, and it does not say that they are there. Could they be small? The masses of the quarks are tiny with respect to the inverse size of the crystal, and one could hope that the effect of the families on the light is tiny too. This is true for the effect of the masses, that decreases as $(ma)^2$. But the masses come from the coupling $y$ of the quarks with the Higgs field, and this field fluctuates at all the scales, also at the scale of the crystal, where a difference between the families is not small at all. A photon can become a pair of quarks, which exchange a Higgs particle and then become a photon again. The estimate for this process, with two loops, is
\begin{equation}\label{eq:lig:size} c_i\sim\frac{e^2y^2}{(16\pi^2)^2}\sim10^{-6} , \end{equation}
if we take $e^2\simeq0.1$ and $y^2$ not far from one, as for the top quark. The size $a$ does not appear, and a smaller crystal does not help. The sky asks for $10^{-35}$. This is an estimate and not a proof, and the numbers in front of it could cancel. But it would be a cancellation of almost thirty digits, without any reason, and we do not build a theory on a coincidence of this type. The road is closed.

We tell this story for two reasons. The first is that a reader who loves the corners would ask. The second is that the failure is instructive. We could have saved this theory by forgetting one of the requirements, i.e., the positivity, or the mixing, or the light of the galaxies. When we kept them all, the crystal answered that matter was in the wrong place. The four kinds of corners were never guilty. In the rooms the kinds are the same and the three waves have the same characters, and there is no conflict.

\section{What the solid still shows}\label{sec:lig:six}
A sphere made of $96$ rotations is not a sphere, and at some order it must be discovered. Where? We look at the terms with dimension six, which are multiplied by $a^2$. For a scalar, or for the speed of any particle, we need the forms of degree four in the momentum.

\begin{proposition}[three forms of degree four]\label{prop:lig:four}
The forms of degree four in $p$ that are invariant under the $96$ rotations have dimension three, and a basis is
\begin{equation}\label{eq:lig:I} I_\kappa(p)=\sum_{f\in\mathcal E_\kappa}(p\cdot f)^4\qquad(\kappa=1,\omega,\omega^2) , \end{equation}
where $\mathcal E_\kappa$ is the frame of the four axes that go from the origin to the nearest corners of the kind $\kappa$. Moreover $I_1+I_\omega+I_{\omega^2}=\frac32\abs p^4$.
\end{proposition}
\begin{proof}
The forms of degree four are $(0,0)+(1,1)+(2,2)$. The first gives $\abs p^4$ and the second nothing. In the spin $2$ the group $Q_8$ has two invariants, and the motions of order three act on them with the eigenvalues $\omega$ and $\omega^2$, as on the combinations $x^2+\omega y^2+\omega^2z^2$. Hence $Q_8\times Q_8$ has four invariants in $(2,2)$, and an element with $l$ in one class and $r$ in the opposite one has on them the eigenvalues $1,1,\omega,\omega^2$, up to the order. Two invariants remain, and the total is three.

The origin has $24$ nearest corners, eight for each of the other three kinds, and they are $\pm\sqrt2f$ with $f$ in an orthogonal frame $\mathcal E_\kappa$, e.g., $(e_1\pm e_2)/\sqrt2$ and $(e_3\pm e_4)/\sqrt2$. The rotations \eqref{eq:lig:96} preserve the kinds and thus each frame, and the $I_\kappa$ are invariant. On the vector $p=e_1+e_2$ the values are $4$ for the frame that we wrote and $1$ for the others, and in the same way for the other frames, hence they are independent. The $24$ corners together are a turned copy of $\TT$, and the last formula is the second one of \eqref{eq:lig:mom}, divided by two because each axis is counted once.
\end{proof}

If the four kinds are equal, only the sum of the three forms is allowed, and also the fourth degree is round. Then the solid can hide up to the sixth degree. If the kinds are different, the energy of a particle with momentum $p$ can depend on the direction at the relative order $(aE)^2$, and the dependence has the shape of the three frames of the $24$-cell. This is an estimate of the size and not of the coefficient. For light one has also to ask whether the two polarisations can separate at this order.

\begin{proposition}[no double image]\label{prop:lig:bir}
Among the terms that are quadratic in the field $F$ of a single light, the $96$ rotations do not allow any one of dimension five, and those of dimension six do not give different speeds to the two polarisations at the first order.\index{double refraction}
\end{proposition}
\begin{proof}
With $F$ twice and one derivative all the pieces have half-integer spins, and $l=-1$, $r=1$ is one of the $96$ rotations, thus there is no invariant. In dimension six there are two derivatives. At the first order the change of the speeds is the value of the term on the free waves with $p^2=0$. There $F_+$ contains one polarisation and $F_-$ the other one. If $p^2=0$ we can write $p$ as a product $\lambda\tilde\lambda$ of two spinors, one for each side, and then $F_+$ is proportional to $\lambda\lambda$ and $F_-$ to $\tilde\lambda\tilde\lambda$. The change of the speeds is a matrix of order two on the polarisations. Its diagonal elements come from the product of a wave with its conjugate, where the two polarisations bring opposite helicities, i.e., from $F_+F_-$ with two derivatives, which is the piece $(2,2)$ of $pppp$ and is the same function of $p$ for both. The elements that exchange the polarisations come from $F_+F_+$ and $F_-F_-$ with two derivatives, i.e., from the pieces $(3,1)$ and $(1,3)$, where the spinors appear as $\lambda^6\tilde\lambda^2$ or in the opposite way. By Lemma~\ref{lem:lig:inv} there is no invariant of $Q_8$ in the spin $1$, thus they vanish.
\end{proof}
A calculation with matrices agrees with this proof. For the free light the $96$ rotations allow no term of dimension five and exactly three terms of dimension six, that on the free waves shift the two polarisations by the same amount. Hence the experiment with the distant galaxies, which is the most precise, does not see the crystal at this order. What remains is a small dependence of the speed on the direction and on the energy, equal for the two polarisations. If the size of the crystal is near to the one of Planck, the square $(aE)^2$ is so small, for all the light that we receive, which we do not expect to observe it soon. For the larger size that we shall estimate in Chapter~\ref{ch:strength} the square is greater by eight or nine powers of ten, and the comparison with the most energetic light of the sky has still to be made.

\begin{status}
\textbf{Proved.} The formulas \eqref{eq:lig:mom}. Every local gauge invariant action with terms of dimension at most four and with the $96$ rotations is round (Theorem~\ref{thm:lig:round}), for any values of the masses, of the mixing and of the four values of $\phi$, and all the particles have the same maximal speed. The families turn as ordinary spinors (Prop.~\ref{prop:lig:eta}). With matter on the corners, under the hypothesis \eqref{eq:lig:hyp}, the solid protects the light only if the quarks do not mix (Theorem~\ref{thm:lig:mix}). The forms of degree four, and the absence of double refraction in the terms of dimension five and six, at the first order (Props.~\ref{prop:lig:four} and \ref{prop:lig:bir}).

\textbf{Calculated.} Light on the doors with ten different coefficients has three massless waves with the same energy in all the directions that were tried. The free light has no terms of dimension five and three of dimension six.

\textbf{Estimated.} The size \eqref{eq:lig:size} of the terms on the corners, and the corrections of the order $(aE)^2$ in the rooms.

\textbf{Assumed.} At large distances the interacting theory is described by a local action with the same symmetries. For the road that fails, that the positivity leaves only the rotations of the hypercube.

\textbf{Open.} A proof of the limit of large distances with the forces, and the coefficients of the corrections.
\end{status}

\section*{Notes and sources}
\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The danger that quantum corrections carry a violation of relativity from the smallest distances to the largest ones was explained by Collins and collaborators \cite{Collins2004}, and the possibility that each particle has its own limiting speed was studied by Coleman and Glashow \cite{Coleman1999}. Chadha and Nielsen \cite{Chadha1983} found that the speeds approach each other at low energy, but only slowly. That supersymmetry can forbid the dangerous terms is due to Groot Nibbelink and Pospelov \cite{GrootNibbelink2005}, and a general discussion of the problem is in Belenchia, Gambassi and Liberati \cite{Belenchia2016}. Here the protection comes from a finite symmetry. The expansion of a lattice theory in local terms ordered by their dimension is due to Symanzik \cite{Symanzik1983}.

The general linear laws of the electromagnetic field, those with double refraction included, are in the book of Hehl and Obukhov \cite{Hehl2003}. The classification of the terms that violate relativity, for every dimension, and the limits that come from distant sources, are due to Kosteleck\'y and Mewes \cite{Kostelecky2001,Kostelecky2009,Kostelecky2013}. The precision of $10^{-35}$ is taken from the analysis of Gerasimov, Bhoj and Kislat \cite{Gerasimov2021}. Fermions on the points of the lattice, with a positive norm, and the loss of symmetry that this requires, are studied by Kulkarni \cite{Kulkarni2026}. The statements that the text calls calculations were obtained numerically, with explicit matrices.
\chapter{One Family on Six Edges}\label{ch:family}
\begin{chapterabstract}
The particles of which ordinary matter is made are sixteen, if we count them with their colours and with a right-handed neutrino. They look like a list. We draw them on the six edges of a room, and the list becomes one sentence: matter is a figure with an even number of edges and without boundary. The same sentence explains why the left hand differs from the right one, and why no inconsistency of the quantum theory appears.
\end{chapterabstract}

In a small village there are four houses, and between any two of them we can build a road. How many maps of the village are possible? There are six possible roads, each of them is there or is not, and so the maps are $2^6=64$. A child can draw all of them in an afternoon.

We have met this village. The four houses are the four corners of a room, one of each kind, and the six roads are its edges. In Chapter~\ref{ch:rooms} we saw that the mirrors never change the kind of a corner, and therefore the edge that joins the kinds $i$ and $j$ has the same name $ij$ in every room of the crystal. In Chapter~\ref{ch:families} three waves appeared on a wall, and we called them families, but we did not say what the members of a family are. In this chapter we look for them among the maps of the village. We begin with two introductions, because one half of our readers knows the guests and the other half knows the house.

\section{The guests}\label{sec:fam:guests}
This section is for the reader who has never met the particles. \index{family of matter}Everything that we touch is made of four of them: the \emph{up quark}\index{quark} $u$, the \emph{down quark} $d$, the \emph{electron} $e$ and the \emph{neutrino} $\nu$. The last two are called \emph{leptons}\index{lepton}. A proton contains the quarks $uud$, a neutron $udd$, and the neutrino is what escapes when a neutron decays.

A particle of spin one half and without mass has a handedness\index{handedness}. In the language of Chapter~\ref{ch:law}, a spinor of dimension four is the sum of two spinors of dimension two, the left-handed and the right-handed one, and without mass they do not speak to each other. The surprise of the twentieth century was that the forces treat the two parts as different objects. We must therefore count them separately, and each part has a list of labels that says how the forces act on it.

The first label is the \emph{colour}\index{colour}. The strong force acts by the group $\SU(3)$ of the special unitary matrices of dimension three. A quark is a vector of $\CC^3$, and we write $3$ for this representation and $\bar3$ for the conjugate one, while a lepton does not feel this force and has the label $1$. The second label is the \emph{weak isospin}\index{isospin}, which belongs to a group $\SU(2)$. Here left and right part company. The left-handed $u$ and $d$ form a doublet, i.e., a vector of $\CC^2$, and the left-handed $\nu$ and $e$ form another one, while the right-handed particles are singlets. The third label is a number, the \emph{hypercharge}\index{hypercharge} $Y$, by which the group $\U(1)$ acts. We write $(A,w)_Y$ for a field with colour $A$, with $w$ components of isospin and with hypercharge $Y$. The electric charge\index{electric charge} is not a fourth label. It is
\begin{equation}\label{eq:fam:QTY} Q_{\rm el}=T_3+Y ,\end{equation}
where $T_3$ is $\pm\frac12$ on the two components of a doublet and zero on a singlet.

One last convention makes the list uniform. The conjugate of a right-handed field is a left-handed field with the opposite labels. If we replace each right-handed field with its conjugate, which we mark with an index $c$, all the fields are left-handed, and one family is
\begin{equation}\label{eq:fam:list}
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
Q=(3,2)_{1/6}, & u^c=(\bar3,1)_{-2/3}, & d^c=(\bar3,1)_{1/3},\\[2pt]
L=(1,2)_{-1/2}, & e^c=(1,1)_{1}, & \nu^c=(1,1)_0 .
\end{array}
\end{equation}
The components are $6+3+3+2+1+1=16$. The last field, the right-handed neutrino\index{neutrino!right-handed}, has all the labels trivial. No force of the list acts on it, nobody has seen it directly, and the first fifteen fields are enough as long as the masses of the neutrinos are neglected. The reader can verify that the charges are the known ones. The quark $u$ of the doublet $Q$ has $Q_{\rm el}=\frac12+\frac16=\frac23$, the $d$ has $-\frac12+\frac16=-\frac13$, the proton $uud$ has $\frac23+\frac23-\frac13=1$, and the electron in $L$ has $-\frac12-\frac12=-1$.

This is the list that every student learns by heart, and it is copied three times, with the same labels and different masses. Now we can say what is strange. Nothing in the three groups suggests these sixteen components, and the numbers $\frac16,-\frac23,\frac13,-\frac12,1,0$ look like the combination of a safe.

\section{To add and to take away}\label{sec:fam:ext}
This section is for the reader who has never met the exterior algebra, or who has met it with another name. Let $U$ be a complex vector space with an orthonormal basis $e_1,\dots,e_n$. We call the vectors of the basis \emph{modes}\index{mode}. A state of our system is a choice of which modes are occupied, and each mode can be occupied at most once. There are $2^n$ such choices, and by the superposition of Chapter~\ref{ch:states} we take all their combinations with complex coefficients. This space of dimension $2^n$ is the \emph{exterior algebra}\index{exterior algebra} $\Lambda U$. The state where the modes $l_1,\dots,l_k$ are occupied is written
\[ e_{l_1}\wedge e_{l_2}\wedge\dots\wedge e_{l_k},\qquad\text{with}\quad e_l\wedge e_m=-e_m\wedge e_l , \]
and $\Lambda^kU$ is the space of the combinations of states with $k$ occupied modes, of dimension $\binom nk$. The rule of the sign says that $e_l\wedge e_l=0$, which is the exclusion principle\index{exclusion principle}. It has a second and deeper effect. The product does not depend on the basis. For any vectors $v_1,\dots,v_k$ of $U$ the product $v_1\wedge\dots\wedge v_k$ is defined, and a linear map $g$ of $U$ acts on it by acting on each factor. On $\Lambda^nU$, which has dimension one, $g$ acts as its determinant, and for this reason a generator of $\Lambda^nU$ is called a \emph{volume}\index{volume of a space}.

A physicist recognises the space of the states of $n$ fermions. Let $a_l^\dagger$ be the operator that adds the mode $l$, i.e., the product by $e_l$ on the left, and let $a_l$ be its adjoint, which takes the mode away with the corresponding sign. They satisfy
\begin{equation}\label{eq:fam:car} a_la_m^\dagger+a_m^\dagger a_l=\delta_{lm},\qquad a_la_m+a_ma_l=0 . \end{equation}
If $X$ is a hermitian map of $U$ with eigenvalues $x_1,\dots,x_n$, then the infinitesimal action of $X$ on the exterior algebra, which we write $\hat X$, has on a set of eigenvectors the sum of their eigenvalues. In other words \emph{charges add}. This is the only rule that we shall need in order to compute all the numbers of the list \eqref{eq:fam:list}.

\section{Six edges on three axes}\label{sec:fam:axes}
Now we enter the room. Let $U_x$ be the space of the complex functions on the six edges of the room $x$, with the basis $e_l$ of the functions that are one on the edge $l$ and zero on the others. By the global names of the edges the spaces of different rooms can be compared, and we write simply $U$. Each edge $l$ has exactly one \emph{opposite}\index{opposite edges} edge $l'$, without common corners, and the six edges are three pairs.

We have already met these pairs. The waves $\chi_1,\chi_2,\chi_3$ of Theorem~\ref{thm:kin:waves} are functions on the four kinds $0,1,\omega,\omega^2$ with values $\pm1$ and zero sum,
\begin{equation}\label{eq:fam:chi} \chi_1=(+,+,-,-),\qquad\chi_2=(+,-,-,+),\qquad\chi_3=(+,-,+,-) . \end{equation}
Each of them divides the kinds in two pairs, i.e., it selects two opposite edges. We carry it to the edges with the mean of the values at the two ends,
\begin{equation}\label{eq:fam:middle} c_a(ij)=\tfrac12\bigl(\chi_a(i)+\chi_a(j)\bigr) . \end{equation}
We recall Proposition~\ref{prop:roo:axes}. For each edge exactly one of the three numbers $c_a(ij)$ is different from zero, and it is $\pm1$. Seen from the hole, the middle of the edge is $\frac12(\sigma+\sum_ac_a(ij)u_a)$, where $u_1,u_2,u_3$ are the axes of the room. Opposite edges have the same axis and opposite signs, and the six middles are the vertices of a regular octahedron (Figure~\ref{fig:fam:axes}).

\begin{figure}[t]\centering
\begin{tikzpicture}[line join=round,line cap=round]
\begin{scope}[x={(.95cm,-.22cm)},y={(.42cm,.30cm)},z={(0cm,1.05cm)}]
\coordinate (A) at (1,1,1);\coordinate (B) at (1,-1,-1);\coordinate (C) at (-1,-1,1);\coordinate (D) at (-1,1,-1);
\end{scope}
\coordinate (h) at (-.2,2.75);
\foreach\v in {A,B,C,D}\draw[gray!55,line width=.5pt] (\v)--(h);
\draw[bookblue,line width=1.5pt] (A)--(B) (C)--(D);
\draw[bookblue,line width=1.5pt,dash pattern=on 4pt off 3pt] (A)--(C) (B)--(D);
\draw[bookblue,line width=1.7pt,dash pattern=on 0pt off 3.6pt] (A)--(D) (B)--(C);
\foreach\v/\k in {A/kA,B/kB,C/kC,D/kD}\shade[ball color=\k] (\v) circle(.13);
\node[right=4pt,font=\small] at (A) {$0$};\node[below right=2pt,font=\small] at (B) {$1$};\node[left=4pt,font=\small] at (C) {$\omega$};\node[below left=2pt,font=\small] at (D) {$\omega^2$};
\draw[thick,fill=white] (h) circle(.11);\node[right=3pt,font=\small] at (h) {hole};
\node[font=\small] at (0,-2.25) {four corners, six edges};
\begin{scope}[xshift=6.1cm,x={(.95cm,-.22cm)},y={(.42cm,.30cm)},z={(0cm,1.05cm)}]
\draw[gray!55,line width=.5pt] (1,0,0)--(0,1,0)--(-1,0,0)--(0,-1,0)--cycle;
\foreach\a in {(1,0,0),(-1,0,0),(0,1,0),(0,-1,0)}\draw[gray!55,line width=.5pt] \a--(0,0,1) \a--(0,0,-1);
\draw[-{Stealth},bookgold,line width=1pt] (-1.5,0,0)--(1.7,0,0) node[right,font=\small,black] {$u_1$};
\draw[-{Stealth},bookgold,line width=1pt] (0,-1.9,0)--(0,2.3,0) node[right,font=\small,black] {$u_2$};
\draw[-{Stealth},bookgold,line width=1pt] (0,0,-1.45)--(0,0,1.7) node[above,font=\small,black] {$u_3$};
\coordinate (e12) at (1,0,0);\coordinate (e34) at (-1,0,0);\coordinate (e13) at (0,1,0);\coordinate (e24) at (0,-1,0);\coordinate (e14) at (0,0,1);\coordinate (e23) at (0,0,-1);
\end{scope}
\foreach\n/\p/\t in {12/below/{0\,1},34/above/{\omega\,\omega^2},13/{above}/{0\,\omega^2},24/{below left}/{1\,\omega},14/{above left}/{0\,\omega},23/{below left}/{1\,\omega^2}}{\shade[ball color=bookblue] (e\n) circle(.1);\node[\p=2pt,font=\footnotesize] at (e\n) {$\t$};}
\node[font=\small] at (6.1,-2.25) {the middles of the edges, on three axes};
\end{tikzpicture}
\caption{Left, a room. The tetrahedron is drawn in the three directions $u_1,u_2,u_3$, and the hole is above it in the fourth one. Opposite edges have the same style. Right, the middles of the edges. They are the vertices of an octahedron, and opposite edges are the two ends of one axis.}\label{fig:fam:axes}
\end{figure}

Thus an edge is an axis and a sign. A function on the edges can use this in two ways, and this gives the most important decomposition of the chapter. We set
\begin{equation}\label{eq:fam:UCW} U=\CC u\oplus V,\qquad u=\sum_le_l,\qquad V=\Bigl\{\sum_lf_le_l:\ \sum_lf_l=0\Bigr\}=C\oplus W . \end{equation}
Here $C$ is the space of the functions that change sign when each edge is exchanged with the opposite one. It has dimension three and the basis $c_1,c_2,c_3$. The space $W$ contains the functions of $V$ that do not change, i.e., the functions of the axis only, with zero sum on the three axes, and it has dimension two. In the notation of vectors, let $l_a$ be the edge of the axis $a$ that contains the kind $0$, i.e., $l_1=01$, $l_2=0\omega^2$, $l_3=0\omega$. It is on the positive side of its axis, and
\begin{equation}\label{eq:fam:cp} c_a=e_{l_a}-e_{l_a'},\qquad p_a=e_{l_a}+e_{l_a'}, \end{equation}
and $W$ is made of the combinations $\sum_ax_ap_a$ with $\sum_ax_a=0$. \emph{A vector of $C$ says on which axis we are and on which side. A vector of $W$ compares the axes, without looking at the side.}\index{colour!on the edges}\index{isospin!on the edges}

We use $C$ for the colour and $W$ for the weak isospin. The forces will be the subject of Chapter~\ref{ch:forces}, where the group that acts on $V$ is derived from the edges. For the moment we need only the result. The group is
\begin{equation}\label{eq:fam:G} \GG=S(\U(3)\times\U(2)),\end{equation}
i.e., the unitary maps of $V$ that preserve $C$ and $W$ and have determinant one, and the hypercharge is the generator
\begin{equation}\label{eq:fam:Y} Y=-\tfrac13\ \text{on}\ C,\qquad Y=\tfrac12\ \text{on}\ W,\qquad Y=0\ \text{on}\ u . \end{equation}
The trace of $Y$ on $V$ is $-1+1=0$, as the determinant requires. In the notation of Section~\ref{sec:fam:guests} we have $C=(3,1)_{-1/3}$ and $W=(1,2)_{1/2}$.

\section{Figures and their boundary}\label{sec:fam:boundary}
We come back to the maps of the village. A \emph{figure}\index{figure on the edges} is a set of edges. We fix an order of the edges, and to the figure $\{l_1<\dots<l_k\}$ we associate the product $e_{l_1}\wedge\dots\wedge e_{l_k}$. The order is only a convention for the signs. The $64$ figures are then a basis of the exterior algebra $\Lambda U$, and the general element of $\Lambda U$ is a superposition of drawings.

There is a very natural operation on a drawing. We take away one edge, in all the possible ways, and we sum the results with their signs. This is the \emph{boundary}\index{boundary of a figure}
\begin{equation}\label{eq:fam:bd} \partial=\sum_la_l,\qquad\partial^2=0 , \end{equation}
where the second formula follows from \eqref{eq:fam:car}, because two edges can be taken away in two orders and the signs are opposite. It is the boundary of topology, if we imagine the six edges as the six vertices of a simplex and the figures as the faces of it. The boundary of a filled triangle is the sum of its three sides, and here in the same way the boundary of a figure of three edges is a sum of three figures of two edges. The reader should not confuse it with the ends of a path, and a closed path of edges can have a boundary in our sense.

\begin{definition}\label{def:fam:cycle}
A combination of figures is \emph{without boundary}, or a \emph{cycle}\index{cycle}, if $\partial\psi=0$.
\end{definition}

\begin{theorem}[a family is made of figures without boundary]\label{thm:fam:cycles}
\textup{(i)} The figures without boundary are the exterior algebra $\Lambda V$. With $0,1,\dots,5$ edges they form spaces of dimension $1,5,10,10,5,1$.

\textup{(ii)} Under $\GG$ the $16$ cycles with an even number of edges are one family of matter with a right-handed neutrino,
\begin{equation}\label{eq:fam:decomp}
\Lambda^0V=\nu^c,\qquad\Lambda^2V=u^c+Q+e^c,\qquad\Lambda^4V=d^c+L .
\end{equation}
The $16$ cycles with an odd number of edges are the conjugate family, i.e., the antiparticles.
\end{theorem}
\begin{proof}
(i) The operator $\partial$ takes away a vector $f$ of $U$ with the coefficient $\sum_lf_l$. It is a derivation with signs, and it is zero on $V$, hence it is zero on $\Lambda V$. Each element of $\Lambda U$ is in one way $\alpha+u\wedge\beta$ with $\alpha,\beta\in\Lambda V$, and since $\partial u=6$ we have $\partial(\alpha+u\wedge\beta)=6\beta$. So it is without boundary if and only if $\beta=0$. The dimensions are the binomials $\binom5k$.

(ii) The even part is $1+10+5$. We have $\Lambda^2V=\Lambda^2C+C\otimes W+\Lambda^2W$, and charges add. The first space has charge $-\frac23$. The volume of $\CC^3$ identifies $\Lambda^2$ of a triplet with an antitriplet, thus it is $u^c=(\bar3,1)_{-2/3}$. The second one is $(3,2)$ with charge $-\frac13+\frac12=\frac16$, i.e., $Q$. The third one is the volume of $W$, a singlet with charge $1$, i.e., $e^c$. For the rest we use that $\GG$ preserves the volume of $V$. The product $\Lambda^kV\times\Lambda^{5-k}V\to\Lambda^5V$ is then an invariant and non-degenerate pairing, hence $\Lambda^{5-k}V$ is the dual, i.e., the conjugate, of $\Lambda^kV$. So $\Lambda^4V=\bar C+\bar W=(\bar3,1)_{1/3}+(1,2)_{-1/2}=d^c+L$, because the representation of dimension two of $\SU(2)$ is equivalent to its conjugate. The odd cycles are the conjugates of the even ones for the same reason.
\end{proof}

The proof is short, but something has happened. The combination of the safe has become an addition. There are two numbers, $-\frac13$ and $\frac12$, and they are determined up to a common factor by the fact that three times the first one plus twice the second one is zero. All the charges of matter are the sums of these numbers over an even set of modes, and they are written in Table~\ref{tab:fam:charges}.

\begin{table}[t]\centering\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccllc@{}}\toprule
field & modes in $C$ & modes in $W$ & hypercharge & electric charge & components\\\midrule
$\nu^c$ & $0$ & $0$ & $0$ & $0$ & $1$\\
$u^c$ & $2$ & $0$ & $-\frac13-\frac13=-\frac23$ & $-\frac23$ & $3$\\
$Q$ & $1$ & $1$ & $-\frac13+\frac12=\frac16$ & $\frac23,\,-\frac13$ & $6$\\
$e^c$ & $0$ & $2$ & $\frac12+\frac12=1$ & $1$ & $1$\\
$d^c$ & $2$ & $2$ & $-\frac23+1=\frac13$ & $\frac13$ & $3$\\
$L$ & $3$ & $1$ & $-1+\frac12=-\frac12$ & $0,\,-1$ & $2$\\\bottomrule
\end{tabular}
\caption{One family, computed. A field is a choice of an even number of modes among the three of $C$ and the two of $W$. The hypercharge is the sum of the ones of the modes. For the electric charge the modes of $W$ have $1$ and $0$, and the ones of $C$ have $-\frac13$. The components are $\binom3p\binom2q$.}\label{tab:fam:charges}
\end{table}

\begin{figure}[t]\centering
\newcommand{\figcell}[5]{\begin{scope}[shift={(#1,#2)},scale=.92]
\coordinate (a) at (0,0);\coordinate (b) at (1.2,0);\coordinate (c) at (.6,1.04);\coordinate (d) at (.6,.36);
\draw[gray!45,line width=.4pt] (a)--(b)--(c)--(a)--(d)--(b) (d)--(c);
\foreach\p/\q in {#3}\draw[#4,line width=1.4pt] (\p)--(\q);
\foreach\p/\k in {a/kA,b/kB,c/kC,d/kD}\fill[\k] (\p) circle(.062);
\node[font=\scriptsize,gray!50!black] at (1.12,.86) {$\times#5$};\end{scope}}
\begin{tikzpicture}[line cap=round]
\foreach\x in {0,3.3,6.6}\fill[bookgold!14,rounded corners=3pt] (\x-.2,-2.75) rectangle (\x+1.32,3.2);
\foreach\x/\n in {0/0,1.65/1,3.3/2,4.95/3,6.6/4,8.25/5,9.9/6}\node[font=\small\sffamily] at (\x+.55,2.9) {\n};
\figcell{0}{0}{}{bookblue}{1}
\figcell{1.65}{0}{a/b}{gray!60!black}{6}
\figcell{3.3}{.8}{a/b,a/d}{bookblue}{12}
\figcell{3.3}{-.8}{a/b,c/d}{bookblue}{3}
\figcell{4.95}{1.5}{a/d,b/d,c/d}{gray!60!black}{4}
\figcell{4.95}{0}{a/b,b/c,c/a}{gray!60!black}{4}
\figcell{4.95}{-1.5}{a/d,d/b,b/c}{gray!60!black}{12}
\figcell{6.6}{.8}{a/b,b/d,d/a,b/c}{bookblue}{12}
\figcell{6.6}{-.8}{a/b,b/c,c/d,d/a}{bookblue}{3}
\figcell{8.25}{0}{a/b,b/c,c/a,a/d,b/d}{gray!60!black}{6}
\figcell{9.9}{0}{a/b,b/c,c/a,a/d,b/d,c/d}{gray!60!black}{1}
\foreach\x/\n/\k in {0/1/bookblue,1.65/5/black,3.3/10/bookblue,4.95/10/black,6.6/5/bookblue,8.25/1/black,9.9/0/black}\node[font=\small,\k] at (\x+.55,-1.95) {$\n$};
\node[font=\small,bookblue] at (.55,-2.42) {$\nu^c$};\node[font=\small,bookblue] at (3.85,-2.42) {$u^c,Q,e^c$};\node[font=\small,bookblue] at (7.15,-2.42) {$d^c,L$};
\end{tikzpicture}
\caption{The $64$ figures on the edges of a room are of $11$ types, up to the permutations of the corners. The small number says how many figures there are of each type, and the number above is the number of edges. Below each column there is the dimension of the space of the figures without boundary. Its even part, in gold, is one family. The six columns that are not empty below repeat the numbers of the triangle of Pascal for five modes, and not for six.}\label{fig:fam:graphs}
\end{figure}

We can now state the principle about matter. The theorem says what the figures without boundary are. It does not say that nature uses them.

\begin{principle}{6}{Matter is a figure without boundary}
In each room the field of matter takes its values in the exterior algebra of the six edges of the room, and precisely in the part made of the combinations of figures with an \emph{even} number of edges and \emph{without boundary}. If all the fields are written as left-handed, this space is one family, and there is one copy of it for each light wave of the wall. The field is a fermion, with the spin of Chapter~\ref{ch:law}, and a force that acts on the edges acts on a figure by acting on each of its factors.
\end{principle}

The words \emph{without boundary} have a physical translation. By \eqref{eq:fam:car} the operator $\frac16\partial^\dagger\partial$ has the eigenvalues $0$ and $1$, and it counts how many times the constant mode $u$ is occupied. So a figure without boundary is a state where the constant mode is empty. The reader may think that we have only thrown away a mode that no force sees. This is true, and in Section~\ref{sec:fam:chiral} we shall see that exactly this mode, silent as it is, would destroy the difference between left and right.

\section{The portraits}\label{sec:fam:portraits}
What does a particle look like? The right-handed neutrino is the empty drawing, and nothing could be more appropriate for a field without charges. For the others we use the vectors \eqref{eq:fam:cp}. We call \emph{angle} a figure of two edges with a common corner. There are $12$ of them, since each corner has three. The complement of an angle is a triangle with a tail, and the complement of two opposite edges is a quadrilateral.

\begin{table}[t]\centering\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}\toprule
field & combination without boundary & figures that appear in it\\\midrule
$\nu^c$ & $1$ & the empty figure\\
$u^c$ & $c_a\wedge c_b$ & $4$ angles\\
$e^c$ & $p_1\wedge p_2+p_2\wedge p_3+p_3\wedge p_1$ & all the $12$ angles\\
$Q$ & $c_a\wedge(p_b-p_c)$ & $8$ angles\\
 & $c_a\wedge(2p_a-p_b-p_c)$ & $8$ angles and one opposite pair\\
$d^c$ & $\partial$ (full figure without $c_a$) & $8$ triangles with a tail, $1$ quadrilateral\\
$L$ & $\partial$ (full figure without $p_b-p_c$) & $12$ triangles with a tail\\
 & $\partial$ (full figure without $2p_a-p_b-p_c$) & $8$ triangles with a tail\\\bottomrule
\end{tabular}
\caption{The portraits of one family. The indices $a,b,c$ are different, and ``without'' means that the vector is taken away with the operator \eqref{eq:fam:car}. The numbers of figures are obtained by computing the products.}\label{tab:fam:portraits}
\end{table}

The table is a direct computation, that the reader can repeat with a pencil for the first lines. For instance $c_1\wedge c_2=(e_{01}-e_{\omega\omega^2})\wedge(e_{0\omega^2}-e_{1\omega})$ has four terms, and in each of them the two edges are on different axes, hence they have a common corner. The most beautiful portrait is the one of the positron $e^c$. It must be the volume of $W$, and in fact
\[ (p_1-p_2)\wedge(p_2-p_3)=p_1\wedge p_2+p_2\wedge p_3+p_3\wedge p_1 . \]
Each of the four faces of the tetrahedron contains one edge of each axis. If we look at the faces from outside, the three axes follow one another always in the same cyclic order, because the rotations of the tetrahedron permute the axes only cyclically and they carry any face to any other. So \emph{the positron is the sum of the twelve angles of the faces, all run in the same sense}, as in Figure~\ref{fig:fam:portrait}. A mirror inverts the sense, and the portrait changes sign.

\begin{figure}[t]\centering
\begin{tikzpicture}[line join=round,line cap=round]
\tikzset{x1/.style={bookblue,line width=1.4pt},x3/.style={bookblue,line width=1.4pt,dash pattern=on 4pt off 3pt},x2/.style={bookblue,line width=1.7pt,dash pattern=on 0pt off 3.6pt}}
\coordinate (a) at (.95,1.645);\coordinate (b) at (-.95,1.645);\coordinate (c) at (0,0);\coordinate (d1) at (-1.9,0);\coordinate (d2) at (1.9,0);\coordinate (d3) at (0,3.29);
\draw[x1] (a)--(b) (d1)--(c) (c)--(d2);\draw[x2] (b)--(c) (d2)--(a) (a)--(d3);\draw[x3] (c)--(a) (b)--(d1) (d3)--(b);
\foreach\p in {(0,1.1),(-.95,.55),(.95,.55),(0,2.19)}\draw[-{Stealth},bookgold,line width=1.1pt] \p ++(80:.28) arc(80:400:.28);
\foreach\p/\k in {a/kA,b/kB,c/kC,d1/kD,d2/kD,d3/kD}\shade[ball color=\k] (\p) circle(.11);
\node[font=\small] at (0,-.65) {$e^c$: twelve angles, one sense};
\newcommand{\onefig}[5]{\begin{scope}[shift={(#1,#2)},scale=1.15]
\coordinate (a) at (0,0);\coordinate (b) at (1.2,0);\coordinate (c) at (.6,1.04);\coordinate (d) at (.6,.36);
\draw[gray!45,line width=.4pt] (a)--(b)--(c)--(a)--(d)--(b) (d)--(c);
\draw[bookblue,line width=1.5pt] #3 #4;
\foreach\p/\k in {a/kA,b/kB,c/kC,d/kD}\fill[\k] (\p) circle(.062);\node[font=\small] at (.02,.85) {$#5$};\end{scope}}
\onefig{4}{1.75}{(a)--(b)}{(a)--(d)}{+}\onefig{6.1}{1.75}{(c)--(d)}{(b)--(c)}{+}
\onefig{4}{.1}{(a)--(b)}{(b)--(c)}{-}\onefig{6.1}{.1}{(c)--(d)}{(a)--(d)}{-}
\node[font=\small] at (5.75,-.65) {one component of $u^c$: four angles};
\end{tikzpicture}
\caption{Left, the four faces of a room unfolded on a plane. The three vertices of the large triangle are the same corner, and the styles of the edges are the three axes. In each face the axes are met in the same order along the arrow, and the sum of the twelve angles is the positron. Right, $c_1\wedge c_2$, which is one colour of the antiquark $u^c$.}\label{fig:fam:portrait}
\end{figure}

We must add a warning. The portraits depend on the basis $c_a$, $p_a$. When the forces are present, a change of basis in the group $\GG$ mixes the drawings of the same line of the table, and it can be made in each room independently. Only the spaces have a physical meaning, and a single drawing cannot be observed. The room gives the house, and the forces forget the names of the furniture.

\section{Why left is not right}\label{sec:fam:chiral}
Two fields can form a \emph{mass}\index{mass term} if their product contains an invariant of the group. For left-handed fields the product of the two spinors is antisymmetric in the spin and the fields anticommute, so that a mass is an invariant symmetric bilinear form on the internal space. If a field $M$ and its conjugate $\bar M$ are both present, the pairing of $M$ with $\bar M$ is a mass, and one expects that nothing forbids it to be very large, so that the two fields disappear from our world. Matter that remains light should not be equivalent to its conjugate. Matter of this kind is called \emph{chiral}\index{chirality}.

The cycles of Theorem~\ref{thm:fam:cycles} have this property. The six fields \eqref{eq:fam:list} are all different, and none is the conjugate of another one or of itself, except the neutral $\nu^c$. What happens if we forget the condition on the boundary?

\begin{proposition}[a drawing and its complement]\label{prop:fam:mass}
All the $32$ figures with an even number of edges, without condition on the boundary, form one family together with its conjugate. The form
\[ m(\psi,\phi)=\text{coefficient of the full figure in }\psi\wedge\phi \]
is on them an invariant mass term for all the components. It joins each figure with the complementary one.
\end{proposition}
\begin{proof}
The even elements are $\alpha+u\wedge\beta$ with $\alpha$ even and $\beta$ odd in $\Lambda V$, and $u$ is invariant, hence we have the even cycles and the odd ones. Elements of even degree commute, so that $m$ is symmetric. It is invariant because the full figure is, up to a factor, the product of $u$ and of the volume of $V$. On two figures it is $\pm1$ if one is the complement of the other, and zero otherwise. The complement of an even set in a set of six elements is even, and no figure remains alone.
\end{proof}

In the language of the village, a map with an even number of roads has a partner, which is the map of the missing roads, and the two together can become heavy. If the boundary is zero the modes are five, the complement of an even set is odd, and the partner is not in the list. The sixth mode has no charge, and exactly for this reason it is dangerous: it can be added to any state without the forces noticing it, and in this way it carries matter into antimatter. The next theorem says that this is the only danger.

\begin{theorem}[no neutral mode]\label{thm:fam:det}
Let $K$ be a compact connected group of unitary maps with determinant one of a space $V$ of odd dimension $n$, and let $\chi$ be the character of $K$ on $\Lambda^{\rm even}V$. Then for every $g\in K$
\begin{equation}\label{eq:fam:det} \chi(g)-\overline{\chi(g)}=\det(1-g) . \end{equation}
The representation $\Lambda^{\rm even}V$ is equivalent to its conjugate if and only if zero is a weight of $V$, i.e., one of the $n$ modes is neutral for a maximal torus of $K$.
\end{theorem}
\begin{proof}
Let $z_1,\dots,z_n$ be the eigenvalues of $g$. We expand the product $\prod_j(1-z_j)$. It is a sum over the sets of modes, and a set gives the product of its $z_j$ with the sign $+$ if the set is even and $-$ if it is odd. Since $\prod_jz_j=1$ and $n$ is odd, the complement exchanges even and odd sets, and it sends each product to its inverse, i.e., to its complex conjugate. So the odd sets give $\overline{\chi(g)}$, and this is \eqref{eq:fam:det}.

Two representations of a compact group are equivalent if and only if they have the same character, and for a connected group it is enough to compare the characters on a maximal torus. There $\det(1-g)$ is the product of the $n$ functions $1-e^{iw_j}$, where the $w_j$ are the weights of $V$. They are analytic functions on a connected space, and their product is identically zero only if one of them is, i.e., if $w_j=0$ for some $j$.
\end{proof}

We find this formula a small jewel. On the left there is a question about sixteen fields and their mirror images. On the right there is the volume of the displacement $1-g$ of five modes. \emph{Left is equal to right exactly when every motion leaves something in its place.}\index{chirality!as a determinant}

For $\GG$ the charges of the five modes under $Y$ are $-\frac13$ and $\frac12$, no weight is zero, and the family is chiral. For other groups the answer can be different, and the following cases will decide in the next chapter which forces are possible.

\begin{corollary}[real numbers do not see the hand]\label{cor:fam:real}
Let $K$ be a compact connected group of real orthogonal maps of $V$. Then the family is equivalent to its conjugate under $K$. The same is true for the finite group of the $24$ permutations of the four corners.
\end{corollary}
\begin{proof}
A real orthogonal map with determinant one of a space of odd dimension has the eigenvalue one, because the other real eigenvalues are $-1$, in even number, and the complex ones come in pairs. This is the theorem of Euler that each rotation has an axis. Hence $\det(1-g)=0$ for each $g$. A connected group of orthogonal maps has determinant one, and we will see in Theorem~\ref{thm:for:S4} that also the permutations have determinant one on $V$. Formula \eqref{eq:fam:det} was proved for each single map, and it applies to them too.
\end{proof}

So the symmetries of the solid, taken alone, cannot tell matter from antimatter. A rotation of a solid has an axis, and an axis is a neutral mode.

\section{The Higgs field adds or takes away a mode}\label{sec:fam:higgs}
If matter is chiral, no mass is allowed, except one for the field $\nu^c$ alone, which has no charge. How can then the electron have a mass? The answer of the Standard Model is that the group is not entirely visible. There is a field with values in the doublet $W=(1,2)_{1/2}$, the field of Higgs\index{Higgs field}, which is different from zero everywhere, and only the part of $\GG$ that leaves its value $h$ fixed is left as an evident symmetry. On the edges this has a very simple form.

For $h\in W$ let $a(h)^\dagger$ be the operator that adds the mode $h$, and $a(h)$ its adjoint.

\begin{proposition}[the hand is a parity]\label{prop:fam:parity}
\textup{(i)} Let $\mathcal F=\Lambda^{\rm odd}C\otimes\Lambda W$, of dimension $16$. It contains
\begin{center}\small
\begin{tabular}{@{}lccc@{}}\toprule
 & no weak mode & one weak mode & two weak modes\\\midrule
one colour mode & $d=(3,1)_{-1/3}$ & $Q=(3,2)_{1/6}$ & $u=(3,1)_{2/3}$\\
three colour modes & $e=(1,1)_{-1}$ & $L=(1,2)_{-1/2}$ & $\nu=(1,1)_0$\\\bottomrule
\end{tabular}
\end{center}
If the fields with one weak mode are left-handed and the others are right-handed, and we conjugate the right-handed ones, we find $\Lambda^{\rm even}V$, i.e., the family of Theorem~\ref{thm:fam:cycles}.

\textup{(ii)} The operator $a(h)^\dagger+a(h)$ is hermitian, its square is $\abs{h}^2$, it commutes with the subgroup of $\GG$ that fixes $h$, and it exchanges the left-handed fields with the right-handed ones with the same number of colour modes.

\textup{(iii)} The subgroup of $\GG$ that fixes $h\neq0$ is isomorphic to $\U(3)$, i.e., the strong force and electromagnetism. Under it the family is equivalent to its conjugate.
\end{proposition}
\begin{proof}
(i) Charges add, and this gives the table. By the volume of $V$ a product with $k$ modes is conjugate to one with $5-k$ modes. A field with an odd number of colour modes and an even number of weak modes has $k$ odd, hence its conjugate is in the even part. The fields with one weak mode have $k$ even already. Together they are $3+3+1+1$ and $6+2$ components, i.e., all the $16$ even products.

(ii) By \eqref{eq:fam:car} $a(h)a(h)^\dagger+a(h)^\dagger a(h)=\abs{h}^2$ while the squares of $a(h)$ and of $a(h)^\dagger$ are zero. The operator changes the number of the weak modes by one, thus it exchanges the middle column with the other two.

(iii) An element $(A,B)$ of $\U(3)\times\U(2)$ with $\det A\det B=1$ that fixes $h$ acts on the vector orthogonal to $h$ by the number $\det A^{-1}$, and $A$ is arbitrary. Since $h$ is a neutral mode, Theorem~\ref{thm:fam:det} gives the last statement.
\end{proof}

\emph{A quark has one colour mode and a lepton has three. A left-handed particle has one weak mode, and a right-handed one has none or two. The field of Higgs adds or takes away one weak mode.} We do not know a shorter description of a family. When $h$ is different from zero it is a neutral mode, the determinant \eqref{eq:fam:det} vanishes for the forces that remain, and the partner of each particle appears again. The part $a(h)^\dagger$ joins $d$ with $Q$, $Q$ with $u$, $e$ with $L$ and $L$ with $\nu$, always from the left column to the right one, and the group permits us to multiply these four passages by four independent numbers. They are the masses of $d$, $u$, $e$ and $\nu$ in one family. The room does not tell their values. That this field exists is not a consequence of the figures. It will be added in Chapter~\ref{ch:action}.

The form $\mathcal F$ is the one that we shall use in the action. In the walls of Chapter~\ref{ch:families} the handedness of the light waves was decided by the sign of the term that joins the layers, and now this sign is $+$ for one weak mode and $-$ for the others, i.e., it is a parity that we read on the edges. The room does not say which parity is left. If we exchange the two hands in the proposition, nothing in the solid protests.

\section{Why five}\label{sec:fam:five}
There is a last test, and it comes from the quantum theory. A symmetry of the classical equations can be destroyed by the quantum fluctuations of the fermions. If this happens for the symmetry on which a force is based, the theory is inconsistent. This obstruction is called an \emph{anomaly}\index{anomaly}, and for left-handed fields in dimension four it is measured by pure algebra. For each generator $X$ of the group, let $\hat X$ be its action on the fields. The group is free from local anomalies if
\begin{equation}\label{eq:fam:anom} \Tr\hat X^3=0\qquad\text{for all}\ X, \end{equation}
and there is a further condition when gravity is present, $\Tr\hat X=0$. The cube remembers a triangle, i.e., a fermion that goes around a loop and meets the force three times. In Appendix~\ref{app:roads} we recall where these conditions come from. For the hypercharge of one family they say
\begin{gather*}
6\cdot\tfrac16-3\cdot\tfrac23+3\cdot\tfrac13-2\cdot\tfrac12+1=0,\\
\tfrac{6}{216}-3\cdot\tfrac8{27}+3\cdot\tfrac1{27}-\tfrac28+1=0 .
\end{gather*}
To see the second line come out zero is a memorable experience for a student, and it looks like a conspiracy. The figures dissolve it.

\begin{theorem}[all the odd sums]\label{thm:fam:odd}
Let $n$ be odd and let $X$ be a hermitian map of $\CC^n$ with eigenvalues $x_j$ and zero trace. On the even sets of modes
\begin{equation}\label{eq:fam:sinh} \Tr\sinh(t\hat X)=-\tfrac12\prod_{j=1}^n2\sinh\tfrac{tx_j}2 . \end{equation}
Therefore $\Tr\hat X^k=0$ for each odd $k<n$, while $\Tr\hat X^n=-\frac{n!}2\det X$.
\end{theorem}
\begin{proof}
We put $z_j=e^{tx_j}$ in the expansion of $\prod_j(1-z_j)$. Since $\sum x_j=0$, the complement changes the sign of the charge of a set, so that the even sets minus the odd ones give $\Tr e^{t\hat X}-\Tr e^{-t\hat X}=2\Tr\sinh(t\hat X)$. On the other side $1-e^{tx_j}=-e^{tx_j/2}\,2\sinh\frac{tx_j}2$, the product of the exponentials is one, and the product of $n$ signs is $-1$. The right side of \eqref{eq:fam:sinh} is a power series that begins with $-\frac12t^n\det X$, and we compare the coefficients.
\end{proof}

An anomaly is a sum of cubes, and it can feel only three modes at the same time. If the modes are five, the even sets and the odd sets are indistinguishable for it. For the hypercharge the formula becomes
\begin{equation}\label{eq:fam:Ysinh} \sum_{\text{family}}\sinh(tY)=16\,\sinh^3\tfrac t6\,\sinh^2\tfrac t4 , \end{equation}
and since the right side begins with $t^5$ the sums of $Y$ and of $Y^3$ are zero for a reason. The first odd sum that is different from zero is the one of the fifth powers, $\sum Y^5=\frac59$.

\begin{corollary}[five is the smallest number]\label{cor:fam:five}
Let $K$ be a compact connected group of unitary maps with determinant one of $\CC^n$, and let the left-handed matter be on the even sets of the $n$ modes. The matter is chiral and free from the local anomalies, the one with gravity included, if and only if $n$ is odd, $n\geq5$, and no mode is neutral.
\end{corollary}
\begin{proof}
If $n$ is even, the complement sends even sets to even sets, and since the volume is preserved the matter is equivalent to its conjugate. If $n$ is odd, chirality means that no weight is zero, by Theorem~\ref{thm:fam:det}. For $n=1$ the group is trivial and the mode is neutral. For $n=3$ the sum of the cubes is $-3\det X$, and it vanishes for all the $X$ of the algebra of a maximal torus only if one weight is zero, so that chirality and consistency exclude each other. For $n\geq5$ we use Theorem~\ref{thm:fam:odd}.
\end{proof}

A solid with $E$ edges has $E-1$ modes without the constant one. The tetrahedron gives $5$, the cube and the octahedron give $11$, the dodecahedron and the icosahedron give $29$. All these numbers are odd and at least five, and so \emph{the anomalies do not select the tetrahedron}. But five is the smallest number that is allowed, and the next solids would give a family with $2^{10}$ components. The simplest body gives the smallest matter of this type, i.e., on the even sets of the modes.

We can also forget the figures and ask directly for the smallest matter. This is a different road to the same list, and we find it a good confirmation.

\begin{theorem}[the smallest matter]\label{thm:fam:min}
Let $R$ be a finite-dimensional representation of $\GG$, read as a set of left-handed fields, such that $\SU(3)$ and $\SU(2)$ both act non-trivially, no mass term is invariant, and the local gauge anomalies vanish. Then $\dim R\geq15$. If $\dim R=15$ and the action of $\GG$ is faithful, then $R$ is one family $Q+u^c+d^c+L+e^c$ or its conjugate.
\end{theorem}

The proof is in Section~\ref{sec:roa:min}. It is elementary, and it has an unexpected guest. In the last step the charges are fixed by the fact that a cube is not the sum of two cubes, i.e., by the theorem of Fermat for the exponent three. Two remarks keep the enthusiasm under control. The theorem does not say why nature should prefer the smallest matter, and nature took three copies of it. Moreover it does not see the right-handed neutrino, which has no charge and can be added or removed at will, while for the figures $\nu^c$ is necessary, because the empty drawing is even and has no boundary.

\begin{status}
\textbf{Proved.} The figures without boundary are $\Lambda V$, and the even ones are one family with its charges (Theorem~\ref{thm:fam:cycles}). Chirality is a determinant, and it fails exactly when a mode is neutral (Theorem~\ref{thm:fam:det}). Real maps do not see the hand. All the local anomalies vanish because five is larger than three (Theorem~\ref{thm:fam:odd}). One family, without the right-handed neutrino, is the smallest matter for $\GG$ on which both $\SU(3)$ and $\SU(2)$ act, without mass terms and local anomalies, if the action is faithful (Theorem~\ref{thm:fam:min}).

\textbf{Assumed.} Principle 6: matter is a fermion with values in the exterior algebra of the edges, the number of the edges is even, the boundary is zero. The choice of the hand is an input, because the odd figures satisfy the same theorems. The exterior algebra is an internal space. We do not say that there is a real fermion on each edge.

\textbf{Taken from the next chapter.} The group $\GG$ and the values $-\frac13,\frac12$ of the hypercharge on $C$ and $W$.

\textbf{Open.} Why matter carries the edges of its room. Why the constant mode is empty. The masses. The reason why this family comes in three copies is in the waves of Chapter~\ref{ch:families}, and the figures do not add anything to it.
\end{status}

\section*{Notes and sources}
\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
That one family, without the right-handed neutrino, is $\Lambda^2V+\Lambda^4V$ for a space $V$ of dimension five is the discovery of Georgi and Glashow \cite{Georgi1974}. Baez and Huerta \cite{Baez2010} explain it with a binary code, i.e., with five questions with answer yes or no, and their article is also an excellent introduction to the particles for a mathematician. The even part of the exterior algebra is a spinor of $\Spin(10)$. Spinors of the orthogonal groups as families were studied with operators that add and take away modes by Mohapatra and Sakita \cite{Mohapatra1980} and by Wilczek and Zee \cite{Wilczek1982}, who recall also that a larger spinor contains the two types of spinors in equal number, as here for six modes. The absence of anomalies for the orthogonal groups, except $\SO(6)$, is in Georgi and Glashow \cite{Georgi1972}, and the exception is our case $n=3$. The difference of the characters of the two half-spin representations, which for determinant one is $\det(1-g)$, is classical \cite{Fulton1991}. Clifford algebras that contain one family are in many works, e.g., Stoica \cite{Stoica2018}. Differential forms were proposed as fermions on a lattice by Becher and Joos \cite{Becher1982}, and Krasnov \cite{Krasnov2018} described one family, with the spin included, with the even forms in dimension seven. That one family is a minimal solution of the anomaly conditions was observed by Geng and Marshak \cite{Geng1989}. For the group $\GG$ a statement very near to Theorem~\ref{thm:fam:min} is due to Froggatt, Nielsen and Smith \cite{Froggatt1997}, and the use of the cubes of Fermat for the hypercharges is due to Lohitsiri and Tong \cite{Lohitsiri2020}. The picture of a family as the figures without boundary on the edges of a tetrahedron is a way of saying these known facts, and what it adds is a place in the crystal.
\chapter{The Forces Are Roads}\label{ch:forces}
\begin{chapterabstract}
Two corners of a room can be exchanged. If the exchange can be made gradually, by the shortest road, if the solid treats all its edges in the same way, and if matter distinguishes left from right, then the six roads of a room generate exactly the group of the strong, weak and electromagnetic forces, with its global form. The mean of the six roads is the hypercharge.
\end{chapterabstract}

A switch for the light has two positions. A dimmer has the same two positions, but it can also pass from one to the other with continuity. If in a house we have six switches we can obtain only a finite number of configurations. If we replace them with dimmers we have a continuum. The wires are the same, and only the allowed values have changed.

The tetrahedron of a room has six switches. For each edge we can exchange its two corners, and the six exchanges generate the $24$ permutations of the four kinds. This is a finite group, and the forces of nature are described by continuous ones. In this chapter we replace the switches with dimmers, and we ask what the house becomes.

\section{What is a force}\label{sec:for:what}
We begin with the idea of a force for the reader who comes from mathematics. In the room $x$ matter has values in the figures built on the space $V_x$ of Chapter~\ref{ch:family}, i.e., on the functions with zero sum on the six edges. When matter passes through a door to the next room $y$, we must compare a vector of $V_y$ with a vector of $V_x$. The global names of the edges give a first way to do it: each edge goes to the edge with its name. But let us suppose that each room can choose its own basis of $V$, and that nobody can say from outside which choice is the good one. Then the comparison is itself a physical quantity. It is a map $U_{xy}\colon V_y\to V_x$ for each step, with values in a group $K$, and it changes as $U_{xy}\mapsto g_xU_{xy}g_y^{-1}$ if the rooms change their bases by the elements $g_x$ of $K$. A mathematician calls it a \emph{connection}\index{connection}, and a physicist calls it a \emph{gauge field}\index{gauge field}. If we go around a closed path of rooms, the product of the maps is an element of $K$, whose class does not depend on the choices. When it is different from the identity there is a force. The state without forces is the one where each edge goes to the edge with its name.

So a force is known when the group $K$ is known. In the Standard Model it is
\begin{equation}\label{eq:for:G} \GG=S(\U(3)\times\U(2))=\bigl(\SU(3)\times\SU(2)\times\U(1)\bigr)/\ZZ_6 , \end{equation}
or a group that differs from it only by the finite quotient. \emph{Why this group?}

A first answer is a description. The space $V_x$ is not a bare vector space. It has a hermitian product, i.e., the one of the functions on the edges. It is divided in $C$ and $W$, because each edge has an opposite one. And it has a volume, i.e., the product of the vectors of a real orthonormal basis, which is unique up to a sign.

\begin{proposition}[the symmetries of a room]\label{prop:for:desc}
The group of the linear maps of $V=C\oplus W$ that preserve the hermitian product, the two parts and the volume is $\GG$. The map $(A,B,z)\mapsto(z^{-2}A,z^3B)$ from $\SU(3)\times\SU(2)\times\U(1)$ to it is onto, and its kernel is the group $\ZZ_6$ of the elements with $z^6=1$, $A=z^2$, $B=z^{-3}$.
\end{proposition}
\begin{proof}
The first two conditions give $\U(3)\times\U(2)$, and the third one says that the product of the two determinants is one. Let $(a,b)$ be such a pair, and let $z$ be a number with $z^{-6}=\det a$. Then $A=z^2a$ has determinant one, and $B=z^{-3}b$ has determinant $z^{-6}\det b=\det a\det b=1$. The kernel is given by $A=z^2$ and $B=z^{-3}$, and both the conditions on the determinants say that $z^6=1$.
\end{proof}

The factor $z$ acts by $z^{-2}$ on $C$ and by $z^3$ on $W$, i.e., it is the circle generated by $6Y$, where $Y$ is the hypercharge \eqref{eq:fam:Y}. The proposition is correct and a little cold. It says that $\GG$ is what remains if we do not want to spoil three objects, but it does not say why a force should be there at all, and the volume enters as a rule given by a policeman. We look for something that moves.

\section{Six switches}\label{sec:for:switch}
For the edge $l=\{x,y\}$ let $\tau_l$\index{exchange of two kinds} be the action on $V$ of the exchange of the kinds $x$ and $y$. We call $z,t$ the other two kinds, and $l'=\{z,t\}$ the opposite edge.

\begin{lemma}[what an exchange reverses]\label{lem:for:plane}
The exchange $\tau_l$ is $-1$ on a plane $\Pi_l$ and $+1$ on the orthogonal space of dimension three. The plane contains one direction of $C$ and one direction of $W$. The product $d_l=\tau_l\tau_{l'}$, i.e., the half turn of the tetrahedron that keeps the edge $l$ and exchanges its ends, is $-1$ on the first direction and $+1$ on the second one.
\end{lemma}
\begin{proof}
The exchange fixes the edges $l$ and $l'$, and it exchanges $xz$ with $yz$ and $xt$ with $yt$. So it reverses the two vectors $\alpha=e_{xz}-e_{yz}$ and $\beta=e_{xt}-e_{yt}$, and it fixes the vectors orthogonal to them. Now $xz$ and $yt$ are opposite, and $yz$ and $xt$ too. Hence $\alpha+\beta$ changes sign when each edge is exchanged with the opposite one, and it is in $C$, while $\alpha-\beta$ does not change and it is in $W$. The half turn exchanges $x$ with $y$ and $z$ with $t$. It sends $\alpha$ to $e_{yt}-e_{xt}=-\beta$ and $\beta$ to $-\alpha$, and this is the last statement.
\end{proof}

We write $P^C_l$ and $P^W_l$ for the projectors on the two directions. The lemma contains a coincidence that belongs to the number four. The exchange is a mirror in $C$ and a mirror in $W$, with determinant $-1$ in each, and in the sum the two signs compensate each other.

\begin{theorem}[the permutations are already in the group]\label{thm:for:S4}
Let $\rho(\pi)$ be the action on $V$ of a permutation $\pi$ of the four kinds.

\textup{(a)} On the basis $c_1,c_2,c_3$ of $C$ the matrix of $\pi$ is the same as the matrix of $\pi$ on the characters $\chi_1,\chi_2,\chi_3$.

\textup{(b)} All the $24$ maps $\rho(\pi)$ are elements of $\GG$, and they commute with the hypercharge.
\end{theorem}
\begin{proof}
(a) The linear map that sends a function $h$ on the kinds, with zero sum, to the function $\frac12(h(i)+h(j))$ on the edges sends $\chi_a$ to $c_a$. It does not use any order of the kinds, hence it commutes with the permutations. (b) The permutations preserve the relation between opposite edges, thus they preserve $C$ and $W$, and they are unitary. By Lemma~\ref{lem:for:plane} an exchange has determinant $(-1)(-1)=1$ on $V$, and the exchanges generate all the permutations. Finally $Y$ is a number on $C$ and a number on $W$.
\end{proof}

This theorem is more important than it seems. In Chapter~\ref{ch:kinds} we saw that the motions of the crystal permute the four kinds in all the $24$ ways. If matter lives on the real edges of the rooms, a motion of the space acts also on the charges, and we cannot decide how. The action is given, it could be wrong, and it is not. If a permutation were outside $\GG$, a rotation of the crystal could change a charge or the sign of the volume. The solid passes the test.

\section{Six roads}\label{sec:for:roads}
Now we want to make an exchange gradually. We walk from the identity to $\tau_l$ among the unitary maps of $V$, and we ask that the walk is the shortest one.

\begin{definition}\label{def:for:road}
A \emph{road}\index{road} for the edge $l$ is a family of unitary maps $e^{itA_l}$ of $V$, with $A_l$ hermitian, which begins with the identity at $t=0$ and arrives to $\tau_l$ at $t=\pi$. Its length is $\pi\sqrt{\Tr A_l^2}$. The \emph{circle} of the road is the set of all the $e^{itA_l}$ with $t$ real.
\end{definition}

The length is the one of the metric of the unitary group that measures a generator $A$ by $\Tr A^2$ and does not change under left and right products. For this metric the shortest paths from the identity are of the form $e^{itA}$, so that we do not lose anything by considering only them.

The condition $e^{i\pi A_l}=\tau_l$ says that the eigenvalues of $A_l$ are even integers on the space fixed by $\tau_l$ and odd integers on the plane $\Pi_l$. The road is the shortest when they are $0$ on the first and $\pm1$ on the second. There remains a freedom. In the complex plane $\Pi_l$ we can choose which direction has which sign, and we would like the solid to decide. The only rotation of the tetrahedron, different from the identity, which keeps the edge $l$ is the half turn $d_l$, and it exchanges the two ends of the edge. Therefore a road can have two characters.
\begin{itemize}
\item It has \emph{no arrow}\index{road!without arrow} if $d_lA_ld_l=A_l$. To go from $x$ to $y$ or from $y$ to $x$ is the same thing.
\item It has \emph{an arrow}\index{road!with an arrow} if $d_lA_ld_l=-A_l$. The road of the opposite arrow is the inverse road.
\end{itemize}

\begin{theorem}[why complex numbers]\label{thm:for:complex}
\textup{(i)} With real numbers there is no road without arrow. No continuous path of real orthogonal maps of $V$ goes from the identity to $\tau_l$ and commutes with $d_l$.

\textup{(ii)} With complex numbers the shortest roads without arrow, that the rotations of the tetrahedron carry one into the other, are four, i.e.,
\begin{equation}\label{eq:for:four} A_l=\pm P^W_l\pm P^C_l , \end{equation}
with the same signs for all the edges.
\end{theorem}
\begin{proof}
(i) On $C$ the half turn $d_l$ has the eigenvalues $1,-1,-1$, and on $W$ it is the identity. So the eigenvalue $-1$ has a plane, which is contained in $C$ and is spanned by the direction reversed by $\tau_l$ and by the one reversed by $\tau_{l'}$. A path that commutes with $d_l$ preserves this plane. There its determinant is real and continuous, it has modulus one, and it is $1$ at the beginning. At the end the map $\tau_l$ reverses the first direction and fixes the second one, and its determinant is $-1$. This is impossible.

(ii) On $\Pi_l$ the map $A_l$ has eigenvalues $\pm1$, and it commutes with $d_l$, which by Lemma~\ref{lem:for:plane} has different eigenvalues on the two directions. Hence $A_l$ is diagonal on them. The rotations carry any edge to any other one and they preserve $C$ and $W$, so that the two signs are the same everywhere. Conversely, the four choices respect the rotations, because these carry the projectors of an edge to the projectors of its image.
\end{proof}

On the real line there is a wall between $1$ and $-1$, because we should pass through zero. The complex numbers allow us to go around, and there are two ways to do it, above and below. This is the oldest reason for the complex numbers, and here it is the reason for the forces. \index{complex numbers}In Chapter~\ref{ch:states} the phases entered with the states of a body. Now we see that without phases the exchange of two corners could not be made little by little, at least if the two ends of an edge have the same rights.

\begin{figure}[t]\centering
\begin{tikzpicture}[line join=round,line cap=round]
\newcommand{\tetr}[1]{\coordinate (a) at (#1-1.5,-1);\coordinate (b) at (#1+1.5,-1);\coordinate (c) at (#1+.32,-.2);\coordinate (d) at (#1,1.6);
\foreach\p/\q in {a/b,a/c,a/d,b/c,b/d,c/d}\draw[gray!65,line width=.7pt] (\p)--(\q);}
\newcommand{\corners}{\foreach\p/\k in {a/kA,b/kB,c/kC,d/kD}\shade[ball color=\k] (\p) circle(.13);}
\tetr{0}\foreach\p/\q/\s in {a/b/.5,a/c/.55,a/d/.5,b/c/.45,b/d/.5,c/d/.5}{\fill[bookblue] ($(\p)!\s!(\q)+(-.17,0)$) circle(.055) ($(\p)!\s!(\q)+(.17,0)$) circle(.055);}\corners
\tetr{6.4}\foreach\p/\q/\s in {a/b/.5,a/c/.55,a/d/.5,b/c/.45,b/d/.5,c/d/.5}{\fill[white] ($(\p)!\s!(\q)$) circle(.17);\draw[bookgold,line width=1.3pt] ($(\p)!\s!(\q)$) circle(.17);\fill[bookblue] ($(\p)!\s!(\q)+(-.17,0)$) circle(.055) ($(\p)!\s!(\q)+(.17,0)$) circle(.055);}\corners
\draw[-{Stealth},semithick] (2.35,.2)--node[above,font=\small]{$\RR\to\CC$}(4.05,.2);
\node[font=\small,align=center] at (0,-1.75) {two positions on each edge\\ the $24$ permutations};
\node[font=\small,align=center] at (6.4,-1.75) {a circle on each edge\\ the group $\GG$, of dimension $12$};
\end{tikzpicture}
\caption{Switches and dimmers. The two dots on an edge are the identity and the exchange of its corners. Over the real numbers there is nothing between them. The complex numbers join them with a circle.}\label{fig:for:rule}
\end{figure}

Theorem~\ref{thm:for:complex} leaves some freedom, and a skeptical reader should feel uneasy. The road could have an arrow, and in this case real numbers would be sufficient. If it has no arrow, there are still two different solutions, i.e., equal signs or opposite signs in \eqref{eq:for:four}. We could add two more rules by hand. It is much better to ask matter.

\section{Matter chooses the road}\label{sec:for:choice}
We recall from Chapter~\ref{ch:family} the two properties of matter that we need. The family $\Lambda^{\rm even}V$ is \emph{chiral} for a group $K$ if it is not equivalent to its conjugate. If $K$ is connected and preserves the volume of $V$, by Theorem~\ref{thm:fam:det} this means that no mode of $V$ is neutral. It has no \emph{gravitational anomaly} if $\Tr\hat X=0$ for all the generators $X$ of $K$. Let us see what happens in the two uncomfortable cases.

A road with an arrow anticommutes with $d_l$, and hence it exchanges the two directions of $\Pi_l$. This is, up to a phase, a half turn of the \emph{real} plane $\Pi_l$. The group that is generated in this way is made of real rotations of a space of dimension five, each rotation has an axis, and an axis is a neutral mode. By Corollary~\ref{cor:fam:real} matter could not distinguish its left hand from the right one. \emph{A world whose roads have an arrow has no hands.}

If the road has no arrow and the two signs are equal, the trace of $A_l$ is $\pm2$, and the road changes the volume. Each mode is present in $8$ of the $16$ even sets, so that $\Tr\hat A_l=8\Tr A_l=\pm16$, and there is an anomaly with gravity. Only the opposite signs survive. The reader may fear a circle, because in Chapter~\ref{ch:family} we proved that the family is chiral for the group $\GG$, and here we use the chirality to find $\GG$. There is no circle, but there is a price. The figures are defined without any group, here the difference between left and right is a request on an unknown group, and $\GG$ is the answer. Hence chirality is an input at this point, and it is not explained twice. We have then a precise principle.

\begin{principle}{7}{The exchanges are roads}
The functions on the edges have complex values. In each room the exchange of the two corners of an edge can be made gradually, and
\begin{itemize}
\item[(a)] each of the six exchanges is the end of a road $e^{itA_l}$, $0\leq t\leq\pi$, of unitary maps of $V$, and the road is a shortest one for the metric $\Tr A^2$;
\item[(b)] no edge is privileged: each of the $12$ rotations $g$ of the tetrahedron carries the circle of the edge $l$ into the circle of the edge $gl$;
\item[(c)] matter is the one of Principle~6. It is chiral, i.e., not equivalent to its conjugate under the group generated by the six circles, and it has no gravitational anomaly;
\item[(d)] the roads can be travelled in each room independently of the others. The force is the field $U_{xy}$ that makes this possible, with values in the closed group generated by the six circles.
\end{itemize}
\end{principle}

\begin{theorem}[the theorem of the roads]\label{thm:for:roads}
Under the hypotheses \textup{(a)}, \textup{(b)} and \textup{(c)} no road has an arrow, all the roads preserve the volume of $V$, and $A_l=\pm H_l$ with
\begin{equation}\label{eq:for:H} H_l=P^W_l-P^C_l=\tfrac12\bigl(\tau_l\tau_{l'}-\tau_{l'}\bigr) . \end{equation}
The closed group generated by the six circles is $\GG=S(\U(3)\times\U(2))$. Conversely, the six roads $e^{itH_l}$ satisfy \textup{(a)}, \textup{(b)} and \textup{(c)}.
\end{theorem}
\begin{proof}[Idea of the proof]
The first part is what we said above. What remains is that the six circles generate the whole group. In $C$ the direction of the edge $\{x,y\}$ is the difference between the kinds $x$ and $y$, and two edges with a common corner give two directions that are not orthogonal. Two such circles do not commute, and their commutators fill all the unitary maps of the plane of the two directions. With a third edge that arrives to the fourth corner we fill $C$. The same happens in $W$, and since $\SU(3)$ and $\SU(2)$ are simple and different, the two parts are generated independently. The only thing that remains tied is the determinant, because each road turns $C$ and $W$ in opposite senses. The complete proof is in Section~\ref{sec:roa:proof}.
\end{proof}

This is the theorem for which the chapter was written, and we say it again in words. In a room there are six pairs of corners. Each pair can be exchanged little by little, by the shortest way, and the solid does not prefer any pair. Matter has a hand, and it is not in conflict with gravity. Then the group of the forces is the one of the strong, the weak and the electromagnetic force, all together, with the isospin in the plane of the comparisons and the colour in the space of the sides. \emph{They were not three forces. They were six edges.}

\begin{figure}[t]\centering
\begin{tikzpicture}[line cap=round]
\begin{scope}
\draw[gray!60] (0,0) circle(1.25);\draw[-{Stealth},gray!70] (-1.6,0)--(1.75,0);\draw[-{Stealth},gray!70] (0,-1.6)--(0,1.75);
\draw[bookgold,line width=2pt,-{Stealth}] (0:1.25) arc(0:170:1.25);
\fill[bookblue] (1.25,0) circle(.08) (-1.25,0) circle(.08);
\node[below right,font=\small] at (1.2,0) {$1$};\node[below left,font=\small] at (-1.2,0) {$-1$};
\node[font=\small] at (0,-2.05) {on $W$: phase $e^{it}$};
\end{scope}
\begin{scope}[xshift=3.9cm]
\draw[gray!60] (0,0) circle(1.25);\draw[-{Stealth},gray!70] (-1.6,0)--(1.75,0);\draw[-{Stealth},gray!70] (0,-1.6)--(0,1.75);
\draw[bookgold,line width=2pt,-{Stealth}] (0:1.25) arc(0:-170:1.25);
\fill[bookblue] (1.25,0) circle(.08) (-1.25,0) circle(.08);
\node[above right,font=\small] at (1.2,0) {$1$};\node[above left,font=\small] at (-1.2,0) {$-1$};
\node[font=\small] at (0,-2.05) {on $C$: phase $e^{-it}$};
\end{scope}
\begin{scope}[xshift=8cm]
\shade[ball color=bookblue!12,opacity=.6] (0,0) circle(1.25);\draw[gray!70] (0,0) circle(1.25);\draw[gray!60] (0,0) ellipse(1.25 and .34);
\draw[densely dashed,gray!80!black] (0,-1.62)--(0,1.62);
\fill[bookgold!90!black] (0,1.25) circle(.09) (0,-1.25) circle(.09);
\node[font=\small] at (.62,1.3) {$H_l$};\node[font=\small] at (.7,-1.35) {$-H_l$};
\draw[-{Stealth},semithick] (-.27,1.56) arc(200:500:.29 and .09);\node[left,font=\small] at (-.3,1.6) {$d_l$};
\fill[kA] (1.13,-.15) circle(.06) (-1.13,.15) circle(.06);
\node[font=\small] at (0,-2.05) {the shortest roads};
\end{scope}
\end{tikzpicture}
\caption{A road $e^{itH_l}$. Left and centre, on the plane $\Pi_l$ the direction in $W$ goes from $1$ to $-1$ above the zero, and the direction in $C$ goes below, so that the volume does not change. Right, the shortest roads that preserve the volume are the points of a sphere. The half turn $d_l$ turns the sphere around its axis, and only the two poles stay in their place. They are one circle in its two senses. The points of the equator, as the two red ones, are the roads with an arrow.}\label{fig:for:road}
\end{figure}

How much does each hypothesis cost? We collect the answers in a table, whose proofs are in Appendix~\ref{app:roads}.

\begin{table}[ht]\centering\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}L{.52\textwidth}lc@{}}\toprule
six circles in the plane of each exchange & group & dimension\\\midrule
the roads of Theorem~\ref{thm:for:roads} & $S(\U(3)\times\U(2))$ & $12$\\
roads without arrow, equal signs: anomaly with gravity & isomorphic to $\GG$ & $12$\\
separate phases on $C$ and on $W$ & $\U(3)\times\U(2)$ & $13$\\
roads with an arrow: no hands & conjugate to $\SO(5)$ & $10$\\
shortest roads with fixed volume, without the condition (b) & $\SU(5)$ & $24$\\\bottomrule
\end{tabular}
\caption{The price of the hypotheses. In the last line all the shortest roads that preserve the volume are admitted for each edge, i.e., the whole sphere of Figure~\ref{fig:for:road}.}\label{tab:for:price}
\end{table}

The last line is instructive. The group $\SU(5)$ is the one of the best-known grand unified theory, and it contains bosons that change quarks into leptons and make the proton decay. Here they are absent, because the road that would give them does not respect the solid, or it has an arrow. We can also ask where the metric enters. If we measure the generators by $\Tr A^2+c\,(\Tr A)^2$ with a constant $c$, the roads of the theorem remain the shortest for $c\geq0$, but for $c<0$ the two roads with equal signs are shorter. The choice of $\Tr A^2$ in Principle~7 is then a real hypothesis, although it is the simplest one.

\section{The hypercharge is a mean}\label{sec:for:Y}
We have six generators $H_l$, one for each edge, and none of them is special. What is their mean? It must be a charge that the solid respects completely.

\begin{theorem}[the hypercharge as the mean of six roads]\label{thm:for:Y}
\begin{equation}\label{eq:for:mean} \frac16\sum_lH_l=Y=\diag\bigl(-\tfrac13,-\tfrac13,-\tfrac13,\tfrac12,\tfrac12\bigr) . \end{equation}
Up to a factor, $Y$ is the only hermitian generator of $\GG$ that commutes with all the permutations of the corners. On the functions on the edges, the constant one included,
\begin{equation}\label{eq:for:hop} 6Y\,e_l=2\,e_{l'}-\tfrac12\sum_{m\sim l}e_m , \end{equation}
where $m\sim l$ are the four edges that have one corner in common with $l$.
\end{theorem}
\begin{proof}
Let $D$ be the sum of the three double exchanges $\tau_l\tau_{l'}$ and $E$ the sum of the six exchanges. In the sum of \eqref{eq:for:H} over the six edges each double exchange appears twice with the factor $\frac12$, and each exchange once, thus $\sum_lH_l=D-\frac12E$. This operator commutes with the permutations, and $C$ and $W$ are irreducible and inequivalent, so that it is a number on each of them. On $C$ each $H_l$ has trace $-1$, and the sum has trace $-6$, i.e., it is $-2$. On $W$ each $H_l$ has trace $1$, and the sum is $3$. This is \eqref{eq:for:mean}. An invariant generator of $\GG$ is a number on $C$ and a number on $W$ with zero total trace, and this gives the uniqueness.

For the last formula, one double exchange fixes $l$ and the other two send it to $l'$, so that $De_l=e_l+2e_{l'}$. The exchanges of the ends of $l$ and of $l'$ fix $l$, and the other four send it to the four edges $m\sim l$, thus $Ee_l=2e_l+\sum_{m\sim l}e_m$. We take $D-\frac12E$. On the constant function it is $3-3=0$, in agreement with $Y=0$ on $u$.
\end{proof}

The strange numbers $-\frac13$ and $\frac12$ are now explained by a small count. In each road one of the three directions of $C$ turns in one sense, and one of the two directions of $W$ turns in the other sense. On the average a direction of $C$ receives one third of a turn, and a direction of $W$ one half. \emph{Quarks have thirds of charge because an edge moves one side out of three.}

The formula \eqref{eq:for:hop} has a picture. In Figure~\ref{fig:fam:axes} the edges are the vertices of an octahedron. The hypercharge moves an edge to the opposite vertex with amplitude $2$ and to the four neighbours with amplitude $-\frac12$, as in Figure~\ref{fig:for:hop}, and it never leaves it where it is. It follows that in every single drawing of Chapter~\ref{ch:family} the mean value of the hypercharge is zero. A drawing has no charge. Only a superposition of drawings can have one, and the empty drawing, which has nowhere to jump, is the right-handed neutrino.

\begin{figure}[t]\centering
\begin{tikzpicture}[line cap=round,line join=round]
\coordinate (t) at (0,1.65);\coordinate (b) at (0,-1.65);\coordinate (w) at (-1.7,-.12);\coordinate (e) at (1.7,.12);\coordinate (n) at (-.5,.42);\coordinate (s) at (.5,-.42);
\foreach\p in {w,e,n,s}\draw[gray!60,line width=.6pt] (t)--(\p) (b)--(\p);
\draw[gray!60,line width=.6pt] (w)--(n)--(e)--(s)--cycle;
\draw[-{Stealth},bookgold!90!black,line width=1.5pt,shorten >=4pt,shorten <=4pt] (t) to[bend right=8] node[pos=.8,left=1pt,font=\small,black] {$2$} (b);
\foreach\p in {w,e,n,s}\draw[-{Stealth},bookblue,line width=1.1pt,shorten >=5pt,shorten <=5pt] (t)--(\p);
\foreach\p in {b,w,e,n,s}\shade[ball color=gray] (\p) circle(.1);\shade[ball color=bookblue] (t) circle(.12);
\node[right=3pt,font=\small] at (t) {$l$};\node[right=3pt,font=\small] at (b) {$l'$};\node[font=\small,bookblue] at (1.45,1.05) {$-\frac12$};
\node[font=\small] at (0,-2.25) {$6Y$: how an edge moves};
\begin{scope}[xshift=5.6cm]
\foreach\i in {0,1,2}{\draw[gray!60] (\i*1.05-1.75,.9) circle(.36);}
\foreach\i in {0,1}{\draw[gray!60] (\i*1.05+1.65,.9) circle(.36);}
\foreach\i in {0,1,2}{\draw[bookgold!90!black,line width=2pt,-{Stealth}] (\i*1.05-1.75,.9) ++(90:.36) arc(90:-30:.36);}
\foreach\i in {0,1}{\draw[bookblue,line width=2pt,-{Stealth}] (\i*1.05+1.65,.9) ++(90:.36) arc(90:270:.36);}
\node[font=\small] at (-.7,.15) {$C$: $-\frac13$ of a turn};\node[font=\small] at (2.2,.15) {$W$: $+\frac12$};
\node[font=\small,align=center] at (.75,-1.0) {one road turns once one direction of $C$\\ and once, in the other sense, one of $W$};
\node[font=\small] at (.75,-2.25) {the mean of the six roads};
\end{scope}
\end{tikzpicture}
\caption{Left, the hypercharge as a jump. The six edges are the vertices of an octahedron, and $6Y$ carries an edge to the opposite one and to the neighbours. Right, the charges of the five modes as the fractions of a turn that each of them receives on the average.}\label{fig:for:hop}
\end{figure}

There is a second appearance of the number six. The group \eqref{eq:for:G} contains a quotient by $\ZZ_6$\index{quotient by $\mathbb Z_6$}, which is often forgotten in the books because the algebra does not see it.

\begin{proposition}[six edges, six windings]\label{prop:for:wind}
\textup{(i)} The fundamental group of $\GG$ is $\ZZ$. The circle of each road generates it, and the circle of the hypercharge winds six times.

\textup{(ii)} Let the Higgs field choose the vector $h$ of $W$ that is fixed by $\tau_l$. Then the electric charge $Q_{\rm el}=T_3+Y$ is $H_l$ up to a generator of $\SU(3)$, and every state that is neutral for the colour has an integer electric charge.
\end{proposition}
\begin{proof}
(i) The determinant on $C$ is a homomorphism from $\GG$ onto $\U(1)$, and its fibre is $\SU(3)\times\SU(2)$, which is connected and simply connected. Hence the class of a loop is the winding number of this determinant. For $e^{itH_l}$, with $0\leq t\leq2\pi$, it is $-1$. For $e^{6itY}$, which is $e^{-2it}$ on $C$ and $e^{3it}$ on $W$, it is $-6$, and since $2$ and $3$ are coprime this loop is covered only once.

(ii) The charge $Q_{\rm el}$ must be zero on $h$. It is then $1$ on the orthogonal vector of $W$, and $-\frac13$ on $C$. In a basis that begins with the direction of $C$ reversed by $\tau_l$, and ends with $h$, we have $H_l=\diag(-1,0,0,1,0)$, so that $H_l-Q_{\rm el}=\diag(-\frac23,\frac13,\frac13,0,0)$. Moreover $e^{2\pi iQ_{\rm el}}$ is a cube root of unity on $C$ and the identity on $W$. It is in the centre of $\SU(3)$, and it acts as the identity on the states that are neutral for the colour.
\end{proof}

So the six of $\ZZ_6$ is the number of the edges of a tetrahedron. The sum of the six roads is $6Y$, each of them winds once, and the sum winds six times. The second statement has a consequence that can be compared with nature\index{charge quantisation}. The proton is neutral for the colour and is made of quarks with charges $\frac23$ and $-\frac13$, and its charge is an integer. This is why it can be exactly opposite to the one of the electron. If one day somebody finds a free particle, without colour, with a fractional electric charge, the group $\GG$ is wrong, and this chapter with it. The present experiments do not tell us if the quotient is realised in nature, because all the known particles are compatible with it.

\section{How much the solid does alone}\label{sec:for:alone}
We want to be honest about the division of the work. Let us give up the roads, and suppose only that the group $K$ of the forces is connected and contains the $24$ permutations. How far do we go?

\begin{theorem}[what the permutations force]\label{thm:for:forced}
Let $K$ be a closed and connected subgroup of $\GG$ that contains the $24$ permutations of the four corners. Then $K$ is $\GG$, or it is the group of dimension seven of the elements $(z^{-2}R,z^3B)$, where $R$ is a real rotation of $C$, $B\in\SU(2)$ and $\abs z=1$.
\end{theorem}

The proof is in Section~\ref{sec:roa:alone}. Inside a connected group that respects $C$, $W$ and the volume, the solid alone forces the weak isospin and the hypercharge, and for the strong force it leaves the choice between $\SO(3)$ and $\SU(3)$. The roads exclude the first one, because $P^C_l$ is not the sum of a generator of a real rotation and of a multiple of the identity. But the word \emph{connected} is essential. The $24$ permutations are a perfectly good group, and nothing in the solid obliges a switch to be a dimmer. \emph{From the tetrahedron alone no continuous group follows.} The passage is the content of Principle~7.

There is also a question about the number four, which we have used so many times. Does the same construction work for the pairs of $n$ objects?

\begin{theorem}[four corners and the volume]\label{thm:for:four}
Let $n\geq3$, and let $V_n$ be the space of the functions with zero sum on the pairs of $n$ objects. For each pair $l$ let $e^{itA_l}$ be a shortest road of unitary maps of $V_n$ from the identity to the exchange $\tau_l$, for the metric $\Tr A^2$, and suppose that all the permutations carry the roads one into the other, i.e., $A_{gl}=gA_lg^{-1}$. Such roads can preserve the volume if and only if $n=4$.
\end{theorem}
\begin{proof}
Let $l=\{x,y\}$. The space reversed by $\tau_l$ is made of the functions with $f\{x,z\}=-f\{y,z\}=r_z$, where $z$ is one of the other objects, and zero on the other pairs. Its dimension is $n-2$. On a shortest road $A_l$ is zero on the space fixed by $\tau_l$ and has eigenvalues $\pm1$ on the reversed one. It commutes with the permutations that keep $l$. They permute the numbers $r_z$, and the exchange of $x$ and $y$ changes their sign. For $n\geq4$ this space has two irreducible and inequivalent parts, i.e., the constant $r$ and the $r$ with zero sum, of dimensions $1$ and $n-3$. Then $A_l$ is $1$ or $-1$ on each of them, and its trace is $\pm1\pm(n-3)$, which can be zero only for $n=4$. For $n=3$ the trace is $\pm1$. For $n=4$ the opposite signs are allowed, and they are the roads of Theorem~\ref{thm:for:roads}.
\end{proof}

Matter wants at least five modes, i.e., six edges, and the forces want four corners. \emph{Four corners have six edges.} We cannot ask more harmony from a solid, and we say at once that the hypotheses are strong. If we give up the shortest roads, there are symmetric roads that keep the volume for every even $n$.

\section{Families and colours: a beautiful fact that is not a prediction}\label{sec:for:fc}
In this book there are now two triples. The three families are the waves $\psi_a=\g{u_a}\,\eta$ of Chapter~\ref{ch:families}, one for each axis of the room. The three colours are the functions $c_a$ on the edges, one for each pair of opposite edges, i.e., again one for each axis. By Proposition~\ref{prop:roo:axes} they are literally the same three axes, and by Theorem~\ref{thm:for:S4} a permutation of the corners acts on both with the same matrix. Moreover $2c_a(ij)=\chi_a(i)+\chi_a(j)$, i.e., a colour is a wave of the families read at the two ends of an edge.

It is a great temptation to say that there are three families \emph{because} there are three colours. Physicists have wondered about the equality of these two numbers for a long time, and here is a tetrahedron that contains both. We resisted, and the following proposition is the reason.

\begin{proposition}[the internal exchange can be undone]\label{prop:for:undo}
Let the fields of the forces have values in $\GG$, with independent changes of basis in each room, and let each motion $g$ of the crystal act on the space and also on the edges, through the permutation $\rho(g)$ of the kinds. Then:

\textup{(i)} the group of all the symmetries is the same that we have if $g$ acts on the space only;

\textup{(ii)} on the space of the three waves $g$ acts, besides the rotation of the spinor, by a matrix $f(g)$ of permutations with signs. If $f(g)$ is not the identity, its action on the waves is not equal to the action of any element of $\GG$.
\end{proposition}
\begin{proof}
(i) Let $T_g$ be the motion without action on the edges. The other one is $k_gT_g$, where $k_g$ is the change of basis equal to $\rho(g)$ in all the rooms. It is an allowed change of basis, because $\rho(g)\in\GG$ by Theorem~\ref{thm:for:S4}. The changes of basis together with the $k_gT_g$, or together with the $T_g$, generate the same group.

(ii) Matter on a wall is the product of the three waves and of the space of one family. The motion acts on the first factor as $f(g)\otimes1$, by the matrix with which the permutation acts on $\chi_1,\chi_2,\chi_3$, and an element $k$ of $\GG$ acts as $1\otimes R(k)$. If they are equal, $f(g)$ is a multiple of the identity. But the $24$ permutations act on the three characters in a faithful and irreducible way, and the only permutation of four objects that commutes with all the others is the identity. Hence $f(g)=1$.
\end{proof}

In simple words, when we turn the crystal the families and the colours turn together, and then each room can turn its colours back, without telling anybody. What remains is the rotation of the families. No experiment that respects the forces can discover that the two rotations began as one. For the same reason a family does not have \emph{its own} colour. Each of the three waves carries quarks of all the three colours, and matter has all the $3\times3$ combinations. If the number of the colours were different from three we should have to change the solid, and this is true also for the number of the families, but these are two consequences of the same solid, and no quantity connects them.

What is then the value of the coincidence? The equality $3=3$ is not a number that was predicted, since both the threes were known before, and the theory does not contain a measurable relation that would fail if the two axes were not the same. We take it as an economy of the drawing, like a table in a small flat that is used for eating and for writing. It is a beautiful fact and we are glad that it is there, but in the ledger of Chapter~\ref{ch:ledger} it will not appear among the successes.

\section{One or three strengths}\label{sec:for:trace}
The roads give the group and not the strength of the forces. In the action of Chapter~\ref{ch:action} a loop of rooms will have an energy that grows with the distance of its variable from the identity, and we can measure this distance in more than one way. The group respects three independent coefficients, one for $\SU(3)$, one for $\SU(2)$ and one for $\U(1)$. If we use the same metric $\Tr A^2$ of the roads there is only one coefficient, and since
\begin{equation}\label{eq:for:trace} \Tr_VT_3^2=\tfrac12,\qquad\Tr_VY^2=\tfrac39+\tfrac24=\tfrac56 , \end{equation}
the three strengths are tied at the scale of the crystal. This is a further hypothesis, which is natural here but is not in Principle~7. Its confrontation with the experiments is in Chapter~\ref{ch:strength}, and it will not be a triumph.

\begin{status}
\textbf{Proved.} The permutations of the kinds are in $\GG$ and respect the hypercharge (Theorem~\ref{thm:for:S4}). Without complex numbers there is no road without arrow (Theorem~\ref{thm:for:complex}). The shortest roads, the same for all the edges, for a chiral matter without gravitational anomaly, generate exactly $S(\U(3)\times\U(2))$ (Theorem~\ref{thm:for:roads}). The hypercharge is the mean of the six roads (Theorem~\ref{thm:for:Y}). Only for four objects such roads keep the volume (Theorem~\ref{thm:for:four}).

\textbf{Assumed.} Principle 7: complex values on the edges, exchanges that can be made gradually, shortest roads for $\Tr A^2$, the same for all the edges, chirality and no gravitational anomaly, independence of the rooms. That matter is chiral is an observed fact and not a consequence.

\textbf{Not a prediction.} Families and colours on the same axes.

\textbf{Open.} Why a switch should be a dimmer. A dynamical reason for the shortest road. The strengths of the forces. No boson beyond the twelve of $\GG$ is expected from the roads, but the roads do not forbid other fields.
\end{status}

\section*{Notes and sources}
\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The group $S(\U(3)\times\U(2))$ as the true group of the Standard Model, with its consequences for the charges, is discussed by Hucks \cite{Hucks1991}, Baez and Huerta \cite{Baez2010} and Tong \cite{Tong2017}. The group $\SU(5)$ of the last line of Table~\ref{tab:for:price} is the one of Georgi and Glashow \cite{Georgi1974}. The Lie algebras generated by the transpositions of a symmetric group were studied by Marin \cite{Marin2007}. That the permutations of four objects could be a germ of the gauge symmetries was suggested by Lampe \cite{Lampe2009}, as a heuristic idea in a model where quarks and leptons are composite, and Beye, Kobayashi and Kuwakino \cite{Beye2015} obtained the permutations of four objects from a gauge theory with the group $\U(1)^2\rtimes S_3$. The equivalence between the condition on the determinant and the absence of anomalies, for matter without right-handed neutrinos, is known in noncommutative geometry \cite{Alvarez1995}. A decomposition $5=3+2$ for a representation of the group of the icosahedron, and its possible relation with $\SU(5)$, was observed by Wilson \cite{Wilson2021}. The global form of the group and its line operators, which could distinguish the quotients, are in \cite{Tong2017}.

\part{The World}
\chapter{One Action}\label{ch:action}
\begin{chapterabstract}
In the chapters before this one we found a place in the room for each thing. Now we put them together and we write one action, in one display, which contains the matter, the forces, the walls and the masses. We read it line by line, we ask which motions of the crystal are its symmetries, we show that it has positive probabilities, and we look at it from far away. At the end we count its free numbers, and the count is not in our favour.
\end{chapterabstract}

\section{A page that can be read aloud}
An architect who has drawn the kitchen, the stairs and the roof on different sheets does not yet have a house. The sheets must be put one over the other, and only then one sees if the chimney goes through the bedroom. Until now we have worked on different sheets. The families were waves that read the kinds of the corners, one family was a set of figures on six edges, the forces were roads that exchange two corners, the law of motion was a sum of steps, and the positive probabilities came from the mirrors on the doors. Each construction was made with its own needs in mind. \emph{Can they all live in the same room at the same time?}

The language in which the question can be asked is the one of an \emph{action}\index{action}. An action is one number $S$ attached to each history of all the fields, and in imaginary time the weight of a history is $e^{-S}$. Everything that the theory says is a mean with this weight. An action is therefore the shortest honest form of a theory, because nothing can be hidden in it. If two pieces of the construction contradict each other, the contradiction appears as a term that spoils a symmetry or a sign.

We recall what we need. A room $x$ has a hole and four corners, one of each kind, and $s_1,\dots,s_4$ are the orthonormal vectors from the hole to the corners, ordered by the kind (Chapter \ref{ch:rooms}). It has five doors $d$. The door opposite to the hole has the weight $w_d=2$ and the other four have the weight $w_d=1$, the outgoing unit normals $n_d$ are motions of the tetrahedron, and $\sum_dw_dn_d=0$. We write $y$ for the room behind the door $d$ of $x$.

\begin{figure}[t]\centering
\begin{tikzpicture}[line join=round,line cap=round,scale=1.25,font=\footnotesize]
\coordinate (H) at (-.2,2.75);\coordinate (A) at (1.561,.834);\coordinate (B) at (.458,-1.36);\coordinate (C) at (-.458,-.437);\coordinate (D) at (-1.561,.763);
\fill[bookblue!10] (A)--(B)--(D)--cycle;
\foreach \p in {A,B,C,D}{\draw[gray!60,densely dashed] (H)--(\p);}
\draw[line width=1.7pt,kA] (A)--(B);\draw[line width=1.7pt,kA] (C)--(D);
\draw[line width=1.7pt,kB] (A)--(C);\draw[line width=1.7pt,kB] (B)--(D);
\draw[line width=1.7pt,kC] (A)--(D);\draw[line width=1.7pt,kC] (B)--(C);
\foreach \p/\c in {A/kA,B/kB,C/kC,D/kD}{\shade[ball color=\c] (\p) circle(.11);}
\draw[thick,fill=white] (H) circle(.1);
\shade[ball color=gray!40] (.05,.55) circle(.13);
\draw[-{Stealth},line width=1.1pt,bookgold!85!black] (.16,.66)--(1.75,1.95);
\node[anchor=west,align=left] at (1.8,2.05) {a door $d$: the step with $w_d(1+\gamma\!\cdot\!n_d)$,\\the force $U_{xy}=U_{xd}U_{dy}$, the Higgs field $\varphi_d$};
\draw[gray] (.18,.5)--(2.1,.95);\node[anchor=west,align=left] at (2.15,.95) {the centre: the matter $\psi_{x,r}$};
\draw[gray] (1.7,.75)--(2.1,.2);\node[anchor=west,align=left] at (2.15,.15) {a corner: the field $\phi$ of the kinds};
\draw[gray] (1.05,-.35)--(2.1,-.6);\node[anchor=west,align=left] at (2.15,-.65) {the six edges: the internal space $V=C\oplus W$,\\and the edge masses};
\node[anchor=east] at (-.35,2.8) {hole};
\end{tikzpicture}
\caption{Where the fields live. The matter is in the centre of the room and never on a mirror. The forces and the Higgs field are on the doors, i.e., exactly on the mirrors, the field of the kinds is on the corners, and the internal space of one family is made of functions on the six edges. Opposite edges have the same colour.}\label{fig:act:room}
\end{figure}

\section{The fields}\label{sec:act:fields}
\emph{Matter.} For each room $x$ let $C_x\oplus W_x=V_x$ be the space of the functions with zero sum on its six edges. In Chapter \ref{ch:family} we saw that one family can be written with particles only, i.e., without antiparticles, as
\begin{equation}\label{eq:act:F} \mathcal F_x=\Lambda^{\mathrm{odd}}C_x\otimes\Lambda W_x,\qquad \dim\mathcal F_x=16 .
\end{equation}
A quark has one colour mode and a lepton has three. The doublets $Q,L$ have one weak mode, and the singlets $d,e$ and $u,\nu$ have none and two respectively. The names of the edges are the same in all the rooms, and thus $\mathcal F_x$ and $\mathcal F_y$ can be compared. The field of matter\index{matter field} is
\[ \psi_{x,r}\in\CC^4\otimes\mathcal F_x ,\qquad r=1,\dots,N, \]
where $\CC^4$ is the space of the Dirac spinors and $r$ counts the layers of the fifth direction of Chapter \ref{ch:families}. As usual for fermions $\psi$ and $\bar\psi$ are independent anticommuting variables.

\emph{Forces.} On each half step, from a room to one of its doors, there is an element of $\GG=S(\U(3)\times\U(2))$, which acts on $V$ and hence on $\mathcal F$. The whole step carries $U_{xy}=U_{xd}U_{dy}$, with $U_{yx}=U_{xy}^{-1}$. We can turn the internal space independently in each room and on each door. The transformations on the doors show that only the product $U_{xy}$ has a meaning, but the half steps are useful, because a mirror passes between them.

\emph{The Higgs field}\index{Higgs field} is a vector $\varphi_d\in W$ on each door, and we write $\bar\varphi_x=\frac15\sum_dU_{xd}\varphi_d$ for its mean in the room. For $h\in W$ let $a(h)^\dagger$ be the operator on $\mathcal F$ that adds the weak mode $h$. We define
\begin{equation}\label{eq:act:Y} \mathsf Y(h)=a(h)^\dagger\,\mathsf c ,
\end{equation}
where $\mathsf c$ is a complex number that depends only on the numbers of colour and weak modes on which the operator acts. There are two possible numbers of colour modes and the mode $h$ can be added to zero or to one weak mode, thus $\mathsf c$ consists of four numbers, one for each of $d,u,e,\nu$. In words, \emph{a mass is the act of taking a weak mode from the vacuum, or of giving it back}.

\emph{The field of the kinds}\index{field of the kinds} is a real number $\phi$ on each corner, without any charge. We take $\varphi$ and $\phi$ bounded.

\begin{remark}[two fields that we add]\label{rem:act:two}
The matter, the forces and the lengths of Chapter \ref{ch:lengths} have a reason in the principles. The two fields $\varphi$ and $\phi$ do not have it. The solid tells us where they can live and which charges they can have, since $W$ is there from the beginning and the corners have four kinds, but it does not tell us that they exist. We add them because the particles have masses and because the families are different. A reader who wants to count them as assumptions is right.
\end{remark}

\section{The action}\label{sec:act:S}
Let $\epsilon$ be $+1$ on the products with one weak mode and $-1$ on the others, and $P_\pm=\frac12(1\pm\epsilon\gamma_5)$. We write $\hat s=\g{s}$, and $\psi_{x,0}=\psi_{x,N+1}=0$. The action is
\begin{equation}\label{eq:act:S}
\boxed{\begin{aligned}
S=\;&-\sum_{\text{loops}}\beta_\ell\,\Real\Tr_VU_{\text{loop}}&&\text{\small forces}\\
&+\sum_{x,r}\bar\psi_{x,r}\Bigl((7-m)\,\psi_{x,r}-\sum_dw_d\,(1+\g{n_d})\,U_{xy}\,\psi_{y,r}\Bigr)&&\text{\small steps}\\
&-\sum_{x,r}\bar\psi_{x,r}\bigl(P_+\psi_{x,r+1}+P_-\psi_{x,r-1}\bigr)&&\text{\small walls}\\
&-\sum_{x,d}\bar\psi_{x,1}\,U_{xd}\bigl(\mathsf Y_d(\varphi_d)+\mathsf Y_d(\varphi_d)^\dagger\bigr)(1+\g{n_d})\,U_{dy}\,\psi_{y,1}&&\text{\small door masses}\\
&+\sum_x\sum_{i<j}\bar\psi_{x,1}\bigl(\hat s_i\hat s_j\,\mathsf Y_{ij}(\bar\varphi_x)+\hat s_j\hat s_i\,\mathsf Y_{ij}(\bar\varphi_x)^\dagger\bigr)\psi_{x,1}&&\text{\small edge masses}\\
&+S_\varphi+S_\phi&&\text{\small two fields}
\end{aligned}}
\end{equation}
\index{action!of the theory}and the last line is
\begin{align}
S_\varphi&=\sum_x\sum_{d<d'}\bigl|U_{xd}\varphi_d-U_{xd'}\varphi_{d'}\bigr|^2+\sum_d\bigl(\mu^2|\varphi_d|^2+\lambda_H|\varphi_d|^4\bigr),\label{eq:act:Sh}\\
S_\phi&=\sum_x\Bigl[\kappa\Bigl(\sum_{i=1}^4\phi_i-\zeta\Bigr)^2+\sum_{i=1}^4v(\phi_i)\Bigr],\label{eq:act:Sf}
\end{align}
where $\phi_1,\dots,\phi_4$ are the values on the corners of the room $x$, $\kappa>0$, and $v$ is a polynomial of degree four with a positive leading coefficient (in Chapter~\ref{ch:masses} we shall have to change it). This is all. Let us read it.

\subsection{Forces}
If we go around a triangle of the crystal, i.e., around a place where two mirrors meet, we pass through four rooms if the triangle contains a hole, and through six rooms if it does not (Chapter \ref{ch:rooms}). The product of the $U_{xy}$ along this path is $U_{\rm loop}$. It is the identity when the path has no force through it, and the first line measures how far from the identity it is. The coefficients are two, $\beta_4\geq0$ for the short loops and $\beta_6\geq0$ for the long ones, and there is a \emph{single trace}\index{single trace}, on the space $V$, for the three forces. Nothing obliges us to this choice, since the symmetry would allow one weight on $C$ and another one on $W$. We make it because it is the simplest, and in Chapter \ref{ch:strength} we shall see what it costs.

\subsection{Steps and walls}
The second line is the law of Chapter \ref{ch:law}, \emph{at each step, turn by the step, and add}, where the step is accompanied by the force. The number $7$ is $1+\sum_dw_d$. The third line joins each layer to the next ones, and it is not symmetric between the two hands. If $\epsilon=1$, i.e., for the doublets, the left-handed waves are light on the first wall. For the singlets the two projectors are exchanged, and the right-handed waves are light. The internal space decides which hand a particle has, through the parity of the number of its weak modes, and the wall does the rest.

\subsection{Masses}
The Higgs field lives on the doors, i.e., on the mirrors, and there are two natural ways to use it. A particle can take a weak mode from the door while it crosses it, and this is the fourth line. Or it can take it from the mean value of the room, while it stays in the room, and this is the fifth line. In the second case the particle feels an oriented edge $ij$, and the product $\hat s_i\hat s_j$ is a quarter turn in the plane of the two corners. We have
\begin{equation}\label{eq:act:orient} \hat s_i\hat s_j=-\hat s_j\hat s_i\qquad(i\neq j),
\end{equation}
hence if we read the edge in the other sense the coefficient must change its sign. This small remark will govern the whole of Chapter \ref{ch:masses}. The masses are only on the first wall.

\subsection{Rule of the coefficients}\label{sec:act:rule}
The four numbers $\mathsf c$ of $\mathsf Y_d$ and $\mathsf Y_{ij}$ may depend on the field of the kinds on the corners of the door or of the edge. We ask that they do it in the same way everywhere, i.e., for each type of particle
\begin{equation}\label{eq:act:rule}
\begin{aligned} \mathsf c_d&=G_0(\phi_1,\phi_2,\phi_3,\phi_4)&&\text{on the door opposite to the hole},\\
\mathsf c_d&=G(\phi_j,\phi_k,\phi_l)&&\text{on the door with the corners }j,k,l,\\
\mathsf c_{ij}&=f(\phi_i,\phi_j),\quad f(b,a)=-f(a,b)&&\text{on the edge }ij, \end{aligned}
\end{equation}
where $G_0$ and $G$ are symmetric functions. The antisymmetry of $f$ is not a decoration. By \eqref{eq:act:orient} it says that the term does not know in which order we have written the two corners.

\subsection{Two fields}
The first sum in \eqref{eq:act:Sh} vanishes when $\varphi$ is the same on all the doors, up to the forces, and the second one is the usual potential\index{potential!of the Higgs field}. In \eqref{eq:act:Sf} the energy of the field of the kinds is the sum of the energies of the rooms. Each room looks at its four corners and compares their sum with a preferred number $\zeta$. We shall see that this simple rule has as its vacua a tetrahedron or an octahedron.

\section{Which motions leave it unchanged}\label{sec:act:sym}
We recall that the mirrors never change the kind of a corner. The group $\Mir$ generated by them contains the translations $\Lap$, and its orthogonal parts are $192$, of which $96$ are rotations. All the motions of the crystal, which contain also the $576$ rotations of the $24$-cell and the translations $\La$, permute the kinds in all the $24$ ways.

\begin{theorem}[symmetries of the action]\label{thm:act:sym}
\begin{enumerate}[label=(\alph*)]
\item The action \eqref{eq:act:S} is invariant under the gauge transformations with values in $\GG$, which are independent in each room and on each door.
\item Let $\phi$ be frozen to any four values, one for each kind. The action is invariant under the translations $\Lap$ and under the $96$ rotations generated by the mirrors.
\item A single mirror sends the action to the same action with $\epsilon$ replaced by $-\epsilon$, i.e., with the two hands exchanged.
\item If $\phi$ is a field, and the coefficients follow the rule \eqref{eq:act:rule}, all the translations $\La$ and all the $576$ rotations of the crystal are symmetries. On $\mathcal F$ they act by the permutation of the edges, or equivalently they do not act on $\mathcal F$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Each term is a product of fields carried to the same place, where $\varphi_d$ is turned together with the space $W$ of its door. The operator $\mathsf Y(h)$ is covariant, because $a(uh)^\dagger=u\,a(h)^\dagger u^{-1}$ for $u\in\U(2)$, and $\mathsf c$ depends only on numbers that $\GG$ does not change.

(b), (c) A motion $g$ generated by the mirrors sends rooms to rooms, doors to doors with the same weight, corners to corners of the same kind, edges to edges with the same name, and loops of four or six rooms to loops of the same type. It turns the vectors $n_d$ and $s_i$ by its orthogonal part. Let $\mathsf S$ be the matrix with $\mathsf S\,\g{v}\,\mathsf S^{-1}=\g{gv}$ if $g$ is a rotation. If $\psi_{x}$ goes to $\mathsf S\psi$ at the image of $x$, every term with $\g{n_d}$ and $\hat s_i\hat s_j$ goes to the corresponding one. For a single mirror with normal $\nu$ the matrix $\mathsf S=\gamma_5\,\g\nu$ has the same property, because it sends $\g\nu$ to $-\g\nu$ and it keeps $\g v$ for $v$ orthogonal to $\nu$. A loop may be reversed, and the real part of the trace does not see it. The coefficients depend only on the values of $\phi$ on the kinds, which are unchanged. The only matrix which is left is the $\gamma_5$ of the walls. A rotation is made with an even number of mirrors, and $\mathsf S$ commutes with $\gamma_5$. For a single mirror $\mathsf S$ anticommutes with it, and $P_+$ and $P_-$ are exchanged.

(d) A general rotation or translation permutes the kinds with a permutation $\pi$, and it carries the values of $\phi$ with it. On $V$ it acts by the permutation $\rho(\pi)$ of the edges, which is an element of $\GG$ by Chapter \ref{ch:forces}. The $U_{xy}$ become $\rho(\pi)U_{xy}\rho(\pi)^{-1}$, which are again in $\GG$ and have the same trace, and $\epsilon$ and $\mathsf c$ depend only on the numbers of modes. The door coefficients are symmetric functions of the values on the door. In the edge term the pair $\hat s_i\hat s_j$ becomes $\hat s_{\pi i}\hat s_{\pi j}$, and if the order of the two kinds is reversed the sign of \eqref{eq:act:orient} is compensated by the one of $f$. Finally $\rho(\pi)$ is a constant element of $\GG$, and by (a) it can be undone.
\end{proof}

We comment on two sentences of this theorem. The first is (c). A room and its image in a mirror are equal in everything, except for the hand. The solid contains the two hands and it does not choose, while the wall chooses, and we chose the wall (Chapter \ref{ch:families}). This is where the parity of our world is broken in this theory, i.e., in the sign $\epsilon$ and nowhere else.

The second is the difference between (b) and (d). \emph{The law has the whole symmetry, the state keeps only what the mirrors generate.} When $\phi$ chooses four different values the four kinds become different, and we could fear that nothing is left. But the mirrors do not know how to exchange the kinds, hence we can paint the four corners with four colours and $96$ rotations do not notice it. In Chapter \ref{ch:light} we proved that these $96$ rotations are enough to keep the light round.

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,line cap=round,scale=.92]
\begin{scope}
\draw[gray!60] (-1.7,0)--(1.7,0) (0,-1.7)--(0,1.7);
\draw[bookblue,line width=1.4pt] (0,-1.7)--(0,1.7);
\foreach \x/\y in {.85/.85,-.85/.85,-.85/-.85,.85/-.85}{\shade[ball color=gray!40] (\x,\y) circle(.12);}
\draw[-{Stealth},bookgold!85!black,line width=1.2pt] (.7,.85)--(-.7,.85);\draw[-{Stealth},bookgold!85!black,line width=1.2pt] (-.85,.7)--(-.85,-.7);
\draw[-{Stealth},bookgold!85!black,line width=1.2pt] (-.7,-.85)--(.7,-.85);\draw[-{Stealth},bookgold!85!black,line width=1.2pt] (.85,-.7)--(.85,.7);
\draw[fill=white,thick] (0,.85) circle(.07) (0,-.85) circle(.07);
\node at (0,-2.05) {four rooms, $\beta_4$};
\end{scope}
\begin{scope}[xshift=4.6cm]
\foreach \a in {30,90,150}{\draw[gray!60] (\a:1.75)--(\a+180:1.75);}
\draw[bookblue,line width=1.4pt] (90:1.75)--(270:1.75);
\foreach \a in {0,60,...,300}{\draw[-{Stealth},bookgold!85!black,line width=1.2pt] ($(\a:1.15)!.14!(\a+60:1.15)$)--($(\a:1.15)!.86!(\a+60:1.15)$);\shade[ball color=gray!40] (\a:1.15) circle(.12);}
\draw[fill=white,thick] (0,.996) circle(.07) (0,-.996) circle(.07);
\node at (0,-2.05) {six rooms, $\beta_6$};
\end{scope}
\begin{scope}[xshift=9cm]
\fill[bookblue!5] (-1.5,-1.7) rectangle (0,1.7);\fill[bookgold!12] (0,-1.7) rectangle (1.5,1.7);
\draw[bookblue,line width=1.4pt] (0,-1.7)--(0,1.7);
\shade[ball color=gray!40] (-.9,.5) circle(.13);\shade[ball color=gray!40] (.9,.5) circle(.13);
\draw[-{Stealth},bookgold!85!black,line width=1.2pt] (-.75,.5)--(.75,.5);\draw[fill=white,thick] (0,.5) circle(.08);
\node[above right=1pt and 2pt] at (0,.6) {$\varphi_d$};\node at (-.8,-.2) {$\theta y$};\node at (.8,-.2) {$y$};
\node at (-.8,-1.2) {past};\node at (.8,-1.2) {future};
\node at (0,-2.05) {a step through a mirror};
\end{scope}
\end{tikzpicture}
\caption{The two types of loops, seen in the plane orthogonal to the triangle around which they go. The lines are mirrors. A mirror that cuts a loop does it on two doors, and the two halves are mirror images. On the right a step from the past to the future. It crosses the mirror along its normal, and the only things that live on the mirror are bosons.}\label{fig:act:loops}
\end{figure}

\section{Probabilities are positive}\label{sec:act:pos}
A weight $e^{-S}$ in imaginary time is not yet a quantum mechanics. There must be a space of states with a positive norm, and by Chapter \ref{ch:time} this means that the mean of $\theta(F)F$ is not negative, where $\theta$ is the reflection in a mirror and $F$ is anything that can be measured on one side of it. Here the action has five kinds of terms, and one of them could spoil the sign.

\begin{theorem}[positivity of the whole action]\label{thm:act:pos}
Let $\beta_4,\beta_6\geq0$, and let the largest value of $|\varphi|$, multiplied by the largest of the $|\mathsf c_d|$ on the doors, be at most $1$. Then the theory \eqref{eq:act:S} is reflection positive\index{reflection positivity} for every mirror $n\cdot x=k$, i.e., in $12$ directions, in each finite set of rooms that is symmetric under the mirror and has open ends, for every real $m$, every $N$, every value of the edge coefficients $\mathsf c_{ij}$, and every choice of the potentials.
\end{theorem}
\begin{proof}
The theorem of Chapter \ref{ch:time}, which is proved in Appendix \ref{app:positivity}, asks for three things, and we verify them on \eqref{eq:act:S}.

\emph{Every term that is not a step or a loop lives in one closed room.} This is true for the number $7-m$, for the walls, for the edge masses, and for $S_\varphi$ and $S_\phi$, where the potential of a door is divided equally between its two rooms. A mirror does not cut any room, so that each of these terms is in the past or in the future. The reflection sends the terms of a room to the ones of the reflected room. For the walls and for the masses one uses that $\epsilon$ and $\mathsf c$ are functions of the numbers of modes, that the edges keep their names, and that the vectors $s_i$ go to the vectors of the corner of the same kind.

\emph{The steps through the mirror have a positive matrix.} Between the past and the future, on the internal space of the door $d$, there is the hermitian matrix
\begin{equation}\label{eq:act:C} w_d+\mathsf Y_d(\varphi_d)+\mathsf Y_d(\varphi_d)^\dagger ,
\end{equation}
multiplied by a projector of the spin. For each number of colour modes the last two terms join the mode along $\varphi_d$ with the state without weak modes, and the orthogonal mode with the state with two weak modes. They are two blocks $\bigl(\begin{smallmatrix}0&z\\\bar z&0\end{smallmatrix}\bigr)$ with $|z|=|\varphi_d||\mathsf c|$. Hence their norm is at most $1$ by hypothesis, and \eqref{eq:act:C} is not negative because $w_d\geq1$.

\emph{The loops are cut in two reflected halves.} A loop goes around a triangle, and it meets only the mirrors that contain it. Each of them cuts the loop on two doors (Fig.~\ref{fig:act:loops}), and with $\beta_\ell\geq0$ the term is a sum of products $\theta(B)B$.
\end{proof}

In words, \emph{the chimney does not go through the bedroom}. The reason is a matter of good manners. The fermions never stand on a mirror, they cross it straight, and what they meet on it are only bosons. We note also what is not there. No bound on the mass $m$ of the wall is necessary, nor on the masses of the edges, because they are private affairs of a closed room.

The bound on the door masses is a true restriction, but it is a mild one. It says that the crystal cannot give in a single door a mass as large as the inverse of its own size. For particles much lighter than the scale of the crystal it is satisfied by a very large margin.

\section{The view from far away}\label{sec:act:long}
What does an observer see, if his instruments are much larger than a room? We collect here what the previous chapters say, and we add the strength of the forces. We call $a$ the size of the crystal, i.e., the length of a motion $n$, so that the step between two rooms is $\frac a3$.

\begin{proposition}[one strength from two loops]\label{prop:act:g}
For slowly varying weak fields the first line of \eqref{eq:act:S} becomes, at the lowest order,
\begin{equation}\label{eq:act:g} \frac1{2g^2}\int d^4x\,\Tr_V\bigl(F_{\mu\nu}F_{\mu\nu}\bigr),\qquad g^2=\frac3{\beta_4}+\frac4{\beta_6} .
\end{equation}
\end{proposition}
The proof is in Appendix \ref{app:numbers}. The formula has a simple reading. The two types of loops behave as two resistances in series, and the square of the coupling is the total resistance. If one of the two coefficients is zero the coupling is infinite, although the other loops are still there. The reason is that the variables on the doors can move a little to hide the flux from one type of loops, and then the whole price is paid by the other one. \emph{Light needs both.} We note that the space has forgotten that the loops were triangles of a crystal, because the $96$ rotations with the mirrors leave only one quadratic law for the force.

For the matter, without forces and for $2<m<4$, we know from Chapter \ref{ch:families} that on the first wall there are exactly three light waves, the vectors $u_1,u_2,u_3$ of the room. They have one hand, and three round cones with the same slope. The parity $\epsilon$ gives opposite hands to doublets and singlets. Near the first wall, for long wavelengths and for small masses, the action takes therefore the form
\begin{equation}\label{eq:act:SM}
\begin{aligned}[b] \mathcal L=\;&\frac1{2g^2}\Tr_VF^2+|D\varphi|^2+\mathcal V(\varphi)\\&+\sum_{a=1}^3\bigl(\bar Q_a\,\g{D}\,Q_a+\bar L_a\,\g{D}\,L_a+\bar u_a\g{D}u_a+\bar d_a\g{D}d_a+\bar e_a\g{D}e_a+\bar\nu_a\g{D}\nu_a\bigr)\\
&+\sum_{a,b}\bigl(M^d_{ab}\,\bar Q_a\varphi\,d_b+M^u_{ab}\,\bar Q_a\tilde\varphi\,u_b+M^e_{ab}\,\bar L_a\varphi\,e_b+M^\nu_{ab}\,\bar L_a\tilde\varphi\,\nu_b\bigr)\\&+\text{the hermitian conjugate}, \end{aligned}\raisetag{16pt}
\end{equation}
where $\tilde\varphi$ is the conjugate doublet and the matrices $M$ are computed in Chapter \ref{ch:masses} from the numbers on the doors and on the edges. \emph{This is the Lagrangian of the Standard Model with right-handed neutrinos}\index{Standard Model}, with the group $\GG$ that contains the quotient by $\ZZ_6$, and with the three strengths tied by one trace. A mass of Majorana type for the right-handed neutrino is allowed by the charges. It is absent only because we did not write it, and without it the number of the leptons is conserved.

We must say with care in which sense \eqref{eq:act:SM} is obtained. The list of the light fields and their cones are proved for free matter, and in Chapter \ref{ch:families} we saw that the gap of the fifth direction survives if the forces are weak enough. If at large distances the theory is described by a local action with the same symmetries, the forces and the masses do not produce any term of dimension at most four which distinguishes the directions. This is a theorem on the symmetry, proved in Chapter \ref{ch:light}, valid for any four values of $\phi$. That the interacting theory has a limit of large distances in which only \eqref{eq:act:SM} remains is an expectation, and nobody has proved such a statement for a theory of this type. Moreover there are three things that \eqref{eq:act:SM} does not show. The corrections of relative order $(aE)^2$ at the energy $E$ are not round, and they are the first trace of the crystal. The field $\phi$ is still there, with masses that are naturally of the order of the inverse size of the crystal. And on the second wall, at the other end of the fifth direction, there are three families with the opposite hand, that the masses do not reach (Fig.~\ref{fig:mir:corridor}).

\section{How many numbers}\label{sec:act:count}
A theory is judged also by what it does not ask us to measure. The Standard Model asks for three strengths, two numbers in the Higgs potential, the angle $\theta$ of the strong force, and the masses and the mixing. If the neutrinos are Dirac particles, the quarks have six masses, three angles and one phase, and the leptons have as many. The total is
\begin{equation}\label{eq:act:26} 3+2+1+10+10=26 ,
\end{equation}
and it is $28$ if the light neutrinos have masses of Majorana type, because there are two more phases. How many numbers has \eqref{eq:act:S}?

\begin{proposition}[the count]\label{prop:act:count}
Let $\phi$ be frozen to four values that are all different, and let the functions in \eqref{eq:act:rule} be arbitrary. The action \eqref{eq:act:S}, with the angle $\theta$, has
\[ \underbrace{2}_{\beta_4,\beta_6}+\underbrace{2}_{m,N}+\underbrace{2}_{\mu^2,\lambda_H}+\underbrace{84}_{\text{doors and edges}}+\underbrace{1}_{\theta}=91 \]
free numbers\index{free parameters}, apart from the size of the crystal. The matrices of the masses of the light families depend on $52$ combinations of the $84$, while the masses and the mixing that can be measured are $20$.
\end{proposition}
\begin{proof}
For each of the four types $d,u,e,\nu$ there are five complex numbers on the doors and six on the edges, thus $4\cdot11=44$ complex numbers, or $88$ real ones. The phases of the six fields $Q,u,d,L,e,\nu$ can be changed. Two combinations, i.e., the ones that count the quarks and the leptons, do not act on the coefficients, and the other four remove four phases. For the light families only seven complex combinations for each type matter, by Proposition \ref{prop:mas:M} of the next chapter, and we have $2\cdot4\cdot7-4=52$.
\end{proof}

The result is sobering. The Standard Model has $26$ numbers and our action has more. If we also write a potential for $\phi$ and choose the functions $G_0,G,f$, the count depends on how complicated we allow them to be, and with all possible functions it has no meaning. \emph{Apart from the three strengths, which are tied by one trace, the action does not save a single number.} In exchange for the numbers the solid gives the shape, i.e., the group, the charges, the number of the families for the chosen interval of $m$, the round cones, and the places where the masses can live. The only relation between numbers that remains in \eqref{eq:act:S} comes from the single trace, and Chapter \ref{ch:strength} is its trial.

One could reduce the list with a decision, for instance by keeping only the terms of the lowest degree in $\phi$. A theory with few terms does speak, and in the next chapter we shall listen to it. It says things that are false.

\begin{status}
\emph{Proved.} The symmetries of the action, i.e., $\Lap$ and $96$ rotations for any four values of $\phi$, and all the motions of the crystal if $\phi$ is a field and the coefficients follow \eqref{eq:act:rule}. A single mirror exchanges the hands. Positivity in the $12$ directions of the mirrors with forces, Higgs field and masses, if the masses on the doors are bounded. The coupling $g^2=3/\beta_4+4/\beta_6$ at the lowest order. The count of the free numbers.

\emph{Assumed.} The principles of the previous chapters; the two fields $\varphi$ and $\phi$; one trace for the three forces; bounded fields; only the simplest terms; masses on the first wall only.

\emph{Open.} The existence of the limit of large distances; the three waves when the forces have their real strength; the second wall. Gravity is not in this action, and the rooms are rigid until Chapter \ref{ch:lengths}.
\end{status}

\section*{Notes and sources}\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The action of gauge fields made of traces around closed loops is due to Wilson \cite{Wilson1974}, who used the squares of a cubic lattice. The steps with a matrix of the type $1+\g n$ are his too. Fermions in the regions between the mirrors of the lattice of the $24$-cell were studied by Cox \cite{Cox2026}, who proves the positivity in all the directions of the mirrors and shows the importance of the straight crossing. In his work the forces live on the bonds between the points. The walls in a fifth direction are due to Kaplan \cite{Kaplan1992} and, in the form that we use, to Shamir \cite{Shamir1993}. The argument for the positivity with gauge fields is the one of Osterwalder and Seiler \cite{Osterwalder1978}. The description of a family by means of the presence or absence of five modes, and the group with the quotient by $\ZZ_6$, are explained by Baez and Huerta \cite{Baez2010}.
\chapter{Masses and Mixing}\label{ch:masses}
\begin{chapterabstract}
The three families are born equal, because the solid has three axes and no preference among them. In nature they are as different as a fly, a cat and a whale. We ask what a broken symmetry of the solid can say about their masses, and the answer is a theorem with a melancholic tone, i.e., it can say only which masses are equal and which are zero. Then we compute what the doors and the edges of a room give. The doors alone are refuted by the quarks, the edges alone are refuted too, and the two together allow everything that is observed, and explain none of it.
\end{chapterabstract}

\section{Three equal sisters}
The electron, the muon and the tau have the same charges. No experiment on the forces can distinguish them, and yet their masses are $0.000511$, $0.1057$ and $1.777$ GeV. For the quarks $u,c,t$ the distance is larger. The top quark weighs as much as an atom of tungsten, and eighty thousand times more than the quark $u$.

In the room the three families are the three waves with the vectors $u_1,u_2,u_3$, or, if we prefer, the three ways to divide the four corners in two pairs. A rotation of the tetrahedron exchanges them. As long as this rotation is a symmetry of everything the three families must have the same mass. \emph{Thus the masses that we see are the measure of how much the symmetry of the solid is broken.} The object that breaks it is the field $\phi$, one number on each kind of corners. It is natural to hope that the way in which a tetrahedron can be broken, which is not very rich, tells us something on the numbers. The history of physics is full of tables of masses made in this hope. We begin therefore from the reason why the hope is, in general, vain.

\section{What a broken symmetry can say}\label{sec:mas:zero}
Let $G$ be a finite group, which acts by orthogonal matrices on a field $\Phi\in\RR^n$, and by unitary matrices $\lambda$ and $\rho$ on the left-handed and right-handed families. The matrix of the masses is a function $Y(\Phi)$, and the symmetry asks that
\begin{equation}\label{eq:mas:equi} Y(g\Phi)=\lambda(g)\,Y(\Phi)\,\rho(g)^{-1}\qquad(g\in G).
\end{equation}
When $\Phi$ chooses a value $\Phi_0$, what remains of the symmetry is the \emph{stabiliser} $H=\{g:\ g\Phi_0=\Phi_0\}$.

\begin{theorem}[equalities and zeros]\label{thm:mas:zero}\index{equalities and zeros, theorem of}
The values $Y(\Phi_0)$ of all the polynomials that satisfy \eqref{eq:mas:equi} are exactly the matrices $M$ with
\begin{equation}\label{eq:mas:stab} \lambda(h)\,M=M\,\rho(h)\qquad\text{for every }h\in H .
\end{equation}
The consequences of the symmetry on the masses, i.e., on the singular values of $M$, are therefore only of two types. Some masses are equal, because they belong to the same irreducible representation of $H$, and some masses are zero, because in $\lambda$ and in $\rho$ a representation appears a different number of times. All the other masses are arbitrary.
\end{theorem}
\begin{proof}
If $h\in H$ then $Y(\Phi_0)=Y(h\Phi_0)=\lambda(h)Y(\Phi_0)\rho(h)^{-1}$, and \eqref{eq:mas:stab} is necessary. Conversely, let $M$ satisfy \eqref{eq:mas:stab}. The orbit of $\Phi_0$ is a finite set of points, and there is a polynomial $p$ with $p(\Phi_0)=1$ that vanishes on the other points of the orbit. We define
\begin{equation}\label{eq:mas:avg} Y(\Phi)=\frac1{|H|}\sum_{g\in G}p(g\Phi)\,\lambda(g)^{-1}M\rho(g) .
\end{equation}
It satisfies \eqref{eq:mas:equi}, since we can change the name of the variable of the sum. In $\Phi_0$ only the terms with $g\in H$ survive, each of them is equal to $M$, and thus $Y(\Phi_0)=M$.

We decompose the two spaces under $H$, so that $\lambda=\bigoplus_\alpha\alpha\otimes\CC^{p_\alpha}$ and $\rho=\bigoplus_\alpha\alpha\otimes\CC^{q_\alpha}$. By the lemma of Schur $M=\bigoplus_\alpha1_\alpha\otimes M_\alpha$, where each $M_\alpha$ is an arbitrary matrix $p_\alpha\times q_\alpha$. Its singular values are arbitrary nonnegative numbers, and each of them is a mass repeated $\dim\alpha$ times. If $p_\alpha\neq q_\alpha$ the matrix is not square, and $|p_\alpha-q_\alpha|$ massless states remain, repeated $\dim\alpha$ times.
\end{proof}

In words, \emph{a symmetry knows how to say ``equal'' and ``nothing'', and it does not know how to say ``two hundred and seven''}. The ratio between the muon and the electron can come from the symmetry only if we add something, e.g., if we decide that only the polynomials of low degree appear, or that the field stays in a minimum of a given potential. Then the prediction belongs to the decision and not to the solid. The theorem does not depend on the solid, on the number of the families and on how clever we are.

For the four kinds of corners the theorem gives this. If $\phi$ takes four different values, nothing remains of the permutations of the corners, there is no equality and no zero, and three different masses are \emph{allowed}. This is good news in disguise. The theory is not in conflict with the masses, provided that $\phi$ has enough different values, and in the last part of the chapter we shall see that ``enough'' has a precise meaning.

\section{The masses of the doors and of the edges}\label{sec:mas:doors}
We now compute the matrices for the true action \eqref{eq:act:S}. We need the characters of the three waves on the four corners,
\[ \chi_1=(+,+,-,-),\qquad\chi_2=(+,-,-,+),\qquad\chi_3=(+,-,+,-), \]
that we read also by columns. The column $i$ is the vector $t_i\in\RR^3$ with components $(t_i)_j=\chi_j(i)$, i.e.,
\begin{equation}\label{eq:mas:t}\thinmuskip=1mu t_1=(1,1,1),\quad t_2=(1,-1,-1),\quad t_3=(-1,-1,1),\quad t_4=(-1,1,-1),\quad\sum_it_i=0 .
\end{equation}
\emph{These are the four corners of a tetrahedron, seen from the space of the families.} The four corners of the room become again four corners. For a vector $v$ we denote by $[v]$ the antisymmetric matrix with $[v]z=v\times z$.

\begin{proposition}[the matrix of the masses]\label{prop:mas:M}
For one type of particle, let $g_0$ be the coefficient on the door opposite to the hole, $g_i$ the coefficient on the door opposite to the corner $i$, and $g_{ij}=-g_{ji}$ the coefficient on the edge $ij$. At the first order in the Higgs field and for a constant Higgs field, the mass matrix of the three light families is, up to a common factor and to the sign of the $g_{ij}$,
\begin{equation}\label{eq:mas:M}
M=g_0\,1+\sum_{i=1}^4g_i\Bigl(1-\tfrac12\,t_i^{\phantom T}t_i^T\Bigr)+\tfrac14\sum_{i<j}g_{ij}\,\bigl[t_i\times t_j\bigr] .
\end{equation}
When the coefficients vary, $M$ takes the values of all the complex $3\times3$ matrices with three equal entries on the diagonal. The doors give the symmetric ones, which are a space of dimension $4$, and the edges give the antisymmetric ones, which are a space of dimension $3$.
\end{proposition}
\begin{proof}
The light waves of the two hands are $\g{u_j}\,\eta$ and $\g{u_k}\,\eta'$, where $\eta,\eta'$ are constant spinors, and $u_j=\frac12\sum_i\chi_j(i)s_i$ is computed in each room with its own vectors. We insert them in the last two terms of the action for the matter and we take the mean over the rooms. For a door with normal $n$ we find the product $\g{u_j}(1+\g n)\,\g{u_k'}$, where $u_k'$ is computed in the room behind the door, i.e., it is the reflection of $u_k$. The term with $\g n$ is a product of three matrices $\gamma$, and it vanishes because of the hands of $\eta$ and $\eta'$. The product of two vectors has a scalar part $u_j\cdot u_k'$ and a part which is an oriented plane. The mean of the second part is zero, since the $96$ rotations generated by the mirrors leave no oriented plane fixed.

It remains to compute $u_j\cdot u'_k$. By Proposition \ref{prop:roo:through}, behind the door opposite to the corner $i$ we have $u_k'=u_k-\chi_k(i)s_i$, and then $u_j\cdot u_k'=\delta_{jk}-\frac12\chi_j(i)\chi_k(i)$. Behind the door opposite to the hole the $u_k$ do not change, and we find $\delta_{jk}$.

On an edge we have the product $\g{u_j}\,\hat s_a\hat s_b\,\g{u_k}$. Its scalar part is $(u_j\cdot s_a)(s_b\cdot u_k)-(u_j\cdot s_b)(s_a\cdot u_k)=\frac14\bigl((t_a)_j(t_b)_k-(t_b)_j(t_a)_k\bigr)$, because $s_a\cdot s_b=0$. This is the matrix $-\frac14[t_a\times t_b]$. The planes vanish as before, and the part proportional to $\gamma_5$ has opposite signs in a room and in its mirror image, and it vanishes in the mean.

For the last statement we observe that $\sum_it_it_i^T=4\cdot1$, and that the four matrices $t_it_i^T$ are independent, have diagonal entries equal to $1$, and span the symmetric matrices with equal diagonal entries. The products $t_i\times t_j$ span $\RR^3$.
\end{proof}

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\small,line join=round,line cap=round,scale=.88,transform shape]
\begin{scope}[scale=.95]
\coordinate (A) at (1.561,.834);\coordinate (B) at (.458,-1.36);\coordinate (C) at (-.458,-.437);\coordinate (D) at (-1.561,.763);
\fill[bookblue!22] (A)--(B)--(D)--cycle;\draw[gray!70] (A)--(B)--(D)--cycle (C)--(A) (C)--(B) (C)--(D);
\foreach \p/\c in {A/kA,B/kB,C/kC,D/kD}{\shade[ball color=\c] (\p) circle(.13);}
\node at (0,-2.0) {a door looks at three corners};
\end{scope}
\begin{scope}[xshift=3.05cm]
\foreach \i in {0,1,2}\foreach \j in {0,1,2}{\draw[gray] (.42*\i,-.42*\j) rectangle +(.42,-.42);}
\foreach \i in {0,1,2}{\fill[bookblue!65] (.42*\i,-.42*\i) rectangle +(.42,-.42);}
\foreach \i/\j/\c in {1/0/kA,0/1/kA,2/0/kB,0/2/kB,2/1/kC,1/2/kC}{\fill[\c!45] (.42*\i,-.42*\j) rectangle +(.42,-.42);}
\draw (0,0) rectangle (1.26,-1.26);\node at (.63,.3) {symmetric};
\end{scope}
\begin{scope}[xshift=7.35cm,scale=.95]
\coordinate (A) at (1.561,.834);\coordinate (B) at (.458,-1.36);\coordinate (C) at (-.458,-.437);\coordinate (D) at (-1.561,.763);
\draw[gray!70] (A)--(B)--(D)--cycle (C)--(A) (C)--(B) (C)--(D);
\draw[-{Stealth[length=3mm]},line width=2pt,bookgold!85!black,shorten >=5pt,shorten <=5pt] (D)--(A);
\foreach \p/\c in {A/kA,B/kB,C/kC,D/kD}{\shade[ball color=\c] (\p) circle(.13);}
\node at (0,-2.0) {an edge has a direction};
\end{scope}
\begin{scope}[xshift=9.75cm]
\foreach \i in {0,1,2}\foreach \j in {0,1,2}{\draw[gray] (.42*\i,-.42*\j) rectangle +(.42,-.42);}
\foreach \i/\j/\c/\s in {1/0/kA/+,0/1/kA/-,2/0/kB/+,0/2/kB/-,2/1/kC/+,1/2/kC/-}{\fill[\c!45] (.42*\i,-.42*\j) rectangle +(.42,-.42);\node at (.42*\i+.21,-.42*\j-.21) {$\s$};}
\draw (0,0) rectangle (1.26,-1.26);\node at (.63,.3) {antisymmetric};
\end{scope}
\end{tikzpicture}
\caption{The two sources of the masses. A door gives a symmetric matrix with three equal entries on the diagonal. An edge gives an antisymmetric matrix. Entries with the same colour are equal, or opposite where the sign is written.}\label{fig:mas:sources}
\end{figure}

The matrix has a remarkable poverty and a remarkable richness. The poverty is the diagonal, where the same number is repeated three times. It says that the hopping between a family and itself does not know which family it is. The richness is everything else. We now ask separately what the doors can do, and what the edges can do.

\section{The doors alone}\label{sec:mas:onlydoors}
Suppose that the edges are silent. Then $M$ is symmetric with equal diagonal entries, and it is a combination of the four matrices $t_it_i^T$. If one mass is much larger than the others, $M$ is nearly of rank one, thus nearly of the form $hh^T$, and equal diagonal entries give $h_1^2\approx h_2^2\approx h_3^2$. The heavy vector is near to one of the four $t_i$, i.e., to a diagonal of a cube\index{cube!and the heavy family}. The following theorem makes the word ``near'' precise.

\begin{theorem}[the heavy family is near to a diagonal]\label{thm:mas:diag}
Let $M$ be a complex symmetric $3\times3$ matrix with three equal diagonal entries, with masses $m_1\leq m_2<m_3$, and let $r=(m_1+m_2)/m_3\leq\frac15$. Let $h$ be the unit vector of the heavy family, i.e., $MM^\dagger h=m_3^2h$. Then $h$ has from one of the four diagonals of the cube a distance
\begin{equation}\label{eq:mas:d} d\leq b(r)=\frac r{2-3r},
\end{equation}
where $d$ is the sine of the angle between the two lines.
\end{theorem}
The proof is in Appendix \ref{app:numbers}. Now the quarks. The mixing matrix compares the left-handed vectors of the quarks $u,c,t$ with the ones of $d,s,b$, and the number $\sqrt{|V_{ub}|^2+|V_{cb}|^2}$ is the sine of the angle between the two heavy vectors. If both are near to the \emph{same} diagonal, the angle between them is at most the sum of the two distances. At the scale $M_Z$ the masses give $r_u=0.00369$ and $r_d=0.01967$, and we have
\begin{equation}\label{eq:mas:V}
\sqrt{|V_{ub}|^2+|V_{cb}|^2}\;\leq\;b(r_u)+b(r_d)=0.0120,\qquad\text{measured: }0.0421 .
\end{equation}
If they are near to two different diagonals we find $|V_{tb}|\leq0.345$, while the measured value is near to $1$. The comparison should be made at the scale of the crystal, but this does not help. In the equations at one loop the mixing and $r_d$ grow with the energy by the same factor, while $r_u$ decreases.

\emph{The doors alone are refuted}, at the first order in the Higgs field and if the three families have the same kinetic term and the ordinary weak current. The failure deserves a moment of respect, because it is a failure of a high class. The theory says that the mixing of the heavy family is small, that it is of the order of $m_s/m_b$, and that a cube is the reason. All this has the right flavour, and the number is wrong by a factor $3.5$. An uncertainty of the masses cannot repair it. We remark that no value of the coefficients was used, real or complex, and that the numbers $g_0,\dots,g_4$ were free. A theory with so much freedom could still be proved wrong with a ruler and a cube.

\section{The edges alone}\label{sec:mas:onlyedges}
Let us try the opposite. We keep the door opposite to the hole, which gives the same mass to everybody, and the six edges.

\begin{theorem}[a common mass and the edges]\label{thm:mas:edges}
Let $M=g\,1+[v]$ with $g\in\CC$ and $v\in\CC^3$. If the masses are $m_1\leq m_2\leq m_3$, then
\begin{equation}\label{eq:mas:third} m_3\leq3\,m_2 ,
\end{equation}
and the equality is reached by $M=1+2i\,[e]$ with $e$ a real unit vector, whose masses are $1,1,3$.
\end{theorem}
\begin{proof}
If we multiply $M$ by a phase we can suppose $g\geq0$. The matrix $[v]$ is antisymmetric, thus its singular values are $s,s,0$ for some $s\geq0$. The inequalities for the singular values of a sum give
\begin{equation}\label{eq:mas:weyl} m_3\leq g+s,\qquad m_2\geq s-g .
\end{equation}
We show that also $m_2\geq g$. Let $n$ be a real unit vector orthogonal to the imaginary part of $v$, and let $x=p+iq$ be a vector orthogonal to $n$, with $p,q$ real. Then $\bar x\cdot Mx=g|x|^2+v\cdot(x\times\bar x)=g|x|^2-2i\,v\cdot(p\times q)$. The vector $p\times q$ is parallel to $n$, and $v\cdot n$ is real, so that the last term is imaginary. Hence $|\bar x\cdot Mx|\geq g|x|^2$ and $|Mx|\geq g|x|$ for all the $x$ in a space of dimension two. This says that two masses are at least $g$. Finally, if $s\leq2g$ then $m_3\leq3g\leq3m_2$, and if $s\geq2g$ then $m_3\leq g+s\leq3(s-g)\leq3m_2$.
\end{proof}

In words, the edges are democratic. They cannot make one family heavy without making a second one at least one third as heavy. For the quarks $u,c,t$ the ratio $m_2/m_3$ is $0.004$, and \emph{the edges alone are refuted}, by a much larger margin than the doors.

\section{Doors and edges together}\label{sec:mas:both}
Two wrong theories can add up to a right one. The reader may be suspicious of this sentence, and he is right, but here it holds in a precise and limited sense. The doors make one family heavy, the edges turn it, and we have seven complex numbers for each type of quarks.

\emph{Calculation.} There are values of the coefficients on the doors and on the edges for which the two matrices \eqref{eq:mas:M} of the quarks have the six measured masses, and for which their left-handed vectors reproduce the measured mixing matrix with its phase, with the errors of a computer. We found them numerically in Appendix \ref{app:numbers}.

We must not celebrate. The two matrices contain $28$ real numbers, and the measured quantities are $10$. It would have been strange to fail. What we learn is only that the obstruction \eqref{eq:mas:V} belongs to the symmetric matrices, and that the edges remove it. \emph{The mixing is allowed, and it is not predicted.}

\subsection{When do the edges speak?}
There is something finer to say, because the coefficients on the edges are not simply six numbers. By the rule \eqref{eq:act:rule} we have $g_{ij}=f(\phi_i,\phi_j)$ with $f$ antisymmetric.

\begin{proposition}[differences of levels are silent]\label{prop:mas:silent}
If the coefficients on the edges are differences of levels, i.e., $g_{ij}=l_i-l_j$, the edges give no mass. In particular this happens
\begin{enumerate}[label=(\alph*)]
\item for $f=\phi_i-\phi_j$ and for $f=\phi_i^k-\phi_j^k$ with any $k$,
\item for every antisymmetric $f$, if $\phi$ takes at most two different values on the four kinds.
\end{enumerate}
The first polynomial that gives a mass is $\phi_i\phi_j(\phi_i-\phi_j)$, and with $P_k=\sum_i\phi_i^kt_i$ the matrix of the edges is $\frac14[P_2\times P_1]$.
\end{proposition}
\begin{proof}
We have $\sum_{i<j}(l_i-l_j)\,t_i\times t_j=\frac12\sum_{i,j}(l_i-l_j)\,t_i\times t_j=\sum_il_i\,t_i\times\sum_jt_j=0$ by \eqref{eq:mas:t}. This proves (a). For (b), let the two values be $\alpha,\beta$. Then $f(\phi_i,\phi_j)=l_i-l_j$, where $l=f(\alpha,\beta)$ on the kinds with the value $\alpha$ and $l=0$ on the others. The antisymmetric polynomials of degree at most three are combinations of $\phi_i^k-\phi_j^k$ with $k\leq3$ and of $\phi_i\phi_j(\phi_i-\phi_j)$, and the last one gives $\frac12\sum_{i,j}(\phi_i^2\phi_j-\phi_i\phi_j^2)\,t_i\times t_j=P_2\times P_1$.
\end{proof}

Thus the edges are a kind of witness that speaks only if it hears \emph{three different voices}. This brings us to the question that the theorem on equalities and zeros has left open, i.e., which values of $\phi$ a potential prefers.

\section{The vacua are polyhedra}\label{sec:mas:vacua}
The vacua of the field $\phi$ are the values with the minimal energy. If four values $(\phi_1,\dots,\phi_4)$ are a vacuum, all their permutations are vacua too, because the crystal does not distinguish the kinds. We can draw them. To each choice of the values we associate the point
\begin{equation}\label{eq:mas:X} X=\sum_{i=1}^4\phi_i\,t_i\in\RR^3 ,
\end{equation}
and a permutation of the kinds moves $X$ by a symmetry of the tetrahedron. \emph{The set of the vacua is a polyhedron.}\index{vacua!as polyhedra} The solid from which we started comes back as the set of the possible states of the vacuum.

\begin{center}\small
\begin{tabular}{@{}lcL{36mm}L{34mm}@{}}\toprule
values of $\phi$ & vacua & polyhedron & families\\\midrule
$a,a,a,a$ & $1$ & a point & three equal masses\\
$a,a,a,b$ & $4$ & tetrahedron & two equal masses\\
$a,a,b,b$ & $6$ & octahedron & $m_3\leq2m_2+m_1$, no mixing\\
$a,a,b,c$ & $12$ & truncated tetrahedron, or cuboctahedron & the edges can speak\\
$a,b,c,d$ & $24$ & truncated octahedron & no equality, no zero\\\bottomrule
\end{tabular}
\end{center}
Here the last two names denote the shape, because the lengths of the edges depend on the values. The statements of the last column will be proved in a moment.

Which row does nature choose? In the action the energy of a room with constant $\phi$ is
\begin{equation}\label{eq:mas:E} E(\phi)=\kappa\Bigl(\sum_i\phi_i-\zeta\Bigr)^2+\sum_iv(\phi_i),\qquad v\text{ of degree four}.
\end{equation}

\begin{theorem}[the simplest energy has at most two voices]\label{thm:mas:two}
In every minimum of \eqref{eq:mas:E} the field $\phi$ takes at most two different values. Moreover, if $v$ has two wells, there are values of $\zeta$ for which the minima are exactly the vertices of a slice of the hypercube, with $1,4,6,4$ or $1$ vertices.
\end{theorem}
\begin{proof}
In a stationary point all the numbers $v'(\phi_i)$ are equal to the same constant $c$. Hence the $\phi_i$ are roots of the polynomial $P=v'-c$ of degree three. Suppose that three different values $\alpha<\beta<\gamma$ appear. They are the three roots, and one of them is taken twice. Since the leading coefficient is positive, $v''=P'$ is positive in $\alpha,\gamma$ and negative in $\beta$, and by the identity of the partial fractions $\frac1{P'(\alpha)}+\frac1{P'(\beta)}+\frac1{P'(\gamma)}=0$. We move $\phi$ by a small vector $\delta$ with zero sum. The first term of \eqref{eq:mas:E} does not change, and the energy changes by $\frac12\sum_iv''(\phi_i)\delta_i^2$. If $\beta$ is taken twice, we take $\delta=(1,-1)$ on these two kinds and the energy decreases. If $\beta$ is taken once, let $\alpha$, for instance, be taken twice. We take $\delta_i=1/v''(\phi_i)$ on the other three kinds and on the kind with the value $\beta$ minus their sum $A$, which by the identity is $A=-\frac1{v''(\beta)}+\frac1{v''(\alpha)}>0$. The energy changes by
\[ \tfrac12\bigl(A+v''(\beta)A^2\bigr)=\frac A2\,\bigl(1+v''(\beta)A\bigr)=\frac A2\,\frac{v''(\beta)}{v''(\alpha)}<0 . \]
In both cases we were not in a minimum.

For the second part we write $v=\lambda\bigl((\phi-b)^2-p^2\bigr)^2+c_1\phi+c_0$, where $\lambda,p>0$ because $v$ has two wells. The linear term can be put inside the square, and with $y_i=(\phi_i-b)/p$ we have
\[ E=\kappa p^2\Bigl(\sum_iy_i-\zeta'\Bigr)^2+\lambda p^4\sum_i(y_i^2-1)^2+\text{const}, \]
where $\zeta'$ is a linear function of $\zeta$. If $\zeta'\in\{-4,-2,0,2,4\}$ the energy reaches the value of the constant, and it does so exactly where $y_i=\pm1$ and $\sum_iy_i=\zeta'$. These are the vertices of the hypercube $\{\pm1\}^4$ on a hyperplane orthogonal to its diagonal.
\end{proof}

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round,scale=.97]
\draw[gray!55,densely dotted,line width=.8pt] (0,1.15)--(5.4,1.75)--(10.8,1.15);
\foreach \x in {0,10.8}{\shade[ball color=bookgold] (\x,1.15) circle(.14);}
\begin{scope}[shift={(2.45,1.1)},scale=.62]
\coordinate (A) at (1.561,.834);\coordinate (B) at (.458,-1.36);\coordinate (C) at (-.458,-.437);\coordinate (D) at (-1.561,.763);\coordinate (T) at (0,1.5);
\fill[white] (T)--(A)--(B)--(D)--cycle;\fill[bookblue!10] (A)--(B)--(D)--cycle;
\draw[bookblue,line width=1pt] (A)--(B)--(D)--cycle;\draw[bookblue,densely dashed] (C)--(A) (C)--(B) (C)--(D);
\foreach \p in {A,B,C,D}{\shade[ball color=bookgold] (\p) circle(.17);}
\end{scope}
\begin{scope}[shift={(5.4,1.12)},scale=.95]
\coordinate (N) at (0,1.15);\coordinate (S) at (0,-1.15);\coordinate (E) at (1.12,.16);\coordinate (W) at (-1.12,-.16);\coordinate (F) at (.38,-.36);\coordinate (G) at (-.38,.36);
\fill[white] (N)--(E)--(S)--(W)--cycle;\fill[bookblue!10] (N)--(E)--(F)--cycle;\fill[bookblue!16] (N)--(F)--(W)--cycle;\fill[bookblue!22] (S)--(F)--(W)--cycle;\fill[bookblue!18] (S)--(F)--(E)--cycle;
\draw[bookblue,line width=1pt] (N)--(E)--(S)--(W)--cycle (N)--(F)--(S) (E)--(F)--(W);\draw[bookblue,densely dashed] (N)--(G)--(S) (E)--(G)--(W);
\foreach \p in {N,S,E,W,F,G}{\shade[ball color=bookgold] (\p) circle(.11);}
\end{scope}
\begin{scope}[shift={(8.35,1.2)},scale=.62,rotate=180]
\coordinate (A) at (1.561,.834);\coordinate (B) at (.458,-1.36);\coordinate (C) at (-.458,-.437);\coordinate (D) at (-1.561,.763);
\fill[white] (A)--(B)--(D)--cycle;\fill[bookblue!10] (A)--(B)--(D)--cycle;
\draw[bookblue,line width=1pt] (A)--(B)--(D)--cycle;\draw[bookblue,densely dashed] (C)--(A) (C)--(B) (C)--(D);
\foreach \p in {A,B,C,D}{\shade[ball color=bookgold] (\p) circle(.17);}
\end{scope}
\foreach \x/\n/\z in {0/1/-4,2.45/4/-2,5.4/6/0,8.35/4/2,10.8/1/4}{\node at (\x,-.45) {$\n$};\node[gray!60!black] at (\x,-.85) {$\zeta'=\z$};}
\end{tikzpicture}
\caption{The vacua of the simplest energy. They are the $16$ vertices of a hypercube, cut in slices orthogonal to a diagonal, i.e., a point, a tetrahedron, an octahedron, the opposite tetrahedron and a point. The parameter $\zeta'$ of the energy chooses the slice.}\label{fig:mas:slices}
\end{figure}

This is one of the small gifts of the theory. We wrote the simplest energy for four numbers on the corners of a tetrahedron, and among its vacua we find the tetrahedron and the octahedron again. Unfortunately it is a gift that we cannot keep.

\begin{corollary}[what two voices say]\label{cor:mas:two}
If $\phi$ takes two different values, for every choice of the functions in \eqref{eq:act:rule} the following holds. If the values are divided as $3+1$, two of the three masses are equal for each type of particle. If they are divided as $2+2$, then $m_3\leq2m_2+m_1$ for each type, and there is no mixing between families of different types, apart from exchanges of their order.
\end{corollary}
\begin{proof}
The edges are silent by Proposition \ref{prop:mas:silent}. The coefficient $g_i$ is a symmetric function of the values on the other three corners, and it depends only on the value of $\phi_i$. Since $\sum_it_it_i^T=4\cdot1$, for $3+1$ we have $M=x\,1+y\,t_1t_1^T$, with two equal masses. For $2+2$ we have $M=x\,1+y\,(t_1t_1^T+t_2t_2^T)$, and the eigenvectors of the last matrix are $(1,0,0)$, $(0,1,1)$ and $(0,1,-1)$, with eigenvalues $2,4,0$. These vectors do not depend on the type of particle. The three numbers $x$, $x+2y$, $x+4y$ are equally spaced in the complex plane, and the masses are their moduli. If the largest modulus is at an end, it is at most twice the one in the middle plus the one at the other end. If it is in the middle, it is at most the mean of the others.
\end{proof}

The number $2m_2+m_1$ is $0.21$ GeV for the leptons, where $m_3=1.78$ GeV. It is $0.19$ against $4.19$ for $d,s,b$, and $2.5$ against $173$ for $u,c,t$. The simplest energy is refuted three times, without any freedom to adjust, and there is a fourth refutation because the mixing exists.

\emph{A theory with few terms does speak, and what it says is false.} We must therefore change the last line of the action \eqref{eq:act:S}. It is not difficult. If $v$ is the polynomial of degree eight
\begin{equation}\label{eq:mas:eight} v(\phi)=\lambda\,(\phi-a_1)^2(\phi-a_2)^2(\phi-a_3)^2(\phi-a_4)^2,\qquad\zeta=a_1+a_2+a_3+a_4 ,
\end{equation}
the energy vanishes if the four kinds take the four values $a_i$, one each. For generic $a_i$ no other choice of four wells has the same sum, and the vacua are the $24$ vertices of a truncated octahedron\index{truncated octahedron}. All the theorems of Chapter \ref{ch:action} remain valid, since they do not depend on $v$. But the reader sees what we have done. We have written the four numbers in the potential to find them in the vacuum. It is a proof that nothing forbids it, and it is not an explanation.

\section{Walls in the sky}\label{sec:mas:walls}
When the symmetry is broken by a field, there is another price, and it is paid in the sky. If the universe was once so hot that $\phi$ had no preference, then, while it was cooling, distant regions chose different vacua without consulting each other. Between a region that has chosen one vertex of the polyhedron and a region that has chosen another one there is a surface where $\phi$ must pass through values of higher energy. It is a \emph{domain wall}\index{domain walls}, and its energy is proportional to its area. The light of the ancient universe is very smooth, and there is no place in it for heavy walls. A recent analysis gives, for a tension $\sigma$ of the walls,
\begin{equation}\label{eq:mas:cmb} \sigma^{1/3}<1.3\ \text{MeV} .
\end{equation}
In our crystal, without small numbers in the potential, we expect $\sigma^{1/3}$ of the order of the scale of the crystal. In the next chapter we shall meet the scale $10^{14.8}$ GeV, and with it the tension is too large by about $53$ powers of ten.

One may hope that the walls disappear by themselves. This happens if one vacuum has slightly less energy than the others, because then its regions grow. Here it cannot happen.

\begin{proposition}[no vacuum is preferred]\label{prop:mas:bias}
If the coefficients follow the rule \eqref{eq:act:rule}, the vacua that are exchanged by a motion of the crystal have exactly the same free energy, at every temperature, with all the quantum corrections.
\end{proposition}
\begin{proof}
On a finite crystal the free energy near a vacuum is the logarithm of an integral of $e^{-S}$ on the fields that are near to it. The motion that sends one vacuum to the other is a change of variables that preserves $S$ by Theorem \ref{thm:act:sym}, and also the measure. The two integrals are equal.
\end{proof}

Thus, without an extremely small number in the potential, the walls after inflation are excluded, and \emph{this is the most direct contact between the tetrahedron and the sky}. There are four ways out, and each of them has its price. The choice of the vacuum was made before the end of inflation, and what we see is a single region. Or the symmetry was never restored, even at high temperature. Or the potential of $\phi$ contains an extremely small number. Or the four values are not a field at all. They are four constants written in the crystal, one for each kind, and there is nothing to choose and there are no walls. By Theorem \ref{thm:act:sym} the light remains round also in this case, and the law keeps the $96$ rotations of the mirrors. It is the most economical way, and also the least satisfactory, since we would give up the idea that the law has the full symmetry of the solid.

\section{A balance}
For the chosen interval of $m$ the solid tells us that the families are three. It tells us also that they can mix, that a mass matrix has equal diagonal entries, and where each coefficient lives. It does not tell us the masses. We tried the doors, the edges and the simplest potential, and each of the three attempts was a sharp statement, and each was wrong. What survives is the general case, in which $52$ numbers describe $20$. \emph{We do not have a theory of the masses.} We have a stage on which a theory of the masses could be played, with a proof that some of the plots have already failed.

There is perhaps a lesson. The things on which the solid speaks are integers, as three families, sixteen particles, charges in sixths. The things on which it is silent are real numbers. We shall see in the next chapter that there is one real number on which it dares to speak.

\begin{status}
\emph{Proved.} A broken symmetry gives only equalities and zeros. The mass matrix of doors and edges at the first order in the Higgs field. The bound $r/(2-3r)$ for the doors alone and $m_3\leq3m_2$ for a common mass with the edges, both refuted by the quarks. Edges need three different values of $\phi$. The simplest energy has at most two values in its vacua, and this is refuted by all the charged particles. The vacua exchanged by the crystal have equal free energy.

\emph{Calculated.} There are coefficients on doors and edges that reproduce the masses and the mixing of the quarks.

\emph{Assumed.} First order in the Higgs field, a constant Higgs field, the usual kinetic terms for the three families, and the ordinary weak current.

\emph{Open.} The masses and the mixing themselves. The potential of the kinds. The domain walls, if the four values are a field and the symmetry was restored after inflation.
\end{status}

\section*{Notes and sources}\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
That a symmetry of the families which is not broken gives only an approximate description at best is studied by Reyimuaji and Romanino \cite{Reyimuaji2018}. The covariant polynomials of a group, and the point at which they fill all the matrices, are treated with a modern method by Grinstein, Lu, Merlo and Quilez \cite{Grinstein2024}. The factorisation of a symmetric complex matrix that we use in the appendix is explained by Haber \cite{Haber2021}. The masses at the scale $M_Z$ are the ones of Huang and Zhou \cite{Huang2021}, and the mixing matrix is taken from the Review of Particle Physics \cite{Takahashi2026,Navas2024}. Relations between $V_{cb}$ and the ratios of the masses have a long history, and two examples near to ours are in \cite{Babu1993,Babu2003}. Energies of the type \eqref{eq:mas:E}, with a competition among a few directions, are well known in the theory of the crystals with an electric polarisation, where the less symmetric phases are known to need energies of a higher degree \cite{Vanderbilt2001}. The problem of the domain walls was discovered by Zel'dovich, Kobzarev and Okun \cite{Zeldovich1975}. The walls that come from the permutations of four objects are studied in \cite{Jueid2024}, the case in which the symmetry is not restored in \cite{Dvali1995}, and walls that end on strings in \cite{Kibble1982}. The bound \eqref{eq:mas:cmb}, with $95\%$ confidence, is in \cite{Caloni2026}.
\chapter{The Strength of the Forces}\label{ch:strength}
\begin{chapterabstract}
Of all the real numbers of particle physics, there is one on which the solid has an opinion. If the three forces are measured with a single trace, their strengths are equal at the scale of the crystal, and the mixing angle of the weak force there is $3/8$. We carry this number down to our energies and we arrive at $0.208$ or $0.211$, while the experiments find $0.231$. We explain what is proved, what is assumed, and which part of the calculation is still missing.
\end{chapterabstract}

\section{Three strings}
When we pluck three strings of a guitar we hear three notes, and we can ask if there is a reason for the intervals between them. The strong force, the weak force and the force of the hypercharge have three strengths, and at the energy of the $Z$ boson, $M_Z=91.19$ GeV, they are roughly in the proportion of $7$ to $2$ to $1$. The Standard Model takes these numbers from the experiment. It adds, however, a remark of great importance, i.e., that \emph{the strings are not in tune with themselves}. The strength of a force depends on the energy at which we measure it, and it varies in a way that we can compute. An interval heard today may be the distant echo of a simpler one.

Our theory has something to say on the simple interval. The internal space $V=C\oplus W$ of the functions with zero sum on the six edges is a single space, which contains colour in $C$ and isospin in $W$, and the hypercharge distinguishes the two. In Chapter \ref{ch:action} we wrote the action of the forces with a single trace on $V$. A single trace is a single ruler for the three forces.

\section{One ruler}\label{sec:str:trace}
We write $g_3,g_2$ for the couplings of colour and isospin, and $g'$ for the hypercharge, normalised as in Chapter \ref{ch:forces}, so that $Y=-\frac13$ on $C$ and $Y=\frac12$ on $W$. It is the custom to use $g_1=\sqrt{5/3}\,g'$. The angle $\theta_W$ of the electroweak mixing\index{weak mixing angle} is defined by $\sin^2\theta_W=g'^2/(g_2^2+g'^2)$.

\begin{theorem}[three eighths]\label{thm:str:38}
If the action of the forces is $\frac1{2g^2}\Tr_V F^2$ with one trace on $V$, then
\begin{equation}\label{eq:str:38} g_3=g_2=g_1=g,\qquad \sin^2\theta_W=\frac38 .
\end{equation}
The same relations hold if the trace is taken on one whole family.
\end{theorem}
\begin{proof}
Let $F=F_3+F_2+Y F_Y$ be the decomposition in colour, isospin and hypercharge. In the trace the mixed terms vanish, because the generators of $\SU(3)$ and $\SU(2)$ have zero trace on $C$ and on $W$. With the usual generators, which satisfy $\Tr T_aT_b=\frac12\delta_{ab}$, the trace gives $\frac1{4g^2}$ in front of the square of each component of colour and isospin, i.e., $g_3=g_2=g$. For the hypercharge
\begin{equation}\label{eq:str:Y2} \Tr_VY^2=3\cdot\frac19+2\cdot\frac14=\frac56 ,
\end{equation}
which is $\frac53$ of $\frac12$. Hence $\frac1{g'^2}=\frac53\cdot\frac1{g^2}$, which is $g_1=g$, and
\[ \sin^2\theta_W=\frac{1/g_2^2}{1/g_2^2+1/g'^2}=\frac{1}{1+\frac53}=\frac38 . \]
For a whole family the traces of the squares are $2$ for a generator of colour, $2$ for one of isospin, and $\frac{10}3$ for the hypercharge. They are the previous ones multiplied by $4$.
\end{proof}

The number $\frac38$ is therefore arithmetic. It says that there are three pairs of opposite edges and two ways to separate them, that the sum of the charges on them is zero, and that the ruler is one. There is also a way to say it with the electric charge $T_3+Y$. The sum of the squares of $T_3$ on $V$ is $\frac12$, the sum of the squares of the electric charges is $\frac12+\frac56=\frac43$, and \emph{$\sin^2\theta_W$ is the ratio of the two sums}.

The hypothesis, on the other hand, is not arithmetic. The symmetry would allow a ruler for $C$ and another one for $W$. With two rulers, instead of two relations between the three strengths there is only one, and the unknown scale is always able to satisfy it, at one loop around $10^{13.7}$ GeV. In that case the theory says nothing. We prefer one trace because it is the simplest choice, and because it makes the theory vulnerable. A theory which can be wrong is in a better condition than a theory which cannot.

\begin{remark}[this is not a unified group]\label{rem:str:gut}
The relations \eqref{eq:str:38} are the famous ones of the theories where the three forces are parts of a larger group, as $\SU(5)$. Here there is no larger group. The forces of the crystal are $\GG$ at every scale, the roads give no other force carriers, and in particular there are no particles that change a quark into a lepton. The action \eqref{eq:act:S} conserves the number of quarks and the number of leptons separately, if both the walls are counted (Proposition~\ref{prop:mir:two}). Therefore the decay of the proton, which has embarrassed many of these theories, is not predicted by it. We have the relation without the group, because the relation needs only the ruler.
\end{remark}

\section{A family does not break the tie}\label{sec:str:blind}
At the scale of the crystal the strengths are equal only at the lowest order. The quantum fluctuations of the fields shift the three numbers $1/g_i^2$, in general in three different ways, and equality is lost already before we start the descent. It is a remarkable fact that the matter cannot do this damage.

\begin{theorem}[a family is blind]\label{thm:str:blind}
Let the Higgs field and the masses be zero, on a finite periodic crystal, and let $m$ and $N$ be the same for all the particles. In a given weak field of the forces, the determinant of the fermions of one family gives to $1/g_1^2$, $1/g_2^2$ and $1/g_3^2$ exactly the same contribution, whatever is the ratio between the size of the crystal and the wavelength.
\end{theorem}
\begin{proof}
For a unitary representation $\rho$ of $\GG$ let $D_\rho$ be the matrix in the second and third line of \eqref{eq:act:S}, and let $\bar\rho$ be the conjugate representation. We claim that
\begin{equation}\label{eq:str:det} \det D_\rho=\det D_{\bar\rho} ,
\end{equation}
independently of the sign $\epsilon$. We transpose the matrix $D_\rho$ and we use the matrix $\mathsf C$ with $\mathsf C\gamma_\mu^T\mathsf C^{-1}=-\gamma_\mu$, and hence $\mathsf C\gamma_5^T\mathsf C^{-1}=\gamma_5$. The transposition exchanges the two ends of each step. The step from $y$ to $x$ has the normal opposite to the one from $x$ to $y$, and the two signs compensate. The link $U_{yx}=U_{xy}^{-1}$ becomes $(U_{xy}^{-1})^T=\bar U_{xy}$. In the walls the terms with $P_+$ and $P_-$ are exchanged, i.e., the fifth direction is reversed, and if we count the layers from the other side we find the matrix that we had before, with $\bar U$ instead of $U$. The same change in the order of the layers, without transposing, shows that the determinant does not depend on $\epsilon$.

Now we take the sixteen particles, and for the four singlets $u,d,e,\nu$ we replace each representation with its conjugate. By \eqref{eq:str:det} the product of the determinants does not change. In Chapter \ref{ch:family} we saw that the result is the restriction to $\GG$ of the even forms on $\CC^5$, i.e., of a representation of $\SU(5)$. Hence the determinant is a function of the links that has a meaning also if they take values in $\SU(5)$, and there it is invariant under all the gauge transformations of $\SU(5)$. Its part of the second order, for fields of any given wavelength, is an invariant quadratic form on the Lie algebra of $\SU(5)$. This algebra is simple, the form is a multiple of the trace on $\CC^5$, and by Theorem \ref{thm:str:38} it gives the same shift to the three numbers.
\end{proof}

In words, \emph{one family is a complete chord}. It changes the pitch of the three strings together and it does not change the intervals. The same is true for the three families, for the heavy states of the crystal that accompany them, and also for the three mirror families on the second wall. Whether these exist or not, and whatever they weigh, if each family is complete and its members have the same mass, their direct contribution leaves the intervals as they are. For given forces the statement is exact on the finite crystal.

The tie is broken by the force carriers themselves. The eight gluons act on each other in one way, the three carriers of isospin in another way, and the carrier of the hypercharge does not act on itself at all. At the scale of the crystal they shift the inverse couplings by constants, and we write
\begin{equation}\label{eq:str:rho} \frac1{\alpha_i(\mu_0)}=\frac1{\alpha_0}+4\pi\varrho_i,\qquad\alpha_i=\frac{g_i^2}{4\pi},
\end{equation}
where $\mu_0$ is the scale of the crystal. The three numbers $\varrho_i$ depend on the geometry of the rooms and on the ratio $\beta_4/\beta_6$. \emph{They can be computed and we have not computed them.}\index{lattice constants} Everything that follows is the result without them, and the reader should keep this sentence in mind.

\section{The long descent}\label{sec:str:run}
Below the scale of the crystal the change of the strengths with the energy $\mu$ is the business of the light particles only. At one loop\index{running of the couplings}
\begin{equation}\label{eq:str:run} \mu\frac{d}{d\mu}\frac1{\alpha_i}=-\frac{b_i}{2\pi},\qquad(b_1,b_2,b_3)=\Bigl(\frac{41}{10},-\frac{19}6,-7\Bigr),
\end{equation}
for the particles of the Standard Model with one Higgs doublet. The inverse strengths are straight lines in the logarithm of the energy. We have three known numbers at $M_Z$, i.e., $\alpha_3=0.1180$, the electromagnetic strength $\alpha=1/127.95$ and the angle, and two unknowns, the scale $\mu_0$ and the common value $\alpha_0$. One number can thus be predicted. We take $\alpha$ and $\alpha_3$ from the experiment and we ask for the angle.

\begin{proposition}[the angle at one loop]\label{prop:str:one}
With equal strengths at $\mu_0$, and with \eqref{eq:str:run},
\begin{equation}\label{eq:str:closed} \sin^2\theta_W(M_Z)=\frac{23}{134}+\frac{109}{201}\,\frac{\alpha(M_Z)}{\alpha_3(M_Z)}=0.2076,\quad
\ln\frac{\mu_0}{M_Z}=\frac{6\pi}{67}\Bigl(\frac1\alpha-\frac8{3\alpha_3}\Bigr) .
\end{equation}
The scale is $\mu_0=10^{14.8}$ GeV and the common strength is $\alpha_0=1/41.5$.
\end{proposition}
\begin{proof}
Let $t=\frac1{2\pi}\ln\frac{\mu_0}{M_Z}$, so that $1/\alpha_i(M_Z)=1/\alpha_0+b_it$. Since $\frac1\alpha=\frac53\frac1{\alpha_1}+\frac1{\alpha_2}$ and $\sin^2\theta_W=\alpha/\alpha_2$, we have
\[ \frac1\alpha-\frac83\frac1{\alpha_3}=\Bigl(\frac53b_1+b_2-\frac83b_3\Bigr)t=\frac{67}3\,t,\qquad \frac{\sin^2\theta_W}\alpha=\frac1{\alpha_3}+(b_2-b_3)\,t=\frac1{\alpha_3}+\frac{23}6\,t . \]
We eliminate $t$. The coefficient of $\alpha/\alpha_3$ is $1-\frac{23}6\cdot\frac3{67}\cdot\frac83=\frac{109}{201}$.
\end{proof}

It is rare to meet a formula with such small integers. The $\frac{23}{134}$ is what remains if the strong force is infinitely strong, and the rest is the correction due to its true strength. The number of the families does not appear, as Theorem \ref{thm:str:blind} promised.

\emph{Calculation.} With the equations at two loops, that include the influence of the forces on each other and of the heavy top quark, and that we integrated with a program (Appendix \ref{app:numbers}), the angle becomes
\begin{equation}\label{eq:str:two} \sin^2\theta_W(M_Z)=0.2107,\qquad\mu_0=10^{14.6}\ \text{GeV} .
\end{equation}
The uncertainty of $\alpha_3$ moves this number by $0.0003$. The experiments give
\begin{equation}\label{eq:str:exp} \sin^2\theta_W(M_Z)=0.23122\pm0.00006 .
\end{equation}

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,x=.61cm,y=.082cm,line cap=round]
\foreach \x in {2,4,...,18}{\draw[gray!25] (\x,0)--(\x,62);\node[below] at (\x,-.8) {$10^{\x}$};}
\foreach \y in {0,10,...,60}{\draw[gray!25] (1.96,\y)--(18,\y);\node[left] at (1.8,\y) {$\y$};}
\draw[thick] (1.96,0)--(18,0) (1.96,0)--(1.96,62);
\draw[kA,line width=1.5pt] (1.96,59.02)--(18,34.92);\draw[kB,line width=1.5pt] (1.96,29.58)--(18,48.20);\draw[kC,line width=1.5pt] (1.96,8.47)--(18,49.62);
\foreach \x/\y in {13.01/42.41,14.39/40.35,16.99/47.03}{\draw[line width=.9pt,fill=white] (\x,\y) circle(.1cm);}
\node[kA,anchor=south west] at (6.4,53.6) {hypercharge $1/\alpha_1$};\node[kB,anchor=south] at (6.1,35.8) {isospin $1/\alpha_2$};\node[kC,anchor=north west] at (7.2,20.5) {colour $1/\alpha_3$};
\draw[bookgold!85!black,densely dashed,line width=1pt] (14.83,0)--(14.83,41.5);\shade[ball color=bookgold] (14.83,41.5) circle(.11cm);
\node[bookgold!65!black,anchor=west,align=left] at (15,9) {the crystal\\of \eqref{eq:str:closed}};
\node at (10,-11) {energy $\mu$ in GeV};
\end{tikzpicture}
\caption{The three inverse strengths, from the measured values at $M_Z$ upwards, with the particles that we know and at one loop. If one trace were the whole truth and the constants $\varrho_i$ were zero, the three lines would meet in one point. They meet two by two (circles), at $10^{13.0}$, $10^{14.4}$ and $10^{17.0}$ GeV. The golden point is where they should meet according to $\alpha$ and $\alpha_3$.}\label{fig:str:lines}
\end{figure}

\section{The verdict}\label{sec:str:verdict}
The echo of $\frac38$ arrives at $0.21$, and we hear $0.23$. The number has done most of the road, since it had to go from $0.375$ to $0.231$, but it went a little too far. But the experimental error is three hundred times smaller than the distance. There is no way to present this as an agreement. If we use $\alpha$ and the measured angle to predict the strong force, the result is $\alpha_3=0.071$ instead of $0.118$, and the disagreement looks even worse. It is the same disagreement seen from another window.

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,line cap=round]
\draw[thick] (0,0)--(11,0);
\foreach \v in {.20,.25,.30,.35}{\pgfmathsetmacro\x{(\v-.19)*56}\draw (\x,.1)--(\x,-.1);\node[below] at (\x,-.12) {$\v$};}
\pgfmathsetmacro\a{(.375-.19)*56}\pgfmathsetmacro\b{(.2076-.19)*56}\pgfmathsetmacro\c{(.2107-.19)*56}\pgfmathsetmacro\d{(.23122-.19)*56}
\draw[-{Stealth},bookblue,line width=1.3pt] (\a,.35) .. controls (\a-1.5,1.75) and (\c+2.6,1.75) .. (\c+.03,.25);
\node[bookblue] at (6.6,1.72) {the descent from the crystal to $M_Z$};
\shade[ball color=bookblue] (\a,0) circle(.13);\node[above right] at (\a-.12,.28) {$\frac38$};
\draw[fill=white,thick] (\b,0) circle(.1);\shade[ball color=bookblue] (\c,0) circle(.12);
\draw[kA,line width=1.6pt] (\d,-.32)--(\d,.32);
\node[align=center] at (\b-.2,-1.0) {one loop\\$0.2076$};\draw[gray] (\b,-.14)--(\b-.15,-.62);
\node[align=center] at (\c+.55,-1.0+1.75) {};
\node[align=center] at (\c+.72,-1.55) {two loops $0.2107$};\draw[gray] (\c,-.14)--(\c+.3,-1.34);
\node[kA,align=center] at (\d+1.05,-1.0) {measured\\$0.2312$};\draw[kA] (\d,-.32)--(\d+.6,-.65);
\end{tikzpicture}
\caption{The travel of the angle $\sin^2\theta_W$. It starts from $\frac38$ at the scale of the crystal and it arrives near to the measured value, but not on it.}\label{fig:str:ruler}
\end{figure}

There are three possible readings, and we must say what each of them costs.

\emph{The constants of the rooms.} In the equations at one loop only one combination of the three $\varrho_i$ matters, and it moves the angle by
\begin{equation}\label{eq:str:k} \delta\sin^2\theta_W=-\frac{4\pi\alpha}{13.4}\Bigl(\frac{23}6\,\varrho_1-\frac{111}{10}\,\varrho_2+\frac{109}{15}\,\varrho_3\Bigr) .
\end{equation}
If the three $\varrho_i$ are equal nothing happens, since $\frac{23}6-\frac{111}{10}+\frac{109}{15}=0$. To repair the result, the combination in the parenthesis must be equal to $-3.2$ at one loop, or $-2.8$ if we start from two loops. To have an idea of the size, it is as if the inverse strength of isospin alone were shifted at the scale of the crystal by $9$ or $8$ per cent. This is not a small correction, and it is not an absurd one. Until the constants are known for the rooms we cannot say that the theory agrees with the experiment, and we cannot say that it is refuted. What we can say is that \emph{its simplest form does not agree}.

\emph{Other particles.} The descent used only the particles that we know. If between $M_Z$ and $\mu_0$ there are others, which do not form complete families, the slopes change. A well-known example is the one of the supersymmetric partners, for which $b=(\frac{33}5,1,-3)$, and the formula becomes $\frac15+\frac7{15}\frac\alpha{\alpha_3}=0.231$. It is a beautiful number, and it has made many people hope. But nobody has seen the partners, and nothing in our crystal asks for them. We shall not borrow a success from another theory.

\emph{Two rulers.} The third reading is that the trace is not one. As we said, then the relation disappears, and with it the disagreement and the prediction.

We chose to put this number in the book because it is the only point where the solid speaks about a real quantity, and because it speaks clearly and it is answered. A reader who came here looking for a triumph will be disappointed. A reader who likes to know where a building is weak, before entering it, has found the exact place.

\section{How big is a room}\label{sec:str:size}
From the descent we have a scale. If $\mu_0$ is the inverse of the size $a$ of the crystal, up to a factor of order one, we find $a\approx3\cdot10^{-31}$ metres. A room of the crystal is smaller than a proton in the same proportion in which the proton is smaller than a room of our house. To see its doors we should have accelerators some tens of billions of times more powerful than ours.

We also know the strength at that scale. From $\alpha_0=1/41.5$ we find $g^2=4\pi\alpha_0=0.30$, and by \eqref{eq:act:g}
\begin{equation}\label{eq:str:beta} \frac3{\beta_4}+\frac4{\beta_6}\approx0.30 ,
\end{equation}
at the lowest order. If the two types of loops have the same weight, it is $\beta\approx23$. The links are then near to the identity, and the forces at the scale of the rooms are gentle. This is good for our approximations. It is also the reason why the world is large.

\subsection{Why the proton is light}
The size of a room and the size of a proton differ by more than fifteen powers of ten, and one may wonder which small number has been put in the theory to obtain such a ratio. None. Going down with the energy, the inverse strength of colour decreases along its line, and at some point it vanishes. There the force becomes strong and the quarks are bound. By \eqref{eq:str:run} this happens at the scale
\begin{equation}\label{eq:str:lambda} \Lambda_3=\mu_0\,e^{-2\pi/(7\alpha_0)}\approx10^{14.8}\ \text{GeV}\cdot e^{-37}\approx0.05\ \text{GeV}
\end{equation}
at one loop and with six light quarks. It is a rough estimate, and the real scale of the strong force is a few tenths of GeV. But the mechanism is right, and it is one of the most beautiful ideas of the last century. \emph{A number like $1/41$, put in an exponent, makes a proton.} The crystal does not need to know anything about protons. It is sufficient that its forces are a little weak.

The mass of the Higgs boson does not enjoy this protection. Here nothing prevents the scale of the crystal from appearing in $\mu^2$, and we have to choose the number in the action \eqref{eq:act:S} with an extreme care, exactly as in the Standard Model on any lattice. The solid does not help, and we say it once and clearly.

The natural scale of gravity is $1.2\cdot10^{19}$ GeV. There are four powers of ten between it and $\mu_0$, and they too are unexplained.

\section{What would settle the question}
The next step is clear, and it does not need a new idea. One has to take the action \eqref{eq:act:S}, with its two types of loops, and to compute with paper, patience and a computer the three numbers $\varrho_i$ at one loop, as functions of $\beta_4/\beta_6$. By Theorem \ref{thm:str:blind} the fermions can be left out, apart from the small effect of the masses, and the calculation concerns the force carriers alone. By \eqref{eq:str:k} what matters is only one combination.

If for every value of $\beta_4/\beta_6$ the combination has the wrong sign, or is too small, the hypothesis of the single trace is dead, with no possible appeal. If it can have the right value for some ratio, then a number has been fitted, and the relation is respected but has lost its power to convince. There would be a true success only if the right value came out for a ratio that we have reasons to choose before. We recall this possibility without counting on it.

\begin{status}
\emph{Proved.} With one trace the three strengths are equal at the lowest order and $\sin^2\theta_W=\frac38$. The determinant of a complete family of equal masses, light or heavy, does not change the relation at the second order in the forces, on every finite periodic crystal. Beyond one loop the families enter through the forces, and the relation notices them. The formula \eqref{eq:str:closed} for the descent at one loop.

\emph{Calculated.} The descent at two loops. The results are $0.2076$ and $0.2107$, without the constants of the lattice, against the measured $0.2312$.

\emph{Assumed.} One trace for the three forces. Only the known particles between $M_Z$ and the scale of the crystal, and the validity of the Standard Model as a theory of the long waves.

\emph{Open.} The constants $\varrho_i$ of the rooms. Without them we cannot decide if the theory agrees with the measured angle. The scale of the crystal comes from the same calculation, and it shares its uncertainty. The small mass of the Higgs boson.
\end{status}

\section*{Notes and sources}\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The relation $\sin^2\theta_W=\frac38$ was found by Georgi and Glashow \cite{Georgi1974} in the theory with the group $\SU(5)$, and the descent to low energies by Georgi, Quinn and Weinberg \cite{Georgi1974b}. That the relation needs only a trace on a complete family, and not a unified group, was observed in other contexts. We recall the model of Terazawa, Chikashige and Akama \cite{Terazawa1977} and the spectral action of Chamseddine and Connes \cite{Chamseddine1997}. The more general possibilities, in which the traces have different weights, are discussed for the theories of strings by Ib\'a\~nez \cite{Ibanez1993}. That the three lines do not meet with the known particles, and that they meet with the supersymmetric ones, was made evident by the precise measurements at LEP \cite{Amaldi1991}. The constants that connect the strength on a lattice with the one of the continuum are computed for the hypercubic lattice by L\"uscher and Weisz \cite{Luscher1995}, where one can see the type of work that is needed. The measured values are from the Review of Particle Physics \cite{Takahashi2026,Patrignani2016}.
\chapter{Ten Lengths, Ten Numbers}\label{ch:lengths}
\begin{chapterabstract}
Until now the rooms of the crystal were rigid. Here their edges become rods whose lengths can change. A room has ten of them, exactly as many as the numbers of a metric in four dimensions. We explain how curvature can be read as a missing angle, and we let the lengths follow the law of Regge. In the flat crystal every displacement of the corners and of the holes costs nothing, and for this reason the law at long distances is the linear theory of Einstein. Two waves too many appear, in which the three pairs of opposite edges of the tetrahedron become different, and one more term removes them.
\end{chapterabstract}

\section{A tent}\label{sec:len:tent}
A tent is made of rods. If somebody gives us the list of the rods, with the length of each of them and with the names of the joints that it connects, we can build the tent, and nobody has to tell us where the joints are. The place of the tent in the field, and the direction of its entrance, are not on the list because they do not belong to the tent. A list of lengths contains the shape and nothing else.

In the previous chapters the crystal was a stage. The fields of matter jumped from room to room, the forces lived on the doors, and the rooms were all equal and perfectly rigid. But we have learned from Einstein that space is not a stage. It bends, its shape carries energy, and a change of its shape travels as a wave. If the crystal has to be the world, and not only the theatre in which the world is performed, it must be possible to change its shape.

What is, then, the shape of a crystal? The answer of the tent is that it is the list of the lengths of its edges. We shall take this answer literally. We remove the coordinates, we keep the rods, and we ask which law they can follow. The surprise of this chapter is how little freedom remains.

\section{The metric of a room}\label{sec:len:metric}
We recall that a room\index{room!lengths} is a simplex with five vertices, a hole $c$ and four corners, one for each kind. In units of the crystal size $a$ the corners are $c+s_1,\dots,c+s_4$, where the vectors $s_i$ are orthonormal. Hence four rods, which go from the hole to the corners, have length $1$, and six rods, which connect the corners, have length $\sqrt2$. In total they are ten (Fig.~\ref{fig:len:room}).

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.12]
\coordinate (A) at (0,1.281);\coordinate (B) at (1.146,-.601);\coordinate (C) at (-.094,-.028);\coordinate (D) at (-1.052,-.652);\coordinate (H) at (2.7,1.1);
\foreach \x/\y in {A/B,A/C,A/D,B/C,B/D,C/D}{\draw[line width=1.5pt,gray!60!black] (\x)--(\y);}
\foreach \x in {A,B,C,D}{\draw[line width=.9pt,bookblue,dashed] (\x)--(H);}
\shade[ball color=kA] (A) circle(.1);\shade[ball color=kB] (B) circle(.1);\shade[ball color=kC] (C) circle(.1);\shade[ball color=kD] (D) circle(.1);
\shade[ball color=bookgold!60!white] (H) circle(.13);\node[font=\small,above] at (2.75,1.2) {hole};
\node[font=\small] at (.7,-1.35) {six rods and four rods};
\begin{scope}[xshift=5.7cm]
\coordinate (A) at (0,1.281);\coordinate (B) at (1.146,-.601);\coordinate (C) at (-.094,-.028);\coordinate (D) at (-1.052,-.652);
\draw[line width=2pt,bookblue] (A)--(B) (C)--(D);
\draw[line width=2pt,bookgold] (A)--(C) (B)--(D);
\draw[line width=2pt,gray!65] (A)--(D) (B)--(C);
\shade[ball color=kA] (A) circle(.1);\shade[ball color=kB] (B) circle(.1);\shade[ball color=kC] (C) circle(.1);\shade[ball color=kD] (D) circle(.1);
\node[font=\small] at (0,-1.35) {three pairs of opposite edges};
\end{scope}
\end{tikzpicture}
\caption{On the left a room with its ten rods. The four corners have the colours of the four kinds, and the hole is above the tetrahedron, in the fourth dimension. On the right the three pairs of opposite edges, that return in Sec.~\ref{sec:len:pairs}.}\label{fig:len:room}
\end{figure}

Ten is a number with a meaning. In a space with four dimensions the metric is a symmetric matrix $g$ with four rows, and it has $\frac{4\cdot5}2=10$ entries. This is not an accident. In dimension $n$ a simplex has $n+1$ vertices and $\frac{n(n+1)}2$ edges, as many as the entries of a metric. The simplex is the body that is made to measure space.

\begin{lemma}\label{lem:len:ten}
The squares of the ten lengths of a non-degenerate room determine the constant metric inside it, and the relation is linear.
\end{lemma}
\begin{proof}
Let $x_1,\dots,x_4$ be the edges that start from one vertex. They are a basis of the space, and
\begin{equation}\label{eq:len:polar} 2g(x_i,x_j)=g(x_i,x_i)+g(x_j,x_j)-g(x_i-x_j,x_i-x_j) , \end{equation}
where on the right there are only squares of lengths of edges.
\end{proof}

In words, a metric is the same thing as ten rods. In the other direction ten lengths are the lengths of a room only if they satisfy some inequalities, as three numbers are the sides of a triangle only if none of them exceeds the sum of the other two. We suppose always that the inequalities hold, i.e., that the room can be built.

The rooms are glued along their doors, and two rooms with a common door agree on its shape, because the door has the same rods from both sides. Thus a choice of the lengths of all the rods gives a space that is flat inside each room, without gaps between the rooms, and that may be curved as a whole. No name of a point has been used. When Regge described this construction he called his work ``General relativity without coordinates''.

How many rods do we have? From each corner start $24$ rods to the holes, one for each motion $n$ in $\TT$, and there are $24$ corners at distance $\sqrt2$. Each rod of the second type belongs to two corners, hence for each corner of the crystal we count
\begin{equation}\label{eq:len:36} 24+12=36 \end{equation}
rods, together with $3$ holes and $48$ rooms. The gravitational field of our crystal has $36$ numbers for each corner. A metric would have only $10$, and a part of our work is to understand what the others do.

\section{Curvature is a missing angle}\label{sec:len:curv}
Take six equal triangles of paper and put them on a table around a point. They fill the turn exactly, because six times $60$ degrees is $360$. Now remove one of them and close the gap (Fig.~\ref{fig:len:cone}). The paper leaves the table and becomes a cone. Each triangle is as flat as before, and also along the edges nothing has happened, since two triangles with a common side can always be opened on a plane. All the curvature is in one point, and it is measured by one number, the angle that is missing, here $60$ degrees. With seven triangles there is too much paper, the angle is negative, and the surface looks like a saddle.\index{curvature!missing angle}

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=.98]
\foreach \k in {0,...,5}{\pgfmathsetmacro\sh{12+14*mod(\k,2)}\filldraw[fill=bookblue!\sh,draw=gray!60!black,line width=.6pt] (0,0)--({30+60*\k}:1.25)--({90+60*\k}:1.25)--cycle;}
\fill[bookgold] (0,0) circle(.09);
\begin{scope}[xshift=3.9cm]
\foreach \k in {0,...,4}{\pgfmathsetmacro\sh{12+14*mod(\k,2)}\filldraw[fill=bookblue!\sh,draw=gray!60!black,line width=.6pt] (0,0)--({120+60*\k}:1.25)--({180+60*\k}:1.25)--cycle;}
\fill[bookgold] (0,0) circle(.09);\draw[kA,line width=1.1pt,<->] (62:.85) arc(62:118:.85);\node[kA] at (0,1.12) {$\varepsilon$};
\end{scope}
\begin{scope}[xshift=7.9cm,yshift=-.35cm]
\coordinate (P) at (0,1.25);
\coordinate (E1) at (1.02,.0);\coordinate (E2) at (.42,.42);\coordinate (E3) at (-.72,.38);\coordinate (E4) at (-.95,-.22);\coordinate (E5) at (.28,-.5);
\filldraw[fill=bookblue!8,draw=gray!60!black,dashed,line width=.5pt] (P)--(E2)--(E3)--cycle;
\filldraw[fill=bookblue!14,draw=gray!60!black,line width=.6pt] (P)--(E3)--(E4)--cycle;
\filldraw[fill=bookblue!26,draw=gray!60!black,line width=.6pt] (P)--(E4)--(E5)--cycle;
\filldraw[fill=bookblue!12,draw=gray!60!black,line width=.6pt] (P)--(E5)--(E1)--cycle;
\fill[bookgold] (P) circle(.09);
\end{scope}
\node[font=\small] at (0,-1.62) {six triangles, flat};\node[font=\small] at (3.9,-1.62) {five, and an angle};\node[font=\small] at (7.9,-1.62) {the gap is closed};
\end{tikzpicture}
\caption{Curvature in dimension two. The triangles are flat and the curvature is all in the golden point. In dimension four the golden point is a triangle, and around it there are rooms.}\label{fig:len:cone}
\end{figure}

A small being that lives in the paper does not see the cone from outside, but it can discover the missing angle. It walks around the point carrying an arrow, always parallel to itself on each triangle, and when it comes back the arrow is turned by $\varepsilon$. This is what a physicist means by curvature.

In dimension three the pieces are tetrahedra. Around a vertex there is a lot of space, and what the pieces can fill or not fill is the turn around an \emph{edge}. In dimension four the pieces are rooms, and they turn around a \emph{triangle}, because the directions orthogonal to a triangle are a plane, and only in a plane there is an angle to close. If $\theta$ is the angle of a room at the triangle $t$, i.e., the angle between its two doors that contain $t$, the missing angle is
\begin{equation}\label{eq:len:eps} \varepsilon_t=2\pi-\sum_{\text{rooms around }t}\theta . \end{equation}
In our crystal there are two types of triangles. A triangle with a hole and two corners has four rooms around it, each with an angle of $90$ degrees. A triangle with three corners has six rooms around it, each with an angle of $60$ degrees. Four squares and six triangles of a floor would close in the same way. These are the shortest closed walks through the doors that we met in Chapter~\ref{ch:rooms}. In Chapter~\ref{ch:action} they carried the forces, and now they carry the curvature.

Which law should the missing angles follow? In the theory of Einstein the action is the total curvature of the space, $\int\!\sqrt g\,R$. The total curvature of a space made of rooms must be a sum over the triangles, and each missing angle must count for the size of the place where it lives, i.e., for the area $A_t$ of its triangle. This is the law of Regge,\index{Regge!law of}
\begin{equation}\label{eq:len:regge} S_{\mathrm R}=-\frac1{8\pi G_N}\sum_tA_t\,\varepsilon_t , \end{equation}
where $G_N$ is Newton's constant\index{Newton's constant} and the sum replaces $\frac12\int\!\sqrt g\,R$. It says how much the crystal fails to close.

If we change the lengths, both the areas and the angles change. There is an identity, due to Schl\"afli\index{Schl\"afli identity}, which makes the calculus simple. In each room the changes of the angles satisfy
\begin{equation}\label{eq:len:schl} \sum_{t}A_t\,d\theta_t=0 . \end{equation}
Therefore the changes of the angles do not contribute to the change of the action, and
\begin{equation}\label{eq:len:first} d\Bigl(\sum_tA_t\varepsilon_t\Bigr)=\sum_t\varepsilon_t\,dA_t . \end{equation}
If the crystal is flat all the $\varepsilon_t$ are zero, and hence the flat crystal is a solution. For small changes around it what counts is the second variation, which is
\begin{equation}\label{eq:len:second} d^2\Bigl(\sum_tA_t\varepsilon_t\Bigr)=\sum_tdA_t\,d\varepsilon_t . \end{equation}
This short formula is the whole linear theory. In the rest of the chapter we read it.

\section{The last principle}\label{sec:len:principle}
We can now state the last principle of the book.\index{principle!eighth}

\begin{principle}{8}{The lengths are alive}
The lengths of the rods of the rooms are not given. They are a field, and they can take all the values with which the rooms can be built. Their law is the one of Regge, i.e., the sum of the areas of the triangles multiplied by their missing angles, together with the same expression on the small sphere around each hole,
\begin{equation}\label{eq:len:action} S_g=-\frac1{8\pi G_N}\Bigl(\sum_tA_t\,\varepsilon_t+\lambda_g\,a^2\sum_{\text{holes }c}C_c\Bigr),\qquad0<\lambda_g<1 . \end{equation}
The constants $G_N$ and $\lambda_g$ are free.
\end{principle}

The function $C_c$ is defined in \eqref{eq:len:C}. The first half of the principle is very natural. The second one has two parts of different quality. The law of Regge is the simplest expression that we can write with rods and missing angles, but it is chosen because we know the theory of Einstein and we want to find it again. The term with $\lambda_g$ is added by hand, for a reason that we explain in Sec.~\ref{sec:len:pairs}, and we have no principle that asks for it. We prefer to say this in the same page where the principle is stated.

\section{Moving the corners costs nothing}\label{sec:len:zero}
Let us take the flat crystal and move its vertices, the corners and the holes, each one by a small vector $\xi$ of its own. All the lengths change. If $d$ is the vector of the rod from the vertex $x$ to the vertex $x+d$, the square of its length changes by
\begin{equation}\label{eq:len:disp} \delta(\ell^2)=2\,d\cdot\bigl(\xi_{x+d}-\xi_x\bigr) \end{equation}
at first order. The list of the rods is now a different one, and it seems to describe a complicated deformation. But nothing has happened. We have only chosen other points in the same flat space.

\begin{theorem}[the exact symmetry]\label{thm:len:zero}
Consider the small changes of the lengths around the flat crystal. The changes \eqref{eq:len:disp} produced by any displacement of the vertices belong to the kernel of the second variation \eqref{eq:len:second}, at every wavelength.
\end{theorem}
\begin{proof}
If we move the vertices in the flat space, the rooms still fill it, and hence $d\varepsilon_t=0$ for all the triangles. The form \eqref{eq:len:second} is symmetric in the two variations, and it is zero when one of them has $d\varepsilon=0$.
\end{proof}

The proof is one line, and the theorem is important. In the theory of Einstein there is a symmetry that everybody finds difficult at the beginning, i.e., the freedom to change the coordinates. If $h$ is a small change of the metric, then
\begin{equation}\label{eq:len:gauge} h_{ij}\longmapsto h_{ij}+\partial_i\xi_j+\partial_j\xi_i \end{equation}
describes the same physics, for every field of vectors $\xi$. One usually says that the coordinates are only names. Here there are no names, and the symmetry has become something that we can touch. \emph{It is the freedom to move the corners and the holes of a flat crystal.}\index{gauge symmetry!of gravity} It holds also for a displacement that changes completely from one corner to the next, hence it does not need long distances. In a rigid crystal nothing similar could be true, because there the places are fixed.

For a wave with a given wave vector $p$ there are four vertices for each corner of the crystal, the corner itself and three holes, and each of them can move in four directions. For a generic $p$ these are $16$ changes that cost nothing among the $36$ lengths. There remain $20$, and we have to see what they cost.

\section{What the other changes cost}\label{sec:len:cost}
The rooms are all equal, hence it is sufficient to know the cost of the changes of one room and then to sum. Let $y_i$ be the change of the square of the rod from the hole to the corner $i$, and $z_{ij}$ the one of the rod between the corners $i$ and $j$. For the law \eqref{eq:len:action} the cost of one room, i.e., its part of $8\pi G_N\,d^2S_g$ with $a=1$, is
\begin{equation}\label{eq:len:room}
\begin{aligned} q(y,z)=&-\frac{1-\lambda_g}2\sum_{i<j}y_iy_j+\frac{1-\lambda_g}4\sum_{l}y_l\sum_{e\not\ni l}z_e\\&+\frac1{48}\sum_ez_e^2-\frac1{24}\sum_{e,e'\text{ adjacent}}z_ez_{e'}-\frac{1-2\lambda_g}8\sum_{e,e'\text{ opposite}}z_ez_{e'} , \end{aligned}
\end{equation}
where $e,e'$ are edges of the tetrahedron, and each pair is counted once. The calculation is in Appendix~\ref{app:regge}. We see that the formula knows only what a tetrahedron knows, i.e., which edges touch each other, which are opposite and which contain a given corner.

We begin with the changes that are the same everywhere, i.e., $p=0$. They are $36$ numbers, and the cost can be calculated completely by hand.

\begin{theorem}[constant changes]\label{thm:len:spectrum}
For the changes of the lengths that are the same around each corner, the form \eqref{eq:len:room} summed on the $48$ rooms has the eigenvalues of Table \ref{tab:len:spectrum}. In particular for $0<\lambda_g<1$ its kernel has dimension $22$, and it consists of the $10$ constant metrics and of the $12$ displacements of the three holes with respect to the corners.
\end{theorem}

\begin{table}[ht]\centering\small
\begin{tabular}{@{}clL{.52\textwidth}@{}}\toprule
number & cost & what changes\\\midrule
$12$ & $0$ & the three holes move with respect to the corners\\
$10$ & $0$ & a constant metric\\
$9$ & $3(1-\lambda_g)$ & rods of the two types do not agree on a metric without trace\\
$1$ & $-9(1-\lambda_g)$ & rods of the two types do not agree on the total size\\
$2$ & $-6(1-\lambda_g)$ & the three classes of holes have rods of different size\\
$2$ & $3\lambda_g$ & the three pairs of opposite edges have different size\\\bottomrule
\end{tabular}
\caption{The cost of the constant changes of the $36$ lengths. For $\lambda_g=0$ the last two cost nothing.}\label{tab:len:spectrum}
\end{table}

The proof is in Appendix~\ref{app:regge}, and it uses only the symmetry of the crystal and some counting. Let us go through the table. The first two lines are what must cost nothing, because a crystal with a constant metric is still flat. The other lines are the $14$ ways in which the rods can be in disagreement, and they have a cost of order one in the units of the crystal. At long distances the rods will therefore agree, and what remains is a metric. There are two warnings, i.e., the negative numbers, which we discuss in Sec.~\ref{sec:len:sign}, and the last line.

\section{Lengths, areas, volumes}\label{sec:len:volumes}
Before we look at the slow waves we ask a question that has nothing to do with rods. Suppose that somebody gives us a field $h$ with two symmetric indices, a law that is quadratic in $h$ and contains two derivatives, and the symmetry \eqref{eq:len:gauge}. How many laws of this type are there?

For a wave with wave vector $p$ the law is a quadratic form $K(p;h,h)$, whose coefficients have degree two in $p$, and the symmetry is
\begin{equation}\label{eq:len:inv} K(p;h+p\odot\xi,h+p\odot\xi)=K(p;h,h),\qquad p\odot\xi=p\otimes\xi+\xi\otimes p . \end{equation}
The symmetric tensors are sums of squares $q\otimes q$, hence $K$ is known if we know the function $F(p,q,r)=K(p;q\otimes q,r\otimes r)$ of three vectors.

\begin{theorem}[gravity measures volumes]\label{thm:len:vol}
The form $K$ has the symmetry \eqref{eq:len:inv} if and only if $F(p,q,r)$ is a quadratic form in the volume $p\wedge q\wedge r$.
\end{theorem}
\begin{proof}
The symmetry says that $K(p;p\odot\xi,h)=0$ for all $h$ and $\xi$. Since $(q+tp)\otimes(q+tp)=q\otimes q+p\odot(tq+\frac12t^2p)$, this is the same as the invariance of $F$ under $q\mapsto q+tp$ and, because $K$ is symmetric, under $r\mapsto r+tp$. We claim that $F$ is also invariant under $p\mapsto p+tq$. The group $\mathrm{SL}(2)$ acts on the pairs $(p,q)$ by linear combinations, and the polynomials with a given total degree in $p$ and $q$ are a representation of finite dimension. In it $F$ is annihilated by the generator of $q\mapsto q+tp$, and it has weight zero, because its degrees in $p$ and in $q$ are both two. A vector of highest weight zero is invariant under the whole group. In the same way $F$ is invariant under $p\mapsto p+tr$.

These transformations generate the group $\mathrm{SL}(3)$ that acts on the triples $(p,q,r)$. By the first fundamental theorem of the theory of invariants $F$ is a polynomial in the minors of order three of the matrix with rows $p,q,r$, i.e., in the components of $p\wedge q\wedge r$, and it is quadratic because it has degree two in each vector. Conversely, a quadratic form in $p\wedge q\wedge r$ does not change under $q\mapsto q+tp$.
\end{proof}

There is a family of three statements of this type, and they are worth seeing together (Fig.~\ref{fig:len:vol}). The law of a scalar wave is a quadratic form in $p$, hence it measures a length. The law of the light has the symmetry $A\mapsto A+tp$, and the same proof with two vectors instead of three shows that it depends only on $p\wedge A$, i.e., it measures an area. The law of gravity measures a volume.\index{volume, law of gravity}

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.12]
\draw[very thick,->,bookblue] (0,0)--(1.5,0) node[below=3pt]{$p$};\node at (.75,-.85) {\small a wave: length};
\begin{scope}[xshift=3.3cm]
\fill[bookblue!15] (0,0)--(1.5,0)--(2,1.1)--(.5,1.1)--cycle;\draw (1.5,0)--(2,1.1)--(.5,1.1);
\draw[very thick,->,bookblue] (0,0)--(1.5,0) node[below=3pt]{$p$};\draw[very thick,->,bookgold] (0,0)--(.5,1.1) node[left=3pt]{$A$};\node at (.95,-.85) {\small light: area};
\end{scope}
\begin{scope}[xshift=7.1cm]
\fill[bookblue!10] (0,0)--(1.5,0)--(1.5,1.2)--(0,1.2)--cycle;\fill[bookblue!28] (1.5,0)--(2.1,.5)--(2.1,1.7)--(1.5,1.2)--cycle;\fill[bookblue!19] (0,1.2)--(1.5,1.2)--(2.1,1.7)--(.6,1.7)--cycle;
\draw (1.5,0)--(1.5,1.2)--(0,1.2) (1.5,0)--(2.1,.5)--(2.1,1.7)--(1.5,1.2) (0,1.2)--(.6,1.7)--(2.1,1.7);
\draw[very thick,->,bookblue] (0,0)--(1.5,0) node[below=3pt]{$p$};\draw[very thick,->,bookgold] (0,0)--(0,1.2) node[left]{$q$};\draw[thick,dashed,->] (0,0)--(.6,.5) node[right]{$r$};\node at (1.05,-.85) {\small gravity: volume};
\end{scope}
\end{tikzpicture}
\caption{Three laws and three measures. If the field is in the direction of the wave vector, the area and the volume are zero. This is the symmetry of the light and the one of gravity.}\label{fig:len:vol}
\end{figure}

In four dimensions a volume has a normal direction, as a length has a direction. The quadratic forms in the volumes are therefore the quadratic forms in four variables, and they are ten. Here a finite symmetry is enough to choose.

\begin{corollary}\label{cor:len:one}
Let a finite group of orthogonal matrices act irreducibly on $\RR^4$. Up to a factor there is only one form $K$ with two derivatives, with the symmetry \eqref{eq:len:inv} and invariant under the group. It is
\begin{equation}\label{eq:len:E} \mathcal E(p;h,h)=p^2\bigl(h_{ij}h_{ij}-h^2\bigr)-2\,p_ih_{ij}h_{jk}p_k+2h\,p_ih_{ij}p_j,\qquad h=h_{ii}, \end{equation}
i.e., the linear theory of Einstein, and it is invariant under all the rotations.
\end{corollary}
\begin{proof}
The volumes of $\RR^4$ are transformed as the vectors, up to the sign of the determinant, hence also on them the group is irreducible. An irreducible group of real matrices has only one invariant quadratic form up to a factor, because the ratio of two of them is a symmetric matrix that commutes with the group, and its eigenspaces are invariant. The form given by the ordinary volume is invariant, and the determinant of Gram of $p,q,r$ is $-\mathcal E(p;q\otimes q,r\otimes r)$, as we see by expanding it.
\end{proof}

A solid cannot be seen by gravity at this order. Without the symmetry \eqref{eq:len:inv} it could. The group of the $24$-cell would then allow five independent laws for $h$, while all the rotations allow four.

\section{Einstein at long distances}\label{sec:len:einstein}
We can put the two things together. We take a metric $h_{ij}$ that changes slowly in space, and we give to each rod the mean of $h$ along the rod, applied to its vector. The rods are free to be different from this value, and we let them choose, i.e., we eliminate the $14$ disagreements of Table \ref{tab:len:spectrum} by means of their equations.

\begin{theorem}[Einstein at long distances]\label{thm:len:ein}
Let $0<\lambda_g<1$. After the elimination of the other lengths the law of $h$ is
\begin{equation}\label{eq:len:ein} K(p;h,h)=\tfrac12\,\mathcal E(p;h,h)+O(p^4) \end{equation}
for each corner of the crystal, where $\mathcal E$ is the form \eqref{eq:len:E}. This is the linear theory of Einstein, with the constant $G_N$ of \eqref{eq:len:action}.
\end{theorem}
\begin{proof}
By Theorem \ref{thm:len:spectrum} the kernel at $p=0$ contains only the metrics and the displacements of the holes, which by Theorem \ref{thm:len:zero} cost nothing also when $p\neq0$, and they can be put to zero. The $14$ lengths that remain have an invertible matrix, hence they can be eliminated near $p=0$, and $K$ is analytic in $p$. The crystal does not change if we invert it with respect to a corner. Hence $K$ is even in $p$, and it has no terms of degree one or three. The term of degree zero vanishes, because a constant metric costs nothing.

It remains the term of degree two. If $h=\partial\odot\xi$, i.e., $h_{ij}=\partial_i\xi_j+\partial_j\xi_i$, then the mean of $h$ along a rod is exactly the change \eqref{eq:len:disp}, given by the displacement $\xi$ of its two ends. By Theorem \ref{thm:len:zero} the form $K$ has the symmetry \eqref{eq:len:inv}. The rule that gives the lengths does not choose any direction, and thus $K$ is also invariant under the $1152$ symmetries of the crystal that fix a corner, which act irreducibly. By Corollary \ref{cor:len:one} the term is a multiple of $\mathcal E$. To know the factor it is sufficient to compute one wave, and this is done in Appendix~\ref{app:regge}. It is $\frac12$ for each corner, i.e., $\frac14$ for a unit of volume. With \eqref{eq:len:action} the action is $\frac1{64\pi G_N}\int\mathcal E$, which is the quadratic part of $-\frac1{16\pi G_N}\int\!\sqrt g\,R$.
\end{proof}

Let us see who has done the work. The rods gave the symmetry, and we did not have to assume it. The solid gave the irreducible group, and then there was only one possible law. Neither of the two would be sufficient alone. It is the same division of labour that we found for matter and for the light. The finite symmetry is not a bad approximation of the round one, it is sufficient to obtain it.

The theorem is proved without the help of a computer. A numerical calculation with the complete matrix with $36$ rows agrees with it, and the distance from the theory of Einstein decreases as $p^2$, as it should. In Table \ref{tab:len:who} we say, for each statement of this chapter, if it has a proof or if it is the result of a calculation.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}L{.62\textwidth}L{.3\textwidth}@{}}\toprule
statement & how we know it\\\midrule
the displacements cost nothing, at every $p$ & proof, one line\\
the kernel at $p=0$ and the block of the $14$ other lengths & proof by hand, and exact fractions\\
the factor $\frac12$ & proof by hand, and exact fractions\\
the cost of the two extra waves at $p=0$ & proof by hand\\
no zero and no change of sign at other $p$, for $0\leq\lambda_g<1$ & calculation at $150$ random $p$ for each of four values of $\lambda_g$\\
the speeds \eqref{eq:len:split} and the value $\lambda_g=\frac12$ & calculation in a few directions\\\bottomrule
\end{tabular}
\caption{What is proved and what is computed by a program.}\label{tab:len:who}
\end{table}

What do we see at long distances? Of the ten components of $h$ four are displacements, and other four are fixed by equations without derivatives with respect to the time. \emph{There are two waves}, as in nature. Their speed is the one of the round metric, the same metric with which Chapter~\ref{ch:light} measures the light, because an irreducible crystal has only one quadratic form for both. In 2017 a gravitational wave and a flash of gamma rays arrived from the same collision of two neutron stars, after a journey of more than one hundred million years, with a delay of $1.7$ seconds. The two speeds are therefore equal within a few parts in $10^{15}$. And if we put by hand a mass at rest as a source, the linear theory of Einstein gives the potential $-G_Nm/r$. The apple falls also here, but we must say that in this theory there is not yet an apple, as we discuss in the next chapter.

\section{Two waves too many}\label{sec:len:pairs}
We come back to the last line of Table \ref{tab:len:spectrum}. The six edges of the tetrahedron form three pairs of opposite edges. The pairs have a global meaning, because the direction of an edge tells the pair to which it belongs, in all the rooms. Let us change the squares of the lengths of the three pairs by $f_1,f_2,f_3$, everywhere, with
\begin{equation}\label{eq:len:f} f_1+f_2+f_3=0 , \end{equation}
and let us leave the rods of the holes as they are. This is not a constant metric, and the crystal does not remain flat. But in \eqref{eq:len:room} the three terms with the edges give, for one room,
\begin{equation}\label{eq:len:fcost} \Bigl(\frac{2}{48}+\frac{2}{24}-\frac{1-2\lambda_g}8\Bigr)\sum_af_a^2=\frac{\lambda_g}4\sum_af_a^2 . \end{equation}
With the law of Regge alone, $\lambda_g=0$, this is zero. If $f$ changes slowly in space the cost is $\frac18p^2$ on a normalised mode, and the crystal has two more waves without mass, in addition to those of Einstein. We do not see them in nature.

The reader has already met these functions. They are the functions on the six edges, even under the exchange of opposite edges and with zero sum, i.e., the space $W$ of Chapter~\ref{ch:family}, in which the weak modes live. It is remarkable that the solid insists on this point, and that it wants the three axes to be different also when we speak of lengths. We do not see any use of this coincidence. For us these two waves are a problem, and we must remove them.\index{extra waves}

For this there is a natural place. Around a hole we consider the small sphere of all the directions, which has dimension three. The rooms divide it in $16$ curved tetrahedra. The edges of these tetrahedra are the angles $\alpha_t$ between two rods of the hole, i.e., the angles at the hole of the triangles $t$ that contain it, and their missing angles are again the $\varepsilon_t$. Hence the small sphere has a law of Regge of its own, with angles in the place of areas,
\begin{equation}\label{eq:len:C} C_c=\frac12\Bigl(\sum_{t\ni c}\alpha_t\,\varepsilon_t+2V_c-4\pi^2\Bigr) , \end{equation}
where $V_c$ is the volume of the small sphere, i.e., the sum of the solid angles of the $16$ rooms at the hole. When the crystal is flat $V_c=2\pi^2$ and $C_c=0$. The volume is there because the sphere is curved, and without it the flat crystal would not be a solution.

\begin{proposition}\label{prop:len:C}
For every $\lambda_g$ the flat crystal is a solution of the law \eqref{eq:len:action}, and the displacements of the vertices cost nothing at every wavelength. At $p=0$ the two modes \eqref{eq:len:f} have the restoring term $3\lambda_g$.
\end{proposition}
\begin{proof}
For a tetrahedron on the sphere of radius one, with edges $\alpha$ and angles $\theta$, the identity of Schl\"afli is $dV=\frac12\sum\alpha\,d\theta$. Hence $dC_c=\frac12\sum\varepsilon_t\,d\alpha_t$, which is zero in a flat crystal, and the second variation is $\frac12\sum d\alpha_t\,d\varepsilon_t$. It is zero if $d\varepsilon=0$, as in Theorem \ref{thm:len:zero}. The restoring term follows from \eqref{eq:len:fcost}. There are $48$ rooms for each corner, and each $f_a$ is the change of four of the twelve edges, thus $48\cdot\frac{\lambda_g}4\sum f_a^2=3\lambda_g\cdot4\sum f_a^2$.
\end{proof}

With $\lambda_g>0$ the two waves become heavy. For small $\lambda_g$ the square of their mass is $24\lambda_g/a^2$, and at long distances they disappear. One could put the same term around the corners, with another coefficient. It would not be a second free number, because the sum of $C$ on all the corners and all the holes is $-2\pi^2$ times the Euler number of the space, whatever the lengths are (Appendix~\ref{app:regge}). Only the difference of the two coefficients has a meaning.

We repeat what we have done. The term \eqref{eq:len:C} is geometric, it chooses no direction and it respects the symmetry, but we have added it in order to remove two particles. It contains the fixed length $a$ and a new free number. A better theory would explain why the three axes do not want to be different.

\section{The speeds of the waves}\label{sec:len:speeds}
The waves of Einstein appear at long distances. If the wavelength is not so long the waves begin to feel the rooms, and we can ask how. We pass to the real time, with the time across one of the mirrors, i.e., $p=(k,iE)$, and we look for the energies $E$ at which the matrix with $36$ rows has a solution that is not a displacement.

\medskip\noindent\textsf{\textbf{Calculation.}} \emph{For small $k$ the two waves have the speeds
\begin{equation}\label{eq:len:split} \frac Ek=1\pm c(\hat k)\,(1-2\lambda_g)\,(ak)^2+\dots,\qquad c(\hat k)=\frac1{48}\prod_{s}|\hat k\times s| , \end{equation}
where $s$ are the four diagonals $(1,\pm1,\pm1)$ of the cube of space.}\medskip

Thus $c=\frac1{12}$ along the axes of the cube, $c=\frac1{16}$ along the diagonals of its faces and $c=0$ along its long diagonals. We verified the formula in these directions and in the direction $(1,2,3)$, with an error smaller than $1\%$ of the largest value of $c$. We have no proof. The crystal behaves as a piece of calcite, in which a ray of light is split in two. Each of the two polarisations of gravity has its own speed, and the difference depends on the direction (Fig.~\ref{fig:len:speed}). In the formula there is a surprise, i.e., the factor $1-2\lambda_g$. \emph{For $\lambda_g=\frac12$ the double refraction disappears},\index{double refraction!of gravity} together with every other correction of order $(ak)^2$, in the six directions that we have tried. Along an axis the law for this value is simple,
\begin{equation}\label{eq:len:cosh} \cosh(aE)=\frac{5-2\cos(ak)}{2+\cos(ak)} , \end{equation}
the same for both waves. The difference between $E$ and $k$ is now of order $k\,(ak)^4$.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.02]
\foreach \X in {0,5.6}{\draw[gray!60,densely dashed] (\X,0) circle (1.35);\draw[->,gray] (\X-1.9,0)--(\X+1.95,0);\draw[->,gray] (\X,-1.9)--(\X,1.95);}
\draw[thick,bookblue,domain=0:360,samples=181,smooth] plot ({1.35*(1+3*(4-sin(2*\x)^2)/48)*cos(\x)},{1.35*(1+3*(4-sin(2*\x)^2)/48)*sin(\x)});
\draw[thick,bookgold,domain=0:360,samples=181,smooth] plot ({1.35*(1-3*(4-sin(2*\x)^2)/48)*cos(\x)},{1.35*(1-3*(4-sin(2*\x)^2)/48)*sin(\x)});
\draw[thick,bookblue] (5.6,0) circle (1.35);
\node[font=\small] at (0,-2.2) {$\lambda_g=0$: two speeds};\node[font=\small] at (5.6,-2.2) {$\lambda_g=\frac12$: one speed};
\end{tikzpicture}
\caption{The speeds of the two gravitational waves as a function of the direction, in a plane that contains two axes of the cube. The difference from the speed of light is much exaggerated. The dashed circle is the speed of light.}\label{fig:len:speed}
\end{figure}

One can see a trace of this special number already in one room. In \eqref{eq:len:room} the product of the changes of two opposite edges has the coefficient $1-2\lambda_g$, and for $\lambda_g=\frac12$ the opposite edges do not speak to each other directly. We do not know if this is the reason, and we do not know a symmetry that asks for this value. For the experiments all this is invisible. If $a$ is the length of $3\cdot10^{-31}$ metres of Chapter~\ref{ch:strength}, for the gravitational waves that we observe $(ak)^2$ is smaller than $10^{-70}$, and it is smaller still if $a$ is the length of Planck. It is however not without importance for the theory, as we shall see in the next chapter.

\section{A cut that is good and a sign that is wrong}\label{sec:len:sign}
In Chapter~\ref{ch:time} the theory of matter had one time and positive probabilities, because a mirror divides the crystal in two halves that communicate only through the wall. For the lengths the cut is equally good. Each room is on one side of every mirror, and the action \eqref{eq:len:action} is a sum over the rooms and over the triangles, where a triangle on the wall can be shared between the two halves. If $\ell_0$ are the lengths on the wall and $\ell_\pm$ the ones on the two sides, then the action is $B(\ell_0,\ell_+)+B(\ell_0,\ell_-)$, up to a constant. For a function $F$ of the lengths of one side and its reflection $\Theta F$ we would have
\begin{equation}\label{eq:len:rp} \int\overline{\Theta F}\,F\,e^{-S_g}=\int d\ell_0\,\Bigl|\int d\ell_+\,F\,e^{-B(\ell_0,\ell_+)}\Bigr|^2\geq0 , \end{equation}
if the measure on the lengths is a product of positive factors, one for each room and for each rod, and if the integral exists.

The last condition is the difficulty. In Table \ref{tab:len:spectrum} there are three negative numbers, and a fourth negative direction is the trace of $h$ in \eqref{eq:len:E}. In the calculation this count does not change with $p$. For $0\leq\lambda_g<1$, among the $20$ changes that are not displacements, $16$ have a positive cost and $4$ a negative one, one for each vertex, i.e., for one corner and three holes. The integral of $e^{-S_g}$ does not converge, not even for small changes. This is not a defect of the crystal. In the theory of Einstein with an imaginary time the total size of the space has the same wrong sign, and it is an old problem without an agreed solution. If we oblige the lengths to remain between a minimum and a maximum, the integral exists and \eqref{eq:len:rp} is true, but the bounds are one more choice by hand, and we do not know which theory they give at long distances.

For this reason we treat the lengths as a classical field, and all that we have said in this chapter is about small deformations of a flat crystal. In these limits the result is clear. A tetrahedron with a hole above it carries on its ten rods the gravitational waves, and what we call the freedom of coordinates is the freedom of its corners.

\begin{status}
\textbf{Proved.} Ten squared lengths are ten numbers of a metric. The displacements of corners and holes are exact zero modes of the linear theory around the flat crystal. The cost of all the constant changes. The law at long distances for $0<\lambda_g<1$ is the linear theory of Einstein, with its factor. The laws with two derivatives and the symmetry of gravity measure volumes, and an irreducible finite group leaves one of them.\\
\textbf{Computed.} The two extra waves for $\lambda_g=0$ have the kinetic term $\frac18p^2$. The signs $16$ and $4$ at other wave vectors. The double refraction \eqref{eq:len:split}, and its absence for $\lambda_g=\frac12$, in a few directions.\\
\textbf{Assumed.} Principle 8, i.e., the law of Regge and the term at the holes, which is added by hand to remove two waves.\\
\textbf{Free.} Newton's constant and $\lambda_g$. A cosmological constant is allowed, and it is zero here by choice.\\
\textbf{Open.} The quantum theory, the four negative directions, a reason for the law, a reason for the value $\lambda_g=\frac12$ if there is one.
\end{status}

\section*{Notes and sources}\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The idea to describe gravity by means of lengths is due to Regge \cite{Regge1961}. Ro\v cek and Williams \cite{Rocek1981} studied the small deformations of a flat hypercubic lattice divided in simplices, and they found the zero modes that are displacements of the vertices and the linear theory of Einstein at long distances. The second variation of one simplex is studied in \cite{Dittrich2007}, and the linear theory in three dimensions, with the convergence of its eigenvalues, in \cite{Christiansen2011}. The evolution in time is considered by Sorkin \cite{Sorkin1975a}. The law of Regge on the lattice of our corners, without the holes as vertices, was studied by Kulkarni \cite{Kulkarni2026b}. There the surroundings of each hole are divided by means of one diagonal, there are zero modes in the diagonals, and the static field of a mass is found. On the same lattice MacGeorge \cite{MacGeorge2026} calculates the waves in closed form, and the formula for $c(\hat k)$ in \eqref{eq:len:split} is his. In this chapter also the holes are vertices, and for this reason all the symmetries of the crystal are kept. A double refraction on the hypercubic lattice is in \cite{Washburn2026a}, and in \cite{Washburn2026b} it is shown that on that lattice the request that the flat space is a solution, together with a law that is a function of the area only, selects the law of Regge.

The laws of a tensor field with the symmetry of gravity and without the symmetry of Lorentz are classified by Kosteleck\'y and Mewes \cite{Kostelecky2016,Kostelecky2018}. The negative sign of the total size is discussed in \cite{Gibbons1978}. The comparison of the speeds of gravity and light is in \cite{Abbott2017}.\chapter{From Linear Gravity to Einstein}\label{ch:einstein}
\begin{chapterabstract}
A gravitational wave carries energy, and energy is a source of gravity. Hence the linear theory of the last chapter cannot be the end. We ask which theories with two derivatives can follow it, and we find only one, the general relativity of Einstein. No symmetry of rotation is needed for this result, because the rotations are produced by the interaction. The same rigidity is in conflict with a crystal that has fixed axes. We explain what changes when the crystal can bend, what does not change, and why the matter of our rooms does not yet feel this gravity.
\end{chapterabstract}

\section{A wave that weighs}\label{sec:ein:weigh}
Two rays of light cross each other without noticing it. Two gravitational waves cannot do the same. Gravity acts on everything that has energy, a gravitational wave has energy, and so gravity acts on gravity. A theory in which the waves are simply added, as the one of Chapter~\ref{ch:lengths}, is a good description when the waves are weak, but it contradicts itself if we take it as exact. As soon as we put a source in it, the source exchanges energy with the waves, and the symmetry \eqref{eq:len:gauge} asks that the energy of the source is conserved alone.

We need therefore a term of degree three in the field $h$, then one of degree four, and so on. In general one would expect an enormous freedom. For the light, for example, we can add to the theory of Maxwell any function of the electric and magnetic field, and nothing contradicts us. For gravity the situation is completely different, and to see it is one of the pleasures of theoretical physics. The symmetry of the linear theory leaves practically no choice.

In this chapter we work in the continuum, i.e., at distances much longer than the size of the rooms, with a field $h_{ij}$ on $\RR^4$ and a constant metric $g$. We ask two questions. \emph{Which interactions are possible?} And then, \emph{do they leave a place for the axes of a crystal?}

\section{The method: names and actions}\label{sec:ein:method}
We look for an action $S=S_0+S_1+S_2+\dots$ and for a symmetry $\delta_\xi=\delta^0_\xi+\delta^1_\xi+\dots$, ordered by the number of fields. $S_0$ is the linear theory of a metric $g$, and
\begin{equation}\label{eq:ein:d0} \delta^0_\xi h_{ab}=\partial_a\xi_b+\partial_b\xi_a . \end{equation}
The action must be invariant at each order, and the first condition that is not already satisfied is
\begin{equation}\label{eq:ein:cons} \delta^0_\xi S_1+\delta^1_\xi S_0=0 . \end{equation}
We suppose that the interactions are local, with constant coefficients and with two derivatives, as the linear theory. Hence $\delta^1_\xi h$ is linear in $h$ and in $\xi$ and it contains one derivative. We do not suppose any symmetry of rotation, neither continuous nor finite. Up to now $g$ is only a matrix with ten numbers, of any signature.

Some solutions of \eqref{eq:ein:cons} are not interactions. If in the linear theory we write $h+Q(h,h)$ in the place of $h$, where $Q$ is any bilinear function without derivatives, a cubic term appears, but the physics is the same. We call this a change of the names of the fields. In the same way we can change the name of the parameter,
\begin{equation}\label{eq:ein:names} h\mapsto h+Q(h,h),\qquad\xi\mapsto\xi+P(h,\xi) . \end{equation}
We are interested in what remains when the changes of names are put aside.

\section{Rotations that sleep}\label{sec:ein:sleep}
Everything depends on a small observation. There are parameters $\xi$ for which \eqref{eq:ein:d0} vanishes. They are the constants $\xi_a=c_a$ and the fields
\begin{equation}\label{eq:ein:killing} \xi_a(x)=w_{ab}x^b,\qquad w\ \text{antisymmetric}, \end{equation}
that are the translations and the infinitesimal rotations. In the linear theory they do nothing on $h$. The rotations are there, inside the gauge symmetry, but they sleep.

What happens when gravity acts on itself? For these parameters the first term in \eqref{eq:ein:cons} is zero, and there remains
\begin{equation}\label{eq:ein:wake} \delta^1_\xi S_0=0 . \end{equation}
The new transformation $\delta^1_\xi$, which is born with the interaction, must be a symmetry of the \emph{old} linear theory. The parameter wakes up and it rotates the waves. A theory of waves that wants to interact must therefore be ready to be rotated, and by means of all the rotations and not only of a finite number of them.\index{rotations!from the interaction}

To make this precise we must know how two gauge transformations are composed. The commutator of $\delta_\xi$ and $\delta_\eta$ is a gauge transformation with a parameter $\zeta(\xi,\eta)$, and at the lowest order $\zeta$ contains one derivative. The changes of names allow us to eliminate the symmetric part of the derivatives of $\xi$ and $\eta$, and then
\begin{equation}\label{eq:ein:T} \zeta(\xi,\eta)=T(\xi,\partial\wedge\eta)-T(\eta,\partial\wedge\xi) , \end{equation}
where $T(C,w)$ is a covector that is linear in a covector $C$ and in an antisymmetric matrix $w$.

\begin{theorem}[how two changes are composed]\label{thm:ein:bracket}
In dimension $n\geq3$ the only possibilities are
\begin{equation}\label{eq:ein:bracket} T_b(C,w)=G^{mk}C_k\,w_{mb}+L(w)\,C_b , \end{equation}
where $G$ is a symmetric matrix and $L$ a linear function of $w$.
\end{theorem}

The proof is in Appendix~\ref{app:regge}. The first term is an old friend. If we use $G$ to transform the covector $\xi$ in a vector field, it is the commutator of two vector fields, i.e., the way in which two changes of coordinates are composed. We had started with the symmetry \eqref{eq:ein:d0}, in which the order does not matter, and we discover that the only good way to make it interact is to interpret $\xi$ as a displacement of the points. The second term is a curiosity, and it does not survive the next theorem.

\begin{theorem}[only one interaction]\label{thm:ein:main}
Let $S_0$ be the linear theory of a non-degenerate metric $g$ in four dimensions. Every interaction $S_1$ that satisfies \eqref{eq:ein:cons} is, up to changes of names, a multiple of the cubic term of the action of Einstein and Hilbert, computed for the metric $g+\kappa h$.
\end{theorem}
\begin{proof}
By Theorem \ref{thm:ein:bracket} and by Lemma \ref{lem:reg:var} of the appendix, up to changes of names $\delta^1_\eta h$ is the sum of the derivative of Lie of $h$ along the vector field $G\eta$ and of the term
\begin{equation}\label{eq:ein:L} L(\partial\wedge\eta)\,h_{ab}-\eta_aA_b(h)-\eta_bA_a(h),\qquad A_a(h)=L^{mk}\partial_mh_{ka} , \end{equation}
where $L(w)=\frac12L^{mk}w_{mk}$.

\emph{The term $L$ is zero.} We use \eqref{eq:ein:wake} with $\xi=c$ constant. The derivative of Lie is a translation, which is a symmetry of $S_0$. Hence also $h_{ab}\mapsto c_aA_b(h)+c_bA_a(h)$ is a symmetry. By Theorem \ref{thm:len:vol} the linear theory is a quadratic form in the volumes, and we call $B$ the corresponding bilinear form. For two waves $q\otimes q$ and $r\otimes r$ with opposite wave vectors $\pm p$ we obtain
\begin{equation} L(p,r)\,B(p\wedge q\wedge c,\,p\wedge q\wedge r)=L(p,q)\,B(p\wedge r\wedge c,\,p\wedge r\wedge q) \end{equation}
for all the $p,q,r,c$. For $c=r$ the right-hand side is zero, hence $L(p,r)$ vanishes when $B(p\wedge q\wedge r,p\wedge q\wedge r)\neq0$, i.e., for generic vectors. Then $L=0$.

\emph{The matrix $G$ is the inverse of $g$.} Now we use \eqref{eq:ein:wake} with the rotations \eqref{eq:ein:killing}. The transformation is the derivative of Lie along the linear vector field $Gwx$, whose divergence is zero, because $G$ is symmetric and $w$ antisymmetric. Its flow is a linear change of coordinates with determinant one that preserves $S_0$. But $S_0$ determines $g$ up to a factor, since the wave vectors are contracted with $g^{-1}$, and hence on the volumes it is the form whose matrix is a multiple of $g$. Therefore the flow preserves $g$, i.e., $gGw$ is antisymmetric for every antisymmetric $w$. We set $X=gG$ and $w=uv^T-vu^T$. Then the symmetric part of $(Xu)v^T-(Xv)u^T$ is zero, i.e., the symmetric products of $Xu$ with $v$ and of $Xv$ with $u$ are equal. If $u$ and $v$ are independent this is possible only if $Xu$ is proportional to $u$. Therefore every vector is an eigenvector of $X$, and
\begin{equation}\label{eq:ein:G} G=\kappa\,g^{-1} \end{equation}
with a number $\kappa$.

\emph{The interaction.} For $G=\kappa g^{-1}$ we know a solution, the cubic term of Einstein and Hilbert for the metric $g+\kappa h$. The difference $V$ between $S_1$ and this term satisfies $\delta^0V=0$. Its equations of motion are a local function of $h$, at least quadratic, which does not change under \eqref{eq:ein:d0}. In a point we can put $h$ and its first derivatives to zero with a gauge transformation, hence such a function depends only on the linear curvature and on its derivatives. A quadratic expression in the curvature has at least four derivatives, and we have only two. Then the equations of $V$ are identically zero, and $V=0$.
\end{proof}

The theorem says more than we asked. We wanted to know if the finite symmetry of a crystal is sufficient to arrive at general relativity, and the answer is that no symmetry is needed. The continuous rotations are not put in the theory, they are obliged by the action of gravity on itself. In all the other chapters a finite group had to do some work before the world could look round. Here the roundness is a condition for the existence of the theory.

The result can be checked with a machine that has no ideas. In four dimensions the possible cubic terms with two derivatives are, up to total derivatives, a space of dimension $6220$. A program imposed \eqref{eq:ein:cons} in exact arithmetic modulo a prime number. The solutions, i.e., the pairs $(S_1,\delta^1)$, are a space of dimension
\begin{equation}\label{eq:ein:count} 711=550+160+1 , \end{equation}
where $550$ and $160$ are the numbers of the parameters $Q$ and $P$ in \eqref{eq:ein:names}. There are $710$ names and one interaction.

\section{All the orders}\label{sec:ein:all}
Once the first step is fixed the others follow. We must add one hypothesis, which is usual for the gauge fields, i.e., that the commutator of two gauge transformations is again a gauge transformation, at least when the equations of motion hold.

\begin{theorem}[Einstein, complete]\label{thm:ein:all}
Consider a theory given by a formal series in $\kappa$, with two derivatives at every order, whose linear part $S_0$ is as in Theorem \ref{thm:ein:main} and whose gauge transformations are closed in the sense above. Up to changes of names the action is $S_0$, without interaction, or the expansion of the action of Einstein and Hilbert
\begin{equation}\label{eq:ein:EH} S=-\frac1{16\pi G_N\,\kappa^2}\int\!\sqrt{|\det(g+\kappa h)|}\;R(g+\kappa h) . \end{equation}
\end{theorem}

The proof is an induction, and it is in Appendix~\ref{app:regge}. We can say it in words. At each order the difference between two possible theories must be invariant under the simple transformation \eqref{eq:ein:d0}, and what is invariant is made of curvatures. But each curvature costs two derivatives, and there is no place for two of them.

There is also a term without derivatives. If we add to the linear theory $c^{ab}h_{ab}$, with a constant matrix $c$, the same argument with the rotations gives that $c$ is proportional to $g^{-1}$. This is the beginning of the cosmological constant\index{cosmological constant}, and also here no axis is allowed. In four dimensions the theorem of Lovelock completes the picture. The symmetric tensors without divergence that are made with a metric and with its first two derivatives are only the metric and the tensor of Einstein. Therefore gravity has two free constants, the one of Newton and the cosmological one, and nothing in our crystal fixes them.

\section{The rigid crystal and its conflict}\label{sec:ein:conflict}
Now the second question. A crystal has axes. In the linear theory the waves can feel them when their length is not much larger than $a$, as we have seen in \eqref{eq:len:split}, where the two polarisations have different speeds. There the symmetry of gravity was exact, and nothing was wrong. Can such a trace of the crystal survive when the waves interact?

\begin{theorem}[no trace]\label{thm:ein:trace}
Let $S_0+\epsilon S_0'$ be a quadratic action with the symmetry \eqref{eq:ein:d0}, where $S_0$ is as in Theorem \ref{thm:ein:main} and $S_0'$ has any number of derivatives. Suppose that there is a consistent interaction at the orders $\kappa$ and $\epsilon\kappa$, which contains only the field $h$, and that at the order $\kappa$ it is the one of Theorem \ref{thm:ein:main}, with $\kappa\neq0$. Then the value of $S_0'$ on the waves that solve the equations of $S_0$ is invariant under all the rotations of $g$.
\end{theorem}
\begin{proof}
We write $\delta=\delta^0+\kappa\delta^1+\epsilon\kappa\,\delta^{1\prime}$ and $S=S_0+\epsilon S_0'+\kappa S_1+\epsilon\kappa S_1'$. At the order $\epsilon\kappa$ the invariance says that $\delta^0S_1'+\delta^1S_0'+\delta^{1\prime}S_0=0$. For a rotation $\delta^0_\xi=0$, and
\begin{equation}\label{eq:ein:shell} \delta^1_\xi S_0'=-\delta^{1\prime}_\xi S_0 , \end{equation}
that is zero on the solutions of the equations of $S_0$. By Theorem \ref{thm:ein:main} the transformation $\delta^1_\xi$ is the rotation of $h$, up to a gauge transformation that does not change $S_0'$. After the transform of Fourier \eqref{eq:ein:shell} is an identity between polynomials, hence it holds also for the complex waves.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=.98]
\foreach \X in {0,6.2}{\draw[gray!60,densely dashed] (\X,0) circle (1.25);}
\draw[thick,bookblue,domain=0:360,samples=181,smooth] plot ({1.25*(1+.13*cos(4*\x))*cos(\x)},{1.25*(1+.13*cos(4*\x))*sin(\x)});
\draw[thick,bookblue] (6.2,0) circle (1.25);
\foreach \X in {0,6.2}{\draw[->,gray] (\X-1.75,0)--(\X+1.8,0);\draw[->,gray] (\X,-1.7)--(\X,1.75);}
\draw[very thick,->,bookgold] (2.3,0)--(4,0) node[midway,above,black]{\small the waves act} node[midway,below,black]{\small on themselves};
\draw[->] (6.2+1.55,.45) arc (16:74:1.61);
\node at (0,-2.05) {\small linear theory: the axes can be seen};
\node at (6.2,-2.05) {\small interacting theory: only the circle};
\end{tikzpicture}
\caption{The speed of a wave as a function of the direction, exaggerated. The interaction obliges the rotations to be symmetries, and at first order the axes of a crystal are forbidden.}\label{fig:ein:round}
\end{figure}

If the waves act on themselves, and if the symmetry of gravity is exact and there is no other field, then the propagation of gravity cannot keep a memory of fixed axes (Fig.~\ref{fig:ein:round}). We consider this as a serious obstacle for our programme, and we prefer to put it in full light. The theory of Einstein says that space has no given frame, a crystal is a frame, and the two ideas collide exactly here.

The theorem has limits that we must respect. It is a statement at first order in $\epsilon$ and in an expansion in the derivatives, and it does not say that a gravity on a crystal is impossible. But if one day a dependence of the gravitational waves on fixed axes was observed, we should conclude that the symmetry is only approximate, or that the axes are carried by another field that takes part in the dynamics.

Let us apply it to the crystal of Chapter~\ref{ch:lengths}. If $\lambda_g\neq\frac12$ the double refraction \eqref{eq:len:split} is of the type that Theorem \ref{thm:ein:trace} excludes. Hence, when the waves interact, the symmetry of gravity must be broken at the order $(ak)^2$. If $\lambda_g=\frac12$ this first trace is absent, at least in the directions in which we have calculated it, and the crystal passes the first test. Among the values between $0$ and $1$ it is the only one. We do not know if it passes the following ones, and we do not say that nature must choose it.

\section{What a crystal that bends changes}\label{sec:ein:bends}
Is the enemy the crystal, or only its rigidity? The rooms with living lengths allow us to give a partial answer.

What changes is the origin of the symmetry. It is possible to write a linear theory of gravity with an exact symmetry also on a rigid lattice. It is sufficient to replace in \eqref{eq:len:E} the components $p_i$ with $\frac2a\sin\frac{ap_i}2$. But in this case the symmetry is imposed on a field that has nothing to do with the points. In a crystal that bends we did not impose it. It is there because a crystal with moved corners is the same flat crystal, and because the action sees only missing angles. We have lost an assumption and we have understood its meaning.

What does not change is the conflict, when there is curvature. Let us go back to the cone of paper of Fig.~\ref{fig:len:cone}. On a flat sheet divided in triangles a vertex can be anywhere, and if we move it we obtain another division of the same sheet. On a cone this is not true. The tip is where the curvature is, and if we want to move the vertex we must move the curvature. In the same way, in a crystal with missing angles different from zero, a displacement of the vertices changes the action. It is known from the study of the solutions of the calculus of Regge that the symmetry of Theorem \ref{thm:len:zero} becomes only approximate, and that it is better when the curvature is small on the scale of a room (Fig.~\ref{fig:ein:tip}). Therefore Theorem \ref{thm:ein:all}, which asks for an exact symmetry, is an argument for the continuum and not a proof for the crystal. The conflict has become milder, but it has not been solved.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1]
\foreach \X/\px/\py in {0/0/0,3.7/.38/.22}{\begin{scope}[xshift=\X cm]
\foreach \k in {0,...,5}{\pgfmathsetmacro\sh{10+12*mod(\k,2)}\filldraw[fill=bookblue!\sh,draw=gray!60!black,line width=.6pt] (\px,\py)--({60*\k}:1.2)--({60+60*\k}:1.2)--cycle;}
\fill[bookgold] (\px,\py) circle(.09);\end{scope}}
\draw[<->,thick] (1.45,0)--(2.25,0);\node[font=\small] at (1.85,-1.5) {flat: the same sheet};
\begin{scope}[xshift=7.6cm,yshift=-.25cm]
\filldraw[fill=bookblue!10,draw=gray!60!black,dashed] (0,1.35)--(.45,.38)--(-.75,.35)--cycle;
\filldraw[fill=bookblue!14,draw=gray!60!black] (0,1.35)--(-.75,.35)--(-1,-.25)--cycle;
\filldraw[fill=bookblue!26,draw=gray!60!black] (0,1.35)--(-1,-.25)--(.3,-.55)--cycle;
\filldraw[fill=bookblue!12,draw=gray!60!black] (0,1.35)--(.3,-.55)--(1.05,0)--cycle;
\fill[bookgold] (0,1.35) circle(.09);\draw[->,kA,thick] (.12,1.38)--(.6,1.2);
\node[font=\small] at (0,-1.25) {curved: the tip has a place};
\end{scope}
\end{tikzpicture}
\caption{On the left a vertex moves on a flat sheet, and nothing has happened. On the right the vertex is the tip of a cone, and it cannot be moved without moving the curvature.}\label{fig:ein:tip}
\end{figure}

There is a second difficulty, which appears also without curvature. We take a scalar field with quantum fluctuations and we put it on the vertices of the \emph{flat} crystal, interpolated linearly inside each room. Then we move the layers of the crystal orthogonal to one axis, as a slow wave with strain $s$ and wave vector $q$. In the continuum nothing has happened, and the energy of the fluctuations, i.e., half the logarithm of the determinant, should not change. We calculated it with a program. For a unit of volume, with $a=1$, the change is
\begin{equation}\label{eq:ein:adv} \tfrac12\langle s^2\rangle\,(C_0+C_2\,q^2+\dots), \end{equation}
with $C_2=+0.0384$ if the layers are compressed and $C_2=-0.0009$ if they slide. The number $C_0$ can be removed by adding to the action a function of the lengths of each room. The number $C_2$ cannot, because in such a wave each room knows only its own strain, and one would need a term that connects different layers, adjusted by hand. It is small, but it is not zero. \emph{The symmetry that is exact for the classical linear law is not kept by the fluctuations of this scalar.}

A crystal that bends is hence a classical answer to our question. It says that the crystal and gravity can live together in the linear theory, exactly and at all wavelengths. When the waves interact, or when quantum mechanics enters, we have only the hope that the symmetry is recovered at long distances.

\section{Who feels this gravity}\label{sec:ein:matter}
Gravity is universal. In the theory of Einstein everything that has energy falls in the same way. What can we say here?

Let us first ask what the consistency obliges. Let $\phi$ be a real scalar field in the continuum, with the action $\frac12\int(M^{ab}\partial_a\phi\,\partial_b\phi+m^2\phi^2)$, where the matrix $M\neq0$ is not related to $g$, i.e., the field could have a light cone of its own. The gauge symmetry can act on it with at most one derivative,
\begin{equation}\label{eq:ein:phi} \delta^1_\xi\phi=N^{ab}\xi_a\partial_b\phi+R^{ab}\partial_a\xi_b\,\phi . \end{equation}

\begin{theorem}[what falls has the same cone]\label{thm:ein:scalar}
Let $\phi$ be coupled to a gravity with $\kappa\neq0$, and let the gauge transformations be closed at second order. Then either $N=0$ or $N=\kappa g^{-1}$. In the second case $M$ is proportional to $g^{-1}$, i.e., the field has the same coupling and the same light cone as gravity.
\end{theorem}
\begin{proof}
On $\phi$ the sleeping parameters must be composed as in \eqref{eq:ein:bracket}, with $G=\kappa g^{-1}$ and $L=0$. The parameter $\xi$ acts on $\phi$ with the vector field $N^T\xi$. For a rotation $wx$ and a translation $c$ the composition gives
\begin{equation} N^T\,w\,(N^T-\kappa g^{-1})\,c=0\qquad\text{for all $w$ and $c$}. \end{equation}
Let $Y=N^T-\kappa g^{-1}$ and suppose $Y\neq0$. If $y=Yc\neq0$, the vectors $wy$, for all the antisymmetric $w$, are a space of dimension $n-1$ on which $N^T$ vanishes, hence $N^T$ has rank at most one. If $N\neq0$ this space is the kernel of $N^T$, and it is the same for all the $y$ in the image of $Y$. Then the image of $Y$ has dimension one, and $\kappa g^{-1}=N^T-Y$ has rank at most two, which is impossible for $n\geq3$. Thus $N=0$ or $Y=0$.

In the second case $R^{ab}w_{ab}$ is a representation of dimension one of the algebra of the rotations of $g$, and it is zero, because every rotation is a sum of commutators. The consistency at $h=0$ says that the action of $\phi$ is invariant under the rotations of $g$, and hence $M$ is proportional to $g^{-1}$.
\end{proof}

A body that falls must look at the world with the same cone as gravity. The case $N=0$ is a field that does not feel gravity at all, and the consistency alone cannot exclude it. We have a proof for a scalar. For the other fields we do not use such a statement in this book.

On the crystal we can do something explicit, but only for test fields\index{test fields}. We put a scalar on the corners and on the holes and we interpolate it linearly in each room. We put an electromagnetic potential on the rods, i.e., one number $A_{ij}$ for each rod, and we interpolate it with $\sum A_{ij}(b_i\,db_j-b_j\,db_i)$, where $b_i$ is the linear function that is $1$ in the vertex $i$ of the room and $0$ in the others. The actions are the usual integrals over the rooms, with the metric of Lemma \ref{lem:len:ten}.

\begin{proposition}[one metric for two test fields]\label{prop:ein:one}
Let the crystal be deformed by a linear map, with metric $g$, and let the corner and the three holes of each cell be moved in any way, the same in all the cells, such that no room is turned inside out. Then at long distances the scalar has exactly the action of the continuum with $\sqrt g\,g^{-1}$, and the potential the one with $\sqrt g\,\Lambda^2g^{-1}$, with the same metric $g$.
\end{proposition}
\begin{proof}
A linear function is interpolated exactly, and also a potential with a constant field, up to a gauge transformation. For these fields the first variation of the action under a periodic perturbation is the integral of a constant multiplied by a derivative, and it is zero. Hence they are the solutions, and their action is the one of the continuum.
\end{proof}

The proof does not use our crystal, it holds for every division in simplices. What the crystal gives is that no room is special. And these two fields are \emph{not} the matter and the forces of this book.

\subsection*{The matter in the rooms}
Our matter has one value for each room and it passes through the doors, turning by the step. Our forces are on the doors. In the law of Chapter~\ref{ch:law}, and in the action of Chapter~\ref{ch:action}, the rooms are equal and rigid, and the lengths do not appear. We have not written how the steps change when the lengths change. Hence the action of matter and forces and the action \eqref{eq:len:action} live on the same body, but they do not speak to each other. \emph{In the theory of this book matter does not yet feel gravity, and it does not produce it.} This is a hole in the construction, and not a detail.

Is there at least a place from which one could start? The law of matter is a sum over the five doors with the weights $2;1,1,1,1$, and it works because $\sum_dw_dn_d=0$. This identity has a simple meaning, and it survives the bending.

\begin{proposition}[the doors close]\label{prop:ein:doors}
In every room, with any lengths, let $A_d$ be the volume of the door $d$ and $\nu_d$ its unit normal that points outside, in the metric of the room. Then $\sum_dA_d\,\nu_d=0$. For the rigid rooms, with $a=1$, one has $A_d=w_d/6$, and the identity is $\sum_dw_dn_d=0$.
\end{proposition}
\begin{proof}
The flux of a constant vector field through the boundary of a body is zero, and this is the first statement. The door opposite to the hole is a regular tetrahedron with edges $\sqrt2$ and volume $\frac13$, and the other four are corners of a cube, with volume $\frac16$.
\end{proof}

The weights of the law of matter are thus the sizes of the doors, and this suggests to write $A_d$ and $\nu_d$ in their place when the room is deformed. But when we pass from a room to the next one we must also say how the frame of the first is turned with respect to the frame of the second, and we must do it for a matter that has a hand and lives on a wall. We must also preserve the positivity of Chapter~\ref{ch:time}. This was not done, and we leave the proposition as a hint.

\section{What we may say, and what we may not}\label{sec:ein:may}
We finish with some sentences that would be wrong. They are tempting, and for this reason we write them down.

\emph{That gravity is derived from the tetrahedron.} The law of Regge is an assumption. The theorem says that, given this law, the symmetry and the theory of Einstein at long distances follow.

\emph{That gravity is unified with the other forces.} The forces of Chapter~\ref{ch:forces} come from the exchanges of the corners, and gravity from the lengths of the rods. They have a place on the same body, and this is all. The strength $G_N$ is a free number. There is an old idea of Sakharov, according to which the action of gravity is produced by the fluctuations of all the matter fields, and then $1/G_N$ would be of the order of the number of the fields divided by $a^2$. We mention it as a direction, since we cannot calculate the coefficient, and even its sign is not guaranteed.

\emph{That gravity is quantised.} Everything that we have proved is classical. We do not have a measure on the lengths. It is known that in four dimensions, already in the linear theory, no local measure is independent of the division of the space in simplices. The four negative directions of Chapter~\ref{ch:lengths} have no remedy that we know. In general there is a theorem of Weinberg and Witten that forbids a massless particle of spin two in a quantum theory with a conserved energy tensor of the ordinary type, covariant under the transformations of Lorentz. A crystal does not satisfy the hypotheses, and so it is not excluded, but the theorem is a good reason to be careful.

One thing, instead, can be said with some confidence about the three families. One could imagine three gravities, one for each axis of the room. With general hypotheses, that include the symmetry of Lorentz, it is known that several fields of the type $h$ cannot interact with each other, and Weinberg has shown that particles that interact must be coupled to gravity with the same strength. Since the families interact, if gravity is coupled to them it must be the same for all, and an electron and a muon of the same energy must have the same weight. This is a condition on the coupling that is missing in our theory, and not a result of it.

What have we obtained, in the end? We have a flat crystal whose ten lengths carry the waves of Einstein, and we have a theorem that says that these waves, if they want to interact in a consistent way, can do it only as in general relativity. Between the two statements there is a bridge that we have not built, i.e., the proof that the interacting crystal recovers at long distances the symmetry that curvature takes away. The reader sees both the banks, and the river.

\begin{status}
\textbf{Proved, in the continuum.} The linear theory of a non-degenerate metric in four dimensions has only one interaction with two derivatives, up to names, the one of Einstein and Hilbert. No rotation is assumed. The same at all orders, if the gauge transformations are closed. No trace of fixed axes on the waves, at first order. A scalar that feels gravity has its light cone.\\
\textbf{Proved, on the crystal.} One metric for two test fields in the long-wavelength limit, for a homogeneous deformation. The doors of a deformed room close.\\
\textbf{Computed.} The count \eqref{eq:ein:count}, and the cost \eqref{eq:ein:adv} of moved layers.\\
\textbf{Assumed.} Locality, two derivatives, translations, one field $h$, a non-degenerate metric, an exact symmetry in the linear theory. On the crystal, Principle 8.\\
\textbf{Free.} $G_N$ and the cosmological constant.\\
\textbf{Open.} The symmetry in the presence of curvature and of quantum fluctuations. The coupling of the matter in the rooms and of the forces on the doors to the lengths. The quantum theory of gravity.
\end{status}

\section*{Notes and sources}\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
That the interaction of the linear theory leads to general relativity is an old result, if the symmetry of Lorentz is assumed. A short argument is due to Deser \cite{Deser1970}, the possible gauge symmetries were studied by Wald \cite{Wald1986}, and the most complete theorem, which contains also the statement on several gravitons, is due to Boulanger, Damour, Gualtieri and Henneaux \cite{Boulanger2001}. The proofs that we gave do not assume this symmetry. In the same spirit, but with a different method, Hertzberg, Litterer and Sandora \cite{Hertzberg2020} assume the rotations of space and obtain the boosts. Kosteleck\'y \cite{Kostelecky2004} observed that a fixed background that violates the symmetry of Lorentz is in general incompatible with the geometry of Riemann, and the catalogue of the possible terms in the linear theory is in \cite{Kostelecky2018}. The theorem on the tensors without divergence is due to Lovelock \cite{Lovelock1971}.

The equality of the gravitational charges was derived by Weinberg \cite{Weinberg1964}. The loss of the symmetry for the curved solutions of the calculus of Regge is shown by Bahr and Dittrich \cite{Bahr2009}, and the absence of a local measure in \cite{Dittrich2014}. The electromagnetic field on a net of simplices was studied by Sorkin \cite{Sorkin1975b}, and the interpolation of the potential uses the forms of Whitney \cite{Whitney1957}. The idea of an induced gravity is in \cite{Sakharov1968}, with a modern review in \cite{Visser2002}. The theorem on massless particles is in \cite{Weinberg1980}, and lattice models in which a linear gravity emerges are proposed in \cite{Gu2012}.
\part{The Accounts}
\chapter{The Other Wall}\label{ch:mirrorfam}
\begin{chapterabstract}
On one wall of our crystal there are three families, and on the other wall there are three families with the opposite hand. We prove that this is not a defect of the construction, because for a very large class of laws the two hands come always in equal number. Then we ask what an interaction could do to empty the second wall. The solid and the forces allow it to keep almost everything, i.e., the group of the forces, the permutations of the families and the difference between the baryon and the lepton number, while the sum of these two numbers must be broken. In the rooms such an interaction can be written in a few words and it respects the positivity of the probabilities. We do not know if it really empties the wall, and we show one simple way in which it does not.
\end{chapterabstract}

\section{A corridor with two ends}\label{sec:mir:corridor}
A corridor has two ends. We can furnish one of them with care, and forget the other one, but whoever builds the first builds also the second. In Chapter~\ref{ch:families} we obtained three families on a wall by adding to the four dimensions of the crystal a fifth one, with the layers $n=1,\dots,N$. We looked only at the layer $n=1$. Who lives near the layer $n=N$?

Let us write again the equation of a particle without forces. In each room and in each layer there is a spinor, and
\begin{equation}\label{eq:mir:five}
(D+1-m)\psi_n-P_+\psi_{n+1}-P_-\psi_{n-1}=0,\qquad \psi_0=\psi_{N+1}=0,\qquad P_\pm=\tfrac12(1\pm\gamma_5),
\end{equation}
where $D\psi_x=6\psi_x-\sum w(1+\g n)\psi_y$ is the sum over the five doors, and $2<m<4$. This is the equation of the doublets, while for the singlets $P_+$ and $P_-$ are exchanged. A mirror of the crystal turns the room $x$ into the room $\theta x$, and it reverses the hand.

\begin{proposition}[the second wall is the mirror image of the first]\label{prop:mir:image}
Let $\theta$ be the reflection in one of the mirrors, with unit normal $\nu$. If $\psi_n(x)$ solves \eqref{eq:mir:five}, then
\begin{equation}\label{eq:mir:image}
\psi'_n(x)=\gamma_5\,\g\nu\;\psi_{N+1-n}(\theta x)
\end{equation}
solves it too. Hence every light wave of the first wall with one hand has its image on the second wall, with the opposite hand and the same charges.
\end{proposition}
\begin{proof}
Let $S=\gamma_5\,\g\nu$. The matrix $\g\nu$ sends $\g n$ to $-\g{n'}$, where $n'=n-2(n\cdot\nu)\nu$ is the reflected step, and $\gamma_5$ changes the sign again. Thus $S\,\g n\,S^{-1}=\g{n'}$, and since the reflection sends doors to doors with the same weight, $D$ is preserved. On the other hand $S\gamma_5S^{-1}=-\gamma_5$, so that $S$ exchanges $P_+$ with $P_-$. The change $n\to N+1-n$ exchanges them a second time, and \eqref{eq:mir:five} returns to itself. The charges are those of the field, which is the same.
\end{proof}

In words, \emph{a solid that is equal to its image in a mirror cannot furnish only one end of the corridor}. We call \emph{mirror families}\index{mirror families} the ones of the second wall. As long as they are light, a photon or a gluon meets them exactly as it meets ours, and our world is not like this. The weak force of the real world acts on one hand only, and there is no light partner of the opposite hand.

For $m=3$, in the middle of the interval, the picture is very sharp.

\begin{proposition}[three and three]\label{prop:mir:three}
Let $m=3$ and let there be no forces. For every number $N\geq1$ of layers the massless waves of \eqref{eq:mir:five} are exactly six Weyl waves, at the momenta $K_1,K_2,K_3$, i.e., three with $\gamma_5=1$, which live only in the first layer, and three with $\gamma_5=-1$, which live only in the last one.
\end{proposition}
\begin{proof}
We write $D=R+A$ as in Chapter~\ref{ch:law}, with $R$ hermitian and $A$ antihermitian, and $B=R+1-m=R-2$. Let $u_n$ and $v_n$ be the parts of $\psi_n$ with $\gamma_5=1$ and $\gamma_5=-1$. The equations are $u_{n+1}=Bu_n+Av_n$ and $v_{n-1}=Bv_n+Au_n$, with $u_{N+1}=v_0=0$. We take the sum of the squares of the equations over the layers. As in the proof of Theorem~\ref{thm:wal:sieve} the mixed terms with $A$ cancel, and what remains is a sum of squares equal to zero, hence $u_{n+1}=Bu_n$, $v_{n-1}=Bv_n$ and $Au_n=Av_n=0$. Then $B^Nu_1=u_{N+1}=0$, and since $B$ is hermitian $Bu_1=0$, i.e., $Ru_1=2u_1$ and $u_2=\dots=u_N=0$. In the same way $Rv_N=2v_N$, and only the last layer is occupied. The common solutions of $R=2$ and $A=0$ are the three waves of Chapter~\ref{ch:families}.
\end{proof}
For the other values of $m$ between $2$ and $4$ the two sets of waves are attached to the two walls with a tail, the tails meet in the middle, and they give to each family and its mirror a common mass that is exponentially small in $N$.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round,scale=.98]
\fill[bookblue!6] (0,-1.7) rectangle (8.4,1.7);
\foreach \x in {1.2,2.4,3.6,4.8,6.0,7.2}\draw[gray!55,line width=.5pt] (\x,-1.7)--(\x,1.7);
\draw[bookblue,line width=2.4pt] (0,-1.7)--(0,1.7) (8.4,-1.7)--(8.4,1.7);
\foreach \y/\c in {1.0/kB,0/kC,-1.0/kD}{
 \draw[\c,line width=1.4pt] plot[domain=0:3.4,samples=40] ({\x},{\y-.12+.5*exp(-1.6*\x)});
 \draw[\c,line width=1.4pt,densely dashed] plot[domain=0:3.4,samples=40] ({8.4-\x},{\y-.12+.5*exp(-1.6*\x)});
 \draw[-{Stealth[length=1.8mm]},\c,line width=.9pt] (.55,\y+.42) arc(200:-110:.13);
 \draw[-{Stealth[length=1.8mm]},\c,line width=.9pt] (7.85,\y+.42) arc(-20:290:.13);}
\draw[bookgold,line width=1.1pt,dash pattern=on 6pt off 2pt on 1pt off 2pt] (4.2,-2.0)--(4.2,2.05);
\node[font=\small,text=bookgold!70!black] at (4.2,2.27) {a mirror};
\node[font=\small,align=center] at (0.35,-2.2) {our wall, $n=1$\\three families};
\node[font=\small,align=center] at (8.05,-2.2) {the other wall, $n=N$\\three mirror families};
\end{tikzpicture}
\caption{The corridor of the fifth dimension. Each family (one colour for each axis of the room) has its image on the other wall, with the opposite hand. The continuous and dashed curves are the amplitudes in the layers.}\label{fig:mir:corridor}
\end{figure}

\section{Why the hands come in pairs}\label{sec:mir:nn}
Is it our fault? Perhaps a more intelligent law, on the same crystal or on another one, would have only one end. The answer was found by Nielsen and Ninomiya\index{Nielsen and Ninomiya, theorem of}, and it belongs to topology rather than to physics. We give a proof that contains also our case, with as many rooms, layers and components as we like.

We consider any law of the form $\sum\bar\psi\,\mathcal D\,\psi$, which is the same after the translations of a lattice in four dimensions, with a finite number of components for each cell, and with steps of finite length. On a wave of momentum $p$ the law is a square matrix $\mathcal D(p)$, whose entries are finite sums of the exponentials $e^{ip\cdot t}$. The momenta form a torus, because $e^{ip\cdot t}$ does not change if we add to $p$ a period. A particle is massless where $\mathcal D(p)$ is not invertible. We say that $p_0$ is a \emph{Weyl point}\index{Weyl point} if near to it, after a change of basis of $\psi$ and one of $\bar\psi$, $\mathcal D$ is an invertible matrix next to a block of order two that at the first order in $q=p-p_0$ is one of the two forms
\begin{equation}\label{eq:mir:weyl}
Z\,(q_4+iq_1\sigma_1+iq_2\sigma_2+iq_3\sigma_3)\quad\text{or}\quad Z\,(q_4-iq_1\sigma_1-iq_2\sigma_2-iq_3\sigma_3),\quad Z\neq0.
\end{equation}
The first one is a particle with one hand, the second one with the other. Several Weyl points can be at the same momentum, as several blocks.

\begin{theorem}[the hands come in pairs]\label{thm:mir:nn}
Let $\mathcal D(p)$ be invertible except at a finite number of Weyl points. Then the numbers of points with the two hands are equal. If the law commutes with a group $G$ of internal transformations, they are equal in each irreducible representation of $G$.
\end{theorem}
\begin{proof}
Where $\mathcal D$ is invertible we define the matrix of differential forms $\omega=\mathcal D^{-1}d\mathcal D$ and the form of degree three
\begin{equation}\label{eq:mir:wind}
\Omega=\frac1{24\pi^2}\Tr\,\omega\wedge\omega\wedge\omega .
\end{equation}
From $d(\mathcal D^{-1})=-\mathcal D^{-1}d\mathcal D\,\mathcal D^{-1}$ we have $d\omega=-\omega\wedge\omega$, hence $d\,\Tr\omega^3=-3\Tr\omega^4$. But $\Tr\omega^4=-\Tr\omega^4$, because if we carry the last factor $\omega$ to the first place it passes over three forms of degree one. Thus $d\Omega=0$.

We cut from the torus a small ball around each Weyl point. In what remains $\Omega$ is closed, and by the theorem of Stokes the sum of its integrals over the small spheres is zero, because the torus has no boundary. Each integral does not change if $\mathcal D$ is deformed on the sphere and remains invertible, again because $\Omega$ is closed. Therefore we can keep only the first order, forget the changes of basis, which can be deformed to the identity because the group of the invertible complex matrices is connected, and forget the invertible block, which can be deformed to a constant. The terms that connect the two blocks are of the first order in $q$, and they change the block of order two only at the second order. On the sphere $\abs q=1$ the first form in \eqref{eq:mir:weyl} is then the identical map from the sphere to $\SU(2)$, and the second one is its inverse. The integral of \eqref{eq:mir:wind} is a number $\varepsilon=\pm1$ for the first map, with a sign that depends only on the orientation, and $-\varepsilon$ for the second, since the inversion changes the sign of $\Omega$. The sum is zero, hence the two numbers are equal.

If $\mathcal D$ commutes with $G$, by the lemma of Schur it is a matrix $\mathcal D_\alpha(p)$ for each irreducible representation $\alpha$, repeated as many times as the dimension of $\alpha$, and we apply the first part to each $\mathcal D_\alpha$.
\end{proof}

\emph{Each hand is a source of a flow on the space of the momenta, the opposite hand is a sink, and on a closed surface what comes out must go in.} There is no trick with the weights of the doors, with the number of the components or with the form of the rooms that can change this count. It is also not the price of positivity, which is not mentioned in the proof.

It is instructive to see the theorem at work inside our own law. If we forget the wall and the part $R$, the antihermitian part $A$ of $D$ alone has $16$ massless waves, as we have calculated in Chapter~\ref{ch:families}. On each of them $R$ has a value $\lambda$, and the count is in Fig.~\ref{fig:wal:ladder}. There are eight waves for each hand. What the wall does is to use $\lambda$ as a sieve, i.e., it keeps the waves with $m-2<\lambda<m$, and for $2<m<4$ only three waves pass, all with the same hand. The theorem says that the remaining part must be somewhere, and it is at the other end of the corridor. For $N\to\infty$ the second wall goes away, and with an infinite number of components the theorem does not apply. This is the idea of Kaplan, and it is beautiful, but the forces do not decrease along the fifth direction in our theory. They reach the second wall as they reach the first one.

How can one escape from a theorem? Only from its hypotheses. The steps could have an infinite range. The hand could be defined in a way that depends on the forces, and we shall say a word on this road in Section~\ref{sec:mir:strong}. Or the law could have terms with more than two fermions, i.e., the particles of the second wall could \emph{interact}. The rest of the chapter is on the last possibility.

\section{What our action conserves}\label{sec:mir:exact}
Before we ask what an interaction must break we need to know what is unbroken. We consider the complete action of Chapter~\ref{ch:action}, with the forces, the Higgs field $\varphi$, the field of the kinds $\phi$ and the masses, which are on the first layer.

\begin{proposition}[two exact numbers]\label{prop:mir:two}
Let $a,b$ be complex numbers with $\abs a=\abs b=1$. The action does not change if in all the rooms and layers the fields with one colour mode, i.e., the quarks, are multiplied by $a$, those with three colour modes, i.e., the leptons, by $b$, and the fields $\bar\psi$ by the inverse numbers. This holds for all the values of the link variables, of $\varphi$ and of $\phi$. In a finite crystal every average with a total baryon number or a total lepton number different from zero vanishes.
\end{proposition}
\begin{proof}
Each term contains one $\bar\psi$ and one $\psi$. The steps between rooms and layers, with their link variables in $\GG$, do not change the number of the colour modes. The masses add or remove one weak mode, and they do not touch the colour modes. The substitution in the finite integral has determinant one, since $\psi$ and $\bar\psi$ have inverse factors.
\end{proof}

We must read this correctly. The number that is conserved is the \emph{total} one, and not the one of the first wall. In the Standard Model there are transitions, found by 't~Hooft\index{'t Hooft, transition of}, in which the weak force creates three baryons and three leptons, one for each family. In our theory they happen too on the first wall, but the same transition creates the opposite numbers on the second one. As long as the mirror families are light, somebody always pays the bill at the other end of the corridor.

\section{What cannot live on one wall alone}\label{sec:mir:anomaly}
The transition of 't~Hooft is an example of an \emph{anomaly}\index{anomaly}, i.e., of a symmetry of the classical law of massless particles that the quantum theory of these particles alone cannot keep. We begin with the case that we can compute with the fingers.

\subsection{Counting zero modes}
Let the weak force have a field with instanton number one. By the theorem of the index each doublet with the left hand has one zero mode in this field, and the integral over the fermions is not zero only if every zero mode is occupied. In each family there are four doublets, i.e., three colours of $Q$ and one $L$. If we multiply the quarks by $a$ and the leptons by $b$, the integral over the three families is multiplied by
\begin{equation}\label{eq:mir:ab}
(a^3b)^{\pm3},
\end{equation}
where the sign depends on the sign of the instanton. When this number is not $1$ the pair $(a,b)$ is not a symmetry of the quantum theory of the first wall. The pairs with $a^3b=1$ form the group of $B-L$, the difference of the baryon and lepton numbers, since a baryon is made of three quarks. What is measured by $a^3b$ is the sum $B+L$. Thus \emph{the sum is lost and the difference may survive}, and the only parts of $B+L$ that pass this test are the ones with $(a^3b)^3=1$, which form a group with three elements because the families are three.

\subsection{One formula for three families}
Is this the only obstruction? There are also the forces themselves, the group of $B-L$, and the motions that exchange the families. In Chapter~\ref{ch:kinds} we saw that the exchanges of the four kinds act on the three waves as the $24$ symmetries of a tetrahedron on its three axes, i.e., as permutations of the axes that may reverse some of them. We denote this group by $S_4$. The general question is the following. We put the three families on a closed space $M$ of five dimensions, with a background for all the symmetries, i.e., when we go around a closed path in $M$ the fields come back multiplied by a symmetry. The quantum theory of the massless particles is consistent with the symmetries if a certain phase, which is computed on $M$ from the operator of Dirac, is $1$ for all the spaces $M$ and all the backgrounds. This is the modern form of the anomaly, due to Dai and Freed and to Witten and Yonekura, and it contains also the obstructions that are invisible near the identity of the group.

Let $c_2$ be the class that counts the instantons of the isospin, and let $\gamma$ be the class of $M$ that gives, on each closed path, the phase $a^3b=e^{2\pi i\gamma}$. Moreover let $X=4Y+(B-L)$. In terms of left-handed fields the six components of a family $Q,u^c,d^c,L,e^c,\nu^c$ have
\begin{equation}\label{eq:mir:X}
X=1,\,-3,\,1,\,-3,\,5,\,1 .
\end{equation}
They are all equal to $1$ modulo $4$. Hence the \emph{quarter turn}\index{quarter turn}, i.e., the multiplication of all the left-handed fields by $i$, belongs to the group of the phases generated by $X$, and its square $-1$ is the rotation of the space by $2\pi$.

\begin{theorem}[three families are one family on three sheets]\label{thm:mir:one}
Let $M$ be a closed oriented manifold of dimension five with a background of $\GG$, of the phases $(a,b)$ and of the group $S_4$ of the three axes. The phase of three families of sixteen components is
\begin{equation}\label{eq:mir:formula}
\exp\Bigl(\pm2\pi i\cdot3\,\bigl\langle\gamma\cup c_2,[M]\bigr\rangle\Bigr) .
\end{equation}
In particular it does not depend on the background of $S_4$, and it is $1$ if $a^3b=1$.
\end{theorem}
The proof uses three results that we take from the literature, i.e., the description of the anomaly by a phase, the theorem of Atiyah, Patodi and Singer on manifolds with a boundary, and the fact that the backgrounds which appear below can always be extended to the interior of a manifold of dimension six. What belongs to the tetrahedron is the first step. The reader who has never met bundles and bordism can read this step, accept the rest, and go on from Corollary~\ref{cor:mir:free} without losing the thread.
\begin{proof}
\emph{Three sheets.} Let $\hat M$ be the set of the pairs $(x,a)$, where $x\in M$ and $a$ is one of the three axes of the tetrahedron at $x$. Since the background permutes the axes along the paths, $\hat M$ is a closed manifold that covers $M$ with three sheets, possibly not connected. Three fields $\psi_1,\psi_2,\psi_3$ on $M$ are the same thing as \emph{one} field on $\hat M$, i.e., $\hat\psi(x,a)=\psi_a(x)$, and the operators of Dirac agree. An axis can come back reversed, and then $\hat\psi$ changes sign along a closed path. This sign is $(-1)^X$, because all the $X$ are odd, and we can absorb it in the phase of $X$. It does not change $a^3b$. Therefore three families on $M$ are one family on $\hat M$, with no sign left.

\emph{One family.} A background of $\GG$ and of the phases can be described by two complex bundles $E_3,E_2$ of rank $3$ and $2$ and by the line of a $Spin^c$ structure, without relations between them, and $\gamma$ is the holonomy of the line $\mathcal B$ of the phase $a^3b$. The bordism group of dimension five of these data is zero, since the classifying space has homology without torsion and only in even degrees, and the same is true for $\Omega_n^{Spin^c}$ with $n=1,3,5$, which vanishes. Hence $\hat M$ is the boundary of a manifold $Z$ where the background extends. By the theorem of Atiyah, Patodi and Singer the phase is the exponential of $2\pi i$ times the integral over $Z$ of the characteristic form of degree six of one family. We compute it now. Let $A_1,A_2,A_3$ and $y_1,y_2$ be the curvatures of $E_3$ and $E_2$ in diagonal form, and $t$ the one of the line, in units of $2\pi i$. The six fields have the charges
\begin{equation}\label{eq:mir:charges}
A_i+y_j-t,\quad -A_i-y_1-y_2+t,\quad -A_i+t,\quad -y_j-t,\quad y_1+y_2+t,\quad t ,
\end{equation}
their sum is zero, and one sixth of the sum of their cubes is
\begin{equation}\label{eq:mir:poly}
-c_1(\mathcal B)\,c_2,\qquad c_1(\mathcal B)=A_1+A_2+A_3+y_1+y_2-4t,\qquad c_2=y_1y_2 .
\end{equation}
This is an identity between polynomials, that the reader can expand by hand. Since $\mathcal B$ is flat on the boundary and $c_2$ is an integral class, the integral of $c_1(\mathcal B)c_2$ over $Z$ is $\langle\gamma\cup c_2,[\hat M]\rangle$ modulo the integers.

\emph{Back to $M$.} Both classes on $\hat M$ come from $M$, and $\hat M$ covers $M$ three times. This gives the factor $3$.
\end{proof}

\begin{corollary}[what is free]\label{cor:mir:free}
Three families of sixteen components have no anomaly of $\GG$, of $B-L$, of the quarter turn and of the group $S_4$ of the axes, all together.
\end{corollary}
It is enough to put $\gamma=0$ in \eqref{eq:mir:formula}. The number sixteen counts. With the quarter turn the obstruction is a number modulo $16$, to which each left-handed field gives one unit, and $3\times15=45$ is not a multiple of $16$ while $3\times16$ is. The empty figure of Chapter~\ref{ch:family}, i.e., the neutrino with the right hand, was the one that seemed to do nothing.

\emph{Does this pass to the rooms?} The theorem speaks of slow fields on a smooth space. It needs only that the three slow fields of a wall are permuted, up to signs, as the axes of a tetrahedron, and this is what the waves $\psi_a=\g{u_a}\,\eta$ of the rooms do, where $u_1,u_2,u_3$ are the axes of the room. The motions of the crystal that exchange the kinds contain also a rotation of the space, and then the background of $S_4$ is tied to the one of the rotations. This is a special case of the theorem, thus there is no anomaly of the motions with determinant one, for the slow fields. It is not a theorem on the crystal at the scale of the rooms.

\section{The list for the movers}\label{sec:mir:list}
Suppose now that a new interaction, on the second wall only, empties it. When we leave a house some objects can be carried away freely and others belong to the building. The list is given by an old argument of 't~Hooft.

\begin{proposition}[the list]\label{prop:mir:list}
Suppose that the new interaction leaves on the second wall a single state, separated by a gap from the others and symmetric under all the symmetries that the interaction keeps. Suppose moreover that it keeps $\GG$. Then it breaks $B+L$, except at most the pairs with $(a^3b)^3=1$. No anomaly forbids that it keeps $\GG$, $B-L$, the quarter turn and the permutations of the families, all together.
\end{proposition}
\begin{proof}
The whole theory is a finite integral, and a symmetry that acts in each room is really a symmetry, also when it is different from room to room, if we introduce link variables for it. At long distance the second wall contributes only a phase that respects the symmetries, and the three families of the first wall remain alone. Hence they must be consistent with the unbroken symmetries. If a pair $(a,b)$ is unbroken, in the field of an instanton the factor \eqref{eq:mir:ab} must be $1$. The last statement is Corollary~\ref{cor:mir:free}.
\end{proof}

\begin{table}[ht]\centering\small
\begin{tabular}{@{}L{.40\textwidth}L{.17\textwidth}L{.31\textwidth}@{}}\toprule
symmetry on the second wall & anomaly & an interaction\\\midrule
the forces, $\GG=S(\U(3)\times\U(2))$ & no & may keep them\\
permutations of the families & no & may keep them\\
$B-L$ and the quarter turn & no, with $16$ fields & may keep them\\
a part $\ZZ_3$ of $B+L$ & no, with $3$ families & may keep it\\
all the rest of $B+L$ & \textbf{yes} & \textbf{must break it}\\
motions with determinant $-1$ & they exchange the walls & breaks them\\\bottomrule
\end{tabular}
\caption{The list. The word \emph{may} means only that no anomaly forbids it. The word \emph{must} holds under the hypothesis of Proposition~\ref{prop:mir:list}, i.e., a single symmetric state with a gap.}\label{tab:mir:list}
\end{table}

The hypothesis is important. The symmetry could break by itself, or the mirror families could take their mass from the Higgs field, and in both cases the state is not symmetric. The list agrees with nature, where the number of the baryons is not exactly conserved by the weak force. When the mirror families are gone the transition of 't~Hooft on our wall does not need a partner any more.

\section{Three quarks and one lepton}\label{sec:mir:terms}
Which is the smallest interaction that respects the list? A product with an odd number of fermions changes sign under a rotation by $2\pi$, and in \eqref{eq:mir:X} no pair of left-handed fields is neutral under $\GG$ and $X$. Thus we need at least four fields. In Table~\ref{tab:mir:types} there are all the products of four fields without derivatives that are invariant under $\GG$, $B-L$ and the rotations and that change the number of baryons. They all contain three quarks and one lepton, and up to conjugation they are of six types (calculation, by a list of all the products of four elements).

\begin{table}[ht]\centering\small
\begin{tabular}{@{}lllcc@{}}\toprule
left-handed fields & brackets & hands & three families & invariant under $S_4$\\\midrule
$QQQL$ & $(QQ)(QL)$ & doublets & $57$ & $3$\\
$u^cu^cd^ce^c$ & $(ud)(ue)$ & singlets & $81$ & $4$\\
$u^cd^cd^c\nu^c$ & $(ud)(d\nu)$ & singlets & $81$ & $4$\\
$QL\,\bar u^c\bar d^c$ & $(QL)(ud)$ & both & $81$ & $4$\\
$QQ\,\bar u^c\bar e^c$ & $(QQ)(ue)$ & both & $54$ & $3$\\
$QQ\,\bar d^c\bar\nu^c$ & $(QQ)(d\nu)$ & both & $54$ & $3$\\\bottomrule
\end{tabular}
\caption{The smallest terms that break $B+L$ and keep $\GG$ and $B-L$, with the number of independent terms for three families, and of those invariant under $S_4$ (calculation, with the characters of the groups).}\label{tab:mir:types}
\end{table}

On our crystal there is a term of great simplicity, i.e., the product of four fields \emph{in the same room}. Let $\mathsf C$ be the matrix with $\gamma_\mu^T\mathsf C=s\,\mathsf C\gamma_\mu$ for the four values of $\mu$, where $s$ is a sign, which commutes with $\gamma_5$. For every rotation $\rho$ of the spinors we have $\rho^T\mathsf C\rho=\mathsf C$. We set
\begin{equation}\label{eq:mir:br}
(fg)=f^T\,\mathsf C\,P\,g ,
\end{equation}
where $P$ is the projector on the hand that the field $g$ has among the mirror families, we contract the isospin of two doublets in a bracket and the three colours with the totally antisymmetric symbols, and in the last layer we add
\begin{equation}\label{eq:mir:SN}
S_{\rm mir}=\sum_x\Bigl[g_1(QQ)(QL)+g_2(ud)(ue)+g_3(ud)(d\nu)+g_4(QL)(ud)\Bigr](x,N)+\text{conj.}
\end{equation}

\begin{proposition}[a term in one room]\label{prop:mir:room}
\textup{(i)} The term \eqref{eq:mir:SN} is invariant under the gauge transformations with values in $\GG$, under $B-L$, under the translations of $\La$ and under all the $576$ rotations of the crystal. A single mirror sends it to a similar term for the opposite hand.

\textup{(ii)} Let the action without \eqref{eq:mir:SN} satisfy the hypotheses of Theorem~\ref{thm:pos:main}. Then the action with \eqref{eq:mir:SN} is reflection positive too, in all the $12$ directions of the mirrors, in finite sets of rooms with open ends, and for all the complex numbers $g_1,\dots,g_4$ for which the integral $Z$ of $e^{-S}$ is not zero.
\end{proposition}
\begin{proof}
(i) In each bracket the two fields have the same hand, a rotation commutes with $\gamma_5$ and preserves $\mathsf C$, and therefore each bracket is a scalar. The rotation sends rooms to rooms. The sums of $Y$ and of $X$ vanish in each term. A mirror changes the sign of $\gamma_5$, hence it changes the hand of the projectors.

(ii) A mirror does not cut any room. Hence the term of a room is entirely on one side, and it has an even number of fermions. Let $-T_x$ be the part of $-S$ that \eqref{eq:mir:SN} gives in the room $x$, with the conjugate terms. The rooms of the future add $-\sum T_x$ to the part $\mathcal A$ of the action in \eqref{eq:pos:form}, which remains even, the rooms of the past must add $\theta$ of the same sum, and the terms that cross the mirror do not change. This is what Theorem~\ref{thm:pos:main} admits, and its only request is $\theta(T_x)=T_{\theta x}$. No bound on the $g_i$ is necessary, because the exponential of a sum of products of fermions is a polynomial. We verify the request. The reflection is antilinear, it reverses the products, and $\theta\psi_x=\bar\psi_{\theta x}\,\g\nu$. Hence
\begin{equation}
\theta\bigl(f^T\mathsf CP\,g\bigr)=\bar g\;\g\nu\,(\mathsf CP)^\dagger(\g\nu)^T\,\bar f^{\,T}=s\;\bar g\,P'\,\mathsf C^\dagger\bar f^{\,T},
\end{equation}
where $P'=1-P$, and all the fields on the right are in the room $\theta x$. We used $\mathsf C^\dagger\gamma_\mu^T=s\gamma_\mu\mathsf C^\dagger$, which is the hermitian conjugate of the definition of $\mathsf C$. The result \emph{does not contain $\nu$}, thus it is the same for all the mirrors. It is the conjugate bracket, and we take it as the definition of the word conjugate in \eqref{eq:mir:SN}. The sign $s$ appears twice in a product of two brackets, the coefficients $g_i$ become $\bar g_i$, and the symbols of colour and isospin are real. The numbers $g_i$ are the same in all the rooms, and $\theta^2=1$. Therefore $\theta$ exchanges each term of \eqref{eq:mir:SN} with its conjugate in the reflected room, i.e., $\theta(T_x)=T_{\theta x}$.
\end{proof}

The second part is a gift of the rooms. If matter lived on the corners, a corner could be on the mirror and the term would be cut in two. Here \emph{whatever happens inside a closed room is invisible to the mirror}, and an interaction as strong as we like does not disturb the positive probabilities.

\subsection*{What the four terms leave}
The proposal of Eichten and Preskill, which is at the origin of all this, asks that the interaction breaks all the symmetries that have an anomaly. The masses are on the first layer, and if we forget them each of the six fields has its own phase. We must see which of the six survive. A phase survives if and only if the sum of its angles vanishes in each term. With $g_1,g_2,g_3\neq0$ and $g_4=0$ three phases remain, i.e., $Y$, $X$ and
\begin{equation}\label{eq:mir:third}
Q\to e^{i\theta}Q,\qquad L\to e^{-3i\theta}L,\qquad\text{the others fixed},
\end{equation}
that has an anomaly with the gluons, because only the left-handed quarks turn. With $g_4\neq0$ this phase is broken, and only those of $Y$ and $X$ survive, without any other discrete part, since the minors of order four of the linear system have greatest common divisor one. Four terms are also necessary, because we have six angles and we want to keep two of them. \emph{The two hands must speak to each other also on the second wall.}

There are also the transformations that mix the families, and here the rooms behave in their own way. For the slow fields $\psi_a=\g{u_a}\eta_a$ we must take the mean over the orientations of the rooms. We calculated that for two brackets with the same hand
\begin{equation}\label{eq:mir:mean}
\delta_{ab}\delta_{cd}\,(\eta_a\eta_b)(\eta_c\eta_d)-\tfrac13\bigl(\delta_{ac}\delta_{bd}-\delta_{ad}\delta_{bc}\bigr)(\eta_a\vec\sigma\eta_b)\cdot(\eta_c\vec\sigma\eta_d)
\end{equation}
is the result, up to a common factor and to a sum over the indices $a,b,c,d$ of the families, while for two brackets with different hands only the first part is present. These tensors do not know the three axes, i.e., they are invariant under all the rotations of the space of the families. Of the $54$ generators of the group $\U(3)^6$, that mixes the families separately for each field, $8$ survive with the four terms (calculation). They are $Y$, $X$ and two groups of rotations $\SO(3)$, one for the doublets and one for the singlets. The two rotations have no anomaly of the usual perturbative type, because their triplets are real and the sums of $Y$ and of $X$ vanish over the doublets and over the singlets separately. Hence the terms \eqref{eq:mir:SN} satisfy the request, but at long wavelength they see the families as a sphere and not as three axes. Terms with more derivatives, or with the edges of the room between the fields, can see the axes.

\section{Is it enough?}\label{sec:mir:strong}
We have an interaction that respects the list, the solid and the probabilities. Does it empty the wall? We do not know. What we can do is to say precisely what is known, in the two extreme cases.

\subsection{When the new interaction is weak}
A product of four fields has dimension six, and at long distances a weak interaction of this type fades away. The mirror families remain massless. If something happens it happens when the $g_i$ are of order one or more in the units of the crystal, where no expansion helps.

\subsection{When it is infinitely strong}
One could hope that the stronger the interaction, the better. In a single room and in the last layer, let us consider only the components on which \eqref{eq:mir:SN} acts, i.e., the mirror hand of $\psi$ and the components of $\bar\psi$ that are its partners. They are $16$ for the doublets and $16$ for the singlets, and as many for $\bar\psi$. If the integral of $e^{-S_{\rm mir}}$ over them is not zero, for $g_i\to\infty$ these components are frozen in each room in a single state, symmetric under everything. We calculated the integral for $g_4=0$. With the normalisation of \eqref{eq:mir:br} it is the product of
\begin{equation}
\int e^{-g_1(QQ)(QL)}=5760\,g_1^4,\qquad \int e^{-g_2(ud)(ue)-g_3(ud)(d\nu)}=360\,g_2^2g_3^2 ,
\end{equation}
up to signs. They are not zero, and by continuity the same holds for small $g_4$. Each room is a closed shell, as in an atom of a noble gas. It looks like a success, and it is not.

\begin{proposition}[freezing is not enough]\label{prop:mir:freeze}
Let there be no forces, and let the mirror hand of $\psi$ in the last layer, and its partners in $\bar\psi$, be frozen in each room. For every real $m$ and every $N\geq1$ the massless waves of what remains are the waves $u_1$ with $Au_1=0$ and $\gamma_5u_1=u_1$. Among them there are the $16$ Weyl waves of Fig.~\ref{fig:wal:ladder}, eight for each hand, and at the momenta $0,K_1,K_2,K_3$ there is no other one (calculation). Here the hand is the one of the form \eqref{eq:mir:weyl} near each massless point, and not the value of $\gamma_5$ on the crystal, which is the same for all.
\end{proposition}
\begin{proof}
In the limit the other terms that contain the frozen components are negligible, hence we remove $v_N$ and the equation of $u_{N+1}$. The equations that remain are $u_{n+1}=Bu_n+Av_n$ for $n\leq N-1$, and $v_{n-1}=Bv_n+Au_n$ for $n\leq N$, where $v_0=v_N=0$. We take again the sum of the squares. The last equation is $v_{N-1}=Au_N$, and the mixed terms of all the layers cancel as before. We obtain
\begin{equation}
0=\sum_{n<N}\Bigl(\langle\psi_n,G\psi_n\rangle+\norm{u_{n+1}-Bu_n}^2+\norm{v_{n-1}-Bv_n}^2\Bigr)+\norm{Au_N}^2+\norm{v_{N-1}}^2 .
\end{equation}
Therefore $v_{N-1}=0$, and going back from layer to layer all the $v_n$ vanish. There remain $u_{n+1}=Bu_n$ and $Au_n=0$. Conversely, let $Au_1=0$. By Theorem~\ref{thm:wal:square} $R$ preserves the solutions of $Au=0$, and $u_n=B^{n-1}u_1$ satisfies all the equations. The count of the waves with $Au=0$ is the calculation of Chapter~\ref{ch:families}.

It remains to see that their hands are the ones of that calculation. The partners, i.e., the solutions of the adjoint equations, have $\gamma_5=-1$ and are $\chi_n=B^{n-1}\chi_1$ with $A\chi_1=0$. We take $u_1$ and $\chi_1$ at the same momentum, with $Ru_1=\lambda u_1$ and $R\chi_1=\lambda'\chi_1$, and we denote by a dot the derivative in the momentum. Since $G\geq0$ vanishes on both, also $\langle\chi_1,\dot Gu_1\rangle=0$, and from $G=RA-AR-A^2$ this number is $(\lambda'-\lambda)\langle\chi_1,\dot Au_1\rangle$. Thus waves with different $\lambda$ do not mix at the first order. For $\lambda'=\lambda$ the first order of the law on the waves of all the layers is $\sum_{n=1}^N(\lambda+1-m)^{2(n-1)}\langle\chi_1,\dot Au_1\rangle$, where the term with $n=1$ is one and the others are not negative. The layers only multiply the slope of $A$ by a positive number, and they do not change the hand.
\end{proof}

The three families of our wall are among them, with $\lambda=2$. The other $13$ are new light waves near the frozen wall, five with the hand of our families and eight with the opposite one, and the balance is again zero. We could have expected it. After the freezing the law has again one $\bar\psi$ and one $\psi$ in each term, and Theorem~\ref{thm:mir:nn} applies. \emph{Whatever only freezes some components, room by room, brings the opposite hand back in another place.} If the second wall can be emptied, it is with values of the $g_i$ that are neither small nor infinite, where the fluctuations of neighbouring rooms are strongly correlated.

\subsection{What is known, and what is not}
In models with fewer dimensions there are examples in which interactions give a gap to a number of fermions that is allowed by the anomalies, without breaking the symmetries. This phenomenon is called \emph{symmetric mass generation}\index{symmetric mass generation}, and in four dimensions there are models in the continuum with one family. There are also serious reasons for doubt. For the first proposal of Eichten and Preskill it was argued that the symmetry breaks by itself, or that the particles that remain have both hands. More recently Golterman and Shamir argued that the same interactions create bound states with the opposite hand, and that under precise conditions the whole massless spectrum is again equal for the two hands. These arguments apply to our crystal without changes, and we do not have an answer.

There is also the question of the forces, that until now were absent. For the three families of the first wall the situation is the following. Let
\begin{equation}\label{eq:mir:Q}
\mathcal Q=\gamma_5\bigl((m-1-D)^2-1\bigr) ,
\end{equation}
where now $D$ contains the link variables. The matrices $R$ and $A$ still satisfy $\gamma_5D\gamma_5=D^\dagger$, hence $\mathcal Q$ is hermitian.

\begin{proposition}[an integer protected by the gap]\label{prop:mir:gap}
In every field of forces the fifth direction without walls has a gap if and only if $\mathcal Q$ is invertible. The difference between the numbers of the positive and of the negative eigenvalues of $\mathcal Q$ is an integer, and it does not change under a deformation of the forces and of $m$ that keeps the gap open.
\end{proposition}
\begin{proof}
Let $\mathcal A=m-1-D$. On a wave with momentum $\vartheta$ along the fifth direction the operator is $-(\mathcal A+\cos\vartheta+i\gamma_5\sin\vartheta)$. If it sends $\psi\neq0$ to zero, we take the scalar product with $\gamma_5\psi$. Since $\gamma_5\mathcal A$ and $\gamma_5$ are hermitian, the imaginary part is $\sin\vartheta\,\norm\psi^2=0$. Hence $\cos\vartheta=\pm1$ and $\mathcal A\psi=\mp\psi$, i.e., $\mathcal Q\psi=0$. The converse is clear. An eigenvalue of a hermitian matrix can change its sign only by passing through zero.
\end{proof}
Without forces the gap is open for $2<m<4$. For weak forces it remains open, uniformly in the size of the crystal, and this is Theorem~\ref{thm:wal:weak}, whose constant we have not calculated. What does the integer count? It is not the number of the light waves. For free matter it is zero, because a mirror exchanges the hands and sends $\mathcal Q$ to $-\mathcal Q$. It becomes interesting in a field with a topological charge, that the mirror reverses too. There one half of the difference is the \emph{index}\index{index}, and by the theorem of the index in the continuum we expect one unit for each family and for each unit of charge, with the sign of the hand. We have not proved this for the rooms, but we have calculated an example. In a periodic crystal with $384$ rooms and a constant field of $\U(1)$ with charge one, the index is $1$ for $m=1$ and $-3$ for $m=3$. It changes sign with the charge, it is zero in a field without charge, and a small random disturbance of the field does not change it. With $1536$ rooms we find the same two numbers (calculation). Thus the field sees one family in the first interval, and three families with the opposite hand in the second. When the forces are strong we know two things that are not good, i.e., the gap cannot stay open for all the fields, since the integer must change when the topology of the field changes, and the interval of $m$ in which the families live moves with the field. We do not know if, at the strength that the forces have in nature, there is a value of $m$ with exactly three light families.

\subsection{One hand from the beginning}
There is another road, in which the second wall is sent to infinity and only one hand is kept. The hand is then defined by the sign of $\mathcal Q$, thus it depends on the forces, and one must choose a phase of the integral over the fermions in a local and gauge invariant way. For the simplest lattices L\"uscher solved this problem for abelian forces, and Kadoh and Kikukawa for the electroweak ones in a part of the fields. A recent preprint of Craig claims a construction for a class that contains the Standard Model, with a bound on the fields. We have not verified it, and we have not done the same work for the rooms. This road has a price. All the small loops must be near to one, and for the operator of the usual lattice Lu and Shao prove that the positivity under reflections fails. We must choose, i.e., \emph{either a second wall that must be emptied, with positive probabilities, or one hand only, without a proof that the probabilities are positive}.

\section{Left and right in the solid}\label{sec:mir:hand}
We cannot leave this subject without asking the solid. Does it know what a hand is? In the plane a hand is the sense in which we go around a clock. We are going to see that in our crystal a hand is the relative sense of \emph{two} clocks.

Around a corner there are $24$ nearest corners, the vectors $\pm e_i\pm e_j$, and $24$ nearest holes, the vectors $\pm e_i$ and $\frac12(\pm1,\pm1,\pm1,\pm1)$. The first ones are divided in three orthogonal frames, e.g., $\{\pm e_1\pm e_2,\pm e_3\pm e_4\}$, and so are the second ones, i.e., $\{\pm e_i\}$ and the vectors $\frac12(\pm1,\pm1,\pm1,\pm1)$ with an even or an odd number of signs minus. The group of the $1152$ motions around a corner permutes the three frames of corners and the three frames of holes. We call $\pi_N(g)$ and $\pi_H(g)$ the two permutations.

\begin{theorem}[the two clocks]\label{thm:mir:hand}
For each of the $1152$ motions
\begin{equation}\label{eq:mir:det}
\det g=\operatorname{sgn}\pi_N(g)\cdot\operatorname{sgn}\pi_H(g) .
\end{equation}
Hence a motion exchanges the two walls if and only if it is odd on exactly one of the two sets of frames. The four combinations of signs are equally frequent, with $288$ motions each.
\end{theorem}
\begin{proof}
Both sides are homomorphisms to $\{\pm1\}$, and the group is generated by its $24$ reflections. They are of two types, and it is enough to look at one reflection for each. The one in the direction $e_1$ changes the sign of one coordinate. It preserves each frame of corners and the frame $\{\pm e_i\}$, and it exchanges the other two frames of holes. The one in the direction $e_1-e_2$ exchanges two coordinates. It preserves the three frames of holes and the frame of corners that contains $e_1-e_2$, and it exchanges the other two. In both cases exactly one permutation is odd and the determinant is $-1$. The pair of signs is a homomorphism onto a group with four elements, whose fibres have $1152/4$ elements.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=.92]
\newcommand{\dial}[5]{\draw[gray!60] (#1,0) circle(.72);
 \shade[ball color=#2] (#1,.72) circle(.15);\shade[ball color=#3] ({#1-.624},-.36) circle(.15);\shade[ball color=#4] ({#1+.624},-.36) circle(.15);
 \ifnum#5>0 \foreach \a in {112,232,352}\draw[-{Stealth[length=1.9mm]},line width=.9pt] ({#1+.72*cos(\a)},{.72*sin(\a)}) arc(\a:\a+72:.72);
 \else \foreach \a in {68,188,308}\draw[-{Stealth[length=1.9mm]},line width=.9pt] ({#1+.72*cos(\a)},{.72*sin(\a)}) arc(\a:\a-72:.72);\fi}
\draw[rounded corners,bookblue!40,fill=bookblue!4] (-1.0,-1.55) rectangle (3.0,1.15);
\draw[rounded corners,bookblue!40,fill=bookblue!4] (5.6,-1.55) rectangle (9.6,1.15);
\dial{0}{kB}{kC}{kD}{1}\dial{2}{bookblue}{bookgold}{gray!60}{1}
\dial{6.6}{kB}{kC}{kD}{1}\dial{8.6}{bookblue}{bookgold}{gray!60}{-1}
\node[font=\small] at (1,-1.25) {one hand};\node[font=\small] at (7.6,-1.25) {the other hand};
\node[font=\small] at (0,0) {$\pi_N$};\node[font=\small] at (2,0) {$\pi_H$};\node[font=\small] at (6.6,0) {$\pi_N$};\node[font=\small] at (8.6,0) {$\pi_H$};
\draw[<->,line width=.9pt] (3.25,.2)--(5.35,.2);\node[font=\small,above] at (4.3,.2) {$\det=-1$};
\end{tikzpicture}
\caption{Two clocks with three hours each, i.e., the three frames of the nearest corners, which are permuted as the three families, and the three frames of the nearest holes. If one clock is reversed the hand changes. If both are reversed it does not.}\label{fig:mir:clocks}
\end{figure}

The solid gives a precise meaning to the hand, and it refuses to prefer one. Every Platonic solid is equal to its image in a mirror, and whatever is built only from it contains both walls with the same rights. The preference comes always from something that is placed by us, i.e., the masses on the first wall and the term \eqref{eq:mir:SN} on the second one. In nature the preference is there, and we do not know from where it comes.

\begin{status}
\emph{Proved.} The second wall is the mirror image of the first (Prop.~\ref{prop:mir:image}), and for $m=3$ without forces the light waves are exactly three and three (Prop.~\ref{prop:mir:three}). For laws of finite range, with finitely many components and two fermions in each term, the hands are equal in number (Thm.~\ref{thm:mir:nn}). The formula for the anomalies of three families, with three results of topology taken from the literature (Thm.~\ref{thm:mir:one}). The term in one room respects the forces, $B-L$, the $576$ rotations and the positivity (Prop.~\ref{prop:mir:room}). Freezing the mirror hand is not enough (Prop.~\ref{prop:mir:freeze}). The two clocks (Thm.~\ref{thm:mir:hand}).

\emph{Calculated.} The hands of the sixteen waves; the numbers of Table~\ref{tab:mir:types}; the mean \eqref{eq:mir:mean} and the eight generators that survive; the two integrals in one room; the index in a field with charge one, on a small crystal.

\emph{Assumed.} For the list, a single symmetric state with a gap; for the motions of the crystal, the slow fields.

\emph{Open.} If any interaction gives a gap to the mirror families and leaves the first wall intact. The survival of the three families when the forces have their real strength. The origin of the hand. \textbf{Until one of these roads is open, the theory is not chiral, and it is not a description of our world.}
\end{status}

\section*{Notes and sources}\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The theorem of Section~\ref{sec:mir:nn} is due to Nielsen and Ninomiya \cite{Nielsen1981}. The families on a wall are due to Kaplan \cite{Kaplan1992} and Shamir \cite{Shamir1993}, and fermions in the rooms between mirrors, also with walls, were studied by Cox \cite{Cox2026}. The violation of $B+L$ is in \cite{tHooft1976} and the argument of Section~\ref{sec:mir:list} in \cite{tHooft1980}. For the anomaly as a phase see \cite{Dai1994,Witten2019}. That one family of sixteen components has no anomaly with these symmetries is known \cite{GarciaEtxebarria2019,Davighi2020}, as is the free part $\ZZ_3$ of $B+L$ for three families \cite{Koren2022,GarciaEtxebarria2019}.

The idea of emptying a wall with interactions that break exactly the anomalous symmetries is of Eichten and Preskill \cite{Eichten1986}, and Creutz, Tytgat, Rebbi and Xue \cite{Creutz1997} put such interactions on the second wall for the matter of the Standard Model. They noted that for an infinite strength the last layer decouples and the mirrors return on the previous one, and Proposition~\ref{prop:mir:freeze} is the form of this remark for our term. That sixteen is the good number is discussed in \cite{You2014}. Models in the continuum are in \cite{Razamat2021}, and a review is \cite{Wang2022}. The doubts are in \cite{Golterman1993b,Golterman2025}, and the tension between exact phases and instantons in \cite{Golterman2003}. The operators with three quarks and one lepton were classified, for the decay of the proton, in \cite{Weinberg1979,Wilczek1979}. For the road with one hand see \cite{Luscher1999,Luscher2000,Kadoh2008,Craig2026}, and for its problem with the positivity \cite{Lu2026}.
\chapter{The Ledger}\label{ch:ledger}
\begin{chapterabstract}
A theory, like a shop, can look prosperous until somebody opens the book of the accounts. In this chapter we open it. We put on one side what the solid gives, on the other side what we have asked, chosen or adjusted, and we collect in one place everything that has failed. Then we say which observations would close the shop, and we leave to the reader a list of open problems, each one with a first step that can be done.
\end{chapterabstract}

\section{Eight minutes of arc}
In the prologue we invited two guests, the Kepler who saw the five solids between the spheres of the planets and the Kepler who gave up the circle for eight minutes of arc. The first one has spoken for seventeen chapters, and it is right that now the second one takes the word. He is not an enemy. He loved the solids as much as the other, and he only asked them to agree with Tycho.

The rule of this chapter is simple. We do not say that something is \emph{explained} if we have put it in by hand, not even if we have put it in with elegance. We do not say that something is \emph{predicted} if it was known before and if we have made a choice in order to find it. A result that is true under a hypothesis is written next to its hypothesis. A failure is called a failure.

\section{The eight principles, one by one}\label{sec:led:principles}
All that we have obtained rests on eight assumptions with a golden frame. In Table~\ref{tab:led:principles} we recall them with few words, and next to each one we write what it buys and where it is weak. The complete statements are in the chapters.

\begin{table}[t]\centering\footnotesize\setlength{\defaultaddspace}{3pt}
\begin{tabular}{@{}L{.235\textwidth}L{.325\textwidth}L{.36\textwidth}@{}}\toprule
principle & what it buys & where it is weak\\\midrule
1. States are moved bodies, and they can be added (Ch.~\ref{ch:states}) & motions of a circle, or rotations of a space with three dimensions; the sign of the electron & it is about one body. It does not give the rule of the probabilities\\\addlinespace
2. The sums form a crystal, and the body prefers no line (Ch.~\ref{ch:crystal}) & three dimensions of space, the tetrahedron, the four dimensions of the crystal & \textbf{the step from states to places}: that a sum of motions is also a place is assumed, and it is the largest jump in the book\\\addlinespace
3. A place is a room (Ch.~\ref{ch:rooms}) & every step crosses one mirror, straight; room for families, light and masses & we know that the other choice fails, and this is a good motive but not a derivation\\\addlinespace
4. Turn by the step, and add; one direction is time (Ch.~\ref{ch:law}) & the equations of Weyl and Dirac; positive probabilities in $12$ directions & the strong form of the word \emph{turn}; that there is a time is put in, and we prove only that there is not more than one, if the world is round from far away\\\addlinespace
5. There is a wall (Ch.~\ref{ch:families}) & three families with one hand & a fifth direction that nobody sees, the interval $2<m<4$, the hand, and the second wall\\\addlinespace
6. Matter is a figure without boundary (Ch.~\ref{ch:family}) & sixteen particles with their charges, no anomaly & why fermions should carry the edges of their room, and why the figures are even\\\addlinespace
7. The exchanges are roads (Ch.~\ref{ch:forces}) & the group $S(\U(3)\times\U(2))$ and the hypercharge as a mean & five requests in one frame. Chirality is one of them, thus it is not obtained here\\\addlinespace
8. The lengths are alive (Ch.~\ref{ch:lengths}) & the linear gravity of Einstein at long distances & the law of Regge is assumed, with one more term and its number $\lambda_g$\\\bottomrule
\end{tabular}
\caption{The eight principles, their gains and their weak points.}\label{tab:led:principles}
\end{table}

Eight is a small number, but we should not be proud of it too quickly, since an assumption can be hidden in a word. Outside the golden frames there are other choices, which we have declared in the text and that we repeat here. The Higgs field and the field of the kinds are added in Chapter~\ref{ch:action}, because masses exist and families are different. The three forces have a single trace. The masses act on the first wall only. All the fields of one family have the same $m$ and the same number of layers. The action contains only the simplest terms for the forces, and there are only two fermions in each of its terms, if we do not add the interaction of Chapter~\ref{ch:mirrorfam}. Finally there is an assumption on which all the comparisons with the world depend, i.e., that at distances much larger than a room the theory has a limit and that this limit is the one suggested by its symmetries.

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,every node/.style={align=center},
 r/.style={draw=bookblue,thick,rounded corners=1.5pt,fill=bookblue!5,inner sep=4pt},
 p/.style={circle,draw=bookgold!80!black,thick,fill=bookgold!30,inner sep=1.6pt,font=\small\sffamily\bfseries},
 o/.style={draw=kA,thick,double,rounded corners=1.5pt,fill=kA!6,inner sep=4pt},
 ar/.style={-{Stealth[length=2mm]},thick,bookblue!75}]
\node[r] (m) at (0,0) {\textbf{the motions of a body}, which can be added};
\node[r] (t) at (0,-1.55) {space has three dimensions, the body is a \textbf{tetrahedron}\\its sums are a crystal of dimension four};
\node[r] (k) at (0,-3.35) {mirrors, \textbf{four kinds} of corners, \textbf{rooms}\\one hole, four corners, five doors, six edges, ten lengths};
\node[r] (l) at (-4.3,-5.6) {\textbf{doors}\\Weyl and Dirac,\\positivity};
\node[r] (f) at (-1.45,-5.6) {\textbf{corners}\\three families\\on a wall};
\node[r] (e) at (1.6,-5.6) {\textbf{edges}\\one family,\\three forces};
\node[r] (g) at (4.5,-5.6) {\textbf{lengths}\\a metric,\\linear gravity};
\node[r,very thick,minimum width=7.4cm] (a) at (-1.35,-7.75) {\textbf{one action}, positive, with a round light\\(and two fields that we add)};
\node[o] (o1) at (-4.35,-9.75) {strong forces:\\not known};
\node[o] (o2) at (-1.7,-9.75) {second wall:\\still inhabited};
\node[o] (o3) at (1.05,-9.75) {numbers:\\none derived};
\node[o] (o4) at (4.4,-9.75) {quantum gravity:\\absent};
\node[p] (p1) at (-4.6,0) {1};\node[p] (p2) at (-5.0,-1.55) {2};\node[p] (p3) at (-5.0,-3.35) {3};
\node[p] at (-5.25,-4.62) {4};\node[p] at (-2.5,-5.0) {5};\node[p] at (.52,-5.0) {6};\node[p] at (2.75,-5.0) {7};\node[p] at (5.3,-4.62) {8};
\draw[ar] (m)--(t);\draw[ar] (t)--(k);\draw[bookgold!80!black,thick,densely dashed] (p1)--(m) (p2)--(t) (p3)--(k);
\draw[ar] (k.south)--(l.north);\draw[ar] (k.south)--(f.north);\draw[ar] (k.south)--(e.north);\draw[ar] (k.south)--(g.north);
\draw[ar] (l.south)--(-4.3,-7.28);\draw[ar] (f.south)--(-1.45,-7.28);\draw[ar] (e.south)--(1.6,-7.28);
\draw[ar,densely dashed] (g.south)--(o4.north);\draw[ar,densely dashed] (-4.35,-8.22)--(o1.north);\draw[ar,densely dashed] (-1.7,-8.22)--(o2.north);\draw[ar,densely dashed] (1.05,-8.22)--(o3.north);
\node[font=\scriptsize\itshape,text=kA] at (3.38,-7.75) {the bridge\\between matter\\and lengths\\is missing};
\end{tikzpicture}
\caption{The whole book on one page. The golden circles are the principles, the blue boxes are what we obtain from them, and the red boxes are the places where the road stops. Matter and gravity stand on the same room, but the two actions do not speak to each other yet.}\label{fig:led:chain}
\end{figure}

\section{The great table}\label{sec:led:table}
Now we go line by line through the theory. In Table~\ref{tab:led:great} the second column is what comes from the solid, under the assumptions of the third one and of the lines above it. The fourth column contains what is refuted and what we do not know. Where a statement is known only by a calculation we write it.

{\footnotesize\setlength{\defaultaddspace}{3pt}\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}L{.115\textwidth}L{.265\textwidth}L{.205\textwidth}L{.305\textwidth}@{}}
\caption{The ledger of the theory.}\label{tab:led:great}\\\toprule
line & what comes from the solid & assumed, or fitted & refuted, or open\\\midrule\endfirsthead
\toprule line & what comes from the solid & assumed, or fitted & refuted, or open\\\midrule\endhead
\midrule\multicolumn{4}{r}{\emph{continues}}\\\endfoot
\bottomrule\endlastfoot
space & dimension three; the tetrahedron and no other regular solid & principles 1, 2 & open: why motions are added, why no line is preferred\\\addlinespace
the crystal & dimension four; mirrors, corners, exactly four kinds, one way to paint them & the unit of length & open: why sums of motions are places\\\addlinespace
the rooms & all equal, one corner of each kind, five doors with their weights, the names of the edges are global & principle 3 & refuted: matter on the corners, if the quarks mix (see the failures)\\\addlinespace
the law & one law up to the scale; Weyl for each hand at long wavelength & principle 4; matter is a spinor & open: why there is a time\\\addlinespace
probabilities & positive in the $12$ directions of the mirrors, in finite sets of rooms with open ends, with forces, Higgs field and masses & bounds on the masses of the doors; $Z\neq0$ & open: the limit of large distances\\\addlinespace
three families & three waves, with one hand and one speed, and no other one, for free matter & principle 5; chosen: $2<m<4$, the hand & weak forces: the gap stays open, with a constant not computed. Open: strong forces\\\addlinespace
the second wall & what an interaction may keep and must break; a term in one room that respects the probabilities & for the list: a single symmetric state with a gap & \textbf{failed until now}: three mirror families are there. Freezing them is not enough\\\addlinespace
light & all the terms of dimension at most four are round, for any masses and mixing & four constant values of $\phi$ & open: the size of the terms of dimension six\\\addlinespace
one family & sixteen fields with their charges; no anomaly; chiral because no mode is neutral & principle 6; the hand & open: why matter carries the edges\\\addlinespace
the forces & the group with its quotient by $\ZZ_6$; the hypercharge as the mean of six roads & principle 7 & not a prediction: families and colours on the same axes\\\addlinespace
their strength & with one trace, $\frac38$ at the scale of the crystal & one trace; known particles only; fitted: one strength and the scale of the crystal & without the constants of the lattice $0.2076$ and $0.2107$ (one and two loops), against $0.2312$. Open: these constants for the rooms\\\addlinespace
Higgs field & the space $W$, hence its charges & that it exists; fitted: $\mu^2,\lambda_H$ & open: its scale, and why it is so far from the one of the crystal\\\addlinespace
masses and mixing & where they can live, on doors and edges; the form of the matrices & the field $\phi$; fitted: all the coefficients & refuted: the simplest choice; doors without edges; edges without doors. The measured mixing is allowed and not predicted\\\addlinespace
gravity & ten lengths for ten numbers; the symmetry of the displacements; the linear law of Einstein at long distances, for $0<\lambda_g<1$ & principle 8; fitted: $G_N$, $\lambda_g$ & against: curvature, and the fluctuations of a scalar, break the symmetry. When the waves interact, only $\lambda_g=\frac12$ passes the first test, in the directions that we have calculated. Open: chiral matter on rooms that bend\\\addlinespace
the sky & the vacua are vertices of solids; walls between them & a vacuum chosen before the end of inflation, or one of the other three ways out of Chapter~\ref{ch:masses} & excluded: walls born later, if their tension is not extremely small. Nothing on dark matter, on the cosmological constant, on the excess of matter\\
\end{longtable}}

If we read only the second column we have the book that we would like to have written. If we read only the fourth one, we have the reason why the theory is not finished. Both are true.

\section{Shape and number}\label{sec:led:shape}
There is a pattern in the table, and Fig.~\ref{fig:led:circles} shows it. On the side of the shape many places are occupied. On the side of the numbers there is nothing.

\begin{figure}[ht]\centering
\begin{tikzpicture}[font=\footnotesize,scale=.98]
\foreach \y/\t in {0/three dimensions of space,-.55/one time at most,-1.1/the equation of matter,-1.65/a round light,-2.2/three families,-2.75/sixteen particles and their charges,-3.3/the group of the forces,-3.85/the linear law of gravity}{
 \shade[ball color=bookgold] (0,\y) circle(.17);\node[anchor=west] at (.35,\y) {\t};}
\foreach \y/\t in {-4.4/one hand only,-4.95/why there is a time}{\draw[thick,gray] (0,\y) circle(.16);\node[anchor=west] at (.35,\y) {\t};}
\foreach \i in {0,...,25}{\pgfmathtruncatemacro\q{mod(\i,6)}\pgfmathtruncatemacro\w{\i/6}\draw[thick,gray] ({6.6+.72*\q},{-.55-.8*\w}) circle(.2);}
\node[anchor=south,font=\small] at (2.1,.35) {the shape};\node[anchor=south,font=\small] at (8.4,.35) {the $26$ numbers};
\node[align=center] at (8.4,-4.65) {strengths, masses, angles, phases:\\none is derived};
\end{tikzpicture}
\caption{What is obtained under the principles (full) and what is not (empty). The $26$ numbers are those of the Standard Model with Dirac neutrinos. Our action, with all the coefficients that its symmetry allows, has more of them and not less.}\label{fig:led:circles}
\end{figure}

We have a partial explanation of the pattern, i.e., Theorem~\ref{thm:mas:zero}. A broken symmetry can say, by itself, only that two masses are equal or that a mass is zero. The tetrahedron has in it the numbers $2$, $3$, $4$, $6$, $12$ and $24$, and with these one can count the families and the colours. The ratio of the masses of the muon and of the electron is not in a tetrahedron, and we do not believe those who find it there. If the numbers have an explanation, it must come from the dynamics, i.e., from the way in which many rooms together find their state of lowest energy, and not from the form of one room.

There is a second remark, which is less comfortable. The count of Chapter~\ref{ch:action} gives $91$ free numbers, and $52$ combinations of them act on the light families, where $20$ masses and angles can be measured. We cannot fail to reproduce these $20$ numbers, and therefore the success has no value. When a theory cannot be wrong, it is not being tested.

\section{The failures, in one place}\label{sec:led:failures}
We put here everything that went wrong, also what we have repaired by changing the theory, because a repair is a part of the history of the accounts.

\emph{Matter on the corners.} It was the first and the most natural idea. Four kinds of corners give three waves, and we could put a particle on each corner. Then the solid can protect the round cone of the light only if the quarks do not mix (Chapter~\ref{ch:light}). In nature they mix, and light that goes at different speeds in different directions is excluded with an enormous precision. The rooms cure this disease, and Principle 3 was chosen when the disease was known. A reader who thinks that it was chosen \emph{because} of the disease is right.

\emph{The simplest masses.} If we take only the terms of lowest degree in the field of the kinds, the vacua are the vertices of a tetrahedron or of an octahedron. They are beautiful, and they give masses that disagree with those of the leptons and of the quarks by large factors (Chapter~\ref{ch:masses}). It is the point in which our own first Kepler was refuted.

\emph{Masses on the doors only, or on the edges only.} The doors do not mix the third family of quarks enough. The bound is $0.0120$, and the measured number is $0.0421$. The edges alone fail by a larger margin. With both the disagreement disappears, together with the predictions.

\emph{One trace.} If the three forces have the same strength at the scale of the crystal, with the known particles only, the mixing angle of the weak force is $0.2076$ at one loop and $0.2107$ at two loops, against the measured $0.2312$ (Chapter~\ref{ch:strength}). The constants that come from the crystal are not known for the rooms, and they shift the result. We should not hope that they save us, because a different form of the action of the forces would give different constants, and a number that we can adjust in this way is not a prediction.

\emph{The mirror families.} They are still there. We have a theorem that says that they must be there for all the actions with two fermions in each term, a list of what could remove them, a term that respects the list, and a proof that the easiest way of using it does not work (Chapter~\ref{ch:mirrorfam}). This is the most serious problem of the theory. As it stands it does not describe our world, where the weak force acts on one hand.

\emph{Gravity is alone.} The ten lengths have the law of Einstein only in the classical linear theory. A rigid crystal is in conflict with a gravity that interacts (Chapter~\ref{ch:einstein}), a crystal that bends loses its symmetry where there is curvature, and it loses it also by the fluctuations of a quantum scalar, as far as we have computed them. The fermions with one hand do not know yet how to walk in a room whose walls move.

\emph{The walls in the sky.} If four equal kinds become different after inflation, distant regions make different choices, and the walls between them are excluded by the observations. Chapter~\ref{ch:masses} gives four ways out, i.e., a choice made before the end of inflation, a symmetry that was never restored, an extremely small number in the potential, or four values that are constants and not a field. We have a reason for none of them.

\emph{The scalars.} The solid does not explain why the Higgs field is so light in comparison with the scale of the crystal. We have to adjust its mass by hand, as everybody does, and this is not a consolation.

\section{What does not count as a success}\label{sec:led:coincidences}
Some facts in this book are pleasant and must not be counted twice. The three families and the three colours are on the same three axes of the room. We proved that no quantity invariant under the forces can see this coincidence, thus it is a property of our description and not of the world. The two waves of gravity that $\lambda_g$ removes are functions of the same type as the isospin. We do not see any use of this. The $24$ motions, the $24$ permutations of the kinds and the $24$ nearest corners are three different sets with the same number, and only a part of their relations has a role.

There is also the question of the choices that we made with the answer in our hands. We knew that the families are three when we chose the interval of $m$. With $0<m<2$ there is one light wave, and with $6<m<8$ there are two. The tetrahedron does not say ``three'', it says ``one, three, three, two, three, three, one'', and we have chosen the second word. It is remarkable that this word is in the list, with the same hand and the same speed for the three waves. It would be dishonest to say more. In the same way we knew that matter is chiral when we asked it in Principle 7, and we knew the charges of one family when we asked for figures without boundary. What the solid gives in these cases is not a prediction of the facts, but a \emph{reason why they stay together}, i.e., a small number of requests from which a long list follows. This is worth something, and its value is the one that we said, not more.

\section{What would refute the theory}\label{sec:led:refute}
A theory that is not refuted by anything says nothing. Ours is exposed on three levels.

\emph{Observations that would end it.} We begin with matter. A fourth family of the known type, i.e., with the same charges and one hand, has no place among the waves of the wall for $2<m<4$, and there is no interval with four. A free particle without colour and with a charge that is not an integer, in the usual units, does not exist among the representations of $\GG$, and if one is found, and if it is not bound by a new force, the quotient by $\ZZ_6$ is wrong. Then there is light. In the rooms all the terms of dimension at most four are round. We have also proved that the $96$ rotations do not allow any term of dimension five for the free light, and that the terms of dimension six, at the first order, change the speed of the two polarisations by the same amount. If a splitting of the polarisations in empty space were observed, constant or growing with the first or the second power of the energy, the $96$ rotations would not be a symmetry of the world, and the protection that made us choose the rooms would be an illusion.

\emph{Calculations that would end it.} These are more probable, and nearer. A simulation of the forces at their real strength could show that for no value of $m$ there are three light waves. In this case the reason for the number three disappears. Somebody could prove that no local interaction can empty the second wall and leave the first one intact. There are already arguments in this direction. Then Principle 5 would be a dead end, and with it the hand of matter. Finally the limit of large distances could not exist, or it could be different from what its symmetries suggest.

\emph{Observations that would change the action.} A decay of nuclei with two electrons and no neutrinos would show that the neutrinos have a mass of Majorana type. The action \eqref{eq:act:S} has only Dirac masses, and it should be completed. A precise anomaly in the unity of the three strengths, or a new force, would act on the hypothesis of one trace and not on the group. The roads generate twelve bosons, but nothing in the principles forbids others.

There is no observation, today, that supports the theory against the Standard Model. The first natural place where the two differ is a correction to the speed of very energetic particles, of the order of $(aE)^2$, with the axes of the solid. If $a$ is near to the length of Planck, the cosmic rays of the highest energy are at the border of the sensitivity for terms of this size, under hypotheses on their composition. If instead $a$ is the length of $3\cdot10^{-31}$ metres suggested by the hypothesis of one trace (Chapter~\ref{ch:strength}), the terms are larger by more than eight powers of ten, the comparison is much more severe, and it has still to be made. For this reason the coefficient of this correction, which we have not calculated, is not an academic question.

\section{Open problems, with a first step}\label{sec:led:open}
We finish with work. A problem is useful if one knows how to begin, and for each of the following we suggest a step that is finite and that can fail. The order is the one of our interest.

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=1.9em,itemsep=4pt]
\item \emph{Do three families survive the strong forces?} In a field with a topological charge the families are seen by the index, i.e., by one half of the difference between the numbers of the positive and of the negative eigenvalues of the matrix $\mathcal Q$ of \eqref{eq:mir:Q}. In a constant field with charge one we calculated $1$ for $m=1$ and $-3$ for $m=3$. First step: take random fields of $\SU(3)$ with the weight of the loops of four and six rooms, on a small crystal and without the effect of the fermions, keep those with a charge different from zero, follow the index when $m$ goes from $0$ to $6$, and see if there is still an interval where it is $-3$ times the charge.

\item \emph{Can the second wall be emptied?} First step: the limit of infinite strength is solved in Chapter~\ref{ch:mirrorfam}, and it leaves thirteen new light waves. Compute the first correction, in which the frozen components make a virtual step to the next room, and see which interactions appear among the thirteen waves. The same question in a crystal of dimension two, where good numerical methods exist, would be a faster test of the idea.

\item \emph{The constant for weak forces.} The gap that protects the three families stays open if all the loops are near to one, and the proof does not say how near. First step: repeat the argument with a free particle in a window and keep all the constants, with the five doors and the two types of loops. A bad constant is better than none.

\item \emph{Fermions in rooms that bend.} This is the bridge that is missing in Fig.~\ref{fig:led:chain}. By Proposition~\ref{prop:ein:doors} the rule $\sum_dw_dn_d=0$, which is what makes the law possible, does not need equal rooms. First step: write the law with the sizes and the normals of a deformed room, join the frames of two rooms by a rotation, and check if a displacement of one corner of the flat crystal, which changes many lengths and no geometry, still costs nothing to the fermion.

\item \emph{The first trace of the crystal.} First step: expand the quadratic form of the light on the doors to the fourth order in the momentum. The $96$ rotations allow exactly three terms (calculation), and one of them is round and does not change the speed. The coefficients of the other two, as functions of $\beta_4/\beta_6$, are a finite calculation of linear algebra, and they can be compared with the cosmic rays.

\item \emph{The strength of the forces.} First step: compute at one loop, for the action with two types of loops, the three constants of colour, isospin and hypercharge as functions of $\beta_4/\beta_6$. If they always go in the wrong direction, one trace is refuted without any escape. If they can go in both, the relation is empty, and it is good to know it.

\item \emph{Masses from four numbers.} The matrices of the quarks have many coefficients because the functions of $\phi$ are arbitrary. First step: take on the edges the simplest antisymmetric function, $f=c\,(\phi_i-\phi_j)$, and on the doors a function of degree one. Then few numbers must reproduce six masses, three angles and a phase. We expect a failure, and we would like to know its form.

\item \emph{The crystal inside the crystal.} The corners $\La=(1+i)\Hur$ are a copy of the sums $\Hur$, larger by $\sqrt2$ and turned. A crystal that contains itself is what one needs to study how a law changes with the scale. First step: for free matter, sum over the rooms that disappear when one goes from a crystal to its larger copy, repeat, and find the fixed point. This is the road to the limit of large distances.

\item \emph{Lengths that fluctuate.} The fluctuations of a scalar break the symmetry of the displacements. First step: repeat the calculation with the fermions of the rooms, whose contribution has the opposite sign. It is improbable that the two cancel, but a crystal that asks for a given number of fermions would be a surprise worth looking for.

\item \emph{Why a switch should be a dimmer.} In Principle 7 the exchange of two corners is made gradually, by the shortest road. First step: write a small mechanical model of one edge, i.e., a rotor whose two positions are the two orders of the corners, and see if the shortest road is its state of lowest energy or only one of the possible ones.

\item \emph{Why a place is a sum of motions.} It is the oldest question of the book and the least technical. A point of the crystal is a sum of motions, and a state of the spin is also a sum of motions. First step: decide if a law exists in which the two are the same thing, i.e., a particle whose state of spin is its position, and say what goes wrong with two of them.

\item \emph{The hand.} The solid contains the two hands with the same rights, and the wall chooses. First step: look for a state of lowest energy in which the choice is made by the rooms together, as a crystal of sugar chooses one of its two forms although the law of the molecules does not.
\end{enumerate}

\section{The balance}
What is the balance of these accounts? A severe reader can say that we have exchanged a list of facts for a list of principles, and that the second list is not much shorter than the first one. We think that he is right on the length and not on the quality. The facts of the Standard Model are of different types, i.e., a dimension, a group, a table of charges, a number of copies, an equation, and nothing in them says that they should be in the same book. The principles all speak of the same body. The corners, the doors, the edges and the lengths of one tetrahedron with a hole are all used, and no use disturbs the others, although each of them could have done it. We have seen many places where a sign could have been wrong.

This is an argument of beauty, and in the prologue we said how much such an argument is worth. The spheres of Kepler were beautiful and false. They were also a way of asking why the planets are at certain distances, a question that was then abandoned, because the distances are an accident of history. It is possible that three families and sixteen particles are an accident of history too. It is also possible that they are not. We have shown that the question can be asked in a precise way, on the simplest of the solids, up to the point in which the answer is a calculation that can say no.

\begin{status}
\emph{Proved, under the principles.} The dimension of space, the solid, the four kinds, the rooms, the law, the positivity, the three waves of free matter, the round light up to dimension four, the sixteen fields, the group of the forces, the symmetry of the linear gravity and, for $0<\lambda_g<1$, its law at long distances.

\emph{Assumed.} Eight principles, two fields, one trace, and a limit of large distances.

\emph{Fitted.} The strengths, the scale of the crystal, the angle $\theta$ of the strong force, the Higgs potential, all the masses and the angles, $G_N$ and $\lambda_g$.

\emph{Refuted.} Matter on the corners together with the mixing of the quarks, under the hypotheses and with the estimate of Chapter~\ref{ch:light}. The simplest masses. Masses on the doors only, or on the edges only. One trace without the constants of the crystal and with the known particles only.

\emph{Open, and decisive.} The second wall. The three families at the real strength of the forces. Matter and gravity in one theory.

\emph{Confirmed by an observation that the Standard Model does not explain.} Nothing, until now.
\end{status}

\section*{Notes and sources}\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The masses, the angles and the strengths that we compare with the theory are those of the Particle Data Group \cite{Takahashi2026}, and the masses at the scale of the $Z$ are in \cite{Huang2021}. That the corrections of a crystal can be transported to low energies, and that this is a danger for all the theories of this type, was observed by Collins and collaborators \cite{Collins2004}. The limits on a light with two speeds are in \cite{Kostelecky2013,Gerasimov2021}, and the sensitivity of the cosmic rays to corrections of the order of $(aE)^2$ is studied in \cite{Abreu2022}. The arguments against a chiral first wall next to a wall emptied by interactions are in \cite{Golterman1993b,Golterman2025}.
\chapter*{Epilogue: What a Solid Can Say}\label{ch:epilogue}
\addcontentsline{toc}{chapter}{Epilogue: What a Solid Can Say}
\markboth{Epilogue}{Epilogue}

\section*{The road, seen from its end}
We began with a question that seemed to have no meaning, whether two motions can be added. Let us look back at what the question has done. It has chosen a space of three dimensions, because in a larger one the sum of two motions is in general not a motion. It has chosen a solid, because among the solids only the tetrahedron has motions whose sums do not crowd together. The motion that does nothing has given a fourth direction. The motions have put their mirrors in the space, and the mirrors have made the rooms, and each room has turned out to be a tetrahedron with a hole above it. Then we have put in the room a particle that is turned by each step that it makes, and we have read on the four corners three families, on the six edges one family of particles and the group of the three forces, and on the ten lengths the ten numbers of a metric.

At no point of this road did we look for the solid. We asked for a property, and the solid came. This is, we believe, the most beautiful feature of the construction, and it is also the reason why we have been careful to count what we were asking. The requests are eight. Some of them, as the sum of the states, are among the best tested facts of nature. Others, as the wall in a fifth direction or the choice of an interval for its mass, are there because without them the road stops, and we have not hidden it.

\section*{Shape without number}
The result has a strange form. The solid says how many and which, and it is silent on how much. It gives three families, but not their masses. It gives the charges of the particles, but not the strength with which they are felt. One could be disappointed. But the same thing happens with every symmetry. A crystal of salt is made of cubes, and the cube does not know the size of the grain. The theorem of Chapter~\ref{ch:masses} says it in a precise way. For the masses of the particles, a symmetry that is broken can make two of them equal, or make one of them vanish, and it can do nothing else. A ratio such as the one between the masses of the electron and of the muon is not in the language of the solids.

There are then two possibilities. The first one is that the numbers have another origin, dynamical or historical, and that a theory of shape is complete when it stops where the shape stops. The second one is that we have not yet asked the right question to the same body. We do not know which of the two is true, and it would be a pity to pretend to know it.

\section*{On necessity}
What does it mean to explain that something is three? In the \emph{Timaeus} the solids were the forms on which a craftsman looked while he was making the world. Today we do not look for a craftsman, but the word \emph{explanation} keeps something of that image. We are satisfied when we see that a thing could not be otherwise. Mathematics gives this satisfaction in the purest form, and there are five solids because there cannot be six.

A physical theory never has this kind of necessity. It has at most a conditional one, i.e., if we grant this, that follows. What we can do is to make the conditions few, simple and visible, and the consequences many. The value of a principle is measured by the distance between what it says and what it gives. To say that motions can be added is to say very little, and to receive from it the dimension of space, a body and a crystal is to receive a great deal. To say that a mass lies between two and four, and to receive three families, is a less good exchange. The reader has now all the elements to judge each exchange, and we would like the judgement to be made in this way, principle by principle, and not by looking at the elegance of the whole.

\section*{What remains to be done}
The open problems are in the last chapter, and we recall here only three of them. The second wall carries a mirror copy of matter, and nobody has seen it in nature, thus it has to be removed or the theory is wrong. The three waves have been counted without forces, and we must know if they survive when the forces have their real strength. Gravity, as it is written here, is classical, and matter does not feel it yet. Each of these problems can be attacked with calculations that can be started tomorrow, and each of them can end the story. We consider this a virtue.

Kepler did not find the distances of the planets in the five solids, but he looked for them with so much care that he found something else. If the reader closes this book with the desire to hold a tetrahedron, to turn it, and to ask it one more question, the book has done its work.

\appendix
\cleardoublepage\thispagestyle{empty}\vspace*{60mm}{\centering\sffamily\color{bookblue}\Huge\bfseries Appendices\par}\phantomsection\addcontentsline{toc}{part}{Appendices}\cleardoublepage
\titleformat{\chapter}[display]{\sffamily\color{bookblue}\raggedright}{\large Appendix \thechapter}{6pt}{\LARGE\bfseries}[\vspace{4pt}{\color{bookgold}\titlerule[1pt]}]
\chapter{Quaternions, Motions and Finite Groups}\label{app:quat}
\begin{chapterabstract}
This appendix contains the tools of the first chapters with their proofs, i.e., the quaternions and the rotations, the algebra of Clifford and its motions, the list of the finite groups of rotations, the three groups of the solids with their characters, and the theorem on two bodies and one phase.
\end{chapterabstract}

\section{Quaternions and rotations}\label{sec:quat:rot}
A quaternion is $q=q_0+\vec q$, where $q_0$ is a real number and $\vec q=q_1i+q_2j+q_3k$ is a vector of $\RR^3$. From $i^2=j^2=k^2=-1$ and $ij=k=-ji$, $jk=i=-kj$, $ki=j=-ik$ the product is
\begin{equation}\label{eq:quat:prod} pq=p_0q_0-\vec p\cdot\vec q+p_0\vec q+q_0\vec p+\vec p\times\vec q . \end{equation}
It is associative, because this can be checked on $i,j,k$. The conjugate $\bar q=q_0-\vec q$ satisfies $\overline{pq}=\bar q\,\bar p$ and $q\bar q=q_0^2+|\vec q|^2=|q|^2$. Hence
\[ |pq|^2=p\,q\,\bar q\,\bar p=|p|^2|q|^2 , \]
each $q\neq0$ has the inverse $\bar q/|q|^2$, and the quaternions of length one are a group, which is the sphere $S^3$.\index{quaternions!unit} The scalar product of $\RR^4$ is $p\cdot q=\Real(\bar pq)=\frac12\mathrm{tr}(\bar pq)$. The left and the right multiplications by unit quaternions are rotations of $\RR^4$. The unit quaternions are the matrices of $\SU(2)$, if we write
\[ i=-\mathrm i\sigma_1,\quad j=-\mathrm i\sigma_2,\quad k=-\mathrm i\sigma_3 \]
with the matrices of Pauli. The elements $a+bk$ are the complex numbers $\CC\subset\HH$, which act from the right, and $\HH=\CC\oplus i\,\CC$ is the space $\CC^2$ of the spinors.

\begin{proposition}[rotations]\label{prop:quat:rot}
Let $n$ be a unit vector and $g=\cos\frac\theta2+n\sin\frac\theta2$. The map $x\mapsto g\,x\,\bar g$ fixes the real numbers, and on $\RR^3$ it is the rotation by the angle $\theta$ around $n$. Every rotation of $\RR^3$ is obtained in this way, from exactly two unit quaternions, which differ by the sign.
\end{proposition}
\begin{proof}
The vector $n$ commutes with $g$ and is fixed. Let $v$ be orthogonal to $n$. Then $vn=-nv$, hence $v\bar g=gv$ and $gv\bar g=g^2v=(\cos\theta+n\sin\theta)\,v=v\cos\theta+(n\times v)\sin\theta$. This is the rotation. Every rotation of $\RR^3$ has an axis and an angle. If $g$ and $h$ give the same rotation, $\bar hg$ commutes with $i,j,k$, hence it is a real number of modulus one.
\end{proof}

In the same way every rotation of $\RR^4$ is $x\mapsto l\,x\,\bar r$ with $l,r$ unit quaternions, and the pair is determined up to a common sign. Indeed, if the rotation sends $1$ to $u$, the map followed by the multiplication by $\bar u$ fixes $1$, and it is a rotation of $\RR^3$.

\section{The algebra of Clifford}\label{sec:quat:cliff}
We must show that the rule $v^2=|v|^2$ of Sect.~\ref{sec:thr:clifford} does not lead to contradictions. For each subset $I$ of $\{1,\dots,n\}$ we take a symbol $e_I$, and we consider the real vector space with these $2^n$ symbols as a basis. We define
\begin{equation}\label{eq:quat:cl} e_I\,e_J=(-1)^{\nu(I,J)}\,e_{I\triangle J},\qquad \nu(I,J)=\#\{(i,j):\ i\in I,\ j\in J,\ i>j\} , \end{equation}
where $I\triangle J$ contains the elements that are in only one of the two sets. The number $\nu$ counts the exchanges that put the indices in order. Modulo two it is linear in $I$ and in $J$, if the sum of two sets is $\triangle$. Hence both $(e_Ie_J)e_K$ and $e_I(e_Je_K)$ have the sign $\nu(I,J)+\nu(I,K)+\nu(J,K)$, and the product is associative. Moreover $e_i^2=1$ and $e_ie_j=-e_je_i$ for $i\neq j$, so that $v^2=|v|^2$ for each vector.

The products of $m$ orthogonal vectors change sign when two of them are exchanged. If we pass to another orthonormal basis, a product of $m$ different vectors of the new one is a combination of products $e_{i_1}\cdots e_{i_m}$, and the terms with a repeated index cancel by antisymmetry. Hence the \emph{degree} does not depend on the basis. For arbitrary vectors the part of degree $m$ of $a_1\cdots a_m$ is linear in each of them and antisymmetric. It is denoted by $a_1\wedge\dots\wedge a_m$, and its coefficients are the determinants of the components, so that it is zero if and only if the vectors are dependent. The reversal multiplies the degree $m$ by $(-1)^{m(m-1)/2}$, i.e., by $+1$ for $m=0,1,4,5,\dots$ and by $-1$ for $m=2,3,6,7,\dots$

\begin{proposition}[motions and rotations]\label{prop:quat:spin}
For each product $g$ of an even number of unit vectors the map $x\mapsto g\,x\,\bar g$ is a rotation of $\RR^n$. Every rotation is obtained in this way, from exactly two motions, $g$ and $-g$.
\end{proposition}
\begin{proof}
The map is a product of an even number of mirrors, hence it is a rotation. Conversely, a rotation turns some orthogonal planes and fixes the rest, and in each of the planes it is the product of two mirrors. If $g$ and $h$ give the same rotation, $f=\bar hg$ is even and commutes with all the vectors. We write $f=A+e_1B$, where $A$ and $B$ do not contain $e_1$, $A$ is even and $B$ is odd. Then $e_1f=e_1A+B$, and $fe_1=e_1A-B$, because $Be_1=-e_1B$. Hence $B=0$, and $f$ does not contain $e_1$. The same is true for each $e_i$, so that $f$ is a number, and from $f\bar f=1$ it is $\pm1$.
\end{proof}

For $n=3$ the motions are the unit quaternions, with the names \eqref{eq:thr:ijk}. In fact by Theorem~\ref{thm:thr:add} every element of even degree is a multiple of a motion.

\section{The finite groups of rotations}\label{sec:quat:klein}
\begin{theorem}[Klein]\label{thm:quat:klein}
Let $R$ be a finite group of rotations of $\RR^3$, with $N\geq2$ elements. Then $R$ is one of the following.
\begin{itemize}
\item[\textup{(i)}] The rotations of a pyramid, i.e., the turns by the multiples of $\frac{2\pi}N$ around one axis.
\item[\textup{(ii)}] The rotations of a prism, i.e., $N=2p$ with $p\geq2$, the turns by the multiples of $\frac{2\pi}p$ around one axis, and $p$ half turns around axes orthogonal to it.
\item[\textup{(iii)}] The $12$ rotations of the tetrahedron, the $24$ of the cube, or the $60$ of the icosahedron.
\end{itemize}
Only the groups in \textup{(iii)} have no line that is sent into itself by all the rotations.
\end{theorem}
\begin{proof}
\emph{The poles.} Each rotation different from $1$ fixes two opposite points of the sphere, which we call its poles.\index{poles, counting of} The group sends poles to poles. We divide them into orbits $O_1,\dots,O_m$. If a pole of $O_a$ is fixed by $p_a\geq2$ rotations, the identity included, then $O_a$ has $N/p_a$ elements. We count the pairs made of a rotation different from $1$ and one of its poles. They are $2(N-1)$, and also $\sum_a\frac N{p_a}(p_a-1)$. Hence
\begin{equation}\label{eq:quat:count} 2-\frac2N=\sum_{a=1}^m\Bigl(1-\frac1{p_a}\Bigr) . \end{equation}
The left-hand side is at least $1$ and less than $2$, and each term on the right is at least $\frac12$ and less than $1$. Therefore $m=2$ or $m=3$.

\emph{Two orbits.} Then $\frac2N=\frac1{p_1}+\frac1{p_2}$ and $p_a\leq N$, so that $p_1=p_2=N$. There are two poles, one axis, and we are in case (i).

\emph{Three orbits.} Then $\frac1{p_1}+\frac1{p_2}+\frac1{p_3}=1+\frac2N>1$. With $p_1\leq p_2\leq p_3$ the solutions are
\[ (2,2,p),\ N=2p;\qquad(2,3,3),\ N=12;\qquad(2,3,4),\ N=24;\qquad(2,3,5),\ N=60 . \]

For $(2,2,p)$ with $p\geq3$ the third orbit has two poles, which are opposite, because the opposite of a pole is a pole fixed by the same rotations. The $p$ rotations that fix them are the turns of case (ii). The other $p$ rotations exchange the two poles, hence they are half turns around orthogonal axes. For $p=2$ there are only half turns, and two of them commute only if their axes are orthogonal, so that there are three orthogonal axes.

For $(2,3,3)$ an orbit has four poles. One of them, $v$, is fixed by the turns by a third, which carry the other three in a circle, because none of them can be fixed alone. So the other three have the same distance from $v$, and this is true for each of the four. They are the corners of a regular tetrahedron, whose rotations are $12$, as many as $R$.

For $(2,3,4)$ an orbit has six poles, with $p=4$, and it contains the opposite of each of its poles, since the other two orbits have different $p$. The turns by a quarter around $v$ carry the four poles different from $\pm v$ in a square, at a constant height with respect to $v$. This set of four contains the opposites of its points, hence the height is zero. The six poles are the corners of a regular octahedron, whose rotations are $24$.

For $(2,3,5)$ an orbit has twelve poles, with $p=5$, and again it contains the opposites. The turns by a fifth around $v$ divide the ten poles different from $\pm v$ in two regular pentagons, at the heights $h$ and $-h$ with $h\geq0$. If $h=0$ the poles would be orthogonal or opposite two by two, and in the plane orthogonal to $v$ there would be ten of them, which is impossible. Hence $h>0$. The scalar product of two neighbours in the upper pentagon is $h^2+(1-h^2)c$ with $c=\cos72^\circ>0$, and since it is positive it must be $h$. The equation $h^2(1-c)-h+c=0$ has the solutions $h=1$, which is excluded, and $h=\frac c{1-c}=\frac1{\sqrt5}$. The twelve points are then determined up to a rotation, and they are the corners of a regular icosahedron, whose rotations are $60$.

\emph{The lines.} In (i) and in (ii) the principal axis is preserved. If one of the groups in (iii) preserved a line, its two poles would be an orbit with two elements, or two orbits with one element, but the smallest orbit of poles has $4$, $6$ or $12$ elements, and the line must be made of poles, because a turn by a third sends into itself only its own axis.
\end{proof}

Now let $\Gamma$ be a finite group of unit quaternions. If it has an even number of elements it contains an element of order two, which can only be $-1$, because $q^2=1$ gives $(q-1)(q+1)=0$. Then each rotation appears in $\Gamma$ with both signs. If the number is odd, the group of its rotations has the same odd number of elements, and by the theorem it is of type (i). Thus the finite groups of unit quaternions are the cyclic ones, the groups $2D_p$ of the prisms, with $4p$ elements, and the three groups $2T$, $2O$ and $2I$.\index{finite groups of quaternions}

\begin{corollary}[the groups that make a crystal]\label{cor:quat:list}
The finite groups of unit quaternions with integer traces are, up to a rotation, the cyclic ones with $1,2,3,4,6$ elements, the group $2D_2=\{\pm1,\pm i,\pm j,\pm k\}$, the group $2D_3$ with $12$ elements, and $2T$.
\end{corollary}
\begin{proof}
A cyclic group with $m$ elements contains the trace $2\cos\frac{2\pi}m$, which is an integer only for these $m$. The group $2D_p$ contains a cyclic group with $2p$ elements, hence $p=2$ or $p=3$, and its other elements are half turns, with trace zero. For the solids see Theorem~\ref{thm:cry:crystal}.
\end{proof}

\section{The three groups of the solids}\label{sec:quat:solids}
In the position where the half turns around three orthogonal axes are $\pm i,\pm j,\pm k$, the elements are the following.
\begin{itemize}
\item $2T$, with $24$ elements, i.e., $\pm1,\pm i,\pm j,\pm k$ and $\frac12(\pm1\pm i\pm j\pm k)$.
\item $2O$, with $48$ elements, i.e., the ones of $2T$ and the $24$ elements $\frac1{\sqrt2}(\pm u\pm v)$, where $u\neq v$ are two of $1,i,j,k$.
\item $2I$, with $120$ elements, i.e., the ones of $2T$ and the $96$ elements obtained from $\frac12\bigl(0\cdot1\pm i\pm\varphi^{-1}j\pm\varphi k\bigr)$ with the even permutations of the four components, where $\varphi=\frac{1+\sqrt5}2$.
\end{itemize}
We count how many times each trace appears in Table~\ref{tab:quat:traces}. The trace $\pm\sqrt2$ is a quarter of a turn, and $\pm\varphi$, $\pm\varphi^{-1}$ are fifths.

\begin{table}[ht]\centering\small
\caption{The number of the motions with a given trace. The sign $\pm$ means that each of the two values appears the written number of times.}\label{tab:quat:traces}
\smallskip
\begin{tabular}{@{}lccccccc@{}}\toprule
trace & $\pm2$ & $0$ & $\pm1$ & $\pm\sqrt2$ & $\pm\varphi$ & $\pm\varphi^{-1}$ & total\\\midrule
$2T$ & $1$ & $6$ & $8$ & -- & -- & -- & $24$\\
$2O$ & $1$ & $18$ & $8$ & $6$ & -- & -- & $48$\\
$2I$ & $1$ & $30$ & $20$ & -- & $12$ & $12$ & $120$\\\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[the rotations as permutations]\label{prop:quat:perm}
The rotations of the tetrahedron are the even permutations $A_4$ of its four corners. The rotations of the cube are all the permutations $S_4$ of its four diagonals. The rotations of the icosahedron are the even permutations $A_5$ of five objects.
\end{proposition}
\begin{proof}
A rotation that fixes all the corners of the tetrahedron is the identity, and the turns by a third are cycles of three corners, which generate $A_4$, with $12$ elements.

Let $d_1,\dots,d_4$ be vectors along the four diagonals of the cube, directed to the corners of one of the two tetrahedra that the cube contains. Then $d_1+d_2+d_3+d_4=0$, and any three of them are independent. A rotation that sends each diagonal into itself sends $d_a$ to $s_ad_a$ with $s_a=\pm1$. From $\sum_as_ad_a=0$ the four signs are equal, and since the inversion is not a rotation it is the identity. Hence the $24$ rotations are $24$ different permutations of the diagonals, i.e., all of them.

The $15$ half turns of the icosahedron have $15$ axes. If two half turns commute their axes are orthogonal, and in the list of $2I$ we read that the ones that commute with $i$, besides $i$ itself, are $j$ and $k$. Since all the half turns are conjugate, the $15$ axes are divided into five frames of three orthogonal axes, and the rotations permute the five frames. Let $K$ be the group of the rotations that preserve each frame. A turn by a fifth is not in $K$, because its order is not the one of a permutation of three axes with signs. A half turn that preserves a frame, without being one of its three half turns, exchanges two axes of the frame and has the axis at $45^\circ$ from them, and its product with one of their half turns would be a quarter of a turn, which is not in the group. Hence a half turn preserves only its own frame, and it is not in $K$. If a turn by a third were in $K$, its $20$ conjugates would be there too. Then $K$ would have at least $21$ elements, i.e., $30$ or $60$, and a group with an even number of elements contains a half turn. Therefore $K$ contains only the identity, and the $60$ rotations are $60$ of the $120$ permutations of five objects. The only subgroup with half of the permutations is the one of the even ones.
\end{proof}

A \emph{character}\index{character of dimension one} of dimension one of a group is a homomorphism to the complex numbers of modulus one. It is $1$ on the commutators $uvu^{-1}v^{-1}$, because the values commute.

\begin{proposition}[characters of dimension one]\label{prop:quat:char}
The group $2T$ has three characters of dimension one, $2O$ has two and $2I$ has one.
\end{proposition}
\begin{proof}
In all the three groups $iji^{-1}j^{-1}=-1$ is a commutator. Let $u=\frac12(1+i+j+k)$, which carries $i\to j\to k\to i$ by $x\mapsto ux\bar u$. In $2T$ the commutator $u\,i\,\bar u\,i^{-1}=-ji=k$ is there, and in the same way $i$ and $j$. Hence the commutators generate at least $\{\pm1,\pm i,\pm j,\pm k\}$. This is a normal subgroup, and the quotient has three elements, thus it is commutative. The characters are the three of the cyclic group with three elements.

In $2O$ the commutators are in $2T$, because $2T$ is half of the group. They contain $-1$, and their rotations are the commutators of $S_4$, which generate $A_4$. Thus they generate $2T$, and there are two characters. In $2I$ the rotations are $A_5$, whose commutators generate $A_5$, and with $-1$ they generate everything.
\end{proof}

The complete table of the characters of $2T$ is Table~\ref{tab:quat:char}. We write $w=\frac12(1+i+j+k)$ and $\epsilon=e^{2\pi\mathrm i/3}$. The representation $\mathbf2$ is the spinor, $\mathbf3$ is the space of the directions, and $\mathbf2'$, $\mathbf2''$ are the products of the spinor with the two characters $\mathbf1'$, $\mathbf1''$. The rows are orthogonal with the weights in the second line, and $1+1+1+9+4+4+4=24$, hence there are no others.

\begin{table}[ht]\centering\small
\caption{The characters of the group $2T$. The first line contains one element of each class, and the second one the number of its elements.}\label{tab:quat:char}
\smallskip
\begin{tabular}{@{}lccccccc@{}}\toprule
 & $1$ & $-1$ & $i$ & $w$ & $\bar w$ & $w^2$ & $\bar w^2$\\
 & $1$ & $1$ & $6$ & $4$ & $4$ & $4$ & $4$\\\midrule
$\mathbf1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$\\
$\mathbf1'$ & $1$ & $1$ & $1$ & $\epsilon$ & $\epsilon^2$ & $\epsilon^2$ & $\epsilon$\\
$\mathbf1''$ & $1$ & $1$ & $1$ & $\epsilon^2$ & $\epsilon$ & $\epsilon$ & $\epsilon^2$\\
$\mathbf3$ & $3$ & $3$ & $-1$ & $0$ & $0$ & $0$ & $0$\\
$\mathbf2$ & $2$ & $-2$ & $0$ & $1$ & $1$ & $-1$ & $-1$\\
$\mathbf2'$ & $2$ & $-2$ & $0$ & $\epsilon$ & $\epsilon^2$ & $-\epsilon^2$ & $-\epsilon$\\
$\mathbf2''$ & $2$ & $-2$ & $0$ & $\epsilon^2$ & $\epsilon$ & $-\epsilon$ & $-\epsilon^2$\\\bottomrule
\end{tabular}
\end{table}

\section{Two bodies and one phase: the theorem}\label{sec:quat:two}
In Sect.~\ref{sec:sta:two} we asked that the turn of each body around its own pole is a phase, and that the phase is the same for all the bodies. Here is the precise statement. We write $q_a$ for the action of the quaternion $q$ on the body $a$.

\begin{theorem}[one phase for all]\label{thm:sta:two}
Let $V$ be a real vector space on which the motions of $N$ bodies act, each as in case \textup{(ii)} of Theorem~\ref{thm:sta:main}, with sums acting as sums, and such that the motions of different bodies commute. Suppose that there are a linear map $J$ that commutes with all the motions, a state $\psi\neq0$ and a pole $r^{(a)}$ for each body, such that
\begin{equation}\label{eq:sta:phase} r^{(a)}_a\,\psi=J\,\psi\qquad\text{for } a=1,\dots,N , \end{equation}
and that the states obtained by moving $\psi$ generate $V$. Then $J^2=-1$. If we call $J$ the imaginary unit, $V$ is the complex tensor product $\CC^2\otimes\dots\otimes\CC^2$ of $N$ factors, each body acts on its own factor as a spin $\frac12$, and $\psi$ is a product vector.
\end{theorem}

\begin{proof}
\emph{The phase is an imaginary unit.} Let $r=r^{(1)}$. Since $J$ commutes with the motions, $J^2\psi=J\,r_1\psi=r_1J\psi=r_1^2\psi=-\psi$. Then $J^2=-1$ on all the states obtained by moving $\psi$, and on their sums, which are all of $V$. Thus $V$ is a complex space, where the imaginary unit is $J$, and the motions are complex linear.

\emph{The algebra.} If we move the reference state, we can suppose that all the poles are $k$. Let $\mathcal A$ be the algebra of the formal sums of products of quaternions of the $N$ bodies, with complex coefficients. Its complex dimension is $4^N$. It acts on $V$, and it acts on $\CC^2\otimes\dots\otimes\CC^2$. On the second space it is the algebra of all the complex matrices with $2^N$ rows, because for one body the complex combinations of $1,i,j,k$ are all the matrices $2\times2$. The dimensions are equal, hence only the zero of $\mathcal A$ acts there as zero.

\emph{The reference state.} Let $e$ be a vector of $\CC^2$ on which $k$ acts as the imaginary unit, and $E=e\otimes\dots\otimes e$. We consider the element
\[ P=\prod_{a=1}^N\tfrac12\,(1-J\,k_a) \]
of $\mathcal A$. On the tensor product it is the projection on $E$, because $\frac12(1-Jk)$ is one on $e$ and zero on the other eigenvector of $k$. In $V$ we have $-J\,k_a\psi=-J^2\psi=\psi$, hence $P\psi=\psi$.

\emph{The two spaces are the same.} For each $A$ in $\mathcal A$ we have $A\psi=AP\psi$, which depends only on the element $AP$, i.e., on the vector $AE$. Hence $AE\mapsto A\psi$ is a well defined linear map from the tensor product to $V$. It commutes with the motions, and it covers $V$, because the states obtained by moving $\psi$ generate $V$. The vectors that it sends to zero are a subspace preserved by all the matrices, which is zero or everything. It is not everything because $\psi\neq0$. Therefore the map is a bijection.
\end{proof}

What happens if each body has a phase of its own, i.e., if in \eqref{eq:sta:phase} there are different maps $J_a$? For two bodies the largest space of this type is $\HH\otimes_\RR\HH$, of real dimension $16$. There $J_1J_2$ commutes with all the motions and its square is $1$. Hence the space is divided into two parts of dimension $8$, that no motion mixes, where $J_2=J_1$ and $J_2=-J_1$. If in the second part we reverse the pole of the second body, the phase is common also there. We do not find a new type of pair, but two copies of the usual one. The request of the theorem is that the world is one of these parts only.

\begin{remark}[Calculation]\label{rem:quat:calc}
We checked by computer the products and the traces of the three groups, the orthogonality of Table~\ref{tab:quat:char}, the numbers of hidden motions in Table~\ref{tab:sta:groups} and in dimension seven, nine and ten for a random state, the formulas of Propositions~\ref{prop:sta:three} and~\ref{prop:cry:look}, the $1152$ symmetries of $\Hur$, and the neighbours in Remark~\ref{rem:cry:neigh}.
\end{remark}

\section*{Notes and sources}
\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The quaternions are of Hamilton \cite{Hamilton1844} and the algebras of Sect.~\ref{sec:quat:cliff} of Clifford \cite{Clifford1878}. The classification of the finite groups of rotations is classical, and its version with quaternions can be found in Du Val \cite{DuVal1964} and in Conway and Smith \cite{Conway2003}. For the finite groups of quaternions with integer traces see Voight \cite{Voight2021}. Among the works on the common phase of several systems, the ones nearest to Sect.~\ref{sec:quat:two} are \cite{Stueckelberg1960,McKague2009,Aleksandrova2013,Barrios2026,Bang2026}.
\chapter{The Crystal, its Mirrors and its Rooms}\label{app:lattice}
\begin{chapterabstract}
This appendix contains the proofs that were left aside in Chapters~\ref{ch:kinds} and \ref{ch:rooms}. We prove that a crystal of motions must have a place where the order of the motions is forgotten, we describe the group of the mirrors and the group of all the motions of the crystal, and we count what there is for each corner. At the end there is a dictionary with the names used in the literature.
\end{chapterabstract}

\section{A crystal must have kinds}\label{sec:lat:why}
We prove Theorem~\ref{thm:kin:why}. Let $G$ be the group of a solid, written with unit quaternions, and let $R=\ZZ G$ be discrete. We write $\operatorname{tr}(x)=x+\bar x$ and we use on $R$ the product
\begin{equation}\label{eq:lat:form} \langle x,y\rangle=\operatorname{tr}(x\bar y)=2\,x\cdot y . \end{equation}

\begin{lemma}\label{lem:lat:disc}
The product \eqref{eq:lat:form} has integer values on $R$, and $\langle x,x\rangle$ is even. The determinant $D$ of the matrix of the products of a basis of $R$ is an integer larger than one.
\end{lemma}
\begin{proof}
We have seen in Chapter~\ref{ch:crystal} that if the sums are discrete then the trace of every motion is an integer. Since $x\bar y$ is a sum of motions, up to the signs, $\langle x,y\rangle$ is an integer. In particular $\operatorname{tr}(z)$ is an integer for each $z\in R$. Let $x=\sum_an_ag_a$ with $g_a\in G$. Then
\[ N(x)=x\bar x=\sum_an_a^2+\sum_{a<b}n_an_b\operatorname{tr}(g_a\bar g_b) \]
is an integer, and $\langle x,x\rangle=2N(x)$ is even. The set $R$ contains $1,i,j,k$, where $i$ and $j$ are two half turns of the solid around orthogonal axes, and it is discrete, hence it is a lattice of dimension four. Thus $D$ is a positive integer.

Suppose that $D=1$. With the scalar product \eqref{eq:lat:form} a cell of the lattice has volume one. A ball with radius $\varrho$ has the volume $\frac{\pi^2}2\varrho^4$. By the theorem of Minkowski, if this volume is at least $2^4$ the ball contains a point $x\neq0$ of the lattice. We take the equality, i.e., $\varrho^2=4\sqrt2/\pi=1.80\dots$, and we find $0<\langle x,x\rangle\leq1.81$. But this number is an even integer, and we have a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kin:why}]
Let $p$ be a prime number that divides $D$, and let
\[ I=\{x\in R:\ \langle x,y\rangle\in p\ZZ\ \text{for every }y\in R\} . \]
Since $\langle ax,y\rangle=\langle x,\bar ay\rangle$ and $\langle xa,y\rangle=\langle x,y\bar a\rangle$, and since $\bar a\in R$ if $a\in R$, the set $I$ is an ideal on both sides. It contains $pR$, and it is larger, because the matrix of the products is not invertible modulo $p$. It does not contain $1$, because $R$ contains a turn $u$ by one third, that with the right sign satisfies $u^2+u+1=0$, and $\langle u,1\rangle=\operatorname{tr}(u)=-1$. The ring $R/pR$ has $p^4$ elements. Therefore $R/I$ is a ring with $p$, $p^2$ or $p^3$ elements.

We take a maximal ideal on both sides that contains $I$. The quotient $S$ is a finite simple ring, and by the theorem of Wedderburn it is the ring of the matrices $m\times m$ on a finite field with $q$ elements. It has $q^{m^2}$ elements, where $q$ is a power of $p$. If $m\geq2$ they are at least $p^4$, which is too much. Hence $m=1$ and $S$ is a field.

In $S$ the motions commute. From $iji^{-1}j^{-1}=-1$ we obtain $1=-1$, i.e., $p=2$. The field $S$ has then two, four or eight elements. The image of $u$ satisfies $u^2+u+1=0$. In the field with two elements this equation has no solution. A solution is different from $1$, because $3\neq0$, and it satisfies $u^3=1$. In the field with eight elements the non-zero elements are a group of order seven, and there is no element of order three. Hence $S=\FF$. The motions are invertible, thus they go to the three elements that are not zero, and $1,u,u^2$ reach all of them.
\end{proof}

For the tetrahedron the four vectors $\omega,i,j,k$ are a basis of $\Hur$, and the determinant is $D=4$. The ideal of the proof is $\La$ itself. In words, a crystal of motions in dimension four cannot be perfect, and its defect is the place where the motions commute.

\section{The group of the mirrors}\label{sec:lat:mir}
We recall what we know. The room $\Delta$ with the vertices \eqref{eq:roo:example} is limited by the five mirrors \eqref{eq:roo:walls}, and every room is the image of $\Delta$ under exactly one element of $\Mir$ (Theorem~\ref{thm:roo:rooms}).

\begin{lemma}\label{lem:lat:five}
The five reflections in the doors of $\Delta$ generate $\Mir$.
\end{lemma}
\begin{proof}
Let $\Mir_5$ be the group that they generate. If a room is $g\Delta$ with $g\in\Mir_5$, its doors are on the mirrors that are the images by $g$ of the five mirrors of $\Delta$, and the reflections in them are $g\tau g^{-1}\in\Mir_5$, where $\tau$ is one of the five. Hence also the next rooms are images of $\Delta$ under $\Mir_5$, and by the doors we reach all the rooms. Each mirror contains a door of some room, because it is covered by the rooms that touch it. Thus the reflection in any mirror is in $\Mir_5$.
\end{proof}

\begin{proposition}\label{prop:lat:W}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The translations of $\Mir$ are the vectors of $\Lap$.
\item Let $\Mir_0$ be the group of the elements of $\Mir$ that leave the origin in its place. Every element of $\Mir$ is in one way the product of an element of $\Mir_0$ and of a translation by a vector of $\Lap$. The group $\Mir_0$ has $192$ elements, one for each room that has the origin as a vertex, and it is generated by the reflections in the $12$ mirrors $n\cdot x=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The translations by $2n$ are in $\Mir$, as we saw in the proof of Theorem~\ref{thm:kin:four}, and they generate $\Lap$. Conversely a translation of $\Mir$ carries the origin to a corner of the same kind, which is in $\Lap$.

(ii) Let $g\in\Mir$. Then $g(0)\in\Lap$, and $g$ is the product of the translation by $g(0)$ and of an element that leaves the origin in its place. If two rooms have the vertex $0$, one element of $\Mir$ carries the first to the second, and it carries the only corner of kind $0$ of the first one, i.e., the origin, to the only corner of kind $0$ of the second one, i.e., again the origin. Hence $\Mir_0$ has as many elements as the rooms with this vertex. Each room has one corner in $\Lap$, and the translations by $\Lap$ carry each vertex of this kind to each other one. Thus the rooms with a given vertex in $\Lap$ are as many as the rooms that fill the volume of one cell of $\Lap$. The volume of a cell of $\Lap$ is $4\cdot2=8$, and the volume of a room is $\frac1{24}$. The number is $8\cdot24=192$.

The reflection in the mirror $n\cdot x=k$ is the one in $n\cdot x=0$ followed by the translation by $2kn$. Hence the group generated by the reflections in the mirrors through the origin and by $\Lap$ is the whole $\Mir$. The first ones preserve $\Lap$, thus each element of $\Mir$ is a product of them followed by a translation by a vector of $\Lap$. If it leaves the origin in its place the translation is zero, and hence the first ones generate $\Mir_0$.
\end{proof}

\begin{proposition}[the rotations of the mirrors]\label{prop:lat:rot}
The rotations in $\Mir_0$ are $96$, and they are the maps $x\mapsto lxr^{-1}$ with $l,r\in\TT$ and $[l][r]=1$. Both $l$ and $r$ take all the values in $\TT$. The maps with $r=\pm1$ are the products on the left by the elements of $Q_8$, and the maps with $l=\pm1$ are the products on the right by the same elements.
\end{proposition}
\begin{proof}
A reflection has determinant $-1$, thus the rotations are one half of $\Mir_0$, i.e., $96$. Since $2\,n\cdot x=n\bar x+x\bar n$, the reflection in $n\cdot x=0$ is
\begin{equation}\label{eq:lat:refl} x\longmapsto x-(n\bar x+x\bar n)\,n=-n\,\bar x\,n . \end{equation}
If we apply first the reflection of $n$ and then the one of $m$ we obtain
\[ x\longmapsto -m\,\overline{(-n\bar xn)}\,m=(m\bar n)\,x\,(\bar nm) , \]
that is \eqref{eq:roo:96} with $l=m\bar n$ and $r=(\bar nm)^{-1}=\bar mn$. In the field $\FF$ the class of $\bar n$ is $[n]^{-1}$, so that $[l]=[m][n]^{-1}$ and $[r]=[m]^{-1}[n]$, and $[l][r]=1$. This condition is preserved by the products, hence all the $96$ rotations have this form. On the other hand the pairs $(l,r)$ with $[l][r]=1$ are $24\cdot8=192$, because for each $l$ the class of $r$ is given and it has eight elements. Two pairs give the same map only if they differ by a common sign. Hence the maps of this form are also $96$, and the two sets coincide. For $r=\pm1$ the condition is $[l]=1$, i.e., $l\in Q_8$.
\end{proof}

\section{All the motions of the crystal}\label{sec:lat:all}
A motion of the crystal is an isometry of $\RR^4$ that carries mirrors to mirrors. We denote by $\mathsf M$ the group that they form.

\begin{proof}[Proof of Theorem~\ref{thm:roo:groups}]
The parts on $\Mir$ are in Propositions~\ref{prop:lat:W} and \ref{prop:lat:rot}.

\emph{The translations.} The translation by $t$ carries the mirror $n\cdot x=k$ to $n\cdot x=k+n\cdot t$. Hence it is in $\mathsf M$ if and only if every motion reads an integer at $t$, i.e., if $t$ is a corner.

\emph{The kinds.} An element of $\mathsf M$ carries corners to corners, and it carries two corners of the same kind to two corners of the same kind, hence it permutes the kinds. We obtain a homomorphism $\mathsf M\to S_4$, and the elements of $\Mir$ go to the identity. Let $g\in\mathsf M$ go to the identity. The room $g\Delta$ is equal to $h\Delta$ for some $h\in\Mir$, and $h^{-1}g$ carries $\Delta$ to itself and preserves the kinds. Then it leaves the four corners and the hole in their places, and it is the identity, i.e., $g=h\in\Mir$.

Let now $\pi$ be a permutation of the kinds. The vectors from the hole of $\Delta$ to its corners are orthonormal, hence there is an isometry $g$ that leaves the hole in its place and permutes the corners as $\pi$ asks. It carries $\Delta$ to itself, and it permutes its five doors. By Lemma~\ref{lem:lat:five} we have $g\Mir g^{-1}=\Mir$. The mirrors are the images under $\Mir$ of the five mirrors of $\Delta$, because each mirror contains a door of a room. Hence $g$ carries mirrors to mirrors, and it is in $\mathsf M$. The homomorphism is then onto, and its kernel is $\Mir$.

\emph{The count.} The translations by the corners are in $\mathsf M$ and they carry the origin to every corner. Therefore the elements of $\mathsf M$ modulo the translations by $\La$ are as many as the elements of $\mathsf M$ that leave the origin in its place. The elements of $\mathsf M$ modulo the translations by $\Lap$ are $192\cdot24=4608$, by what we have proved, and there are four classes of $\La$ modulo $\Lap$. The result is $4608/4=1152$. One half of them are rotations, because the reflections are among them.
\end{proof}

The rotations around a corner can be written with quaternions also in this case. They are the maps $x\mapsto lxr^{-1}$, where $l$ and $r$ are both in $\TT$, which are $288$, and the maps where both are motions of the cube that are not motions of the tetrahedron, i.e., elements of $\frac{1+i}{\sqrt2}\TT$, which are again $288$. All of them preserve the set $\TT$, because $\frac{1+i}{\sqrt2}$ permutes $\TT$ by conjugation, and hence they carry mirrors to mirrors. They are all different up to the common sign, and their number is $576$. A map of the first type acts on the kinds as $z\mapsto([l][r])^{-1}z$, by Proposition~\ref{prop:kin:ops} and by the product on the right, which acts on $(1+i)y$ in a direct way. This gives again the condition $[l][r]=1$ of the mirrors.

Theorem~\ref{thm:roo:groups} and the group of a room can be seen in the shape of its doors. In Fig.~\ref{fig:lat:dynkin} there is one dot for each door, and two dots are joined if their mirrors form an angle of $60^\circ$. Two dots that are not joined have orthogonal mirrors. The symmetries of the drawing are the $24$ permutations of the four external dots.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round]
\foreach \a/\q/\t in {135/kA/$0$,45/kB/$1$,-45/kC/$\omega$,-135/kD/$\omega^2$}{\draw[line width=1.2pt,gray!80] (0,0)--(\a:1.7);\shade[ball color=\q] (\a:1.7) circle(.16);\node at (\a:2.2) {\t};}
\fill[bookgold] (0,0) circle(.2);\draw[thick] (0,0) circle(.2);\node[right=6pt,font=\small] at (0,0) {fifth door};
\begin{scope}[xshift=5.6cm]
\node[font=\small,align=left,text width=4.9cm] at (0,0) {joined dots: mirrors at $60^\circ$,\\ loops of six rooms\\[6pt] dots that are not joined:\\ orthogonal mirrors,\\ loops of four rooms};
\end{scope}
\end{tikzpicture}
\caption{The five doors of a room. The golden dot is the door opposite to the hole, and the others are the doors opposite to the four corners, with the name of the kind of the corner. In the theory of the groups generated by mirrors this drawing is the extended diagram of type $D_4$, and the weights $2;1,1,1,1$ of the doors are its usual marks.}\label{fig:lat:dynkin}
\end{figure}

\section{What there is for each corner}\label{sec:lat:count}
We count the pieces of the crystal, for each corner. The rooms are $48$, and we divide the number of the pieces of a room by the number of the rooms that share the same piece.

\begin{proposition}[the count]\label{prop:lat:count}
The numbers of the pieces for each corner are the ones of Table~\ref{tab:lat:count}.
\end{proposition}
\begin{proof}
There are three holes for each corner, by Theorem~\ref{thm:kin:corners}, and $16$ rooms around each hole, which are the choices of four signs. The rooms around a corner are $192$ by Proposition~\ref{prop:lat:W}. An edge from a hole to a corner is contained in the rooms around the hole where one sign is fixed, i.e., in $8$ rooms. For the edges between linked corners we count the edges first. Each corner has $24$ linked ones, and each edge has two ends, thus there are $12$ edges for each corner, and all of them belong to some room, since the motions of the crystal carry each one to each other. Indeed the products by $Q_8$ on the left exchange in all the ways the eight links of a given kind that start from the origin, and the other motions permute the kinds. The rooms around an edge are then $48\cdot6/12=24$. The rooms around a triangle are $4$ or $6$ by Proposition~\ref{prop:roo:loops}, and a door belongs to two rooms.
\end{proof}

\begin{table}[ht]\centering\small\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{4.5pt}\begin{tabular}{@{}lccc@{}}\toprule
piece & in one room & rooms that share it & for each corner\\\midrule
corner & $4$ & $192$ & $1$\\
hole & $1$ & $16$ & $3$\\
edge from hole to corner, length $1$ & $4$ & $8$ & $24$\\
edge between two corners, length $\sqrt2$ & $6$ & $24$ & $12$\\
triangle with the hole & $6$ & $4$ & $72$\\
triangle with three corners & $4$ & $6$ & $32$\\
door $i$, volume $\frac16$ & $4$ & $2$ & $96$\\
fifth door, volume $\frac13$ & $1$ & $2$ & $24$\\
room, volume $\frac1{24}$ & $1$ & $1$ & $48$\\\bottomrule
\end{tabular}
\caption{The pieces of the crystal. The number in the last column is $48$ times the first one, divided by the second one.}\label{tab:lat:count}
\end{table}

There is a check that does not use the geometry. In a crystal closed on itself, i.e., on a torus, the alternating sum of the numbers of the vertices, edges, triangles, doors and rooms is zero. Here we have
\[ (1+3)-(24+12)+(72+32)-(96+24)+48=4-36+104-120+48=0 . \]

\section{Dictionary}\label{sec:lat:dict}
The words that we use in this book are chosen for the eyes. In the literature the same objects have other names, and we collect them in Table~\ref{tab:lat:dict} for the reader who wants to compare.

\begin{table}[ht]\centering\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}L{.36\textwidth}L{.57\textwidth}@{}}\toprule
in this book & in the literature\\\midrule
the sums $\Hur$ of the motions & Hurwitz quaternions, which are the dual $D_4^*$ of the lattice of the corners\\
the corners $\La$ & the lattice $D_4$\\
the corners $\Lap$ of the kind of the origin & twice the dual, $2D_4^*$; it is the lattice of the coroots of the affine group\\
the $24$ motions $n$ & vertices of the $24$-cell; the vectors $2n$ are a root system of type $D_4$\\
the $24$ links & the short roots, and with the $2n$ a root system of type $F_4$\\
the group $\Mir$ of the mirrors & the affine Weyl group of type $D_4$\\
$\Mir_0$, with $192$ elements & the Weyl group $W(D_4)$\\
the $1152$ motions around a corner & the Weyl group $W(F_4)$\\
the rooms & the alcoves of the affine group\\
the $16$ rooms around a hole & a $16$-cell of the honeycomb $\{3,3,4,3\}$\\\bottomrule
\end{tabular}
\caption{Dictionary.}\label{tab:lat:dict}
\end{table}

The field $\FF$ and the exceptional group $F_4$ have only the name in common.

\section{Calculations}\label{sec:lat:calc}
None of the proofs of this appendix, or of Chapters~\ref{ch:kinds} and \ref{ch:rooms}, uses a computer. As a check, a program repeats the statements with integer numbers only. It compares the definition of the corners with the ideal $(1+i)\Hur$ on a grid of step $\frac14$, it computes the kinds and the values \eqref{eq:kin:values} of the three waves, it starts from the room \eqref{eq:roo:example} and it goes through the doors until no new room appears, up to the translations of $\Lap$. It finds $192$ rooms, i.e., $48$ for each corner, and for each of them it checks the orthonormal vectors, the four kinds, the balance of the weights and the step $\frac13n$. Finally it generates the $192$ elements of $\Mir_0$, it compares the $96$ rotations with the pairs $(l,r)$, and it counts the $1152$ motions around a corner and their action on the kinds.
\chapter{The Complete Proof of Positivity}\label{app:positivity}
\begin{chapterabstract}
We prove Lemma~\ref{lem:time:cross} and Theorem~\ref{thm:time:pos} with all the details. The theory contains matter in the rooms, forces and a Higgs field on the doors, a real field on the corners, a fifth direction with walls, and masses on the doors and on the edges. At the end we compare the mirror of time with the same mirror used as an ordinary symmetry.
\end{chapterabstract}

\section{The fields and the action}\label{sec:pos:action}
The action is the one of Chapter~\ref{ch:action}, but we write it in a slightly more general form, because the proof uses very little of the meaning of the fields. Let $B$ be a finite set of rooms. The fields are the following.

\emph{Matter.} For each room $x\in B$ and each layer $r=1,\dots,N$ there are the independent anticommuting variables $\psi_{x,r}$ and $\bar\psi_{x,r}$, with values in the product of the spinors and of an internal space $\mathcal F$ of finite dimension. On $\mathcal F$ the group of the forces acts by unitary matrices. There is also a Hermitian matrix $\epsilon$ with $\epsilon^2=1$, which commutes with the group and says which hand is light on the first wall, and $P_\pm=\frac12(1\pm\epsilon\gamma_5)$.

\emph{Forces.} For each room $x$ and each door $d$ of $x$ there is an element $U_{xd}$ of the compact group of the forces, which carries from the door to the room, and $U_{dx}=U_{xd}^{-1}$. The step from $y$ to $x$ through $d$ is $U_{xy}=U_{xd}U_{dy}$. We denote by the same letter the matrices on $\mathcal F$.

\emph{Higgs field.} For each door $d$ there is a vector $\varphi_d$ of a complex space of finite dimension, with $|\varphi_d|\leq\rho$. We call $\bar\varphi_x$ the mean of $U_{xd}\varphi_d$ over the five doors of $x$.

\emph{The field of the kinds.} For each corner $P$ there is a real number $\phi_P$, in a bounded interval.

The masses are given by matrices on $\mathcal F$, which commute with the matrices of the spinors. For each door there is a Hermitian matrix $\mathcal Y_d$, which is a continuous function of $\varphi_d$ and of the values of $\phi$ on the corners of the door. For each room and each pair $i<j$ of kinds there is a matrix $Y_{ij}$, which is a continuous function of $\bar\varphi_x$ and of the values of $\phi$ on the edge $ij$ of the room. \emph{These functions depend only on the names of the door and of the edge, and they are the same in all the rooms.} In Chapter~\ref{ch:action} the matrix $\mathcal Y_d$ is $\mathsf Y_d(\varphi_d)+\mathsf Y_d(\varphi_d)^\dagger$, where $\mathsf Y_d$ adds one weak mode.

The action is $\mathcal S=\mathcal S_{\rm b}+\mathcal S_{\rm m}$. The part of the matter is
\begin{align}\label{eq:pos:Sm}
\mathcal S_{\rm m}=\ &\sum_{x,r}\bar\psi_{x,r}\Bigl((7-m)\,\psi_{x,r}-\sum_dw_d\,(1+\g{n_d})\,U_{xd}U_{dy}\,\psi_{y,r}\Bigr)\\
&-\sum_{x,r}\bar\psi_{x,r}\bigl(P_+\psi_{x,r+1}+P_-\psi_{x,r-1}\bigr)\notag\\
&-\sum_{x,d}\bar\psi_{x,1}\,U_{xd}\,\mathcal Y_d\,(1+\g{n_d})\,U_{dy}\,\psi_{y,1}\notag\\
&+\sum_x\sum_{i<j}\bar\psi_{x,1}\bigl(\hat s_i\hat s_j\,Y_{ij}+\hat s_j\hat s_i\,Y_{ij}^\dagger\bigr)\psi_{x,1},\notag
\end{align}
where $y$ is the room behind the door $d$ of $x$, $\hat s_i=\g{s_i}$, $m$ is real, and $\psi_{x,0}=\psi_{x,N+1}=0$. If the room behind a door is not in $B$, the corresponding step is absent, i.e., the ends of $B$ are open. The part of the bosons is
\begin{equation}\label{eq:pos:Sb} \mathcal S_{\rm b}=-\sum_\ell\beta_\ell\,\Real\Tr U(\ell)+\sum_{x\in B}g_x . \end{equation}
The first sum is over the loops $\ell$ of four or six rooms around the triangles of the crystal (Prop.~\ref{prop:roo:loops}), when they are contained in $B$. The matrix $U(\ell)$ is the product along the loop in some unitary representation. The function $g_x$ is any real continuous function of the bosons in the closed room $x$, i.e., of $U_{xd}$, $\varphi_d$ and $\phi_P$ for the doors and the corners of $x$, with a rule that depends only on the names. The kinetic terms and the potentials \eqref{eq:act:Sh} and \eqref{eq:act:Sf} are of this type, if the potential of a door is divided equally between its two rooms.

\emph{Other terms in one room.} The proof also allows us to add to $\mathcal S$ a sum $\sum_{x\in B}T_x$, where $T_x$ is an \emph{even} polynomial, of any degree, in the matter fields of the room $x$ in all the layers, whose coefficients are continuous functions of the bosons in the closed room $x$. The only request is that $\theta(T_x)=T_{\theta x}$ for the reflection $\theta$ of the next section. In the theory of Chapter~\ref{ch:action} there is no such term, and we shall need one with four fields in Chapter~\ref{ch:mirrorfam}.

The expectation of a function $X$ of the fields is
\begin{equation}\label{eq:pos:exp} \langle X\rangle=\frac1Z\int d\mu\int\prod d\psi\,d\bar\psi\;X\,e^{-\mathcal S} , \end{equation}
where $\mu$ is the product of the measures of Haar for the $U_{xd}$ and of the measures of Lebesgue for the $\varphi_d$ and the $\phi_P$. The integral on the matter fields is the one of Berezin, with the order in which the product of all the pairs $\psi_a\bar\psi_a$ has integral one. The integral without $X$ is $Z$, and we suppose that it is not zero. All the bosons are bounded, thus there is no question of convergence.

\section{The reflection}\label{sec:pos:theta}
Let $\theta$ be the reflection in the mirror $\mathcal M=\{\nu\cdot x=k\}$, where $\nu\in\TT$, $k\in\ZZ$ and $\nu$ goes to the future. We suppose that $\theta B=B$, and we put $\Gamma=\g\nu$. We need three facts of geometry, which were proved in Chapter~\ref{ch:rooms}.
\begin{enumerate}[label=(G\arabic*)]
\item No room is cut by $\mathcal M$. Hence $B=B_+\cup B_-$, and $\theta$ exchanges the future $B_+$ with the past $B_-$ (Def.~\ref{def:roo:rooms}).
\item If a room $y\in B_+$ has a door on $\mathcal M$, the room behind this door is $\theta y$, and the outgoing normal of $y$ is $-\nu$ (Prop.~\ref{prop:roo:doors}).
\item $\theta$ sends each corner to a corner of the same kind, hence doors and edges to doors and edges with the same name and the same weight, and the vectors $s_i$ of $x$ to the vectors $s_i$ of $\theta x$ (Theorem~\ref{thm:roo:names}).
\end{enumerate}

On the configurations $\Phi$ of the bosons the reflection acts by $(\vartheta U)_{xd}=U_{\theta x,\theta d}$, $(\vartheta\varphi)_d=\varphi_{\theta d}$ and $(\vartheta\phi)_P=\phi_{\theta P}$. The bosons $\varphi_d$ and $\phi_P$ that live on $\mathcal M$ do not move. For a function $f$ of the bosons we define $(\theta f)(\Phi)=\overline{f(\vartheta\Phi)}$, and on the matter
\begin{equation}\label{eq:pos:theta} \theta\psi_{x,r}=\bar\psi_{\theta x,r}\,\Gamma,\qquad\theta\bar\psi_{x,r}=\Gamma\,\psi_{\theta x,r} . \end{equation}
We extend $\theta$ to all the polynomials as an antilinear map with $\theta(XY)=\theta(Y)\theta(X)$. Since $\Gamma$ is Hermitian and $\Gamma^2=1$, we have $\theta^2=1$. The \emph{future} $\mathcal A_+$ is the algebra generated by $\psi_{x,r}$ and $\bar\psi_{x,r}$ for $x\in B_+$ and by the continuous functions of the bosons in the closed rooms of $B_+$, those on $\mathcal M$ included.

\begin{lemma}\label{lem:pos:bil}
Let $X=X(\Phi)$ be a matrix on the spinors and on $\mathcal F$, function of the bosons. Then
\begin{equation}\label{eq:pos:bil} \theta\bigl(\bar\psi_{x,r}\,X\,\psi_{y,r'}\bigr)=\bar\psi_{\theta y,r'}\,\Gamma\,X(\vartheta\Phi)^\dagger\,\Gamma\,\psi_{\theta x,r} . \end{equation}
\end{lemma}
\begin{proof}
The left-hand side is $\sum_{a,b}\theta(\psi_{y,r'})_b\,\overline{X_{ab}(\vartheta\Phi)}\,\theta(\bar\psi_{x,r})_a$, and we insert \eqref{eq:pos:theta}.
\end{proof}

\begin{lemma}[the action is equal to its image]\label{lem:pos:inv}
$\theta(\mathcal S)=\mathcal S$. More precisely, $\theta$ sends each term of \eqref{eq:pos:Sm} and \eqref{eq:pos:Sb} to a term of the same sum, for the reflected rooms.
\end{lemma}
\begin{proof}
We look at the terms one after the other. For the diagonal term $X$ is a real number, and $\Gamma\Gamma=1$.

\emph{Steps.} We have $\Gamma\,\g n\,\Gamma=-\g{(\theta n)}$, where $\theta n$ is the image of the vector. For $X=w(1+\g n)U_{xd}U_{dy}$ the matrix in \eqref{eq:pos:bil} is therefore $w(1-\g{(\theta n)})\,U_{\theta y,\theta d}\,U_{\theta d,\theta x}$. The room $\theta y$ has the door $\theta d$ with the outgoing normal $-\theta n$, thus this is the step from $\theta x$ to $\theta y$. The masses on the doors have in addition the factor $\mathcal Y_d$ between the two half steps. It is Hermitian, it commutes with the spinors, and by (G3) its value on $\vartheta\Phi$ is $\mathcal Y_{\theta d}$.

\emph{Fifth direction.} The matrix $\gamma_5$ anticommutes with $\Gamma$ and $\epsilon$ commutes with it, hence $\Gamma P_\pm\Gamma=P_\mp$. The term $\bar\psi_{x,r}P_+\psi_{x,r+1}$ goes to $\bar\psi_{\theta x,r+1}P_-\psi_{\theta x,r}$, i.e., to the opposite step in the reflected room.

\emph{Edges.} The matrix $X=\hat s_i\hat s_jY_{ij}+\hat s_j\hat s_iY_{ij}^\dagger$ is Hermitian. In $\Gamma\hat s_i\hat s_j\Gamma=(\Gamma\hat s_i\Gamma)(\Gamma\hat s_j\Gamma)$ the two signs compensate, and by (G3) we obtain the product of the vectors with the same names in the room $\theta x$. The coefficients are the ones of $\theta x$ for the same reason.

\emph{Bosons.} The function $g_x$ is real and it goes to $g_{\theta x}$, and $T_x$ goes to $T_{\theta x}$ by hypothesis. The loop $\ell$ goes to the loop $\theta\ell$, possibly with the opposite direction, and $\Real\Tr$ does not see it.
\end{proof}

\section{The matrix that crosses the mirror}\label{sec:pos:cross}
We prove first the lemma of Chapter~\ref{ch:time}. We need the sign of an integral and the sign of an exchange. Let $f_1,\dots,f_K$ be the components of $\psi$ and $\bar\psi$ in the future, and let $f_{\rm top}$ be the product of all their pairs $\psi_a\bar\psi_a$. We have $\theta(\psi_a\bar\psi_a)=\theta(\bar\psi_a)\theta(\psi_a)=(\Gamma\psi')_a(\bar\psi'\Gamma)_a$, where the prime denotes the reflected room. Hence $\theta(f_{\rm top})$ is the product of the pairs of the past multiplied by $(\det\Gamma)^2=1$, and
\begin{equation}\label{eq:pos:top} \int\theta(f_{\rm top})\,f_{\rm top}=1 . \end{equation}
For two polynomials $G$ and $G'$ in the matter fields of the future it follows that
\begin{equation}\label{eq:pos:fact} \int\theta(G)\,G'=\overline{G_{\rm top}}\;G'_{\rm top} , \end{equation}
where $G_{\rm top}$ is the coefficient of $f_{\rm top}$ in $G$, because only the monomials that contain all the variables contribute. As for the exchange, we say that a polynomial is \emph{even} or \emph{odd} if all its monomials have an even or an odd number of matter fields. If $X$ and $Y$ are even or odd, then
\begin{equation}\label{eq:pos:prod} \theta(X)X\;\theta(Y)Y=\theta(Y)\,\theta(X)\,X\,Y=\theta(XY)\,XY , \end{equation}
because $\theta(Y)$ passes through the product $\theta(X)X$, which is always even, without a sign.

\begin{proof}[Proof of Lemma~\ref{lem:time:cross}]
Let $-\mathcal S=\mathcal A+\theta(\mathcal A)+\sum\theta(f_i)C_{ij}f_j$, where $\mathcal A$ is even. If $C\geq0$, we write $C=c^\dagger c$ and $B_l=\sum_jc_{lj}f_j$. The last sum is $\sum_l\theta(B_l)B_l$, and the positivity follows from the argument of Sec.~\ref{sec:pos:end}, that here is without bosons.

Conversely, suppose that the theory is reflection positive. For $F=e^{-\mathcal A}f_{\rm top}$ the integral of $\theta(F)Fe^{-\mathcal S}$ is one, by \eqref{eq:pos:top}, hence $Z>0$. Let $f'_1,\dots,f'_K$ be obtained from the $f_i$ with a unitary matrix, let $C'$ be the matrix $C$ in the new basis, and take $F=e^{-\mathcal A}g$ with $g=f'_1\cdots f'_{K-1}$. The even factors $e^{\pm\mathcal A}$ and their images cancel. In the expansion of the exponential of the crossing terms only the one with the two missing variables gives a contribution, and
\begin{equation}\label{eq:pos:nec} \int\theta(F)\,F\,e^{-\mathcal S}=C'_{KK}\int\theta(g)\,g\;\theta(f'_K)\,f'_K=C'_{KK}\int\theta(gf'_K)\,gf'_K=C'_{KK} , \end{equation}
by \eqref{eq:pos:prod} and \eqref{eq:pos:top}, since $gf'_K$ is $f_{\rm top}$ multiplied by a number of modulus one. Thus every diagonal element of $C$, in every orthonormal basis, is non-negative, i.e., $C\geq0$.
\end{proof}

\section{The theorem}\label{sec:pos:thm}
\begin{theorem}\label{thm:pos:main}
Let $B$ be a finite set of rooms with $\theta B=B$. Suppose that all the $\beta_\ell$ are non-negative, and that on each door on $\mathcal M$
\begin{equation}\label{eq:pos:cond} w_d+\mathcal Y_d\geq0 \end{equation}
for all the values of the bosons, for example that $\|\mathcal Y_d\|\leq w_d$. Then $\langle\theta(F)F\rangle\geq0$ for every $F\in\mathcal A_+$, for every real $m$, for every $N$, and for every choice of the functions $Y_{ij}$ and $g_x$, and of the even polynomials $T_x$ with $\theta(T_x)=T_{\theta x}$, as long as $Z\neq0$.
\end{theorem}

Theorem~\ref{thm:time:pos} is this statement for all the mirrors $\nu\cdot x=k$. To prove it, we divide the terms of $-\mathcal S$ in three groups, i.e., those that live on one side, the steps through the mirror and the loops through the mirror.

\subsection{What lives on one side} By (G1) the terms with $7-m$, the steps in the fifth direction, the masses on the edges, the functions $g_x$ and the polynomials $T_x$ belong to one room, and hence to one side. The same is true for a step through a door that is not on $\mathcal M$, because its two rooms are on the same side. A loop goes around a triangle through the doors that contain it. If the triangle is not contained in $\mathcal M$, none of these doors is on $\mathcal M$, and all the rooms of the loop are on one side. Some of these terms contain bosons that live on $\mathcal M$, but these belong to $\mathcal A_+$. Let $\mathcal A$ be the sum of the terms of $-\mathcal S$ of the future. By Lemma~\ref{lem:pos:inv} the terms of the past are $\theta(\mathcal A)$.

\subsection{The steps through the mirror} Let $y\in B_+$ have a door $d$ on $\mathcal M$. By (G2) the other room is $\theta y$, and the action contains the step from $y$ to $\theta y$ and the opposite one. We carry the matter of $y$ to the door,
\begin{equation}\label{eq:pos:chi} \chi_r=U_{dy}\,\psi_{y,r},\qquad\bar\chi_r=\bar\psi_{y,r}\,U_{yd} , \end{equation}
and these are elements of $\mathcal A_+$. Since $\theta d=d$, we have $\theta\bigl((U_{dy})_{ab}\bigr)=\overline{(U_{d,\theta y})_{ab}}=(U_{\theta y,d})_{ba}$, and therefore
\begin{equation}\label{eq:pos:chith} \theta(\chi_r)=\bar\psi_{\theta y,r}\,U_{\theta y,d}\,\Gamma,\qquad\theta(\bar\chi_r)=\Gamma\,U_{d,\theta y}\,\psi_{\theta y,r} . \end{equation}
Let $C_r=w_d+\delta_{r1}\mathcal Y_d$. It acts on $\mathcal F$ only, it is a function only of the bosons on $\mathcal M$, i.e., of $\varphi_d$ and of $\phi$ on the corners of $d$, and it is non-negative by \eqref{eq:pos:cond}. The two steps contribute to $-\mathcal S$ the sum over $r$ of
\begin{align}\label{eq:pos:two}
&\bar\psi_{\theta y,r}U_{\theta y,d}\,C_r(1+\Gamma)\,U_{dy}\psi_{y,r}+\bar\psi_{y,r}U_{yd}\,C_r(1-\Gamma)\,U_{d,\theta y}\psi_{\theta y,r}\\
&\qquad=\theta(\chi_r)\,\Gamma(1+\Gamma)C_r\,\chi_r+\bar\chi_r\,C_r(1-\Gamma)\Gamma\,\theta(\bar\chi_r) .\notag
\end{align}
In the first term $\Gamma(1+\Gamma)=1+\Gamma$. In the second one $(1-\Gamma)\Gamma=-(1-\Gamma)$, and the exchange of the two anticommuting factors gives another sign. Therefore \eqref{eq:pos:two} is
\begin{equation}\label{eq:pos:K} \sum_{a,b}\theta(\chi_{r,a})\,\bigl[(1+\Gamma)C_r\bigr]_{ab}\,\chi_{r,b}+\sum_{a,b}\theta(\bar\chi_{r,b})\,\bigl[(1-\Gamma)C_r\bigr]_{ab}\,\bar\chi_{r,a} . \end{equation}
The matrices $1\pm\Gamma$ and $C_r$ are non-negative and they commute. Their products are non-negative, and so are the transposed matrices. We write each of them as $c^\dagger c$, where $c$ is the square root, which is a continuous function of the bosons on $\mathcal M$. On these functions $\theta$ is the complex conjugation, thus $\theta\bigl(\sum_bc_{lb}\chi_b\bigr)=\sum_b\overline{c_{lb}}\,\theta(\chi_b)$. Hence \eqref{eq:pos:K} is a sum of terms $\theta(B_l)B_l$ with $B_l\in\mathcal A_+$.

\subsection{The loops through the mirror} Let the triangle of the loop $\ell$ be contained in $\mathcal M$. The rooms of $\ell$ are arranged in a circle around it, in the orthogonal plane, and $\mathcal M$ cuts this plane in a line through the centre of the circle. Since $\mathcal M$ does not cut any room, the two halves of the line are in two doors $d,d'$ of the loop, and $\theta$ exchanges the two arcs between them (Fig.~\ref{fig:pos:loop}). If the rooms of the future are $x_1,\dots,x_q$, in the order from $d$ to $d'$, and $d_1,\dots,d_{q-1}$ are the doors between them, let
\begin{equation}\label{eq:pos:V} V=U_{dx_1}U_{x_1d_1}U_{d_1x_2}\cdots U_{x_qd'} , \end{equation}
whose elements are in $\mathcal A_+$. The other arc goes from $d'$ to $d$ through the rooms $\theta x_q,\dots,\theta x_1$, and its product is the inverse of the same road in the reflected configuration, i.e., $V(\vartheta\Phi)^\dagger$. Therefore
\begin{equation}\label{eq:pos:loop} \beta_\ell\,\Real\Tr U(\ell)=\beta_\ell\,\Real\sum_{a,b}V_{ab}\,\overline{V_{ab}(\vartheta\Phi)}=\frac{\beta_\ell}2\sum_{a,b}\Bigl(\theta(V_{ab})V_{ab}+\theta(\overline{V_{ab}})\,\overline{V_{ab}}\Bigr) , \end{equation}
that is again a sum of terms $\theta(B_l)B_l$, because $\beta_\ell\geq0$.

\begin{figure}[t]\centering
\begin{tikzpicture}[line cap=round,scale=.95]
\foreach \shift/\N/\st in {0/4/90,6/6/60}{
\begin{scope}[xshift=\shift cm]
\fill[bookblue!9] (1.8,0) arc(0:180:1.8)--cycle;\fill[black!5] (-1.8,0) arc(180:360:1.8)--cycle;
\foreach \k in {1,...,\N}{\draw[black!45,line width=.8pt] (0,0)--({\k*\st}:1.8);}
\draw[bookgold,line width=2pt] (-2.1,0)--(2.1,0);
\draw[->,>=Stealth,bookblue,line width=1.3pt] (4:1.2) arc(4:175:1.2);
\draw[->,>=Stealth,black!55,line width=1.3pt] (184:1.2) arc(184:355:1.2);
\foreach \k in {1,...,\N}{\shade[ball color=black!25] ({(\k-.5)*\st}:1.2) circle(.14);}
\fill (0,0) circle(.09);
\node[font=\small,right] at (2.1,0) {$d$};\node[font=\small,left] at (-2.1,0) {$d'$};
\end{scope}}
\node[font=\small,bookblue] at (0,2.08) {road $V$, future};\node[font=\small] at (0,-2.1) {its image, past};
\node[font=\small,bookblue] at (6,2.08) {road $V$, future};\node[font=\small] at (6,-2.1) {its image, past};
\end{tikzpicture}
\caption{The four or six rooms around a triangle, seen in the orthogonal plane, where the triangle is the point in the middle. If the triangle is on the mirror (in gold), the mirror contains two doors of the loop, and it divides the loop in a road $V$ of the future and its own image.}\label{fig:pos:loop}
\end{figure}

\subsection{The end of the proof}\label{sec:pos:end} We have obtained
\begin{equation}\label{eq:pos:form} -\mathcal S=\mathcal A+\theta(\mathcal A)+\sum_l\theta(B_l)B_l,\qquad\mathcal A,B_l\in\mathcal A_+ , \end{equation}
where $\mathcal A$ is even, also when it contains the polynomials $T_x$, and each $B_l$ is even or odd. All the terms are even, hence they commute with each other. Let first $F\in\mathcal A_+$ be even or odd. We expand the exponential of the last sum,
\begin{equation}\label{eq:pos:expa} \theta(F)\,F\,e^{-\mathcal S}=\sum_{q\geq0}\frac1{q!}\sum_{l_1,\dots,l_q}\theta(F)F\;\theta(e^{\mathcal A})e^{\mathcal A}\;\theta(B_{l_1})B_{l_1}\cdots\theta(B_{l_q})B_{l_q} . \end{equation}
By \eqref{eq:pos:prod} each term is $\theta(G)G$ with $G=Fe^{\mathcal A}B_{l_1}\cdots B_{l_q}$, and its coefficient is positive.

It remains to integrate $\theta(G)G$. By \eqref{eq:pos:fact} the integral on the matter gives $\overline{G_{\rm top}(\vartheta\Phi)}\,G_{\rm top}(\Phi)$, where $G_{\rm top}$ is a function of the bosons $\Phi_+$ of the future and of the bosons $\Phi_{\mathcal M}$ on the mirror. If $\Phi_-$ are the bosons of the past, the measure is $d\mu(\Phi_+)\,d\mu(\Phi_-)\,d\mu(\Phi_{\mathcal M})$, and $\vartheta$ exchanges the first two factors. Hence
\begin{equation}\label{eq:pos:last} \int d\mu\;\overline{G_{\rm top}(\vartheta\Phi)}\;G_{\rm top}(\Phi)=\int d\mu(\Phi_{\mathcal M})\,\Bigl|\int d\mu(\Phi_+)\,G_{\rm top}(\Phi_+,\Phi_{\mathcal M})\Bigr|^2\geq0 . \end{equation}
All the functions are bounded, thus the series can be integrated term by term. For $F=1$ we find $Z\geq0$, hence $Z>0$.

If $F=F_0+F_1$ with $F_0$ even and $F_1$ odd, then $\langle\theta(F_0)F_1\rangle=\langle\theta(F_1)F_0\rangle=0$, because $\mathcal S$ is even and the number of all the matter variables is even. Hence $\langle\theta(F)F\rangle$ is the sum of the two terms with $F_0$ and with $F_1$, and Theorem~\ref{thm:pos:main} is proved.\hfill$\square$

\section{Where the hypotheses are used}\label{sec:pos:hyp}
The mass $m$ of the wall, the number of the layers and the masses on the edges can have any value, because they live inside one room. The condition \eqref{eq:pos:cond} concerns only the doors. In the theory of Chapter~\ref{ch:action} let $c_{\max}$ be the largest modulus of the coefficients of the doors. The matrix $\mathcal Y_d$ joins the states in pairs, i.e., the state without weak modes with the mode along $\varphi_d$, and the orthogonal mode with the state with two modes. Hence $\|\mathcal Y_d\|\leq c_{\max}|\varphi_d|$, and it is enough that $c_{\max}\,\rho\leq1$, because the smallest weight is $1$. This is why the length of the Higgs field is taken bounded. If it could be arbitrarily large, the condition would fail for some values of the field, and this proof would stop.

The geometry is used only through (G1), (G2) and (G3). For a crystal where matter lives on the corners (G1) is false, because there is matter on the mirror, and (G2) is false for the steps that are oblique.

The number $1$ in the matrix $1+\g n$ of the steps can be replaced by a real number $a$. Then in \eqref{eq:pos:K} the products $w_d(1\pm\Gamma)$ become $w_d(1\pm a\Gamma)$, and without masses on the doors the proof holds for $|a|\leq1$. For $|a|>1$ the statement is false already without forces, by Theorem~\ref{thm:time:a}.

\begin{example}[a check with numbers]\label{ex:pos:num}
Signs are treacherous in this subject, and we made an independent calculation. We take a loop of four rooms with half steps in the group $\ZZ_3$, and a loop of six rooms with half steps in $\ZZ_2$, cut by a mirror in two equal parts. We sum over all the configurations of the forces, and we compute the matrix of the numbers $\langle\theta(F_i)F_j\rangle$, where each $F_i$ is a character of a half step of the future, alone or multiplied by one component of $\psi$ and one of $\bar\psi$. For $a=1$, $\frac12$ and $0$ the matrix is Hermitian and non-negative, within the precision of the machine. For $a=1.3$ it has a negative eigenvalue. It has one also if the matrix of the crossing step is the one of an oblique vector. With a mass on the doors of weight one, it is non-negative for $\|\mathcal Y_d\|=0.9$ and it has a negative eigenvalue for $\|\mathcal Y_d\|=1.6$.
\end{example}

\section{A mirror as a symmetry}\label{sec:pos:sym}
In the proof the mirror acts on the fields as an antilinear map that exchanges $\psi$ with $\bar\psi$. There is also the ordinary action, which moves the rooms and turns the spinors, $\psi_x\mapsto S_\nu\psi_{\theta x}$ with $S_\nu=\gamma_5\Gamma$. The two must not be confused, and for the second one a single mirror is \emph{not} a symmetry. By Theorem~\ref{thm:act:sym} it exchanges the two hands, i.e., it changes $\epsilon$ into $-\epsilon$, because it anticommutes with the $\gamma_5$ of the walls. Only the products of an even number of mirrors are symmetries for all the values of $\phi$ on the four kinds, i.e., the translations of $\Lap$ and the $96$ rotations \eqref{eq:roo:96}.

Why then is the same mirror good for the time? Because $\theta$ exchanges also $\psi$ with $\bar\psi$, and with them the direction of each step. A step upwards in the fifth direction with $P_+$ becomes a step downwards with $P_-$, and this is a term of the same action. In the language of Chapter~\ref{ch:time}, the mirror of time sends a left-handed particle to its right-handed antiparticle, and both of them live on the same wall. The ordinary mirror would send it to a right-handed particle, which lives on the other wall.

\begin{remark}[the sign of the edges]\label{rem:pos:edges}
The coefficients on the edges must change their sign when the two kinds are exchanged, as in \eqref{eq:act:rule}, if we want that also the rotations that permute the kinds are symmetries. The positivity does not need this condition, because a mirror never exchanges two kinds.
\end{remark}

\begin{status}
\textbf{Proved.} The theory with matter, forces, Higgs field, field of the kinds, walls and masses is reflection positive for each mirror $\nu\cdot x=k$, in each finite set of rooms that is symmetric under the mirror and has open ends, if $\beta_\ell\geq0$ and $w_d+\mathcal Y_d\geq0$. For matter with a quadratic action the positivity of the crossing matrix is also necessary.

\textbf{Calculated.} The control of Example~\ref{ex:pos:num}.

\textbf{Assumed.} That $Z\neq0$, and that the bosons $\varphi$ and $\phi$ are bounded.

\textbf{Open.} The limit of infinitely many rooms, and the necessity of the bound on the masses of the doors when the forces are present.
\end{status}

\section*{Notes and sources}
\phantomsection\addcontentsline{toc}{section}{Notes and sources}\markright{Notes and sources}
The structure of the proof, with an action of the form $\mathcal A+\theta(\mathcal A)+\sum\theta(B)B$ and the expansion of the exponential, is the one of Osterwalder and Seiler for the gauge theories on the hypercubic lattice \cite{Osterwalder1978}. The role of the matrix of the couplings is explained in general by Jaffe and Janssens \cite{Jaffe2016,Jaffe2017}. The positivity for a spinor in the chambers between the mirrors, with forces on the bonds, is in Cox \cite{Cox2026}. The numbers of Example~\ref{ex:pos:num} are our own calculation.
\chapter{Exactly Three Waves}\label{app:waves}
\begin{chapterabstract}
Here are the complete proofs of the statements of Chapter~\ref{ch:families}, i.e., the square of the law, the possible values of the toll, the three waves with toll two and the absence of any other one, the sixteen waves, their cones, and the gap for weak forces.
\end{chapterabstract}

\section{The algebra of the five doors}\label{sec:wav:alg}
Without forces the law can be written with five operators. Let $T_0$ be the step through the fifth door and $T_i$ the step through the door opposite to the corner of the kind $i$, i.e., $(T_d\psi)_x=\psi_y$, where $y$ is the room behind the door $d$ of $x$. We write $\hat v=\g v$. The vectors $s_i$ and $\sigma$ depend on the room, and $\hat s_i,\hat\sigma$ are also operators, which multiply $\psi_x$ by the matrix of the room $x$. With the normals $n_0=\sigma$ and $n_i=-s_i$ we have
\begin{equation}\label{eq:wav:RA} R=6-2T_0-\sum_iT_i,\qquad A=-2\hat\sigma T_0+\sum_i\hat s_iT_i . \end{equation}
All the rules follow from the geometry of a door (Prop.~\ref{prop:roo:through}). When we go through the door $i$ only $s_i$ changes its sign, and when we go through the fifth door $s_i$ becomes $s_i-\sigma$ and $\sigma$ becomes $-\sigma$. Hence
\begin{equation}\label{eq:wav:rules}
\begin{aligned}
&T_d^2=1,\qquad T_iT_j=T_jT_i,\qquad(T_0T_i)^3=1,\\
&T_i\hat s_i=-\hat s_iT_i,\quad T_i\hat s_j=\hat s_jT_i\ (j\neq i),\quad T_i\hat\sigma=(\hat\sigma-\hat s_i)T_i,\\
&T_0\hat s_i=(\hat s_i-\hat\sigma)T_0,\qquad T_0\hat\sigma=-\hat\sigma T_0 .
\end{aligned}
\end{equation}
The first line says that a door crossed twice brings us back, and that the loops have four or six rooms (Prop.~\ref{prop:roo:loops}). The steps are unitary and hermitian. We recall that $\hat v\hat w+\hat w\hat v=2\,v\cdot w$, with $s_i\cdot s_j=\delta_{ij}$ and $\sigma\cdot s_i=\frac12$, and that $\sum_is_i=2\sigma$.

\section{The square}\label{sec:wav:square}
We prove \eqref{eq:wal:GC}. With $X=6-R=2T_0+\sum_iT_i$ we have $G=RA-AR-A^2=AX-XA-A^2$, and we collect the products of two steps.

\emph{The same door twice.} For the fifth door $AX$ gives $-4\hat\sigma$, $-XA$ gives $4T_0\hat\sigma T_0=-4\hat\sigma$ and $-A^2$ gives $-4\hat\sigma T_0\hat\sigma T_0=4$. For the door $i$ we find in the same way $\hat s_i+\hat s_i+1$. The sum is
\begin{equation}\label{eq:wav:diag} 4-8\hat\sigma+4+2\sum_i\hat s_i=8-4\hat\sigma . \end{equation}

\emph{Two doors opposite to corners.} For $i\neq j$ the terms of $AX$ are $(\hat s_i+\hat s_j)T_iT_j$, the ones of $-XA$ are the opposite, and the ones of $-A^2$ are $-(\hat s_i\hat s_j+\hat s_j\hat s_i)T_iT_j=0$.

\emph{The fifth door and the door $i$.} With \eqref{eq:wav:rules} the coefficient of $T_0T_i$ is
\[ -2\hat\sigma-2(\hat s_i-\hat\sigma)+2\hat\sigma(\hat s_i-\hat\sigma)=2(\hat\sigma\hat s_i-\hat s_i-1) , \]
and the one of $T_iT_0$ is
\[ 2\hat s_i+2(\hat\sigma-\hat s_i)+2\hat s_i(\hat\sigma-\hat s_i)=2(\hat s_i\hat\sigma+\hat\sigma-1) . \]
Now let $\nu_i=\sigma-s_i$. It is a unit vector, because $1-2\cdot\frac12+1=1$, and $\hat\nu_i\hat s_i=\hat\sigma\hat s_i-1$, $\hat\nu_i\hat\sigma=1-\hat s_i\hat\sigma$. We define
\begin{equation}\label{eq:wav:C} C_i=\hat\nu_i\hat s_i\,T_0T_i,\qquad C_i'=-\hat\nu_i\hat\sigma\,T_iT_0 . \end{equation}
Then $2(1-\hat\nu_i)C_i$ and $2(1-\hat\nu_i)C'_i$ are exactly the two terms above. Since $\sum_i\nu_i=2\sigma$, the sum of the $2(1-\hat\nu_i)$ is $8-4\hat\sigma$, which is \eqref{eq:wav:diag}, and we obtain
\begin{equation}\label{eq:wav:G} G=2\sum_{i=1}^4(1-\hat\nu_i)(1+C_i+C_i') . \end{equation}

\begin{lemma}\label{lem:wav:C}
$C_i$ is unitary, $C_i'=C_i^{-1}$, $C_i^3=1$ and $C_i\hat\nu_i=\hat\nu_iC_i$.
\end{lemma}
\begin{proof}
We omit the index $i$ and we set $U=T_0T_i$. By \eqref{eq:wav:rules} the two steps turn the vectors of the plane of $\sigma$ and $s$ by $120^\circ$,
\begin{equation}\label{eq:wav:rot} U\hat\sigma=-\hat s\,U,\qquad U\hat s=\hat\nu\,U,\qquad U\hat\nu=-\hat\sigma\,U . \end{equation}
Since $\sigma=s+\nu$, with $\sigma\cdot s=\sigma\cdot\nu=\frac12$, we have $\hat s\hat\sigma\hat s=\hat s-\hat\sigma=-\hat\nu$ and $\hat\nu\hat s\hat\sigma=\hat\nu(1-\hat\nu\hat\sigma)=\hat\nu-\hat\sigma=-\hat s$. Therefore
\begin{align*}
CC'&=-\hat\nu\hat s\,U\hat\nu\hat\sigma\,U^{-1}=-\hat\nu\,\hat s\hat\sigma\hat s=\hat\nu^2=1,\\
C\hat\nu&=\hat\nu\hat s\,U\hat\nu=-\hat\nu\hat s\hat\sigma\,U=\hat s\,U=\hat\nu\,\hat\nu\hat s\,U=\hat\nu C,\\
C^2&=\hat\nu\hat s\,U\hat\nu\hat s\,U=-\hat\nu\hat s\hat\sigma\hat\nu\,U^2=\hat s\hat\nu\,U^{-1} ,
\end{align*}
where in the last line $U^3=1$. But $\hat s\hat\nu=\hat s\hat\sigma-1=-\hat\nu\hat\sigma$, hence $C^2=C'=C^{-1}$ and $C^3=1$. Finally $C$ is a product of unitary operators.
\end{proof}

By the lemma $\frac13(1+C_i+C_i^{-1})$ is the orthogonal projector on the space where $C_i=1$. It commutes with the projector $\frac12(1-\hat\nu_i)$, and their product $\Pi_i$ is a projector. Thus $G=12\sum_i\Pi_i\geq0$, and the proof of Theorem~\ref{thm:wal:square} is complete.\qed

\section{The possible tolls}\label{sec:wav:tolls}
\begin{proof}[Proof of Theorem~\ref{thm:wal:three}\,(a)]
Let $A\psi=0$ and $R\psi=\lambda\psi$. From $A\psi=0$, since $\hat\sigma^2=1$, we have
\begin{equation}\label{eq:wav:fifth} T_0\psi=\tfrac12\hat\sigma\sum_i\hat s_iT_i\psi , \end{equation}
and therefore
\begin{equation}\label{eq:wav:N} (6-\lambda)\psi=\mathcal N\psi,\qquad\mathcal N=\sum_iT_i+\hat\sigma\sum_i\hat s_iT_i . \end{equation}
The operator $\mathcal N$ uses only the doors opposite to the corners, and it acts separately on the sixteen rooms around each hole. We fix one hole. Its rooms have $s_i=\varepsilon_if_i$ with $f_1,\dots,f_4$ orthonormal and $\varepsilon_i=\pm1$. For $S\subset\{1,2,3,4\}$ let $\hat s_S$ be the product of the $\hat s_i$ with $i\in S$, in increasing order. Every field on the sixteen rooms can be written in a unique way as $\sum_S\hat s_S\,\eta_S$ with constant spinors $\eta_S$, because the products of the signs $\varepsilon_i$ are a basis of the functions of the signs, and the products of the $\hat f_i$ are invertible.

We can say it in another way. The fields are generated by $\psi_x=M(x)\eta$, where $M$ is a combination of the products $\hat s_S$, with numerical coefficients that do not depend on the room. The matrices $M$ are a copy of the exterior forms in four dimensions, and the products with $k$ factors are the forms of degree $k$. For $i\in S$ we have $T_i\hat s_S\eta=-\hat s_S\eta$, otherwise $T_i\hat s_S\eta=\hat s_S\eta$. Hence on the degree $k$
\begin{equation}\label{eq:wav:sumT} \sum_iT_i=(4-k)-k=4-2k . \end{equation}
Moreover $\hat s_i$ goes through $\hat s_S$ with a sign $(-1)^k$ if $i\notin S$ and with a sign $(-1)^{k-1}$ if $i\in S$. The product of this sign and of the previous one is always $(-1)^k$, so that $\sum_i\hat s_iT_iM\eta=(-1)^kM\sum_i\hat s_i\eta=2(-1)^kM\hat\sigma\eta$, and the right side of \eqref{eq:wav:fifth} is
\begin{equation}\label{eq:wav:refl} M\eta\longmapsto(-1)^k\hat\sigma M\hat\sigma\,\eta . \end{equation}
For a vector $-\hat\sigma\hat v\hat\sigma=\hat v-2(\sigma\cdot v)\hat\sigma$ is the reflection in the direction $\sigma$, and for a product of $k$ vectors \eqref{eq:wav:refl} is the product of the reflected vectors. Thus \eqref{eq:wav:refl} is the reflection acting on the forms of degree $k$. It has the value $-1$ on the forms that contain the factor $\sigma$, which are $\binom3{k-1}$, and $+1$ on the ones made with the directions orthogonal to $\sigma$, which are $\binom3k$. In conclusion the values of $\mathcal N$ are $4-2k\pm2$, and
\begin{equation}\label{eq:wav:lam} \lambda=\begin{cases}2k,&k=0,\dots,3\quad(T_0\psi=\psi),\\2k+4,&k=1,\dots,4\quad(T_0\psi=-\psi).\end{cases} \end{equation}
The number $\lambda$ is even and it is between $0$ and $12$.
\end{proof}

If $\lambda=0$ then $k=0$, the wave is constant around each hole, and $T_0\psi=\psi$ says that it does not change from a hole to the next. This is the first statement of (b).

\section{The waves with toll two}\label{sec:wav:two}
Let $\lambda=2$. In \eqref{eq:wav:lam} there is only the case $k=1$ without $\sigma$. Thus around each hole $c$ there are four spinors $a_i(c)$ with
\begin{equation}\label{eq:wav:loc} \psi_x=\sum_i\hat s_i\,a_i(c),\qquad\sum_ia_i(c)=0,\qquad T_0\psi=\psi . \end{equation}
The second relation is the condition that the form is orthogonal to $\sigma$.

\subsection{Step 1, a potential on the corners}
When we go from $x$ to $y$ through the door $i$, the corner $P=c+s_i$ of the kind $i$ is replaced by the opposite one $P'=c-s_i$, the other three corners remain, and
\begin{equation}\label{eq:wav:b} \psi_x-\psi_y=2\hat s_i\,a_i(c)=\g{(P-P')}\,a_i(c)=:b(P,P') . \end{equation}
The corners of the kind $i$ are a translate of $\La'=2\Hur$, and $P-P'$ is one of its $24$ shortest vectors, which have length $2$. The middle point of two such corners is a hole, and so $b(P,P')=-b(P',P)$ is defined for all the pairs of corners of the same kind at distance two.

\begin{lemma}\label{lem:wav:tri}
If $P,P',P''$ are of the same kind and their mutual distances are $2$, then $b(P,P')+b(P',P'')+b(P'',P)=0$.
\end{lemma}
\begin{proof}
We walk through the doors $i,0,i,0,i,0$, which is one of the loops of six rooms (Fig.~\ref{fig:wav:hex}). The fifth door changes the hole and leaves the four corners at their place. Each passage through the door $i$ moves the corner of the kind $i$ to a corner at distance two. After the loop we are again in the first room, hence this corner visits the three vertices of a triangle with sides $2$. The spinor $\psi$ does not change through the fifth door, and it comes back to its value, thus the sum of the three changes $b$ is zero.

We must show that all the triangles are obtained. We put $P$ at the origin, as we can do with a translation of $\La$. The other two vertices are $2m$ and $2n$, where $m,n\in\TT$ and $\abs{m-n}=1$, i.e., $m\cdot n=\frac12$. The motions $x\mapsto lx r^{-1}$ with $l,r\in\TT$, and $x\mapsto\bar x$, preserve the origin and carry $\TT$ to itself, hence they carry mirrors to mirrors and loops of rooms to loops of rooms. With a multiplication we bring $m$ to $1$. The possible $n$ are then the eight units $\frac12(1\pm i\pm j\pm k)$. The conjugations by $i,j,k$ change two of the three signs, and $x\mapsto\bar x$ changes the three signs, so that the eight units are all equivalent. Hence the motions act transitively on the pairs $(m,n)$, and since one triangle is obtained, all are.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round,line join=round,>=Stealth]
\begin{scope}
\foreach \k in {0,...,5}{\coordinate (r\k) at ({120-60*\k}:1.6);}
\foreach \a/\b in {0/1,2/3,4/5}{\draw[kA,line width=2.2pt] (r\a)--(r\b);}
\foreach \a/\b in {1/2,3/4,5/0}{\draw[bookgold,line width=2.2pt] (r\a)--(r\b);}
\foreach \k in {0,...,5}{\draw[thick,fill=white] (r\k) circle(.26);}
\foreach \k/\t in {0/P,1/P',2/P',3/P'',4/P'',5/P}{\node[font=\scriptsize] at (r\k) {$\t$};}
\node[kA,font=\small] at (0,1.72) {door $i$};\node[bookgold!75!black,font=\small] at (0,-1.05) {fifth door};
\node[font=\small] at (0,-2.2) {six rooms};
\end{scope}
\begin{scope}[xshift=5.9cm]
\coordinate (A) at (90:1.8);\coordinate (B) at (-30:1.8);\coordinate (C) at (210:1.8);
\fill[kA!10] (A)--(B)--(C)--cycle;
\foreach \a/\b in {A/B,B/C,C/A}{\draw[->,kA,line width=1.6pt,shorten >=6pt,shorten <=6pt] (\a)--(\b);\draw[thick,fill=white] ($(\a)!.5!(\b)$) circle(.09);}
\foreach \p/\t/\d in {A/P/above,B/P'/right,C/P''/left}{\shade[ball color=kA] (\p) circle(.16);\node[\d=4pt,font=\small] at (\p) {$\t$};}
\fill[black] (0,.2) circle(.07);\node[below,font=\scriptsize,align=center] at (0,.14) {three corners\\do not move};
\node[font=\small] at (0,-2.2) {one corner};
\end{scope}
\end{tikzpicture}
\caption{The walk in the proof of Lemma~\ref{lem:wav:tri}. On the left are the six rooms, each with the position of its corner of the kind $i$. On the right is the walk of this corner, that visits an equilateral triangle, with the holes (white) in the middle of the sides. The other three corners of the six rooms are always the same.}\label{fig:wav:hex}
\end{figure}

\begin{lemma}\label{lem:wav:loops}
Every closed walk among the corners of one kind, made of steps of length two, is a composition of triangles, and of steps that are made and undone.
\end{lemma}
\begin{proof}
Let $\Gamma$ be the group with a generator $x_n$ for each $n\in\TT$, with $x_{-n}=x_n^{-1}$ and with the relations of the triangles, i.e., $x_mx_n=x_{m+n}$ when $m+n\in\TT$, which is $m\cdot n=-\frac12$. The statement is that the map $\Gamma\to\La'$, $x_n\mapsto2n$, is an isomorphism. We show first that $\Gamma$ is commutative.

If $m\cdot n=-\frac12$ then $x_mx_n=x_{m+n}=x_nx_m$.

If $m\cdot n=\frac12$ then $m=(m-n)+n$ with $(m-n)\cdot n=-\frac12$. Thus $x_m=x_{m-n}x_n$, and both factors commute with $x_n$.

If $m\cdot n=0$ there is $a\in\TT$ with $a\cdot m=a\cdot n=\frac12$. Indeed we can take $m=1$, then $n$ is one of $\pm i,\pm j,\pm k$, and $a=\frac12(1\pm i\pm j\pm k)$ with the right sign. Then $x_m=x_{m-a}x_a$, with $(m-a)\cdot n=-\frac12$ and $a\cdot n=\frac12$, and by the previous cases both factors commute with $x_n$.

Now let $\omega=\frac12(1+i+j+k)$. By subtraction of $i$, $j$ and $k$ from $\omega$, one after the other and always with scalar product $\frac12$, we obtain the units $\frac12(1\pm i\pm j\pm k)$, and $1=\omega+\bar\omega$ with $\omega\cdot\bar\omega=-\frac12$. Therefore $\Gamma$ is generated by $x_i,x_j,x_k,x_\omega$. A commutative group with four generators that is mapped onto $\La'\cong\ZZ^4$ is isomorphic to it.
\end{proof}

By the two lemmas the sum of $b$ along any closed walk is zero. Hence for each kind $i$ there is a function on the corners of the kind $i$, with spinor values, which we call again $G$ although it has nothing to do with the operator of the square, such that $G(P)-G(P')=b(P,P')$. By \eqref{eq:wav:b} the difference $\psi_x-\sum_{P\in x}G(P)$ does not change through the doors opposite to the corners, and it does not change through the fifth one. It is a constant, which we absorb in $G$ on one of the kinds, and
\begin{equation}\label{eq:wav:pot} \psi_x=\sum_{P\in x}G(P) . \end{equation}
The function $G$ is unique up to the addition of a constant $h_i$ on each kind, with $\sum_ih_i=0$. From \eqref{eq:wav:b}, multiplying by $\g{(P-P')}$, we have also
\begin{equation}\label{eq:wav:a} 4\,a_i(c)=\g{(P-P')}\bigl(G(P)-G(P')\bigr),\qquad P=c+s_i,\ P'=c-s_i . \end{equation}

\subsection{Step 2, the momenta that are not allowed}
Let $\psi_{x+t}=e^{ip\cdot t}\psi_x$ for $t\in\La$, and suppose that there is $t_0\in\La'$ with $e^{ip\cdot t_0}\neq1$. The functions $G(P+t_0)$ and $e^{ip\cdot t_0}G(P)$ give the same field, thus they differ by constants $h_i$. Since $e^{ip\cdot t_0}\neq1$ we can change $G$ by constants in a unique way, so that
\begin{equation}\label{eq:wav:norm} G(P+t_0)=e^{ip\cdot t_0}G(P) . \end{equation}
For every $t\in\La$ the function $e^{-ip\cdot t}G(P+t)$ gives again $\psi$ and satisfies \eqref{eq:wav:norm}, and by uniqueness it is $G$. As $\La$ is transitive on the corners,
\begin{equation}\label{eq:wav:plane} G(P)=e^{ip\cdot P}g \end{equation}
with one spinor $g$, the same for the four kinds. By \eqref{eq:wav:a} $a_i(c)=i\,e^{ip\cdot c}\sin(p\cdot s_i)\,\hat s_i\,g$, and the condition $\sum_ia_i=0$ becomes
\begin{equation}\label{eq:wav:tau} \hat\tau\,g=0,\qquad\tau=\sum_i\sin(p\cdot s_i)\,s_i . \end{equation}
The vector $\tau$ is real, because $p$ is real, and $\hat\tau^2=\abs\tau^2$. If $g\neq0$ then $\tau=0$, i.e., $\sin(p\cdot s_i)=0$ for all $i$ and for all the holes. The vectors $\pm s_i$ of the three types of holes are the $24$ units $f$ of $\TT$. Hence $p\cdot2f\in2\pi\ZZ$ for all of them, and since the $2f$ generate $\La'$ we have $e^{ip\cdot t}=1$ on $\La'$, against the hypothesis. So $\psi=0$.

\subsection{Step 3, the four momenta that remain}
Now $e^{ip\cdot t}=1$ on $\La'$, i.e., $p$ is one of $0,K_1,K_2,K_3$, and $e^{ip\cdot P}=\chi(P)$ is a character of the kinds. For $t\in\La'$ we have $\psi_{x+t}=\psi_x$, thus $G(P+t)-G(P)$ is a constant on each kind, additive in $t$. If we translate by a vector of $\La$, which multiplies $\psi$ by a value of $\chi$, we see that the constants of two kinds differ by this factor. Hence
\begin{equation}\label{eq:wav:L} G(P+t)-G(P)=\chi(P)\,L(t)\qquad(t\in\La') , \end{equation}
where $L$ extends to a linear function from $\RR^4$ to the spinors. By \eqref{eq:wav:a}, with $t=2s_i$,
\begin{equation}\label{eq:wav:aL} a_i(c)=\chi(i)\,\hat s_i\,L(s_i),\qquad\psi_x=\sum_i\hat s_ia_i(c)=\sum_i\chi(i)\,L(s_i) . \end{equation}

If $\chi=1$ we take the sum of \eqref{eq:wav:L} on the four corners of a room, and we find $4L(t)=\psi_{x+t}-\psi_x=0$. Then $L=0$ and $\psi=0$, i.e., with toll two there is nothing at the momentum $0$.

If $\chi=\chi_3$ we write the condition $\sum_i\chi_3(i)\,\hat s_iL(s_i)=0$ for the holes of the three types. It is quadratic in the $s_i$, so that their signs do not matter. Two vectors $s,s'$ of the same hole go to corners with the same value of $\chi_3$ if and only if $\chi_3(s-s')=1$, and $\chi_3(t)=(-1)^{t_1+t_2}$ on the corners. For the first type of hole the vectors are $e_1,\dots,e_4$, and the two pairs are $\{e_1,e_2\}$ and $\{e_3,e_4\}$. For the other two types the vectors are $\frac12(\pm1,\pm1,\pm1,\pm1)$, with an even or with an odd number of minus signs. The two pairs are, up to signs, $\frac12\bigl((e_1+e_2)\pm(e_3+e_4)\bigr)$ and $\frac12\bigl((e_1-e_2)\pm(e_3-e_4)\bigr)$ in the first case, and the same with $e_4$ replaced by $-e_4$ in the second case. With $L_\mu=L(e_\mu)$ the three conditions are
\begin{align}
\gamma_1 L_1+\gamma_2 L_2&=\gamma_3 L_3+\gamma_4 L_4,\label{eq:wav:f1}\\
(\gamma_1 L_2+\gamma_2 L_1)+(\gamma_3 L_4+\gamma_4 L_3)&=0,\label{eq:wav:f2}\\
(\gamma_1 L_2+\gamma_2 L_1)-(\gamma_3 L_4+\gamma_4 L_3)&=0.\label{eq:wav:f3}
\end{align}
From the last two $\gamma_1 L_2=-\gamma_2 L_1$ and $\gamma_3 L_4=-\gamma_4 L_3$. Let $\eta=\gamma_1 L_1$ and $\eta'=\gamma_3 L_3$. Then $L_1=\gamma_1 \eta$ and $L_2=-\gamma_1 \gamma_2 L_1=\gamma_2 \eta$, and in the same way $L_3=\gamma_3 \eta'$ and $L_4=\gamma_4 \eta'$. Now \eqref{eq:wav:f1} says $2\eta=2\eta'$. Therefore
\begin{equation}\label{eq:wav:Leta} L(v)=\hat v\,\eta , \end{equation}
and by \eqref{eq:wav:aL} $\psi_x=\sum_i\chi_3(i)\,\hat s_i\,\eta=2\hat u_3\,\eta$. The permutations of $e_1,e_2,e_3$ preserve the mirrors and exchange $K_1,K_2,K_3$, and they give the same result for the other two characters.

Conversely, we saw in Section~\ref{sec:wal:axes} that $\hat u_j\eta$ satisfies $A\psi=0$ and $R\psi=2\psi$. Theorem~\ref{thm:wal:three} is proved.\qed

The three types of holes, each with its frame of axes, are all necessary. With \eqref{eq:wav:f1} and \eqref{eq:wav:f2} alone there would be other solutions. The three frames of the $24$-cell are what forces a linear function to be a vector that turns a spinor.

\section{The sixteen waves}\label{sec:wav:sixteen}
\begin{proof}[Proof of Prop.~\ref{prop:wal:sixteen}]
Around a hole the $u_j$ are combinations of the $s_i$ with fixed coefficients, and $\sigma,u_1,u_2,u_3$ are orthonormal. Hence $\hat u_S$ is a form of degree $\abs S$ without $\sigma$, and $\hat\sigma\hat u_S$ is a form of degree $\abs S+1$ that contains $\sigma$. We know the action of the fifth door on them. The axes $u_j$ do not change and $\sigma$ becomes $-\sigma$, thus $T_0\hat u_S\eta=\hat u_S\eta$ and $T_0\hat\sigma\hat u_S\eta=-\hat\sigma\hat u_S\eta$. These are exactly the values of the reflection \eqref{eq:wav:refl}, i.e., \eqref{eq:wav:fifth} is satisfied, and this is the equation $A\psi=0$. The values of $\lambda$ are given by \eqref{eq:wav:lam}. A translation by $t\in\La$ multiplies $u_j$ by $\chi_j(t)=e^{iK_j\cdot t}$ and does not change $\sigma$, hence the momenta.
\end{proof}

\section{The cones}\label{sec:wav:cones}
\begin{proof}[Proof of Prop.~\ref{prop:wal:cones}]
We take $\psi_x=e^{iq\cdot b_x}\,\hat u(x)\,\eta$, where $u=u_j$ and $b_x$ is the centre of the ball inside the room. The distance of this centre from each door is $\frac16$, so that a step through the door $d$ is a displacement $\frac13n_d$. Since $D\hat u\eta=2\hat u\eta$ and $D^\dagger\hat u\eta=(R-A)\hat u\eta=2\hat u\eta$, and there are no other waves of toll $2$ with $A\psi=0$ at the momentum $K_j$, the first order is the mean on the $48$ rooms of the matrix
\begin{equation}\label{eq:wav:first} -\tfrac i3\sum_dw_d\,(q\cdot n_d)\,\hat u(x)\,(1+\hat n_d)\,\hat u(y_d) , \end{equation}
where $y_d$ is the room behind the door $d$. In the terms with $1$ all is of odd degree in the vectors of the room, and the mean is zero, because $x\mapsto-x$ is a motion of the group of the mirrors. In the terms with $\hat n_d$, the fifth door has $u(y_0)=u$ and gives $2(q\cdot\sigma)\,\hat u\hat\sigma\hat u=-2(q\cdot\sigma)\hat\sigma$. The door $i$ has $n_i=-s_i$ and $u(y_i)=u-\chi(i)s_i$, and it gives
\[ (q\cdot s_i)\,\hat u\hat s_i\bigl(\hat u-\chi(i)\hat s_i\bigr)=(q\cdot s_i)\bigl(\chi(i)\hat u-\hat s_i-\chi(i)\hat u\bigr)=-(q\cdot s_i)\,\hat s_i , \]
because $2u\cdot s_i=\chi(i)$. The sum on the four doors is $-\hat q$. The mean of $(q\cdot\sigma)\hat\sigma$ is $\frac14\hat q$, since the mean of $\sigma\otimes\sigma$ is invariant and has trace one. In total the mean of the sum is $-\hat q-\frac12\hat q=-\frac32\hat q$, and \eqref{eq:wav:first} becomes $\frac i2\hat q$. For the constant wave there is $1$ in the place of $\hat u$, and the mean of $\sum_dw_d(q\cdot n_d)\hat n_d$ is $\frac64\hat q$, which gives $-\frac i2\hat q$.

On the wall the wave is $\psi_n=(3-m)^{n-1}\hat u\eta$ with $\gamma_5\hat u\eta=\hat u\eta$. The adjoint of the operator in \eqref{eq:wal:five} has the same form with the two hands exchanged, and its waves have the same factors $(3-m)^{n-1}$ and the hand $-1$. Between the two only the part that changes the hand contributes, which is $\frac i2\hat q$, and the slope is the same.
\end{proof}

\section{Weak forces}\label{sec:wav:weak}
Here the crystal is infinite, or it is periodic with a period larger than a length $\ell(m)$, which depends only on $m$. For $\vartheta$ real let $H_U=D_U+1-m-e^{i\vartheta\gamma_5}$, and let $H_0$ be the same operator without forces. By Prop.~\ref{prop:wal:gap} $\norm{H_0\psi}\geq g_0\norm\psi$ for all the fields with finite norm on the infinite crystal, since they are superpositions of waves.

\begin{lemma}\label{lem:wav:window}
Let $\rho\geq1$. There is a number $C(\rho)$ with the following property. If all the loops of four and six rooms satisfy $\norm{1-U}\leq\varepsilon$, in each ball of radius $\rho$ around a room we can choose unitary matrices $g(x)$, one for each room, such that $\norm{g(x)U_{xy}g(y)^{-1}-1}\leq C(\rho)\,\varepsilon$ for all the doors between rooms of the ball.
\end{lemma}
\begin{proof}
For each room $x$ of the ball we choose a path from the room at the centre to $x$, and $g(x)$ is the product of the link variables along it. Then $g(x)U_{xy}g(y)^{-1}$ is the product along a closed walk that starts from the central room. The group of the mirrors is generated by the reflections in the five doors of a room, and all its relations are consequences of $T_d^2=1$ and of the relations of the loops with four and six rooms, as in every group generated by mirrors. Hence a closed walk is a composition of small loops, each reached by a path and left by the same path. The path does not change the norm of $1-U$, and for unitary matrices $\norm{1-U_1U_2}\leq\norm{1-U_1}+\norm{1-U_2}$. Up to motions of the crystal there is only one ball of radius $\rho$, thus there is a finite number of closed walks to consider, and $C(\rho)$ is the largest number of small loops that is needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wal:weak}]
Let $\varphi\geq0$ be a regular function on $\RR^4$, equal to zero outside of the ball of radius $\rho$, with $\int\varphi^2=1$. If we obtain $\varphi$ from a fixed function by a dilation, there is a number $\kappa$, independent of $\rho$, with
\begin{equation}\label{eq:wav:phi} \int\bigl|\varphi(z+v)-\varphi(z)\bigr|^2dz\leq\frac{\kappa^2}{\rho^2}\qquad\text{for }\abs v=\tfrac13 . \end{equation}
For each point $z\in\RR^4$ let $g_z(x)$ be the matrices of Lemma~\ref{lem:wav:window} in the ball of radius $\rho+2$ around the room that contains $z$, and
\begin{equation}\label{eq:wav:J} (J_z\psi)(x)=\varphi(b_x-z)\,g_z(x)\,\psi(x) . \end{equation}
Then $\int\norm{J_z\psi}^2dz=\norm\psi^2$. The matrices $g_z$ act on the space of the forces, and they commute with the matrices of the spin. In $H_0J_z\psi-J_zH_U\psi$ all the terms without steps cancel, and for each door $d$ there remains
\[ -w_d(1+\hat n_d)\Bigl[\varphi(b_y-z)\,g_z(y)-\varphi(b_x-z)\,g_z(x)U_{xy}\Bigr]\psi(y) . \]
The norm of the matrix $1+\hat n_d$ is $2$, and the one of the bracket is at most $\abs{\varphi(b_y-z)-\varphi(b_x-z)}+\varphi(b_x-z)\,C(\rho+2)\,\varepsilon$. We integrate the squares over $z$ and we sum over the rooms. Since $\sum_d2w_d=12$, we find
\begin{equation}\label{eq:wav:comm} \Bigl(\int\norm{H_0J_z\psi-J_zH_U\psi}^2dz\Bigr)^{1/2}\leq12\Bigl(\frac\kappa\rho+C(\rho+2)\,\varepsilon\Bigr)\norm\psi . \end{equation}
Therefore
\[ \norm{H_U\psi}=\Bigl(\int\norm{J_zH_U\psi}^2dz\Bigr)^{1/2}\geq\Bigl(g_0-\frac{12\kappa}\rho-12\,C(\rho+2)\,\varepsilon\Bigr)\norm\psi . \]
We choose first $\rho$ with $12\kappa/\rho\leq g_0/4$ and then $\varepsilon$ with $12\,C(\rho+2)\,\varepsilon\leq g_0/4$. If the crystal is periodic, it is enough that the balls do not meet their images, and this defines $\ell(m)$.
\end{proof}

The order of the two choices is the content of the proof. The window must be large, so that the particle does not notice its border, and then the field must be weak enough to be almost trivial in the whole window. The number $C(\rho)$ grows with $\rho$, and we did not try to estimate it.

\section{Calculations}\label{sec:wav:calc}
A program writes the operator $D$ on the $192$ components of a wave and verifies the statements of this appendix, i.e., the square \eqref{eq:wav:G} and its lemma, the sixteen waves with their tolls and momenta, and the slopes of the cones in one direction, which are $-\frac i2$ for the forms of even degree and $+\frac i2$ for the ones of odd degree. It also calculates two things that we did not prove. At the momenta $0,K_1,K_2,K_3$, for all the values $\lambda=0,2,\dots,12$, there are no other solutions, and at $32$ other momenta there is none. For $m=3$ the smallest value of the gap $g_0$, on the momenta and on the values of $\vartheta$ of the search, is $1$.
\chapter{Roads and Anomalies: the Complete Proofs}\label{app:roads}
\begin{chapterabstract}
Here are the proofs that Chapters~\ref{ch:family} and \ref{ch:forces} have left open: the theorem of the roads, the price of its hypotheses, what the permutations force by themselves, the statements on the anomalies, and the theorem on the smallest matter, down to the cubes of Fermat. The reader needs linear algebra, the first facts on compact Lie groups, and little more.
\end{chapterabstract}

\section{Notation}\label{sec:roa:not}
The four corners of a room are the kinds $0,1,\omega,\omega^2$. The space $V=C\oplus W$ contains the complex functions with zero sum on the six edges, with the hermitian product of the functions. The exchange of the ends of the edge $l$ is $\tau_l$, the opposite edge is $l'$, and $d_l=\tau_l\tau_{l'}$. By Lemma~\ref{lem:for:plane} the map $\tau_l$ is $-1$ on the plane spanned by two real unit vectors $u_l\in C$ and $w_l\in W$, and $+1$ on the orthogonal space, while $d_lu_l=-u_l$ and $d_lw_l=w_l$. The two vectors are determined up to a sign. For a unit vector $v$ we write $P_v$ for the projector on its line, thus $P^C_l=P_{u_l}$ and $P^W_l=P_{w_l}$. We write $\mathfrak u(m)$ and $\mathfrak{su}(m)$ for the Lie algebras of $\U(m)$ and $\SU(m)$, i.e., the antihermitian matrices, and the ones with zero trace.

We need the angles between these vectors.

\begin{lemma}\label{lem:roa:angles}
Let $l,m$ be two edges with exactly one common corner. Then $u_l$ and $u_m$ are independent and not orthogonal, and the same is true for $w_l$ and $w_m$. Moreover $w_{l'}=\pm w_l$, while $u_{l'}$ is orthogonal to $u_l$.
\end{lemma}
\begin{proof}
The map that sends a function $h$ on the corners, with zero sum, to the function $\frac12(h(i)+h(j))$ on the edges commutes with the permutations, and it is an isomorphism onto $C$. Since both spaces are irreducible, it preserves the angles. The exchange of $x$ and $y$ reverses the function $\delta_x-\delta_y$, that corresponds to $u_l$. The scalar product of $\delta_x-\delta_y$ and $\delta_x-\delta_z$ is $1$, and the one of $\delta_x-\delta_y$ and $\delta_z-\delta_t$ is zero. The space $W$ is made of the functions with zero sum on the three axes, and $\tau_l$ fixes the axis of $l$ and exchanges the other two. So $w_l$ is, up to a factor, the difference of the two axes to which $l$ does not belong, and it is the same for $l'$. Two edges with one common corner have different axes, and the scalar product of $(0,1,-1)$ and $(1,0,-1)$ is $1$.
\end{proof}

\section{Circles that generate a unitary group}\label{sec:roa:lemma}
\begin{lemma}\label{lem:roa:lines}
Let some lines span $\CC^m$, and let any two of them be joined by a chain of lines of the set, where consecutive lines are not orthogonal. Then the projectors on the lines, multiplied by $i$, generate the Lie algebra $\mathfrak u(m)$.
\end{lemma}
\begin{proof}
Two different lines that are not orthogonal span a plane. The parts with zero trace of $iP$ and $iP'$ are two vectors of $\mathfrak{su}(2)=\RR^3$ that are not parallel, and with their commutator, which is the vector product, they generate $\mathfrak{su}(2)$. Together with $iP$ we have $\mathfrak u(2)$.

Suppose now that we have $\mathfrak u(A)$ for a subspace $A$ spanned by some of the lines. By the hypothesis on the chains, if $A$ is not the whole space there is a line of the set that is not in $A$ and is not orthogonal to $A$. Let $v=a+b$ be a vector on it, with $a\in A$ and $b\perp A$, both different from zero. The projectors on $a$, which is in $\mathfrak u(A)$ after the multiplication by $i$, and on $v$ generate $\mathfrak u$ of the plane of $a$ and $b$, by the first step. This contains the operators that exchange $a$ and $b$, and their commutators with $\mathfrak u(A)$ give all the antihermitian operators between $A$ and $b$. So we have $\mathfrak u(A\oplus\CC b)$. In a finite number of steps we arrive at $\CC^m$.
\end{proof}

\begin{proposition}[the circles of a connected set of edges]\label{prop:roa:gen}
Let $H_l=P^W_l-P^C_l$, and let $S$ be a set of edges. If the edges of $S$ connect the four corners, the circles $e^{itH_l}$ with $l\in S$ generate $\GG=S(\U(3)\times\U(2))$. If they do not, there is a non-zero vector of $C$ that is fixed by all these circles.
\end{proposition}
\begin{proof}
Let $S$ connect the corners. The functions $\delta_x-\delta_y$ of its edges span the functions with zero sum, hence the $u_l$ span $C$, and by Lemma~\ref{lem:roa:angles} they are joined by chains, because two edges of $S$ are joined by a path of edges where consecutive ones have a common corner. Since four corners are connected by at least three edges, there are two edges of $S$ with one common corner. Their vectors $w_l$ span $W$, and the $w_l$ of any two edges are parallel or not orthogonal.

Let $\mathfrak k$ be the Lie algebra generated by the $iH_l$. It is contained in the algebra $\mathfrak g$ of the pairs of $\mathfrak u(C)\oplus\mathfrak u(W)$ with zero total trace, of dimension $9+4-1=12$. By Lemma~\ref{lem:roa:lines} the projection of $\mathfrak k$ on $\mathfrak u(C)$ and the one on $\mathfrak u(W)$ are onto. Hence the commutator algebra $\mathfrak k'=[\mathfrak k,\mathfrak k]$ is contained in $\mathfrak{su}(3)\oplus\mathfrak{su}(2)$ and it is projected onto each summand. The elements of $\mathfrak k'$ whose component in $\mathfrak{su}(2)$ is zero form an ideal of $\mathfrak{su}(3)$, because the projection on it is onto. The algebra $\mathfrak{su}(3)$ is simple, thus the ideal is zero or everything. If it were zero, $\mathfrak k'$ would have dimension at most $3$, against the projection on $\mathfrak{su}(3)$. So $\mathfrak k'$ contains $\mathfrak{su}(3)$, and then also $\mathfrak{su}(2)$, and its dimension is $11$. The trace of $iH_l$ on $C$ is $-i\neq0$, hence $iH_l$ is not in $\mathfrak k'$, and the dimension of $\mathfrak k$ is at least $12$. Therefore $\mathfrak k=\mathfrak g$. The circles generate the connected group with this algebra, which is $\GG$, because $\GG$ is connected by Proposition~\ref{prop:for:desc}.

If $S$ does not connect the corners, let $B$ be a set of corners, not empty and not all, that no edge of $S$ joins with the others. The function that is $1-\abs{B}/4$ on $B$ and $-\abs{B}/4$ outside has zero sum, and it is orthogonal to $\delta_x-\delta_y$ for each edge of $S$. The corresponding vector of $C$ is orthogonal to all the $u_l$, and it is fixed.
\end{proof}

With Theorem~\ref{thm:fam:det} the proposition has a curious consequence. If only the circles of $S$ are available, the family is different from its conjugate if and only if the edges of $S$ connect the four corners. If the village is divided in two parts, a traveller cannot know if he is made of matter or of antimatter. Of the $64$ sets of edges $38$ are connected, and the smallest ones are the $16$ trees.

\section{The theorem of the roads}\label{sec:roa:proof}
We repeat the statement with all its hypotheses. For each of the six edges let $e^{itA_l}$ be a road from the identity to $\tau_l$, among the shortest ones for the metric $\Tr A^2$. Let $K$ be the closed group generated by the six circles, and let matter have values in $\Lambda^{\rm even}V$. We suppose that (b) each of the $12$ rotations $g$ of the tetrahedron carries the circle of $l$ into the circle of $gl$, and (c) that matter is not equivalent to its conjugate under $K$, and that $\Tr\hat X=0$ on $\Lambda^{\rm even}V$ for all the $X$ of the algebra of $K$. \emph{Then $A_l=\pm H_l$ and $K=\GG$, and conversely.}

\begin{proof}[Proof of Theorem~\ref{thm:for:roads}]
\emph{Step 1, the eigenvalues.} From $e^{i\pi A_l}=\tau_l$ it follows that $A_l$ commutes with $\tau_l$, that its eigenvalues are even integers where $\tau_l=1$, and odd integers on the plane $\Pi_l$. Then $\Tr A_l^2\geq2$, and the minimum is reached when $A_l$ is zero on the first space and has eigenvalues $\pm1$ on $\Pi_l$.

\emph{Step 2, the arrow.} Let $g$ be a rotation. The maps $gA_lg^{-1}$ and $A_{gl}$ generate the same circle, hence they are proportional, and since their squares have the same trace they are equal up to a sign. For $g=d_l$, which keeps $l$, we have $d_lA_ld_l=\varepsilon_lA_l$ with $\varepsilon_l=\pm1$. If $g$ carries $l$ to $m$ then $gd_lg^{-1}=d_m$, and by conjugation $\varepsilon_m=\varepsilon_l$. The rotations carry each edge to any other one, so that the sign $\varepsilon$ is the same for the six edges.

\emph{Step 3, $\varepsilon=-1$ is impossible.} In this case $A_l$ exchanges the two eigenlines of $d_l$ in $\Pi_l$, which are the lines of $u_l$ and of $w_l$. It is hermitian with eigenvalues $\pm1$, so there is a phase $\theta_l$ with
\[ A_lu_l=e^{i\theta_l}w_l,\qquad A_lw_l=e^{-i\theta_l}u_l . \]
A rotation $g$ is a real map that preserves $C$ and $W$ and carries $\Pi_l$ to $\Pi_{gl}$, hence $gu_l=\pm u_{gl}$ and $gw_l=\pm w_{gl}$. From $gA_lg^{-1}=\pm A_{gl}$ we obtain $e^{i\theta_{gl}}=\pm e^{i\theta_l}$. So $e^{i\theta_l}=\pm e^{i\theta}$ with the same $\theta$ for all the edges. Let $D$ be the unitary map of $V$ that is the identity on $C$ and the multiplication by $ie^{-i\theta}$ on $W$. Then $DA_lD^{-1}u_l=\pm iw_l$ and $DA_lD^{-1}w_l=\mp iu_l$, i.e., $iDA_lD^{-1}$ is a real antisymmetric matrix. All the circles $De^{itA_l}D^{-1}$ are made of real rotations, and also the closed group $DKD^{-1}$ is made of real rotations. It is connected, because it is the closure of a group generated by connected sets that contain the identity. By Corollary~\ref{cor:fam:real} the family is equivalent to its conjugate under $DKD^{-1}$, and then under $K$, against the hypothesis (c).

\emph{Step 4, $\varepsilon=+1$.} Now $A_l$ commutes with $d_l$, and it is diagonal on the lines of $u_l$ and of $w_l$. Hence $A_l=\pm(P^W_l+\eta_lP^C_l)$ with $\eta_l=\pm1$. The rotations preserve $C$ and $W$ and carry $A_l$ to $\pm A_{gl}$, so that $\eta_l$ is the same for all the edges. If $\eta=1$ then $\Tr A_l=\pm2$. A mode is occupied in $2^{n-2}=8$ of the even sets of $n=5$ modes, therefore $\Tr\hat A_l=8\Tr A_l=\pm16$, against (c). We have $\eta=-1$, i.e., $A_l=\pm H_l$, whose trace is zero, and the roads preserve the volume.

\emph{Step 5, the formula and the group.} On $\Pi_l$ we have $\tau_l=-1$ and $\tau_{l'}=\tau_ld_l=-d_l$, hence $\frac12(\tau_l\tau_{l'}-\tau_{l'})=\frac12\tau_{l'}(\tau_l-1)=d_l$ there, i.e., $-1$ on $u_l$ and $1$ on $w_l$. Where $\tau_l=1$ the same expression is zero. This is \eqref{eq:for:H}. The circles of $H_l$ and of $-H_l$ are the same, and by Proposition~\ref{prop:roa:gen}, where $S$ contains all the edges, they generate $\GG$, which is closed.

\emph{Converse.} The roads $e^{itH_l}$ are shortest by Step~1. The rotations carry $H_l$ to $H_{gl}$, by the formula \eqref{eq:for:H}. The weights of $V$ under $\GG$ are all different from zero, because $Y$ is $-\frac13$ or $\frac12$, and the family is chiral by Theorem~\ref{thm:fam:det}. Finally $\Tr\hat X=8\Tr X=0$ for all the $X$ of the algebra of $\GG$.
\end{proof}

We remark what has not been used. The third part of the consistency conditions, i.e., the absence of the anomaly $\Tr\hat X^3$, is not a hypothesis. It is true at the end by Theorem~\ref{thm:fam:odd}.

\section{The price of the hypotheses}\label{sec:roa:price}
\begin{proposition}\label{prop:roa:price}
\textup{(i)} The circles of $P^W_l+P^C_l$ generate the group of the pairs $(a,b)\in\U(3)\times\U(2)$ with $\det a=\det b$, which is isomorphic to $\GG$.

\textup{(ii)} The circles of $P^W_l$ and of $P^C_l$, taken separately, generate $\U(3)\times\U(2)$.

\textup{(iii)} If the roads have an arrow, i.e., in the case of Step 3, the group generated by the circles is conjugate to the group $\SO(5)$ of the real rotations of $V$.

\textup{(iv)} All the shortest roads that preserve the volume, for the six edges, generate $\SU(5)$.
\end{proposition}
\begin{proof}
(i) Let $\kappa$ be the complex conjugation of the coordinates of $W$ in a real basis. The projector $P^W_l$ is a real matrix, and $\kappa$ transforms the maps $e^{itP^W_l}$ in $e^{-itP^W_l}$. So it carries these circles to the ones of $H_l$, up to the sense, and the pairs $(a,b)$ with $\det a\det b=1$ to the pairs $(a,\bar b)$. (ii) This is Lemma~\ref{lem:roa:lines} on $C$ and on $W$.

(iii) After the conjugation by $D$ the generators are the rotations $u_l\wedge w_l$, where $v\wedge w$ denotes the real antisymmetric operator $vw^T-wv^T$. If $l$ is on the axis $a$, then $u_l$ is $(c_b\pm c_c)/2$ up to the sign, with $b,c$ the other two axes, because the values of $\chi_a$ at the ends of $l$ are equal and the ones of $\chi_b$ and $\chi_c$ are opposite. For $l'$ we have the other sign, and $w_{l'}=\pm w_l$. Hence the two edges of the axis $a$ give the span of $c_b\wedge w_l$ and $c_c\wedge w_l$. Each $c_b$ appears for two axes, with two independent vectors of $W$, so that we have all the six operators between $C$ and $W$. The commutator of $c_b\wedge w$ and $c_c\wedge w$ is proportional to $c_b\wedge c_c$, and the one of $c_b\wedge w$ and $c_b\wedge w^\perp$ to $w\wedge w^\perp$. In total we have $6+3+1=10$ dimensions, i.e., all the real antisymmetric matrices.

(iv) If the volume is preserved and the road is shortest, $A_l$ is zero on the space fixed by $\tau_l$, and on $\Pi_l$ it is any hermitian matrix with eigenvalues $1$ and $-1$. Multiplied by $i$, these matrices span $\mathfrak{su}(\Pi_l)$. The algebra that is generated contains the $iH_l$, hence the algebra $\mathfrak g$ of $\GG$, and a non-zero operator $N$ between $C$ and $W$. The antihermitian operators between $C$ and $W$ are given by the linear maps from $C$ to $W$, a complex space of dimension six on which $\SU(3)\times\SU(2)$ acts irreducibly, and $iY$ acts on it as the multiplication by $\frac56i$. So a real invariant subspace is also complex, and it is zero or everything. The commutators of $N$ with $\mathfrak g$ give then all these operators, and $12+12=24$ is the dimension of $\mathfrak{su}(5)$. All the roads are in $\SU(5)$, and the statement is proved.
\end{proof}

\begin{remark}[other metrics]\label{rem:roa:metric}
Up to a factor the metrics of $\U(5)$ that do not change under left and right products are given by $\Tr A^2+c(\Tr A)^2$ with $c>-\frac15$. For $c\geq0$ this is at least $\Tr A^2\geq2$, and the value $2$ is reached by $\pm H_l$, for $c>0$ only by generators with zero trace. For $-\frac15<c<0$ we write it as
\[ (1+5c)\Tr A^2-5c\,\bigl(\Tr A^2-\tfrac15(\Tr A)^2\bigr), \]
with two positive coefficients. The bracket is $\sum_j(a_j-\bar a)^2$, where $\bar a$ is the mean of the eigenvalues. For three even and two odd integers it is at least $\frac65$, because the integers that are nearest to each other are $k,k,k,k\pm1,k\pm1$, and this value is reached by equal signs. So for $c<0$ the roads with equal signs are the only shortest ones without arrow, and Principle~7 with such a metric would be in contradiction with the matter of Principle~6.
\end{remark}

\section{What the permutations force}\label{sec:roa:alone}
\begin{proof}[Proof of Theorem~\ref{thm:for:forced}]
Let $K$ be closed and connected in $\GG$, with the $24$ permutations inside.

\emph{The projections.} The projection of $K$ on $\U(W)$ is a connected group that contains the permutations of three objects. It is not commutative, hence its algebra contains $\mathfrak{su}(W)$. The projection on $\U(C)$ is connected, and it is irreducible because the permutations are. Its semisimple part acts irreducibly too, since the centre is made of numbers. The connected semisimple groups that act irreducibly on $\CC^3$ are $\SU(3)$ and the image of $\SU(2)$ in the representation of spin one. Let $\mathfrak a$ be the algebra of this semisimple part. It is invariant under the conjugation by the permutations.

\emph{The second case is the real one.} In the basis $c_1,c_2,c_3$ the permutations act by permutations of the coordinates and changes of sign. Under them $\mathfrak{su}(3)$ is the sum of three irreducible and inequivalent parts, i.e., the diagonal matrices, the symmetric matrices with zero diagonal, both multiplied by $i$, and the real antisymmetric matrices, of dimensions $2,3,3$. To see that the last two are inequivalent it is enough to look at an exchange. It has trace $1$ on the symmetric ones, that transform as $C$, and trace $-1$ on the antisymmetric ones, that transform as $\Lambda^2C$. If $\mathfrak a$ has dimension three it is one of the last two. The commutator of two matrices $iS_1,iS_2$ of the first type is $-[S_1,S_2]$, which is real and antisymmetric, so that the first space is not an algebra. Hence $\mathfrak a$ is the algebra $\mathfrak{so}(3)$ of the real rotations of $C$.

\emph{The two parts are independent.} The algebra of the commutator subgroup $K'$ is contained in $\mathfrak a\oplus\mathfrak{su}(2)$ and it is projected onto both summands. As in Proposition~\ref{prop:roa:gen}, it is the whole sum, or $\mathfrak a=\mathfrak{so}(3)$ and it is the graph of an isomorphism with $\mathfrak{su}(2)$. In the last case each element of $K$ has the form $(\alpha R(q),\beta q)$, with $q\in\SU(2)$, $R(q)$ the corresponding rotation and two phases $\alpha,\beta$. A double exchange is the identity on $W$, hence $\beta q=1$, thus $q=\pm1$ and $R(q)=1$, and the double exchange would be a number on $C$. But there it has the eigenvalues $1,-1,-1$, and this is a contradiction.

\emph{The centre.} The centre of the algebra of $K$ commutes with two irreducible actions, on $C$ and on $W$, and it has zero trace, so it is contained in the multiples of $iY$. If it were zero, $K=K'$ would have determinant one on $C$, but an exchange has determinant $-1$. So $iY$ is in the algebra. The dimension is $8+3+1=12$ and $K=\GG$, or $3+3+1=7$ and $K$ is the group of the elements $(z^{-2}R,z^3B)$. This second group contains the permutations. An exchange is $(-R,s)$, where $R$ is a rotation by $180$ degrees and $\det s=-1$, and it is obtained with $z=i$ and $B=is$, because $i^{-2}=-1$, $i^3\cdot i=1$ and $\det(is)=1$.
\end{proof}

\section{What an anomaly is}\label{sec:roa:anomaly}
The proofs of Chapter~\ref{ch:family} on the odd sums are complete, but the reader may ask why the numbers $\Tr\hat X^3$ and $\Tr\hat X$ are the right ones. This is the only point of the appendix where we take a result from quantum field theory. Let left-handed fermions in dimension four take values in a representation $R$ of a compact group $K$, and let us sum over all the configurations of the fermions in the presence of a fixed gauge field. The result is a function of the gauge field, and it should not change under the changes of basis. Under an infinitesimal change of basis its phase changes by an integral over the space-time, whose coefficient is proportional to
\begin{equation}\label{eq:roa:dabc} \Tr_R\bigl(X_1\{X_2,X_3\}\bigr) , \end{equation}
where $X_1,X_2,X_3$ are generators. The expression is symmetric in the three generators, and therefore it is determined by its values $2\Tr_RX^3$ on the diagonal. This is the reason for \eqref{eq:fam:anom}, which contains also the mixed cases. If the space-time is curved there is one more term, with two curvatures and one generator, and its coefficient is $\Tr_RX$. A right-handed field contributes as its conjugate, i.e., with the opposite sign.

For $\GG$ the condition \eqref{eq:fam:anom} splits in four numbers. They are the cubic anomaly of $\SU(3)$, the two mixed anomalies $\SU(3)^2\U(1)$ and $\SU(2)^2\U(1)$, i.e., the sums of the hypercharges weighted with the index of the representation of $\SU(3)$ or of $\SU(2)$, and the sum of the cubes of the hypercharges. The other combinations vanish because a generator of $\SU(2)$ or $\SU(3)$ has zero trace and $\SU(2)$ has no symmetric cubic invariant. By Theorem~\ref{thm:fam:odd}, with $n=5$, all of them are zero on one family.

\begin{proposition}[why the volume matters]\label{prop:roa:vol}
Let $n\geq3$, let $X$ be a hermitian map of $\CC^n$, and $\ell=\Tr X$. On the even sets of modes $\Tr\hat X=2^{n-2}\ell$. If $n\geq5$ is odd and $\ell\neq0$, the anomalies of the shifted charge $\hat X-\frac\ell2$ vanish, while $\hat X$ has an anomaly with gravity.
\end{proposition}
\begin{proof}
Each mode is present in half of the even sets, which are $2^{n-1}$. The complement of a set with charge $q$ has charge $\ell-q$, hence the shifted charges change sign under the complement, and the proof of Theorem~\ref{thm:fam:odd} can be repeated, with $\prod_j(1-e^{tx_j})=-e^{t\ell/2}\prod_j2\sinh\frac{tx_j}2$.
\end{proof}

So a circle that changes the volume is not forbidden for every matter. It is forbidden for a matter whose charges are the sums of the charges of the edges, i.e., for the matter of Principle~6, and this is the way in which it enters in Step~4.

There is also a more subtle obstruction. A change of basis that cannot be reached with continuity from the identity could change the sign of the sum over the fermions, even if all the traces vanish.

\begin{proposition}[no global anomaly on the sphere]\label{prop:roa:global}
On the space-time $S^4$, for gauge fields on the trivial bundle, one family has no global anomaly for $\GG$.
\end{proposition}
\begin{proof}
We consider the gauge fields on the trivial bundle, where a change of basis is a map $g\colon S^4\to\GG\subset\SU(5)$. The representation $\Lambda^{\rm even}V$ of $\GG$ is the restriction of a representation of $\SU(5)$, which has no local anomaly by Theorem~\ref{thm:fam:odd}. In $\SU(5)$ every map from $S^4$ can be deformed to a constant, because the homotopy group $\pi_4(\SU(m))$ is zero for $m\geq3$. We follow the deformation. At each instant the change of basis is infinitesimal, the variation of the phase is given by the local anomaly of $\SU(5)$, and it is zero. So the total variation is zero.
\end{proof}

In particular the doublets of $\SU(2)$ in a family are $3+1=4$, an even number, as the known condition for this group asks. On more general space-times with a spin structure the absence of further anomalies for $\GG$ is a theorem of algebraic topology \cite{GarciaEtxebarria2019,Davighi2020}. We quote it for completeness, and we never use it.

\section{The smallest matter}\label{sec:roa:min}
Now the group $\GG$ is given and the matter is free. We write $(A,w)_n$ for an irreducible representation of $\GG$, where $A$ is a representation of $\SU(3)$, $w$ is the dimension of the one of $\SU(2)$, and $n=6Y$ is an integer. Let $t$ be the triality of $A$, i.e., $1$ for $3$, $2$ for $\bar3$, and additive modulo $3$ in the products. The element of the kernel of Proposition~\ref{prop:for:desc} acts as $z^{2t}z^{-3(w-1)}z^n$, and it must be the identity for each $z$ with $z^6=1$. This says
\begin{equation}\label{eq:roa:z6} n\equiv t\pmod3,\qquad n\equiv w-1\pmod2 , \end{equation}
and in particular \emph{the charge $n$ of a doublet is odd}.

\begin{lemma}\label{lem:roa:mass}
There is no invariant mass term if and only if $R$ and $\bar R$ have no irreducible component in common. In particular no component is equivalent to its conjugate, and $(A,w)_n$ and $(\bar A,w)_{-n}$ are never both present.
\end{lemma}
\begin{proof}
A mass is an invariant symmetric bilinear form. By the lemma of Schur an invariant bilinear form pairs a component $M$ with a component equivalent to $\bar M$, and without common components there is none. Conversely, if $M$ and $\bar M$ are two different components, their pairing gives a symmetric form. If $M=(A,w)_n$ is equivalent to its conjugate, then $n=0$, and $w$ is odd by \eqref{eq:roa:z6}. The representations of $\SU(3)$ equivalent to their conjugates and the ones of $\SU(2)$ of odd dimension have an invariant symmetric form, and then $M$ has one.
\end{proof}

The representations of $\SU(3)$ with dimension at most $15$, except the trivial one, are $3,6,8,10,15,15'$ and the conjugates. If we normalise the cubic anomaly so that it is $1$ on the triplet, it is
\begin{equation}\label{eq:roa:cub}
\begin{array}{c|cccccc}
\text{representation} & 3&6&8&10&15&15'\\\hline
\text{cubic anomaly} & 1&7&0&27&14&77
\end{array}
\end{equation}
with the opposite sign for the conjugates. The numbers are obtained from the weights. With $X=\diag(1,1,-2)$ the triplet gives $1+1-8=-6$, the symmetric products of two vectors have charges $2,2,2,-1,-1,-4$ with sum of the cubes $24-2-64=-42$, and so on. The index of the representations of $\SU(2)$ of dimensions $2,3,4$ is $1,4,10$, i.e., $2\Tr T_3^2$.

\begin{proof}[Proof of Theorem~\ref{thm:fam:min}]
Let $R$ satisfy the hypotheses, with $\dim R\leq15$.

\emph{Step 1, the colour.} We show that the coloured fields are only triplets and antitriplets. A $15$ or a $15'$ fills everything, and its cubic anomaly is not compensated. A $10$ leaves five components, which contain at most one triplet or antitriplet. A $(6,2)$ has anomaly $14$ and leaves three components. For a $(6,1)$ we need $-7$ from the other nine components. Triplets and antitriplets give at most $3$ in absolute value, an octet gives zero, hence there is a $\bar6$, and by the cubic anomaly the last three components are colourless. The mixed anomaly $\SU(3)^2\U(1)$ says that the $6$ and the $\bar6$ have opposite charges, and this is excluded by Lemma~\ref{lem:roa:mass}. The same argument holds for the conjugates. An $(8,w)$ with $w\geq2$ is too large. An $(8,1)_n$ leaves seven components, which contain no colour, or one triplet and one antitriplet. In the first case the mixed anomaly gives $n=0$ and there is a mass. In the second case one component is left, and $\SU(2)$ does not act.

The coloured fields are then of the types $(3,w)$ and $(\bar3,w)$. By the cubic anomaly the sum of the numbers $w$ is the same number $k\geq1$ for the two types, and $6k\leq15$ gives $k=1$ or $k=2$. If $k=1$ the fields are $(3,1)_n$ and $(\bar3,1)_{-n}$, by the mixed anomaly, and there is a mass. So $k=2$. Twelve components are coloured and at most three are not.

\emph{Step 2, the isospin.} If no coloured field is a doublet, $\SU(2)$ acts on the last three components. For a doublet $(1,2)_n$ the anomaly $\SU(2)^2\U(1)$ gives $n=0$, but $n$ is odd. For a triplet $(1,3)_n$ it gives $n=0$, and there is a mass. If there are $(3,2)_n$ and $(\bar3,2)_m$, then $m=-n$ by $\SU(3)^2\U(1)$, and there is a mass. Therefore, up to conjugation, the coloured fields are
\[ (3,2)_q+(\bar3,1)_a+(\bar3,1)_b,\qquad a+b=-2q,\qquad q\ \text{odd}. \]
The colourless fields must give $-3q$ to the anomaly $\SU(2)^2\U(1)$, which is an odd number. A triplet $(1,3)_n$ gives $4n$, which is even. So there is one doublet $(1,2)_{-3q}$, and at most one more field, a singlet of charge $s$. We set $s=0$ if it is absent. If it is present then $s\neq0$ by Lemma~\ref{lem:roa:mass}.

\emph{Step 3, the cubes.} We write $a=-q+x$ and $b=-q-x$, with $x$ an integer. The sum of the cubes of the charges is
\begin{equation}\label{eq:roa:u1} 6q^3+3(a^3+b^3)+2(-3q)^3+s^3=s^3-54q^3-18qx^2 , \end{equation}
and it vanishes if and only if
\begin{equation}\label{eq:roa:fermat} s^3+(x-3q)^3=(x+3q)^3 . \end{equation}
Since $q\neq0$, the number $s^3=18q(x^2+3q^2)$ is not zero, thus the singlet is necessary and $\dim R=15$. By Theorem~\ref{thm:roa:fermat} below one of the three terms of \eqref{eq:roa:fermat} is zero, hence $x=\pm3q$, $s=6q$, and the two antitriplets have the charges $2q$ and $-4q$. We have found
\begin{equation}\label{eq:roa:fam} R=(3,2)_q+(\bar3,1)_{-4q}+(\bar3,1)_{2q}+(1,2)_{-3q}+(1,1)_{6q} , \end{equation}
that for $q=1$ is one family.

\emph{Step 4, the integer.} By \eqref{eq:roa:z6} we have $q\equiv1$ modulo $6$. All the charges are multiples of $q$, hence the elements of the circle of $6Y$ with $z^q=1$ act as the identity on $R$. In $\GG$ they are different from the identity for $z\neq1$, because $z^{-2}=z^3=1$ implies $z=1$. So if the action is faithful we have $\abs q=1$, i.e., $q=1$. Conversely for $q=1$ an element that acts trivially on $R$ acts trivially on $(1,2)_{-3}=\bar W$ and on $(\bar3,1)_2=\bar C$, hence on $V$, and it is the identity. The hypotheses are satisfied by \eqref{eq:roa:fam}, by the computation above and by Lemma~\ref{lem:roa:mass}.
\end{proof}

\subsection*{The cubes of Fermat}
The last ingredient is classical. We prove it, because it is short in the ring $\ZZ[\omega]$ of the numbers $a+b\omega$ with $\omega^2+\omega+1=0$, and because this ring is an old friend. If we forget the even numbers it becomes the field with four elements of Chapter~\ref{ch:kinds}. We use only that its elements have a unique decomposition in primes, and that its units are $\pm1,\pm\omega,\pm\omega^2$.

\begin{theorem}\label{thm:roa:fermat}
If $x,y,z$ are integers with $x^3+y^3=z^3$, then $xyz=0$.
\end{theorem}
\begin{proof}
Let $\lambda=1-\omega$. Then $\lambda^2=-3\omega$, so that $\lambda$ is a prime, the quotient $\ZZ[\omega]/\lambda$ has the three elements $0,1,-1$, and $\omega\equiv1$ modulo $\lambda$.

\emph{(a) If $\lambda$ does not divide $\alpha$, then $\alpha^3\equiv\pm1$ modulo $\lambda^4$.} Up to the sign $\alpha=1+\lambda\beta$, and
\[ \alpha^3-1=(\alpha-1)(\alpha-\omega)(\alpha-\omega^2)=\lambda^3\,\beta\,(\beta+1)\,(\beta-\omega^2) , \]
because $1-\omega^2=-\omega^2\lambda$. Modulo $\lambda$ the last three factors are $\beta,\beta+1,\beta-1$, and one of them is zero.

\emph{(b) One of the three numbers is divisible by $\lambda$.} Suppose that $xyz\neq0$, and that $x,y,z$ have no common factor, so that they are pairwise coprime. If $\lambda$ does not divide any of them, by (a) $\pm1\pm1\equiv\pm1$ modulo $\lambda^4$, i.e., $\lambda^4=9\omega^2$ divides one of the numbers $\pm1,\pm3$. This is false. By changing signs and names we can suppose that $\lambda$ divides $z$. We have a solution of the more general equation
\begin{equation}\label{eq:roa:desc} x^3+y^3=\epsilon\,\lambda^{3n}w^3,\qquad n\geq1, \end{equation}
where $\epsilon$ is a unit, $x,y,w$ are non-zero elements of $\ZZ[\omega]$, $x$ and $y$ are coprime, and $\lambda$ does not divide $xyw$.

\emph{(c) In \eqref{eq:roa:desc} we have $n\geq2$.} By (a) the left side is $0$ or $\pm2$ modulo $\lambda^4$, and it is divisible by $\lambda$, which does not divide $2$. So it is $0$, and $\lambda^4$ divides $\lambda^{3n}$.

\emph{(d) From a solution with $n$ we obtain one with $n-1$.} The left side is the product of $x+y$, $x+\omega y$ and $x+\omega^2y$. The difference of two of them is $\lambda y$ up to a unit, so that they are congruent modulo $\lambda$, and all are divisible by $\lambda$. A common factor of two of them divides $\lambda x$ and $\lambda y$, hence $\lambda$. So two of the factors contain $\lambda$ once, and the third one contains $\lambda^{3n-2}$. If we replace $y$ with $\omega y$ or $\omega^2y$ the equation does not change, and we can suppose that the third one is $x+y$. After the division by $\lambda$ the three factors are coprime, their product is a cube up to a unit, and by the unique decomposition
\[ x+y=\epsilon_1\lambda^{3n-2}\alpha^3,\qquad x+\omega y=\epsilon_2\lambda\beta^3,\qquad x+\omega^2y=\epsilon_3\lambda\gamma^3 , \]
where the $\epsilon_i$ are units, and $\alpha,\beta,\gamma$ are coprime and not divisible by $\lambda$. Now
\[ (x+y)+\omega(x+\omega y)+\omega^2(x+\omega^2y)=(x+y)(1+\omega+\omega^2)=0 . \]
We divide by $\omega\epsilon_2\lambda$, and we find $\beta^3+\epsilon_4\gamma^3=\epsilon_5\lambda^{3(n-1)}\alpha^3$ with two units $\epsilon_4,\epsilon_5$. Since $n\geq2$, the right side is divisible by $\lambda^3$, and by (a) $\pm1\pm\epsilon_4\equiv0$ modulo $\lambda^3$. This is possible only if $\epsilon_4=\pm1$. Indeed $1-\omega$ and $1-\omega^2$ contain $\lambda$ only once, and $1+\omega$, $1+\omega^2$ are units. If $\epsilon_4=-1$ we change the sign of $\gamma$, and we have a solution of \eqref{eq:roa:desc} with $n-1$ in the place of $n$.

After a finite number of steps we arrive at $n=1$, which by (c) is impossible.
\end{proof}

It is a strange and pleasant fact that our proof of the charge of the electron, in units of the charge of the quarks, rests on this descent. If a cube could be the sum of two cubes, this proof would not exclude another smallest matter, with other charges, and perhaps other readers.

\section{The computer as a witness}\label{sec:roa:num}
None of the proofs above needs a computer. A program gives an independent check of the statements on explicit matrices. It builds the $24$ permutations and the six roads on $V$ and computes the dimensions $12,12,13,10,24$ of the algebras of Table~\ref{tab:for:price} and the dimension $7$ of Theorem~\ref{thm:for:forced}. It verifies Proposition~\ref{prop:roa:gen} on all the non-empty sets of edges, the $64$ figures with their boundaries, the charges and the portraits of Tables~\ref{tab:fam:charges} and \ref{tab:fam:portraits}, the determinant \eqref{eq:fam:det} and the odd sums on random examples, Theorem~\ref{thm:for:four} for $n$ from $3$ to $9$, the table \eqref{eq:roa:cub}, and the solutions of \eqref{eq:roa:u1} for $\abs q\leq29$ and $\abs a\leq90$.
\chapter{Strengths, Masses and Numbers}\label{app:numbers}
\begin{chapterabstract}
Here are the proofs and the calculations that Chapters \ref{ch:action}, \ref{ch:masses} and \ref{ch:strength} use without giving them, with the numbers that we took from the experiments and their sources. All the numerical statements were checked independently on a computer.
\end{chapterabstract}

\section{One strength from two types of loops}\label{sec:num:g}
We prove Proposition \ref{prop:act:g}. The unit of length is $a$. By the results of Chapter \ref{ch:rooms} there are $48$ rooms per corner and one corner in each volume $2$. A loop of four rooms turns around the triangle where two doors opposite to two corners meet. The plane of the loop contains the orthogonal normals $s_i,s_j$, its steps have length $\frac13$, and it encloses a square of area $\frac19$. A loop of six rooms turns around the triangle where the door opposite to the hole meets another door. It is a regular hexagon with side $\frac13$ and area $\frac{\sqrt3}6$. Each room has $6$ pairs of doors of the first type and $4$ of the second. A loop of four rooms belongs to four rooms, and there are $48\cdot\frac64=72$ of them per corner, i.e., $36$ per unit volume. In the same way there are $48\cdot\frac46=32$ loops of six rooms per corner, i.e., $16$ per unit volume.

For weak fields $U=e^{iA}$, and a loop contributes to the action with $\frac{\beta_\ell}2\Tr_V\Phi_\ell^2$, where $\Phi_\ell$ is the total flux through it. At the second order the components of the Lie algebra do not mix, and it is enough to consider one real field. Let $F_{\mu\nu}$ be constant and $|F|^2=\sum_{\mu<\nu}F_{\mu\nu}^2$. The flux through a loop with area $A_\ell$ in the oriented plane $e\wedge f$ is $A_\ell F(e,f)$, plus the variation of a periodic field on the doors, over which we must take the minimum. Let $E$ be the minimal energy per unit volume. The claim \eqref{eq:act:g} is that $E=|F|^2/g^2$.

\begin{proof}
We use the dual form of the minimum. For numbers $J_\ell$ on the oriented loops, such that on each door the sum of the $J_\ell$ of the loops which cross it, with their orientation, is zero, we have
\begin{equation}\label{eq:num:dual} \min\sum_\ell\frac{\beta_\ell}2\Phi_\ell^2=\max_J\sum_\ell\Bigl(J_\ell\Phi_\ell-\frac{J_\ell^2}{2\beta_\ell}\Bigr),
\end{equation}
and on the right side the variation of the field on the doors gives no contribution. The function on the right is strictly concave, thus its maximum is unique, it is linear in $F$, and it is equivariant under the translations, the mirrors and the permutations of the corners. Two of the mirrors contain the triangle of the loop and reverse the plane $e\wedge f$, while they fix the orthogonal plane. Hence $J_\ell$ is proportional to $F(e,f)$, with a coefficient $x$ for the loops of four rooms and $y$ for the others.

We impose the condition on the door opposite to the corner $i$. Its normal is $-s_i$, and it belongs to three loops of the first type, with planes $s_i\wedge s_j$, and to one loop of the second type, with plane $-s_i\wedge w$, where $w$ is the unit vector orthogonal to $s_i$ in the plane of $s_i$ and $\sigma$. Since $\sigma=\frac12s_i+\frac{\sqrt3}2w$ and $\sigma=\frac12\sum_js_j$, we have $F(s_i,w)=\frac1{\sqrt3}\sum_{j\neq i}F(s_i,s_j)$. The condition is
\[ \Bigl(x-\frac y{\sqrt3}\Bigr)\sum_{j\neq i}F(s_i,s_j)=0,\qquad\text{i.e.,}\qquad y=\sqrt3\,x . \]
On the door opposite to the hole the condition is $y\sum_iF(\sigma,-w_i)=0$, where $w_i$ is the unit vector along $s_i-\frac12\sigma$, and it holds because $\sum_i(s_i-\frac12\sigma)=0$.

The mean of $F(e,f)^2$ over the loops of one type is $\frac16|F|^2$, since the group of the mirrors leaves only one quadratic form on the oriented planes. Then \eqref{eq:num:dual} gives, per unit volume,
\begin{align*} E&=\frac{|F|^2}6\,\max_x\Bigl[36\cdot\frac x9+16\cdot\frac{\sqrt3}6\cdot\sqrt3\,x-\frac{x^2}2\Bigl(\frac{36}{\beta_4}+\frac{48}{\beta_6}\Bigr)\Bigr]\\
&=\frac{|F|^2}6\cdot\frac{12^2}{2\cdot12\,\bigl(\frac3{\beta_4}+\frac4{\beta_6}\bigr)}=\frac{|F|^2}{\frac3{\beta_4}+\frac4{\beta_6}} . \end{align*}
Finally $\frac1{g^2}|F|^2=\frac1{2g^2}\sum_{\mu,\nu}F_{\mu\nu}^2$, and this is \eqref{eq:act:g}.
\end{proof}
If we forgot the relaxation of the doors we would find $1/g^2=\beta_4/27+\beta_6/9$, i.e., two resistances in parallel instead of in series. The two formulas agree only for $\beta_4/\beta_6=\frac32$, where the uniform field is already in equilibrium. The program solved the problem of the minimum on the $120$ doors of the cell for four choices of the weights, and it found the result with nine digits.

\section{The descent of the strengths}\label{sec:num:run}
At two loops the inverse strengths satisfy
\begin{equation}\label{eq:num:two} \mu\frac d{d\mu}\frac1{\alpha_i}=-\frac{b_i}{2\pi}-\frac1{8\pi^2}\Bigl(\sum_jB_{ij}\,\alpha_j-c_i\,\frac{y_t^2}{4\pi}\Bigr),
\end{equation}
where $y_t$ is the coupling of the top quark, the other couplings of this type are neglected, and
\begin{equation}\label{eq:num:B} B=\begin{pmatrix}\frac{199}{50}&\frac{27}{10}&\frac{44}5\\[2pt]\frac9{10}&\frac{35}6&12\\[2pt]\frac{11}{10}&\frac92&-26\end{pmatrix},\qquad c=\Bigl(\frac{17}{10},\frac32,2\Bigr) .
\end{equation}
The coupling of the top follows its equation at one loop,
\begin{equation}\label{eq:num:yt} \mu\frac{dy_t}{d\mu}=\frac{y_t}{16\pi^2}\Bigl(\frac92y_t^2-4\pi\Bigl(8\alpha_3+\frac94\alpha_2+\frac{17}{20}\alpha_1\Bigr)\Bigr),\qquad y_t(M_Z)=0.968 .
\end{equation}
In the calculation at two loops one must also say where the top quark enters. The values $\alpha=1/127.95$ and $\alpha_3=0.1180$ refer to a theory with five quarks. We pass to six quarks at $M_Z$ by adding $\frac{16}9\frac1{2\pi}\ln\frac{m_t}{M_Z}$ to $1/\alpha$ and $\frac23\frac1{2\pi}\ln\frac{m_t}{M_Z}$ to $1/\alpha_3$, and at the end we subtract $0.0002$ from $\sin^2\theta_W$ to return to the convention of the measured value. The unknowns are three, i.e., the angle, the scale and the common value $1/\alpha_0$, and the conditions are the three equalities at $\mu_0$. We integrate \eqref{eq:num:two} with the method of Runge and Kutta, with $500$ steps, and we solve with the method of Newton. The same program with $B=0$, $c=0$ and without thresholds reproduces the closed formula \eqref{eq:str:closed}.

\begin{table}[ht]\centering\small
\begin{tabular}{lccc}\toprule
 & $\sin^2\theta_W(M_Z)$ & $\log_{10}\mu_0/\text{GeV}$ & $1/\alpha_0$\\\midrule
one loop & $0.2076$ & $14.8$ & $41.5$\\
two loops & $0.2107$ & $14.6$ & $41.4$\\
measured & $0.23122\pm0.00006$ & & \\\bottomrule
\end{tabular}
\caption{The descent from one trace, with the particles of the Standard Model and without the constants of the rooms. If $\alpha_3$ varies by its error $\pm0.0009$, the second line varies by $\mp0.0003$.}\label{tab:num:run}
\end{table}

\emph{The effect of the constants.} If at $\mu_0$ the inverse strengths are $\frac1{\alpha_0}+4\pi\varrho_i$, the equations at one loop are linear, and we eliminate $\alpha_0$ and $t$. For $k=(b_2-b_3,\,b_3-b_1,\,b_1-b_2)=(\frac{23}6,-\frac{111}{10},\frac{109}{15})$ we have $\sum k_i=\sum k_ib_i=0$. Then $\sum_ik_i/\alpha_i(M_Z)=4\pi\sum_ik_i\varrho_i$. With $1/\alpha_1=\frac35(1-\sin^2\theta_W)/\alpha$ and $1/\alpha_2=\sin^2\theta_W/\alpha$, the coefficient of $\sin^2\theta_W/\alpha$ on the left is $-\frac{23}{10}-\frac{111}{10}=-13.4$, and this gives \eqref{eq:str:k}. The program finds that at two loops the sensitivity differs by less than one per cent.

\section{The heavy family and the diagonals of the cube}\label{sec:num:diag}
\begin{proof}[Proof of Theorem \ref{thm:mas:diag}]
A complex symmetric matrix can be written as $M=\sum_km_k\,v_kv_k^T$ with $v_1,v_2,v_3=h$ orthonormal in $\CC^3$. We multiply $M$ by a phase, and the $v_k$ by the corresponding one, so that the common diagonal entry of $M/m_3$ is $c\geq0$. Let $h^2$ and $w$ be the vectors with components $h_a^2$ and $w_a=\sum_{k=1,2}\frac{m_k}{m_3}(v_k)_a^2$. The equality of the diagonal entries says
\begin{equation}\label{eq:num:h2} h_a^2=c-w_a,\qquad\sum_a|w_a|\leq r .
\end{equation}

\emph{A first rough bound.} From $\sum_a|h_a|^2=1$ we have $3c\geq1-r$, hence $c\geq A=\frac{1-r}3>r\geq|w_a|$. Let $\sqrt{\cdot}$ be the root with positive real part. Then $h_a=\varepsilon_a\sqrt{c-w_a}$ with signs $\varepsilon_a$, and $|\sqrt{c-w_a}-\sqrt c|=|w_a|/|\sqrt{c-w_a}+\sqrt c|$. The vector $(\varepsilon_1,\varepsilon_2,\varepsilon_3)$ is on one of the four diagonals, and the distance $d$ of $h$ from it satisfies
\begin{equation}\label{eq:num:B0} d\leq B_0=\frac r{\sqrt A+\sqrt{A-r}} .
\end{equation}
For $r\leq\frac15$ we have $B_0\leq0.26$.

\emph{A better one.} If we change the signs of the coordinates the hypotheses remain true, and we can suppose $\varepsilon=(1,1,1)$. Let $n=\varepsilon/\sqrt3$ and $h=\alpha n+\eta$ with $\eta$ orthogonal to $n$, $|\eta|=d$ and $|\alpha|^2=1-d^2$. Let $P$ be the projector on the vectors with zero sum. From \eqref{eq:num:h2}
\begin{equation}\label{eq:num:P} \tfrac2{\sqrt3}\,\alpha\,\eta+P(\eta^2)=-Pw .
\end{equation}
For every $\zeta\in\CC^3$ with zero sum $\sqrt3\,|P(\zeta^2)|\leq|\zeta|^2$. Indeed, let $f=(1,\omega,\omega^2)/\sqrt3$ with $\omega=e^{2\pi i/3}$. If $\zeta=pf+q\bar f$ then $P(\zeta^2)=(p^2\bar f+q^2f)/\sqrt3$, and $\sqrt{|p|^4+|q|^4}\leq|p|^2+|q|^2$. Now let $v$ be $v_1$ or $v_2$, and $v=\beta n+\zeta$. Since $v$ is orthogonal to $h$, we have $|\alpha||\beta|\leq d|\zeta|$, that with $|\beta|^2+|\zeta|^2=1$ gives $|\beta|\leq d$. Then
\[ \sqrt3\,|P(v^2)|=\sqrt3\,\bigl|\tfrac2{\sqrt3}\beta\zeta+P(\zeta^2)\bigr|\leq2d+1 , \]
and $\sqrt3|Pw|\leq r(1+2d)$. From \eqref{eq:num:P} we find $2d\sqrt{1-d^2}\leq d^2+r(1+2d)$, i.e.,
\begin{equation}\label{eq:num:G} G(d)=d\,\bigl(2\sqrt{1-d^2}-d-2r\bigr)\leq r .
\end{equation}

\emph{Conclusion.} On $[0,B_0]$ the function $G$ is increasing, because $d\leq0.26$ and $r\leq\frac15$ give $G'\geq0.8$. Let $d_*=r/(2-3r)$. We have $G(d_*)\geq r$ if and only if $r-d_*\geq2\bigl(1-\sqrt{1-d_*^2}\bigr)$. The left side is $d_*(1-3r)$, the right side is at most $2d_*^2$, and $1-3r\geq\frac25>\frac27\geq2d_*$. Hence, if $d_*\leq B_0$, then $G(d)\leq r\leq G(d_*)$ gives $d\leq d_*$, and otherwise $d\leq B_0<d_*$.
\end{proof}
The coefficient $\frac12$ of the first order cannot be improved. It is reached, for small masses, when one kind has a large coefficient and the coefficients of the other three kinds are the vertices of an equilateral triangle in the complex plane, centred in zero.

For the quarks, let $\vartheta$ be the angle between the two heavy vectors in $\CC^3$. Since the mixing matrix is unitary, $\sin\vartheta=\sqrt{|V_{ub}|^2+|V_{cb}|^2}$ and $\cos\vartheta=|V_{tb}|$. Angles between complex lines satisfy the triangle inequality, and this gives \eqref{eq:mas:V}. Two diagonals of the cube form the angle $\arccos\frac13$, and in the second case $|V_{tb}|\leq\cos\bigl(\arccos\frac13-\arcsin b(r_u)-\arcsin b(r_d)\bigr)=0.345$.

\section{Masses and mixing with doors and edges}\label{sec:num:fit}
We describe the calculation of Section \ref{sec:mas:both}. Let $m_u,m_d$ be the diagonal matrices of the measured masses, and $V$ the measured mixing matrix. For any unitary matrices $O$, $X$, $X'$ the pair
\begin{equation}\label{eq:num:pair} M_u=O\,m_u\,X,\qquad M_d=O\,V\,m_d\,X'
\end{equation}
has the right masses and the right mixing. By Proposition \ref{prop:mas:M} we need that each of the two matrices has three equal diagonal entries, i.e., two complex equations for each of the matrices $X,X'$, which have nine real parameters. We fix $O$ as a rotation that sends the third axis on a diagonal of the cube, and we solve with the method of Newton starting from random unitary matrices. The program finds solutions for both types. Then it computes the coefficients on the doors and on the edges, and it verifies that the matrices built with them have singular values and mixing equal to the assigned ones. We have not proved that a solution exists for every choice of the masses and of the mixing, and we have not repeated the calculation for the leptons.

\begin{table}[ht]\centering\small
\begin{tabular}{lL{76mm}}\toprule
quantity & value and source\\\midrule
$M_Z$, $m_t$ & $91.1879$ GeV, $172.60$ GeV \cite{Takahashi2026}\\
$\alpha_3(M_Z)$ & $0.1180\pm0.0009$ \cite{Takahashi2026}\\
$1/\alpha(M_Z)$ & $127.95$ \cite{Patrignani2016}\\
$\sin^2\theta_W(M_Z)$ & $0.23122\pm0.00006$ \cite{Takahashi2026}\\\addlinespace
$e,\mu,\tau$ & $0.000511$, $0.10566$, $1.77693$ GeV \cite{Takahashi2026}\\
$d,s,b$ & $0.00470$, $0.0929$, $4.186$ GeV \cite{Takahashi2026}\\
$u,c,t$ & $0.00216$, $1.273$, $172.6$ GeV \cite{Takahashi2026}\\\addlinespace
$d,s,b$ at $M_Z$ & $2.67$, $53.16$, $2839$ MeV \cite{Huang2021}\\
$u,c,t$ at $M_Z$ & $1.23$, $620$, $168260$ MeV \cite{Huang2021}\\
mixing of the quarks & $s_{12}=0.225$, $s_{23}=0.0419$, $s_{13}=0.0037$, phase $1.14$ \cite{Takahashi2026}\\
walls in the sky & $\sigma^{1/3}<1.3$ MeV \cite{Caloni2026}\\\bottomrule
\end{tabular}
\caption{The experimental numbers used in Chapters \ref{ch:masses} and \ref{ch:strength}. The three groups of masses in the middle are used only in the test of Corollary \ref{cor:mas:two}, where the scale is not important.}\label{tab:num:data}
\end{table}

\section{What the program verifies}\label{sec:num:list}
The proofs of the three chapters do not depend on a computer. But whoever writes a proof can make mistakes, and a program makes other mistakes, so that it is wise to use both. The list of the checks is the following.

\begin{center}\small
\begin{longtable}{L{62mm}L{45mm}}\toprule
statement & how\\\midrule\endhead
\bottomrule\endfoot
$g^2=3/\beta_4+4/\beta_6$ & minimum on the $120$ doors of the cell, four pairs of weights, random field\\
$\det D_\rho=\det D_{\bar\rho}$, and independence from $\epsilon$ & $48$ rooms, two layers, random links in $\U(2)$\\
$\Tr_VY^2=\frac56$, a family gives $2,2,\frac{10}3$ & direct sums\\
$0.2076$ and $0.2107$, the scales, the crossings of the lines & closed formula and integration\\
the matrix \eqref{eq:mas:M} and the dimensions $4,3,7$ & mean over the $48$ rooms with explicit matrices $\gamma$\\
differences of levels are silent & random values of $\phi$\\
$m_3\leq3m_2$ for a common mass and the edges & $20\,000$ random matrices, and the case of equality\\
the bound $r/(2-3r)$ & $20\,000$ random matrices\\
masses and mixing of the quarks with doors and edges & solution of \eqref{eq:num:pair}\\
slices with $1,4,6,4,1$ vertices, $m_3>2m_2+m_1$ in nature & enumeration\\
the counts $91$, $52$ and $26$ & arithmetic\\
\end{longtable}
\end{center}
\chapter{The Ten Lengths: Calculations and Proofs}\label{app:regge}
\begin{chapterabstract}
We calculate the cost of a small change of the lengths of one room, we sum it on the crystal, and we prove the two statements of Chapter~\ref{ch:lengths} that need a calculation, i.e., the list of the constant changes and the factor of the theory of Einstein. Then we describe what was computed by a program. In the last section there are the proofs of Chapter~\ref{ch:einstein} that were postponed. We set $a=1$.
\end{chapterabstract}

\section{The cost of one room}\label{sec:reg:room}
Let the hole be the origin, and let $x_1,\dots,x_4$ be the vectors to the corners. In the rigid room they are orthonormal. We call $1+y_i$ the square of the length of $x_i$ and $2+z_{ij}$ the one of $x_i-x_j$. By \eqref{eq:len:polar} the matrix of the scalar products of the $x_i$ is $1+\gamma$, with
\begin{equation}\label{eq:reg:gram} \gamma_{ii}=y_i,\qquad\gamma_{ij}=\tfrac12(y_i+y_j-z_{ij}) . \end{equation}
We work at first order in $\gamma$. For each corner $l$ we set
\begin{equation}\label{eq:reg:Z} Z_l=\sum_{e\not\ni l}z_e,\qquad Z'_l=\sum_{e\ni l}z_e , \end{equation}
i.e., the sums on the edges of the face opposite to $l$ and on the edges that arrive in $l$.

\begin{lemma}\label{lem:reg:first}
Let $\{i,j,k,l\}$ be the four corners. The changes of the areas and of the angles are
\begin{align}
\label{eq:reg:hole} \text{triangle hole},i,j:&\quad dA=\tfrac14(y_i+y_j),& d\theta&=-\gamma_{kl}=\tfrac12(z_{kl}-y_k-y_l),\\
\label{eq:reg:corner} \text{triangle }i,j,k:&\quad dA=\tfrac1{4\sqrt3}Z_l,& d\theta&=\tfrac1{\sqrt3}\bigl(\tfrac32y_l+\tfrac18Z_l-\tfrac38Z'_l\bigr).
\end{align}
The angle at the hole of the triangle hole,$\,i,j$ changes by $d\alpha=-\gamma_{ij}$.
\end{lemma}
\begin{proof}
The area of a triangle whose sides have squares $x,y,z$ is $\frac14\sqrt{4xy-(x+y-z)^2}$, and this gives the areas. The normals to the doors are, up to the length, $b_i=e^i$ for $i=1,\dots,4$ and $b_0=-\sum e^i$, where $e^i$ is the dual basis, and the angle between the doors opposite to the vertices $\mu$ and $\nu$ is given by $\cos\theta_{\mu\nu}=-\frac{b_\mu\cdot b_\nu}{|b_\mu||b_\nu|}$. The matrix of the products of the $e^i$ is $1-\gamma$. For two corners $\cos\theta_{kl}=\gamma_{kl}$ at first order, and the angle was $90$ degrees, hence $d\theta_{kl}=-\gamma_{kl}$. This angle is at the triangle that does not contain $k$ and $l$. For the hole and a corner
\begin{equation} \cos\theta_{0l}=\tfrac12\Bigl(1-\sum_j\gamma_{lj}\Bigr)\Bigl(1+\tfrac18\sum_{jk}\gamma_{jk}\Bigr)\Bigl(1+\tfrac12\gamma_{ll}\Bigr) , \end{equation}
the angle was $60$ degrees, and $d\theta_{0l}=\frac1{\sqrt3}\bigl(\sum_j\gamma_{lj}-\frac18\sum_{jk}\gamma_{jk}-\frac12\gamma_{ll}\bigr)$. If we insert \eqref{eq:reg:gram} the $y_j$ with $j\neq l$ disappear, and we obtain \eqref{eq:reg:corner}. Finally $\cos\alpha$ is $\gamma_{ij}$ at first order.
\end{proof}

By \eqref{eq:len:second}, and since $d\varepsilon=-\sum d\theta$, the contribution of a room to $8\pi G_N\,d^2S_g$ is $\sum_tdA_t\,d\theta_t+\frac{\lambda_g}2\sum_{t\ni c}d\alpha_t\,d\theta_t$. The triangles with the hole give to the first sum
\begin{equation} \sum_{i<j}\tfrac18(y_i+y_j)(z_{kl}-y_k-y_l)=\tfrac18\sum_ly_lZ_l-\tfrac12\sum_{i<j}y_iy_j , \end{equation}
because a product $y_iy_k$ appears each time that the pair $\{i,j\}$ contains one of the two corners and not the other, i.e., four times. The triangles of corners give
\begin{equation}\label{eq:reg:zz} \tfrac18\sum_ly_lZ_l+\tfrac1{96}\sum_lZ_l(Z_l-3Z'_l) . \end{equation}
Let us count. An edge avoids two corners. Two adjacent edges avoid together one corner, and there are two corners that belong to one and not to the other. Two opposite edges avoid no common corner, and each of the four corners belongs to one and not to the other. Hence the coefficients in \eqref{eq:reg:zz} are $\frac2{96}$ for $z_e^2$, $\frac{2-6}{96}=-\frac1{24}$ for a pair of adjacent edges and $-\frac{12}{96}=-\frac18$ for a pair of opposite ones. The term with $\lambda_g$ is
\begin{equation}\label{eq:reg:hole2} \lambda_g\bigl(\gamma_{12}\gamma_{34}+\gamma_{13}\gamma_{24}+\gamma_{14}\gamma_{23}\bigr) , \end{equation}
a simple expression, i.e., the sum on the three pairs of opposite edges. If we write it with \eqref{eq:reg:gram}, it gives $\frac{\lambda_g}2\sum_{i<j}y_iy_j-\frac{\lambda_g}4\sum_ly_lZ_l+\frac{\lambda_g}4\sum_{\text{opp.}}z_ez_{e'}$. The sum of all the terms is \eqref{eq:len:room}.

\section{Constant changes}\label{sec:reg:const}
We prove Theorem \ref{thm:len:spectrum}. The variables are $y_n$, for the $24$ motions $n\in\TT$, where $y_n$ belongs to the rods from a corner $x$ to the hole $x+n$, and $z_d$, for the $12$ lines of the vectors $d$ of $\La$ with length $\sqrt2$. The lines of the $24$ motions are $12$, and they form three orthogonal frames, one for each class of holes. We write $\bar n$ for the line of $n$, and
\begin{equation}\label{eq:reg:s} s_{\bar n}=y_n+y_{-n} . \end{equation}
Also the $12$ lines $d$ form three orthogonal frames, which are the three pairs of opposite edges. We use two facts, which are seen immediately on the vectors. Each line $d$ is orthogonal to two lines of each frame of the motions, and each line of a motion is orthogonal to two lines of each frame of the $d$.

\begin{lemma}\label{lem:reg:sum}
Let $\Sigma_c$ be the sum of the $s$ in the frame $c$, and $S_b$ the sum of the $z$ in the frame $b$. For constant changes the sum of \eqref{eq:len:room} on the $48$ rooms is
\begin{equation}\label{eq:reg:sum}
\begin{aligned} (1-\lambda_g)&\Bigl[\sum_{\bar n}s_{\bar n}^2-\sum_c\Sigma_c^2+\sum_dz_d\sum_{\bar n\perp d}s_{\bar n}+\sum_dz_d^2\Bigr]\\&-\Bigl(\tfrac12-\lambda_g\Bigr)\sum_bS_b^2-\tfrac12\sum_{b<b'}S_bS_{b'} . \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
A room at a hole is a choice of one sign for each of the four axes of the frame of the hole. Two rods with orthogonal directions of the same frame are together in $4$ of the $16$ rooms, thus $\sum y_iy_j$ gives $4$ times the sum on the pairs of axes of $s_{\bar n}s_{\bar n'}$, i.e., $2\sum_c\Sigma_c^2-2\sum s^2$. An edge $d$ belongs to $24$ rooms, around two holes for each class. At one of these holes it is in $4$ rooms, and the two corners that are not on the edge run over the two axes orthogonal to $d$, with all the signs. Hence $\sum y_lZ_l$ gives $4\sum_dz_d\sum_{\bar n\perp d}s_{\bar n}$. The square $z_d^2$ appears $24$ times. The opposite edge has a direction orthogonal to $d$, and in the $24$ rooms it runs $8$ times over each of the three other lines of the frame of $d$. The four adjacent edges run $12$ times over each of the eight lines of the other two frames. Therefore the last three terms of \eqref{eq:len:room} give
\begin{equation*} \tfrac12\sum_dz_d^2-\tfrac{1-2\lambda_g}2\sum_b\Bigl(S_b^2-\sum_{d\in b}z_d^2\Bigr)-\tfrac12\sum_{b<b'}S_bS_{b'} , \end{equation*}
and the sum is \eqref{eq:reg:sum}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:len:spectrum}]
The $12$ differences $y_n-y_{-n}$ do not appear in \eqref{eq:reg:sum}. They are the displacements of the three holes, which change $y_n$ by $2n\cdot\xi$. The variables $s$ and $z$ are divided in four parts, which by the two facts above do not mix.

\emph{(a) The size of the classes.} Let $s$ be constant in each frame, with $\sum\Sigma_c=0$, and $z=0$. The form is $(1-\lambda_g)(\frac14-1)\sum\Sigma_c^2$. The norm is $\sum y_n^2=\frac12\sum s^2=\frac18\sum\Sigma_c^2$, and the eigenvalue is $-6(1-\lambda_g)$, two times.

\emph{(b) The size of the pairs.} Let $z$ be constant in each frame, with $\sum S_b=0$, and $s=0$. Since $2\sum_{b<b'}S_bS_{b'}=-\sum S_b^2$, the form is $\bigl(\frac{1-\lambda_g}4-\frac12+\lambda_g+\frac14\bigr)\sum S_b^2=\frac34\lambda_g\sum S_b^2$. The norm is $\frac14\sum S_b^2$, and the eigenvalue is $3\lambda_g$, two times.

\emph{(c) The total size.} Let all the $s$ be equal to $\sigma$ and all the $z$ to $\zeta$. The form is $-36(1-\lambda_g)(\sigma-\zeta)^2$, and the norm is $6\sigma^2+12\zeta^2$. It is zero for the metric proportional to the identity, which has $\sigma=\zeta$, and the other eigenvalue is $-36(1-\lambda_g)(\frac16+\frac1{12})=-9(1-\lambda_g)$.

\emph{(d) The rest.} Let the sums in all the frames be zero, for $s$ and for $z$. These are $9+9$ variables. Let $\mathsf A$ be the matrix with $12$ rows $d$ and $12$ columns $\bar n$ that is $1$ if $d\perp\bar n$ and zero otherwise. The form is
\begin{equation}\label{eq:reg:square} (1-\lambda_g)\bigl(|s|^2+z\cdot\mathsf As+|z|^2\bigr) . \end{equation}
The entry $dd'$ of $\mathsf A\mathsf A^T$ is the number of the lines $\bar n$ orthogonal to both. It is $6$ if $d=d'$. If $d$ and $d'$ are different and orthogonal it is $2$, because this happens in only one of the three frames. For the other eight lines $d'$ it is the same number by symmetry, and it is $3$, because the sum on all the $d'$ is $6\cdot6=36=6+3\cdot2+8\cdot3$. On the vectors with zero sum in each frame we have $\mathsf A\mathsf A^T=6-2=4$. Hence $\frac12\mathsf A$ is an isometry, and \eqref{eq:reg:square} is $(1-\lambda_g)\,|z+\frac12\mathsf As|^2$. It has a kernel of dimension $9$, and since $|y|^2=\frac12|s|^2$ the other eigenvalue is $(1-\lambda_g)(1+2)=3(1-\lambda_g)$, nine times.

The kernel in (c) and (d) has dimension $10$. The constant metrics are contained in it, because they leave the crystal flat, and they are ten independent vectors, because a metric that is zero on the $12$ lines $\bar n$ is zero. Hence they are all the kernel, together with the holes and, if $\lambda_g=0$, with (b).
\end{proof}

A program repeated this calculation with exact fractions for $\lambda_g=0,\frac17,\frac12,\frac9{10}$, and it found the same multiplicities.

\section{The factor of Einstein}\label{sec:reg:factor}
For a wave with wave vector $p$ we give to each rod the phase of its middle point $m_a$. The form becomes $\sum_{\text{rooms}}\sum_{ab}q_{ab}\,e^{-ip\cdot(m_a-m_b)}\,\bar v_av_b$, where $q_{ab}$ is the symmetric matrix of \eqref{eq:len:room}. We look for the term of order $p^2$ on the changes $v$ that come from a metric $h$.

\emph{The elimination does not contribute.} The inversion with respect to a corner exchanges $y_n$ and $y_{-n}$ and leaves the $z$ as they are. The metrics and the $14$ lengths that are eliminated are even under it. The form between two even vectors is then even in $p$. The mixed term between a metric and the other lengths is zero at $p=0$, because the metric is in the kernel, hence it is of order $p^2$, and its contribution after the elimination is of order $p^4$. Also the difference between the mean of $h$ along a rod and its value in the middle, which is of order $p^2$, does not matter, because it multiplies a vector of the kernel. There remains only
\begin{equation}\label{eq:reg:second} K_2=-\tfrac12\sum_{\text{rooms}}\sum_{a,b}q_{ab}\,\bigl(p\cdot(m_a-m_b)\bigr)^2v_av_b . \end{equation}

\emph{One wave.} By Corollary \ref{cor:len:one} it is sufficient to compute one case. We take $p$ along the fourth axis and $h=\diag(1,-1,0,0)$, which is transverse and has no trace. For it $\mathcal E=2p^2$. We need the rooms of the three classes of holes.

\emph{Integer holes, $16$ rooms.} The rods go along the axes, with signs $s_1,\dots,s_4$. We have $y=(1,-1,0,0)$, $z_{13}=z_{14}=1$, $z_{23}=z_{24}=-1$ and $z_{12}=z_{34}=0$. The middle of a rod, seen from the hole, has $p\cdot m=\frac12s_4p$ if the rod contains the corner $4$ and zero otherwise, thus the square in \eqref{eq:reg:second} is $\frac14p^2$ if exactly one of the two rods contains the corner $4$. The matrix elements $q_{ab}$ are half of the coefficients of \eqref{eq:len:room} for $a\neq b$. For $a=\{1,4\}$ the sum of $q_{ab}v_av_b$ on the rods $b$ that do not contain $4$ is
\begin{equation*} -\frac{1-\lambda_g}8-\frac1{48}+\frac{1-2\lambda_g}{16}=-\frac1{12} , \end{equation*}
where the three terms come from the rod between the hole and the corner $2$, from the adjacent edge $13$ and from the opposite edge $23$. The number $\lambda_g$ disappears. For $a=\{2,4\}$ the result is the same. Each room gives $-\frac12\cdot2\cdot\frac{p^2}4\cdot\bigl(-\frac16\bigr)=\frac{p^2}{24}$, and the $16$ rooms give $\frac23p^2$.

\emph{The other holes, $32$ rooms.} For one class we use the frame $\frac12(1,1,1,1)$, $\frac12(1,1,-1,-1)$, $\frac12(1,-1,1,-1)$, $\frac12(1,-1,-1,1)$, with signs. Here $y=0$ and $z_{12}=z_{34}=0$. If $\frac12t_i$ is the fourth component of the rod $i$, with $t_i=\pm1$, we find $z_{13}=t_1t_3$, $z_{14}=-t_1t_4$, $z_{23}=-t_2t_3$ and $z_{24}=t_2t_4$, while the middle of the edge $ij$ has $p\cdot m=\frac14(t_i+t_j)p$. For the adjacent edges $13$ and $14$ we have
\begin{equation*} z_{13}z_{14}\,\bigl(p\cdot(m_{13}-m_{14})\bigr)^2=-t_3t_4(t_3-t_4)^2\frac{p^2}{16}=(2-2t_3t_4)\frac{p^2}{16} , \end{equation*}
and the mean on the signs is $\frac{p^2}8$. The other three adjacent pairs give the same. For the opposite edges the product of the two values of $z$ is $t_1t_2t_3t_4$, the square contains only a constant and products of two signs, and the mean is zero. With the coefficient $-\frac1{24}$ of the adjacent pairs, the mean on the rooms is $-\frac12\cdot\bigl(-\frac1{24}\bigr)\cdot4\cdot\frac{p^2}8=\frac{p^2}{96}$. The $16$ rooms of this class give $\frac16p^2$, and the other class, which is its image under the reflection of the fourth axis, gives the same.

The total is $\frac23p^2+\frac13p^2=p^2=\frac12\mathcal E$. This is the factor of Theorem \ref{thm:len:ein}. With exact fractions a program verified the $100$ entries of the form on the metrics for three pairs of $p$ and $\lambda_g$.

\section{The small spheres}\label{sec:reg:spheres}
In Chapter~\ref{ch:lengths} we said that a term at the corners, similar to the one at the holes, does not give a new free number. For every vertex $v$ of the crystal, corner or hole, let $C_v$ be defined as in \eqref{eq:len:C}.

\begin{lemma}\label{lem:reg:euler}
In a closed crystal $\sum_vC_v=-2\pi^2\chi$, where $\chi$ is the Euler number of the space, for all the lengths with which the rooms can be built. Hence, if the coefficient of $C$ is $\lambda_g$ at the holes and $\mu_g$ at the corners, only the difference $\lambda_g-\mu_g$ appears in the equations.
\end{lemma}
\begin{proof}
The three angles $\alpha_{t,v}$ of a triangle $t$ have sum $\pi$, thus $\sum_v\sum_{t\ni v}\alpha_{t,v}\varepsilon_t=\pi\sum_t\varepsilon_t$. The relation of Gram says that the sum of the five solid angles of a room is $\frac\pi2\sum_t\theta_t-2\pi^2$. If $N_k$ is the number of the simplices of dimension $k$, we obtain
\begin{equation*} \sum_vC_v=\tfrac\pi2\sum_t\varepsilon_t+\tfrac\pi2\sum_{\text{rooms}}\sum_t\theta_t-2\pi^2N_4-2\pi^2N_0=\pi^2(N_2-2N_4-2N_0) . \end{equation*}
In a closed space of dimension four $2N_3=5N_4$ and $2N_1-3N_2+5N_4=0$, and the result is $-2\pi^2\chi$.
\end{proof}

In our crystal the numbers of the simplices for each corner are $4,36,104,120,48$, and $104=2\cdot4+2\cdot48$. A crystal closed periodically has $\chi=0$.

\section{What was computed by a program}\label{sec:reg:computed}
\textsf{\textbf{Signs.}} The matrix with $36$ rows was calculated at $150$ random wave vectors for each value of $\lambda_g$ in Table \ref{tab:reg:signs}. Near $p=0$ the count $16,16,4$ for $0<\lambda_g<1$ is a consequence of the theorems, since there are $9+2$ positive and $1+2$ negative numbers in Table \ref{tab:len:spectrum}, and the form $\mathcal E$ on the ten metrics has $5$ positive, $4$ zero and $1$ negative eigenvalues. For the other $p$ it is an observation.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}lccc@{}}\toprule
$\lambda_g$ & positive & zero & negative\\\midrule
$-0.2$ & $14$, $15$ or $16$ & $16$ & $6$, $5$ or $4$\\
$0,\ 0.1,\ 0.5,\ 0.9$ & $16$ & $16$ & $4$\\
$1$ & $7$ & $28$ & $1$\\
$1.2$ & $10$ & $16$ & $10$\\\bottomrule
\end{tabular}
\caption{The signs of the cost of the $36$ lengths, at $150$ random wave vectors for each value.}\label{tab:reg:signs}
\end{table}

\textsf{\textbf{The two extra waves.}} For $\lambda_g=0$ the form on the two normalised modes \eqref{eq:len:f} is $\frac18p^2$, and at order $p^2$ they do not mix with the metric. This was verified with numbers in five directions of $p$.

\textsf{\textbf{The speeds.}} At $p=(k,iE)$ the matrix has always the $16$ displacements in its kernel. We reduce it to $20$ random directions, and we look for the zeros in $E$ of the determinant that remains, by integration on a small circle around $E=k$ in the complex plane. For $\lambda_g=0$ there are four zeros near $k$, and for the other values two. Table \ref{tab:reg:speeds} contains the coefficient of $\pm(ak)^2$ in \eqref{eq:len:split}, extrapolated from $k=0.2$ and $k=0.4$. In the direction $(1,1,1)$ the zeros coincide within the precision, and they were found again by solving the linearised problem at their mean.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}lcccccc@{}}\toprule
direction & \multicolumn{4}{c}{computed $c\,|1-2\lambda_g|$} & \multicolumn{2}{c}{formula}\\
& $\lambda_g=0$ & $0.2$ & $0.5$ & $0.8$ & $0$ & $0.2$, $0.8$\\\midrule
$(1,0,0)$ & $0.08333$ & $0.05000$ & $0$ & $0.05000$ & $0.08333$ & $0.05000$\\
$(1,1,0)$ & $0.06254$ & $0.03750$ & $0$ & $0.03750$ & $0.06250$ & $0.03750$\\
$(1,2,3)$ & $0.05305$ & $0.03182$ & $0$ & $0.03182$ & $0.05304$ & $0.03182$\\
$(1,1,1)$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$\\\bottomrule
\end{tabular}
\caption{The double refraction of the gravitational waves.}\label{tab:reg:speeds}
\end{table}

For $\lambda_g=\frac12$ we tried also the directions $(1,2,4)$ and $(3,1,-2)$. In all the six cases $|E/k-1|$ is smaller than $5\cdot10^{-5}$ at $k=0.4$ and than $8\cdot10^{-4}$ at $k=0.8$. When $k$ is doubled it becomes about $16$ times larger, or more along the axis, hence we see no term of order $k^2$. The law \eqref{eq:len:cosh} was verified at $k=0.4$, $1.2$ and $2.4$.

\textsf{\textbf{Test fields.}} For $20$ random deformations of the crystal, with the corner and the holes moved at random, the constant fields of Proposition \ref{prop:ein:one} solve the equations up to $10^{-15}$. For \eqref{eq:ein:adv} the layers $x_4=m$ are moved by a wave of period $8$, $12$, $16$ and $24$, either along $x_4$ or along $x_1$, and inside a layer of rooms the displacement is linear. The logarithm of the determinant is calculated with $6$ values for each momentum in the other three directions, and the second derivative with respect to the strain is fitted with a polynomial in $q^2$. The result is $C_0=0.2090$ and $C_2=0.0384$ for the compression, $C_0=0.4725$ and $C_2=-0.0009$ for the shear. The error due to the finite number of momenta was not estimated.

\section{The proofs of Chapter \ref{ch:einstein}}\label{sec:reg:proofs}
\subsection*{The composition}
\begin{proof}[Proof of Theorem \ref{thm:ein:bracket}]
First we justify \eqref{eq:ein:T}. The antisymmetric part of $\delta^0_\xi\delta^0_\eta S_1$ is zero, and by \eqref{eq:ein:cons} this means that $M=\delta^0_\xi\delta^1_\eta h-\delta^0_\eta\delta^1_\xi h$ solves the linear equations of $S_0$ for all the $\xi$ and $\eta$. For a generic wave vector the only solutions are $M_{ab}=p_a\zeta_b+p_b\zeta_a$, and $\zeta$ is a polynomial, because $p_a^2M_{bb}+p_b^2M_{aa}=2p_ap_bM_{ab}$ implies that $p_b$ divides $M_{bb}$. Hence
\begin{equation}\label{eq:reg:br} \delta^0_\xi\delta^1_\eta h_{ab}-\delta^0_\eta\delta^1_\xi h_{ab}=\partial_a\zeta_b+\partial_b\zeta_a . \end{equation}

We compute it in a point $x$ for $\xi=wx$ and $\eta=w'x$, with $w,w'$ antisymmetric. The left-hand side is zero, because $\delta^0_\xi=\delta^0_\eta=0$. We contract the right-hand side twice with $x$, and we write $T(C,w;x)=T_b(C,w)x^b$. We obtain
\begin{equation}\label{eq:reg:cond} T(i_xw,w';x)=T(i_xw',w;x)\qquad\text{for all }x,w,w' , \end{equation}
where $i_xw$ is the covector $w_{ab}x^a$. The covectors $i_xw$ are all the $C$ with $C(x)=0$. If $i_xw'=0$, then $T(C,w';x)=0$ for all these $C$. Hence, when $C(x)=0$, the number $T(C,w;x)$ depends only on $C$ and on $i_xw$, and it is symmetric in them.

We take a basis $e_j$ with dual basis $e^j$, and $x=e_j$. For $i,k\neq j$ the number $T(e^i,e^j\wedge e^k;e_j)=S_{ik}$ is symmetric, and $T(e^i,e^k\wedge e^l;e_j)=0$ when $j$ is different from $i,k,l$. A priori $S$ and the numbers $L_{kl}=T(e^j,e^k\wedge e^l;e_j)$ depend on $j$. Now we use $x=e_j+te_m$ and $f=e^m-te^j$, for which $f(x)=0$. For $i,k,l$ different from $j$ and $m$ we have $T(C,w;x)=0$ for the three choices $(f,e^k\wedge e^l)$, $(e^i,f\wedge e^k)$ and $(f,f\wedge e^k)$ of $(C,w)$, because $C(x)=0$ and $i_xw=0$. The terms of first order in $t$ say, respectively, that $L_{kl}$ does not depend on $j$, that $S_{ik}$ does not depend on $j$, and that $T(e^m,e^m\wedge e^k;e_m)=L_{mk}+S_{mk}$. Thus $T$ is determined by a symmetric matrix and an antisymmetric one, i.e., by at most $n^2$ numbers.

On the other hand \eqref{eq:ein:bracket} satisfies \eqref{eq:reg:cond}. For the first term the contraction is $x^TwGw'x$, up to a sign, which is symmetric in $w$ and $w'$ because $G$ is symmetric. For the second one $C(x)=0$. The two families are independent and they have $n^2$ parameters in total, hence they are all the solutions.
\end{proof}

\begin{lemma}\label{lem:reg:var}
Up to the changes of names \eqref{eq:ein:names}, $\delta^1_\eta h$ is the sum of the derivative of Lie $\mathcal L_{G\eta}h$ and of the term \eqref{eq:ein:L}.
\end{lemma}
\begin{proof}
We write $(\partial\odot\xi)_{ab}=\partial_a\xi_b+\partial_b\xi_a$. The two expressions satisfy \eqref{eq:reg:br}, with the two terms of \eqref{eq:ein:bracket}, up to a normalisation and to a change of $\xi$. For the first one suppose that $G$ is invertible. Then $\partial\odot\xi=\mathcal L_{G\xi}G^{-1}$, and the commutator of two derivatives of Lie is the derivative of Lie along the commutator. For the other $G$ the identity holds by continuity. For the second one $A_a(\partial\odot\xi)=\partial_aL(\partial\wedge\xi)$, and the terms combine in $\partial\odot(L(\partial\wedge\eta)\xi-L(\partial\wedge\xi)\eta)$.

Let $D_\eta h$ be the difference of two solutions with the same $\zeta$. Then $D_\eta(\partial\odot\xi)$ is symmetric in $\xi$ and $\eta$. If near a point $\eta$ is constant, $D_\eta(\partial\odot\xi)$ vanishes for every $\xi$. The first derivatives of $\partial\odot\xi$ in a point are arbitrary, as in the definition of the symbols of Christoffel, hence $D_\eta h$ does not contain the derivatives of $h$. If we take $\partial\eta$ antisymmetric, we find in the same way that $D_\eta$ depends only on $\partial\odot\eta$. Therefore $D_\eta h=2Q(h,\partial\odot\eta)$ with $Q$ symmetric, and this is the effect of $h\mapsto h+Q(h,h)$.
\end{proof}

\subsection*{All the orders}
\begin{proof}[Proof of Theorem \ref{thm:ein:all}]
We proceed by induction. Suppose that the theory coincides with the one of Einstein, or with the free one, up to the order $k-1$, with $k\geq2$. The differences $\Delta S$, $\Delta\delta$ and $\Delta\zeta$ at the order $k$ satisfy linear equations that contain only $\delta^0$. It is convenient to consider $\xi$ as an anticommuting parameter, so that $(\delta^0)^2=0$. Up to signs the closure is
\begin{equation}\label{eq:reg:clo} \delta^0\Delta\delta h=\partial\odot\Delta\zeta+M\cdot E_0(h) . \end{equation}
Here $E_0(h)$ are the linear equations of motion, $\Delta\delta h$ has degree $k$ in $h$ and one derivative, $\Delta\zeta$ has degree $k-1$ and one derivative, and $M$ has degree $k-2$ and no derivatives.

We need a fact on the polynomials in $h$, in $\xi$ and in their derivatives. All the derivatives of $\xi$, except $\xi$ itself and $\partial\wedge\xi$, are the variations of $h$ and of its derivatives, and the other combinations of the derivatives of $h$ are the linear curvature and its derivatives. Hence an expression with zero variation is the sum of a variation and of a polynomial in $\xi$, in $\partial\wedge\xi$, in the curvature and in its derivatives, and this polynomial is unique. The curvature has two derivatives. Therefore \emph{an expression with zero variation, which contains $h$ in each term and has at most one derivative, is a variation}.

We take the variation of \eqref{eq:reg:clo}. With $X=\delta^0\Delta\zeta$ and $Y=\delta^0M$ we have $\partial\odot X+Y\cdot E_0(h)=0$, up to signs. If $h$ is a pure gauge then $E_0(h)=0$, hence $\partial\odot X=0$ and $X=0$. Thus every term of $X$ contains the curvature, and since $X$ has two derivatives it is linear in the curvature, with coefficients without derivatives. Then $\partial\odot X$ contains the first derivatives of the curvature, which do not appear in $Y\cdot E_0(h)$. These terms must vanish alone, i.e., if we consider the coefficients of $X$ as constants, $X$ is a solution of $\partial\odot X=0$ for every $h$. As before this is possible only if $X=0$. There remains $Y\cdot E_0(h)=0$, and $Y=0$, because the values of $E_0(h)$ in a point are arbitrary.

Now $\delta^0M=0$ and $M$ has no derivatives, hence $M$ does not contain $h$. It is zero for $k>2$, and for $k=2$ it depends only on $\xi$. Since $\delta^0\Delta\zeta=0$, by the fact above $\Delta\zeta$ is a variation, and a change of the name of $\xi$ removes it. For $k=2$ the equation \eqref{eq:reg:clo} says now that $M\cdot E_0(h)$ is a variation. But it is a polynomial in $\xi$ and in the curvature, hence $M=0$. Then $\delta^0\Delta\delta h=0$, and by the same fact a change of the name of $h$ removes $\Delta\delta$. Finally $\delta^0\Delta S=0$, and $\Delta S=0$ as in the last step of Theorem \ref{thm:ein:main}.
\end{proof}

For the count of the solutions, i.e., the number \eqref{eq:ein:count} we write the most general $S_1$, with $6220$ coefficients, and the most general $\delta^1$, and we evaluate \eqref{eq:ein:cons} for random values of the momenta and of the fields, which are integers modulo the prime number $2^{31}-1$. The rank of the linear system gives the dimension of the space of the solutions. With random points the rank can only be smaller than the true one, hence $711$ is an upper bound. The $710$ changes of names and the interaction of Einstein and Hilbert are independent solutions, and the bound is attained. The calculation is done for $g=1$, and it holds for every signature, because a linear change of coordinates, also complex, does not change the dimension. In three dimensions the same program finds $186=180+6$. There the linear theory depends only on the volume of $p,q,r$, it does not contain a metric, and it is the interaction that chooses the six numbers of $G$.

\backmatter
\IfFileExists{bib/all.tex}{\cleardoublepage\phantomsection
}{}
\cleardoublepage\phantomsection\addcontentsline{toc}{chapter}{Index}{\small\begin{theindex}

  \item 't Hooft, transition of, \hyperpage{188}
  \item $24$-cell, \hyperpage{31}
  \item $2I$, \hyperpage{27}
  \item $2O$, \hyperpage{27}
  \item $2T$, \hyperpage{27}
  \item $5$-cell, \hyperpage{18}
  \item $96$ rotations, \hyperpage{99}

  \indexspace

  \item action, \hyperpage{133}
    \subitem of the theory, \hyperpage{135}
  \item anomaly, \hyperpage{118}, \hyperpage{189}
  \item axes of a room, \hyperpage{57}

  \indexspace

  \item Born, rule of, \hyperpage{12}
  \item boundary of a figure, \hyperpage{111}

  \indexspace

  \item centre of a room, \hyperpage{53}
  \item character of dimension one, \hyperpage{219}
  \item charge quantisation, \hyperpage{128}
  \item chirality, \hyperpage{115}
    \subitem as a determinant, \hyperpage{116}
  \item Clifford algebra, \hyperpage{16}
  \item colour, \hyperpage{108}
    \subitem on the edges, \hyperpage{111}
  \item complete turn, sign of, \hyperpage{9}
  \item complex numbers, \hyperpage{124}
  \item connection, \hyperpage{121}
  \item coordinates $x_1,\dots,x_4$, \hyperpage{30}
  \item corner, \hyperpage{38}
  \item cosmological constant, \hyperpage{177}
  \item crystal
    \subitem made by a body, \hyperpage{26}
  \item cube
    \subitem and the heavy family, \hyperpage{146}
  \item current, \hyperpage{70}
  \item curvature
    \subitem missing angle, \hyperpage{163}
  \item cycle, \hyperpage{112}

  \indexspace

  \item dimension of a term, \hyperpage{99}
  \item Dirac equation, \hyperpage{66}
  \item Dirac matrices, \hyperpage{61}
  \item domain wall, \hyperpage{86}
  \item domain walls, \hyperpage{151}
  \item door, \hyperpage{49}
  \item double refraction, \hyperpage{105}
    \subitem of gravity, \hyperpage{171}
  \item doubling, \hyperpage{72}

  \indexspace

  \item electric charge, \hyperpage{109}
  \item equalities and zeros, theorem of, \hyperpage{143}
  \item exchange of two kinds, \hyperpage{122}
  \item exclusion principle, \hyperpage{109}
  \item exterior algebra, \hyperpage{109}
  \item extra waves, \hyperpage{170}

  \indexspace

  \item family of matter, \hyperpage{108}
  \item Feynman, sum over paths, \hyperpage{71}
  \item field of the kinds, \hyperpage{134}
  \item field with four elements, \hyperpage{41}
  \item fifth door, \hyperpage{52}
  \item figure on the edges, \hyperpage{111}
  \item finite groups of quaternions, \hyperpage{218}
  \item free parameters, \hyperpage{141}
  \item Fueter operator, \hyperpage{66}

  \indexspace

  \item gap, \hyperpage{94}
  \item gauge field, \hyperpage{121}
  \item gauge symmetry
    \subitem of gravity, \hyperpage{165}
  \item golden number, \hyperpage{29}
  \item group of the mirrors, \hyperpage{38}

  \indexspace

  \item hand, \hyperpage{61}
  \item handedness, \hyperpage{108}
  \item Higgs field, \hyperpage{116}, \hyperpage{134}
  \item hole, \hyperpage{43}
  \item Hurwitz quaternions, \hyperpage{31}
  \item hypercharge, \hyperpage{109}
  \item hypercube, \hyperpage{102}

  \indexspace

  \item identity, axis of the, \hyperpage{32}
  \item index, \hyperpage{196}
  \item isospin, \hyperpage{108}
    \subitem on the edges, \hyperpage{111}

  \indexspace

  \item kind of a corner, \hyperpage{39}

  \indexspace

  \item lattice constants, \hyperpage{155}
  \item layers, \hyperpage{87}
  \item lepton, \hyperpage{108}
  \item light or mixing, \hyperpage{103}
  \item light wave, \hyperpage{89}
  \item line
    \subitem preferred, \hyperpage{21}
  \item link, \hyperpage{39}
  \item loops of rooms, \hyperpage{55}
  \item Lorentz group, \hyperpage{79}

  \indexspace

  \item magnetic moment, \hyperpage{70}
  \item mass of the wall, \hyperpage{87}
  \item mass term, \hyperpage{115}
  \item matter field, \hyperpage{134}
  \item McKay graph, \hyperpage{67}
  \item mirror, \hyperpage{16}, \hyperpage{38}
  \item mirror families, \hyperpage{186}
  \item mode, \hyperpage{109}
  \item motion, \hyperpage{5}
    \subitem as product of mirrors, \hyperpage{16}
  \item motions of the crystal, \hyperpage{45}

  \indexspace

  \item names of the edges, \hyperpage{57}
  \item neutrino
    \subitem right-handed, \hyperpage{109}
  \item Newton's constant, \hyperpage{164}
  \item Nielsen and Ninomiya, theorem of, \hyperpage{187}

  \indexspace

  \item opposite edges, \hyperpage{110}

  \indexspace

  \item Pauli matrices, \hyperpage{61}
  \item phase, \hyperpage{11}
  \item Platonic solids
    \subitem groups of, \hyperpage{27}
  \item pole and flag, \hyperpage{11}
  \item poles, counting of, \hyperpage{217}
  \item potential
    \subitem of the Higgs field, \hyperpage{136}
  \item principle
    \subitem eighth, \hyperpage{164}

  \indexspace

  \item quark, \hyperpage{108}
  \item quarter turn, \hyperpage{190}
  \item quaternions, \hyperpage{6}
    \subitem as sums of motions, \hyperpage{20}
    \subitem unit, \hyperpage{215}
  \item quotient by $\mathbb Z_6$, \hyperpage{128}

  \indexspace

  \item reflection positivity, \hyperpage{75}, \hyperpage{138}
  \item Regge
    \subitem law of, \hyperpage{163}
  \item road, \hyperpage{123}
    \subitem with an arrow, \hyperpage{123}
    \subitem without arrow, \hyperpage{123}
  \item room, \hyperpage{49}
    \subitem lengths, \hyperpage{161}
  \item rotation
    \subitem and quaternions, \hyperpage{9}
  \item rotations
    \subitem from the interaction, \hyperpage{175}
  \item running of the couplings, \hyperpage{156}

  \indexspace

  \item Schl\"afli identity, \hyperpage{164}
  \item single trace, \hyperpage{135}
  \item six directions, \hyperpage{31}
  \item spin, \hyperpage{98}
  \item spinor, \hyperpage{61}
  \item square of the law, \hyperpage{88}
  \item Standard Model, \hyperpage{140}
  \item state, \hyperpage{5}
  \item sum of two motions, \hyperpage{8}
  \item superposition principle, \hyperpage{5}
  \item symmetric mass generation, \hyperpage{196}

  \indexspace

  \item test fields, \hyperpage{181}
  \item three families, \hyperpage{90}
  \item toll, the part $R$ of the law, \hyperpage{65}
  \item trace of a motion, \hyperpage{28}
  \item truncated octahedron, \hyperpage{150}

  \indexspace

  \item vacua
    \subitem as polyhedra, \hyperpage{148}
  \item volume of a space, \hyperpage{109}
  \item volume of mirrors, \hyperpage{16}
  \item volume, law of gravity, \hyperpage{167}

  \indexspace

  \item wave on the corners, \hyperpage{46}
  \item weak forces, \hyperpage{95}
  \item weak mixing angle, \hyperpage{153}
  \item weight of a door, \hyperpage{53}
  \item Weyl equation, \hyperpage{66}
  \item Weyl point, \hyperpage{187}
  \item Wilson term, \hyperpage{65}

\end{theindex}
}
\end{document}